\documentclass[11pt,oneside]{article}
\usepackage[paperwidth=7.55in,paperheight=10.3in,left=.93in,right=.93in,top=1.03in,bottom=.97in,headheight=15pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,fancyhdr}
\definecolor{ocean}{HTML}{135771}
\definecolor{ink}{HTML}{193245}
\usepackage[colorlinks=true,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,bookmarksnumbered=true,pdfauthor={David Ganz},pdfkeywords={polynomial transducers, undecidability, border rank, catalecticants, retractions, Turing degrees},pdftitle={Finite tests for computational universality, NP-hard border rank on smooth cubics and a universal five-manifold}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\fi
\begin{document}

\thispagestyle{plain}
\begin{center}
{\sffamily\bfseries\color{ink}\LARGE
Finite tests for computational universality,\\[3pt]
NP-hard border rank on smooth cubics\\[3pt]
and a universal five-manifold\par}
\medskip
{\large David Ganz}\qquad December 2026
\end{center}
\begin{abstract}
When does a system of integer measurements acquire the power to express arbitrary computation? For polynomial updates with finite residue control, we compute two finite lists of experiments that locate the transitions from affine feasibility to Boolean constraints and then to definable multiplication and undecidable feasibility. Under an explicit size convention the three regimes are in P, NP-complete and computably enumerable complete. We realize these same transitions on a common binary input in two fixed tensor formats, systems of bilinear differences, group equations and retractions of one open five-manifold onto marked spheres. All the constructed group systems are soluble in every finite quotient, and every compact stage containing the marked sphere admits a retraction.

We also give finite equivalence tests for polynomial register tree transducers valid simultaneously over all commutative rings and resource budgets. Polynomial consequences of the experiments admit two exact geometric comparisons, by normalized counts of lifts on catalecticant rank loci and by Turing reducibility of attainable sphere degrees. Every singularity type of finite type over the integers occurs on the rank loci at all interior splits of a single form of sufficiently high degree, with optimal rank growth exponents for concise forms. On the topological side, every effectively closed subset of Baire space occurs as the space of path components of retractions, with a continuous section and a common weak homotopy type for the components. A separate polynomial-time reduction gives a constant NP-hardness gap for border rank of sparse symmetric tensors defining smooth hypersurfaces in every fixed odd degree at least three.
\end{abstract}
\medskip
\noindent{\small\textbf{Reading guide.} The first section develops the argument in eleven steps. Theorems~\ref{root:unify} and~\ref{root:common} join the algebraic and topological constructions. The final section distinguishes earlier results, extensions and limits of the applications.}

\clearpage
\section{A guided introduction in eleven steps}\label{root:intro}

Suppose a device has two integer inputs. You may ask it for the area of the parallelogram spanned by $(x,ax)$ and $(y,by)$, with a sign for the orientation. What can you compute with this device? If it is a component of a much larger system, how would you find out? If the same operation could be built out of sphere maps or out of low-rank tensors, would that answer survive the change of language?

The area is $(b-a)xy$. If $a=b$ it tells us nothing. Otherwise a single comparison with $(b-a)z$ tests whether $xy=z$. If our other resources include integer linear equations and existential variables, this already lets us ask whether an arbitrary polynomial has an integer zero. It can be easy to recognize that a device is strong enough to pose an undecidable problem.

The example has three features worth retaining. First, the answer depends on what can be read, including cancellation. Second, a nonzero measurement is useful because we can \emph{compare} it with another one. Third, the assertion about undecidability uses a very particular freedom to compose measurements. We will keep these distinctions even when the device has an infinite set of possible operating instructions.

\subsection*{1. Decide which answer has to survive}

Imagine that the input is a graph. We can ask whether it is three-colourable, ask for a colouring, count the colourings, or require two people who see different edges to agree on the colours at common vertices. A solver for the last task gives a colouring. An existence theorem for every individual view may fail to give a common choice.

Put the possible answers above the input $x$ in a set $W(x)$. Think of a reduction as moving to an input $F(x)$ in a second problem. A reliable decoder must turn \emph{any} permitted answer over $F(x)$ into one over $x$. For counting we also need to know how many answers lie above each original one. For continuous selection we need to know whether the answer can be followed as $x$ moves.

For example, in Section~\ref{root:strategy} one construction has exactly six graph colourings above every satisfying truth assignment. The six are the possible names for the colours. Another construction has exactly one independent set of the required size above each assignment. This is enough information to translate a sum over witnesses or to transfer a uniform distribution on a nonempty finite solution set. A graph that merely detected satisfiability would require a separate argument for either use.

\subsection*{2. Price the observations before searching for answers}

Suppose a hidden object answers yes-or-no questions. Looking at all its answers partitions the objects into classes. A strategy using only those questions must be able to return one correct answer common to every object of a class. There is a useful converse when the objects are all models of a first-order theory and the tests and correctness conditions are formulas. If the full information would suffice, a \emph{finite} tree of questions already suffices. The proof uses compactness twice, first to recognize one safe answer locally and then to cover all objects by finitely many such regions.

How would we certify that a proposed tree costs as little as possible? Exhibit a few objects on which every cheaper tree fails. Theorem~\ref{root:cost} bounds the number needed by a dimension. Expand each path as a product of bits and their complements. Only products whose total price is affordable can occur. This counts the information available to the tree even when the choice of later questions depends on earlier answers.

\subsection*{3. Test for an interaction that is actually visible}

For an output $f$, compare the effect of two changes made together with the sum of their separate effects:
\[
        D_f(r;x,y)=f(r+x+y)-f(r+x)-f(r+y)+f(r).
\]
An affine output always gives zero. For $f(t)=t^2$ the answer is $2xy$. But for $f(t)=t\bmod 2$, treated as an integer in $\{0,1\}$, taking $r=0$ and $x=y=1$ gives $-2$. The latter instrument sees a discrete choice, yet on each parity class it is constant. We need a second test.

Make both changes multiples of the control modulus $m$. This keeps the computation on one polynomial branch. For the finite grammars of Section~\ref{eng:start} a surviving interaction there recovers multiplication by repeated differences and a comparison with an integer multiple. If interactions survive only across branches, all finite Boolean relations become available but feasibility still translates to Presburger arithmetic. With neither interaction we have affine integer systems. The striking direction is that a single failure of affinity in the middle case suffices to build a Boolean alphabet. The proof has to produce that alphabet using only the permitted equalities and existential variables.

\subsection*{4. Replace an infinite search by actual finite tests}

A library of finitely many rules can build arbitrarily large expressions. Testing expressions up to some convenient depth could miss the first interaction. Instead keep the polynomial value $g(a)$ of a test in the parameters and attach a monomial to its resource cost $b$:
\[
                               g(a)z^b .
\]
Multiplying by another cost monomial expresses that a test remains available with more resources. Taking polynomial combinations records consequences of tests. The resulting ideal has finitely many generators. The real difficulty is knowing when enough experiments have been seen. There can be long intervals in which nothing new happens.

Sections~\ref{eng:finite} and~\ref{eng:integral} give a terminating test for completeness of a candidate list. The list consists of actual experiments and works for all budgets. A separate consequence is worth emphasizing. Given two finite-control tree machines with polynomial register updates, one can print a finite list of input trees and pairs of runs \emph{before being told the coefficient ring}. Comparing the indicated outputs suffices over the complex numbers, over integers modulo four and over any other commutative ring with identity. The mixed characteristic argument in Theorem~\ref{eng:transducers} handles the difficult case of this assertion. Even on words, finiteness does not give a primitive recursive bound on the required height (Proposition~\ref{eng:large}).

\subsection*{5. Locate the boundary by removing operations}

Consider a binary tree of polynomial depth whose labels are supplied by a small circuit reading a node address. There can be exponentially many leaves. OR lets us ask if one leaf succeeds. AND lets us ask if every leaf succeeds. Iterating both in arbitrary order gives the choices in a quantified Boolean formula. XOR counts success modulo two. NAND already supplies both of the first two operations. Applying it to a duplicated input gives negation, and negation converts NAND into AND and converts AND into OR by De Morgan's rule.

We can ask which collections of permissions make each operation possible. For example, one permission may enable OR, another may enable AND, and a third may provide only copying. With neither of the first two the answer can be read along one path in this example. With just one we obtain NP or coNP completeness. With both we obtain PSPACE completeness. There is a classification with five rows when parity is included (Theorem~\ref{eng:eval}). It includes every subset of the sixteen binary Boolean tables. Theorem~\ref{eng:gates} goes in the reverse direction, building a single commutative operation with optional constants to realize every allowed diagram of the three gates.

The upper bounds are as important as the simulations. If a physical system can simulate NAND, it may have additional dynamics quite unrelated to Boolean evaluation. Deleting a known implementation need not remove all implementations. We return to this point for Newtonian prediction in Section~\ref{root:motion}.

\subsection*{6. Recover arithmetic even when the coordinates are hidden}

In the area example we could hand the device a vector of our choosing. Now imagine that all vectors are unknown. We may only demand a prescribed difference between two readings of the same bilinear pairing $B$. Can a solver hide the computation by choosing a different basis?

We ask for the whole table of pairings of two bases, measured relative to an extra unknown origin. A rank argument forces the origin to be correct after invisible directions are removed. The two lists of vectors must actually form integral bases. We can therefore work in the solver's own coordinates. An array of readings represents an endomorphism with an adjoint, composition multiplies such arrays, and commuting with a fixed finite list isolates a commutative ring. This is how a vector-valued operation with no distinguished scalar output recovers arithmetic.

Here the earlier solution of Manin's bilinear problem \cite{rootManin,rootGanz} is a starting point. Theorem~\ref{root:diff} retains undecidability with only differences, bounded occurrences and bounded pathwidth, even when the systems have compatible answers modulo every integer. Theorem~\ref{root:growth} implements those rows by one fixed word pattern in every finitely generated group of polynomial growth that is not virtually abelian. Every finite quotient can return yes.

\subsection*{7. Pass through a limit without losing the witness}

A tensor has rank at most $r$ when it is a sum of $r$ products. Over the complex numbers its border rank is at most $r$ if such sums can approach it arbitrarily closely. The individual products can diverge. Trying to extract a colouring or cover by reading their limiting coefficients is unsafe.

For a graph $G$ with $m$ edges we use a tensor with a private coordinate for each edge and one shared coordinate. Choosing an endpoint at each edge creates a correction term. All corrections using the same endpoint can be purchased together. A vertex cover of size $k$ gives a decomposition with $m+k$ terms. In reverse, keep a \emph{plane} on which the rows of a matrix pencil satisfy a closed identity. Planes of a fixed dimension live in a compact space, so the identity survives the limit. On that plane the endpoint coordinates of each edge must be dependent. A basis of independent coordinates therefore names an independent set.

This explains the identity $\underline R(T_G)=m+\tau(G)$ of \cite{trnGanzGap}, with $\tau$ the minimum vertex-cover size. The proof in Section~\ref{trn:start} also gives the obstruction for border cactus rank. A more involved form of recovery gives Theorem~\ref{trn:smooth}. Even a sparse symmetric tensor with entries zero or one defining a smooth projective hypersurface can encode a constant factor gap between a positive bound on symmetric border rank and a negative bound on ordinary border rank.

\subsection*{8. Ask who can find a decomposition}

Suppose two people know the minimum length of a decomposition. Alice must announce its left vectors using her private input, and Bob its right vectors using his. They succeed when the resulting simple matrices integrally span all the required slices. Is knowing the length useful for agreeing on the vectors?

In Theorem~\ref{trn:exchangeThm} the minimum length is always $r^k$ for $k$ simultaneous copies. A public integer determines which of two situations applies. In one, local choices already suffice. In the other, a minimum list reveals information about both parties' data, forcing almost the cost of exchanging the data when the input alphabet is large. One extra product \emph{in total} eliminates communication at every power. The set of public integers in the first case can be any computably enumerable set, for a suitable choice of the family.

Theorem~\ref{trn:twoThresholds} also gives a precise connection back to step 3. Two fixed tensor formats, with one public integer carrying the input, display the same two arithmetic transitions. For a fixed prefix identifying the library, parameters and inventory, the decisions are in P, NP-complete or computably enumerable complete in the three respective regimes under the size convention of Section~\ref{eng:size}.

The same numerical slogan about one extra term would be false for another question. If the cost is the excess of integral spanning width over the dimension of a lattice, independent obstructions can multiply. Theorem~\ref{trn:exp} exhibits exponential excess even as the ratio of width to dimension tends to one. The distinction is between the cost of coordinating witnesses of a known size and the existence of witnesses of that size at all.

\subsection*{9. Keep the equations, including their infinitesimal information}

The measurements $axy$ and $a^2xy$ switch on at exactly the same integer parameters. Over a ring containing an element $\epsilon\ne0$ with $\epsilon^2=0$, they are different at $a=\epsilon$. The ideals $(a)$ and $(a^2)$ remember this. If one retains only the set of parameter values over a field at which the device is silent, the difference disappears.

A catalecticant is a matrix built from coefficients of a form. Its rows and columns are indexed by monomials of complementary degrees. Whenever two products of monomials are equal the corresponding entries coincide. Could such a simple pattern remember a complicated system of equations? Theorem~\ref{geom:main} shows that a single rank inequality on such a matrix can have every local singularity type of finite type over the integers. The same form works at all the interior splits. Even the ranks can grow with the smallest possible exponents. The degree is taken sufficiently large for the singularity under consideration.

Smooth changes of variables can introduce irrelevant free choices. We account for them by counting lifts of a fixed residue point and dividing out the tangent contribution. Theorems~\ref{geom:detect} and~\ref{geom:effective} turn the question whether one family of experiments forces another into comparisons of these numbers. This is a use of singularity theory to test consequences of equations. Its computational cost is different from that of the graph reduction.

\subsection*{10. Turn infinitely many choices into the topology of one space}

A map to a two-sphere gives integers by restriction to embedded two-spheres. We want those integers to be the coordinates of an entire witness. Whitehead products let us impose quadratic conditions on degrees. A sequence of nested compact five-manifolds carries one more integer per stage, with a recurrence that forces all of the conditions at once. Each finite part can be solved backwards. The infinite system demands a single integer with prescribed residues at every prime.

Consider a machine listing forbidden finite beginnings of an integer sequence. On one fixed manifold, changing the marked two-sphere according to the machine selects precisely the infinite sequences avoiding all those beginnings. Each allowed sequence specifies one path component of the space of retractions onto the mark. We can even select actual maps continuously. Every component has the same higher homotopy groups, regardless of which machine was chosen. Thus all the variation in weak type is visible already in the space of components (Theorem~\ref{root:witness}).

\subsection*{11. Compare the power of two systems in a different language}

Finally suppose two programs list enabled operations. We want to know whether the first list is contained in the second. To turn this into a comparison by arbitrary oracle algorithms, give each operation its own undecidable problem that cannot be computed even from all the other problems together. The delicate point is that the \emph{list itself} might reveal too much. We require each query to name the stage at which its operation was first enabled. That part of the query can now be verified by finite simulation.

One family of spheres records the resulting problems at prime degrees. A second records them in a unique cohomology class. On the first family almost every integer is attainable. On the second every integer is attainable. Nevertheless inclusion of the original lists is equivalent both to reducibility of the first degree sets and to reducibility of the second recovery problems (Theorem~\ref{root:orderthm}). Taking the lists to enumerate polynomial consequences closes the connection to step 4.

There is a further change of quantifier. Instead of asking whether an individual challenge has an answer, require a Borel rule giving one for every challenge. Section~\ref{root:select} implements this question by two equalities of degree streams. Every challenge has answers, with the same space of components in every case. The set of parameters admitting such a rule is nevertheless complete at the second existential level of the boldface projective hierarchy.

\medskip
These steps describe what we mean by the \emph{universal engine} in this paper. Its mathematical content is a collection of constructions with explicit hypotheses, comparison theorems and recovery maps. Theorem~\ref{root:unify} gives several equivalent tests for the same order, including one by smooth diagrams and one by oracle computations. Theorem~\ref{root:common} carries a single binary decision problem through all four settings. Each application needs its own proof that the intended observations are available.

\clearpage
\tableofcontents
\clearpage

\section{What constitutes a solution?}\label{root:strategy}

There are two elementary reasons to start with a relation. A computation can have several correct outputs, and a reduction can preserve some features of those outputs while destroying others. Both phenomena occur even for three colours.

Let $X$ be a set of instances, $A$ a set of answers, and $W(x)\subseteq A$ the correct answers. In the geometric examples these will be points of spaces with specified coordinates. For now even the empty fibre is allowed. The feasibility set is $\{x:W(x)\ne\varnothing\}$. A decision procedure is asked to compute its characteristic function. A selection procedure on the feasible instances is asked to produce an element of $W(x)$. A third problem, given a parameter $p$, asks whether a whole family $x\mapsto W(p,x)$ admits a selector of prescribed regularity. Theorem~\ref{root:borel} will separate the last two quantifier patterns on a fixed space.

A family of readings $r_q:X\to B_q$ defines an equivalence relation on instances by equality of every reading. For a subset $S\subseteq X$ an answer depending only on the record can exist only if every nonempty equivalence class $D$ in $S$ has
\[
                           \bigcap_{x\in D}W(x)\ne\varnothing .
\]
With ordinary choice this is also sufficient for a set-theoretic rule. This condition is stronger than pairwise intersection. The three subsets of size two of a three-element answer set give a counterexample with a constant observation.

There is an exact comparison interpretation. If the record $r$ is a function of the record $s$, then every decision possible from $r$ is possible from $s$. Conversely apply the latter statement just to the tests $r(x)=b$ for single values $b$. They separate distinct $r$-records, so $r$ factors through $s$ on realized records. This argument is the deterministic, unrestricted version of an information comparison. Randomized statistical experiments require a different theorem \cite{rootBlackwell}. Even here the existence of a factor as a function of sets says nothing about an effective procedure for evaluating it.

\subsection{From a complete record to the exact cost of a finite strategy}

For bit readings let $c_q$ be nonnegative integer costs. A tree queries a bit at each internal vertex and gives a single answer at each leaf. Its price is the maximum sum on any root-to-leaf path, even one inconsistent with the instances. Write $V(S)$ for the least price of a finite tree correct on $S$, with infinity if none exists, and take $A$ nonempty. At a node reached on $D$, a leaf suffices exactly if there is a common answer. Otherwise the recursion for a finite tree pays $c_q$ plus the larger price on the two slices $D\cap r_q^{-1}(i)$. This is the usual minimax recursion for decision trees \cite{rootBDW,rootHR}. For zero costs the recursion is interpreted through finite trees, since repeating a free test forever would solve nothing.

\begin{theorem}[Two finite certificates]\label{root:cost}
Suppose $S$ consists of all models of a first-order theory $T$, with fixed formulas for the readings and the validity of each answer. Free parameters can be treated as constants. Then the common-answer condition for complete records is equivalent to $V(S)<\infty$. In that case finitely many axioms of $T$ already give exactly the same optimum.

For arbitrary worlds, suppose $k=|A|<\infty$ and there are finitely many questions costing at most $b$. Define
\[
 d_b=\dim_{\mathbb Q}\operatorname{span}
       \left\{\prod_{q\in J}r_q:\sum_{q\in J}c_q\le b\right\}
                  \quad\text{as functions on } S ,
\]
including the empty product. If $V(S)>b$, some $W\subseteq S$ with $|W|\le1+(k-1)d_b$ has $V(W)>b$.
\end{theorem}
\begin{proof}
For $x\in S$ choose an answer $a$ common to its full record. Append all the signed reading sentences true at $x$ and the assertion that $a$ fails to $T$. There is no model. Compactness \cite{rootMarker} yields a finite conjunction $P_x$ of the signs forcing success of $a$ on models of $T$. These cylinders cover $S$. Apply compactness to $T$ with all $\neg P_x$ to obtain a finite subcover. Read the combined finite list, returning the answer of the first satisfied cylinder, with an arbitrary default at impossible records. The reverse implication follows by running identical records down the same path. For a minimum-price tree, each leaf implication from its signed path conditions to validity uses only finitely many axioms, again by compactness. Retain their union. The same tree works and the class of worlds only grows, so the price stays optimal.

For the second part remove repeats on a path by following the already known branch. There are now only finitely many trees of price at most $b$. Take one failing world per tree and shrink the resulting set to a minimal obstruction $W$. For each $w\in W$ a tree correct on $W\setminus\{w\}$ must have error vector $e_w$ on $W$. Let $p_a$ denote the indicator that such a tree returns $a$ and $f_a$ the indicator that $a$ is wrong. Each $p_a$ is a sum of products of readings and their complements on paths. Expanding gives only the affordable monomials. Fix $a_0\in A$. Every error vector lies in the span given by
\[
                f_{a_0}+\sum_{a\ne a_0}p_a(f_a-f_{a_0}).
\]
This span has dimension at most $1+(k-1)d_b$ and contains the independent vectors $e_w$. This proves the bound.
\end{proof}

For a positive finite optimum $v$, take $b=v-1$. Under the finiteness assumptions, a tree over a finite fragment and this finite obstruction trap $v$ from opposite sides. The models in the obstruction need not themselves be finite. The distinction is material. Take worlds indexed by $\mathbb N$, readings $r_q(n)=[q=n]$, and ask for parity. Every full record determines the answer. Following the all-zero path of any finite tree leaves both parities possible. This family does not contain a world realizing the finitely consistent all-zero type.

\begin{example}[A price that survives a change of description]
For all $n$-bit strings take the goal to be their parity, with bits of positive prices $c_1,\ldots,c_n$. Any reachable leaf omitting a bit would contain an opposite pair, so the price is $\sum c_i$. At budget just below that sum, the affordable monomials span the proper squarefree monomials, of dimension $2^n-1$ by triangular evaluation on subsets. The estimate in Theorem~\ref{root:cost} gives $2^n$. This upper bound on obstruction size need not be attained. For $n\ge2$ the origin and its $n$ unit neighbours already require all bits on the path of the origin.
\end{example}

For a sharp example with $d_b=1$, let there be $k$ worlds and $k$ answers. In world $i$ only answer $i$ fails. With no affordable informative question every proper subset admits a common answer, while all $k$ worlds are necessary to obstruct one.

\subsection{Composition, fibres and adaptive use}

For relations $W$ on $X$ and $V$ on $Y$ an instance map $F:X\to Y$ together with maps
\[
       E_x:W(x)\longrightarrow V(Fx),\qquad
       D_x:V(Fx)\longrightarrow W(x)
\]
preserves feasibility in both directions. The decoder must work for \emph{every} permitted response. A section has $D_xE_x=1$ and a bijection has also $E_xD_x=1$. If fibres are finite, call the decoding multiplicity $m_x(w)=|D_x^{-1}(w)|$. With the indicated effective or continuous maps the one-call use of $D$ is a familiar reduction between multivalued functions \cite{rootBG}. Encoders, multiplicities and uniform bounds on size are extra data. The following rules make explicit which data one has to prove for a composition.

\begin{proposition}\label{root:compose}
For a second such pair $(E',D')$ along $F'$ the composite has encoder $E'_{Fx}E_x$ and decoder $D_xD'_{Fx}$. Sections compose. Finite multiplicities obey
\[
                   m''_x(w)=\sum_{v\in D_x^{-1}(w)}m'_{Fx}(v).
\]
In particular uniform multiplicities multiply. If a target query on the represented instances can be simulated by a source tree at cost at most $\alpha$ times its price and terminal answers can be decoded at additional cost at most $\beta$, a target strategy of price $v$ gives a source strategy of price at most $\alpha v+\beta$. Two such bounds compose as affine functions, with the outer simulation applied last to the numerical cost.
\end{proposition}
\begin{proof}
The identity on a source witness follows by canceling the inner decoder and encoder first. Partition a composite fibre by its intermediate witness. For the price bound graft a simulation at each query vertex, attaching the appropriate continuation at each simulation leaf. Attach a decoder at every final leaf. Along every path the queried target prices sum to at most $v$. This proves the claim including impossible paths if the simulations have the stipulated tree prices.
\end{proof}

An existential projection of a relation gives no canonical section, even when every nonempty fibre is finite. A representative example is the cover $z\mapsto z^2$ of the complex unit circle. A continuous section would give $2\deg(s)=1$. We shall encounter a stronger failure in which even Borel selection can be impossible.

\subsection{A fully costed passage from logic to a graph}

The purpose of this calculation is to give the reader an exact point at which to stop carrying counts into geometry. Parsimonious reductions to colouring, including stronger planar results, are well established \cite{rootBarb}. We give the local truth table to fix the convention on labelled colours. The term functional below means unique internal values once the inputs and the palette are fixed.

\begin{proposition}\label{root:colors}
From a CNF formula one can construct in linear combinatorial size a simple graph with exactly six labelled proper three-colourings per satisfying assignment, with linear-time conversion in either direction. A second simple graph of maximum degree five has an independent-set threshold with exactly one feasible set per assignment. The conversions include unused variables.
\end{proposition}
\begin{proof}
Use a triangle $F,T,B$ and one adjacent pair for the two literals of each variable, both joined to $B$. With the palette fixed these are opposite Boolean values. Join a unit literal to $F$. An empty clause is represented by a vertex adjacent to the whole palette.

For Boolean inputs $x,y$ make fresh vertices $a,b,c,z$, triangles $(x,a,b)$ and $(b,c,z)$ and edges $Fa,Tb,yc,Bz$. The unique possibilities are
\[
\begin{array}{cc|cccc}
 x&y&a&b&c&z\\ \hline
 F&F&T&B&T&F\\
 F&T&T&B&F&T\\
 T&F&B&F&B&T\\
 T&T&B&F&B&T
\end{array}
\]
Indeed the first triangle and its pins force $a,b$. When $b=B$ the second triangle forces $c$ opposite to $y$ and $z=y$. When $b=F$ it forces $z=T$ and $c=B$. Thus $z=x\lor y$. Chain the construction in each clause and join the final output to $F$. Each satisfying input extends uniquely for each of six palettes, including when literals repeat. If there are $n$ variables, $g$ binary gates, $h$ clauses of width at least two, $u$ distinct unit literals and $e$ indicating the presence of an empty clause, the counts are
\[
                 3+2n+4g+e,\qquad 3+3n+10g+h+u+3e .
\]
The only repeated pins to suppress are the unit tests.

For the second graph, shorten clauses of width exceeding three by replacing the first two literals with their OR, using the three defining clauses for the new bit. The extension is unique. An empty clause can be handled by a triangle with threshold two. Otherwise, for each variable with $t$ occurrences make an even cycle with $t+2$ consecutive pairs, each ordered false then true. Assign distinct pairs to occurrences. In each clause make a clique with one vertex per position. Join choice $j$ to the vertex making its occurrence false, and to the vertices making any earlier occurrence in the clause true.

The threshold is the number of pairs plus the number of clauses. At most one vertex can be taken from each pair or clique. At threshold every cycle must alternate, since choosing true forbids the next false. This gives one bit per variable. A choice vertex is now available precisely at the first true literal in its clause. This proves the bijection. Each cycle vertex has two cycle neighbours and at most two choice neighbours. A choice has at most two clique neighbours and at most three tests. This verifies size and degree bounds. Taking complements gives the corresponding vertex-cover statement.
\end{proof}

As a running example the single clause $x\lor y$ has three models. The graph has eleven vertices and twenty edges and eighteen labelled colourings. If $x$ is pinned false only six remain. In the tensor construction of Theorem~\ref{trn:graph} what continues through the reduction is a threshold assertion. Even a single nonzero simple tensor has infinitely many factorizations over $\mathbb C$ by rescaling factors. Multiplying a count by six makes sense at the graph stage. Dividing a number of decompositions by six does not follow.

\subsection{An application with quantifiers in the opposite order}\label{root:fair}

Let a finite menu of allocations be given. An allocation $a$ is good at a valuation vector $x\ge0$ exactly when $r\cdot x\ge0$ for all $r$ in an explicit finite set $R_a$ of integral rows. For example for indivisible goods, take one coordinate for every observer and good. Each comparison of the observer's own bundle with a rival bundle after removal of one good gives such a row by subtracting incidence vectors in the observer's coordinates. Requiring every such comparison, including removal of zero-valued goods, gives the corresponding strong envy condition. The general existence problem for fair division has a much wider literature \cite{rootEFX}. We ask here for a finite certificate for a \emph{specified} menu.

\begin{proposition}\label{root:menus}
The assertion $\forall x\ge0\ \exists a\ \forall r\in R_a,\ r\cdot x\ge0$ holds if and only if for each choice of one row $r_a$ per allocation the origin lies in the convex hull of the rows $-r_a$ and the positive coordinate vectors. In dimension $d$ a positive certificate for each choice needs at most $d+1$ vectors. If the assertion fails it fails at a strictly positive integer point for a nonempty set of coordinates.
\end{proposition}
\begin{proof}
Negate the assertion, choosing one strictly failing comparison per allocation. A sufficiently small common positive perturbation of all coordinates preserves the finitely many strict inequalities, so seek a point having positive inner product with every vector listed. This exists precisely when the origin is outside their convex hull. For a nonempty hull use its nearest point to the origin as a strict separating normal, by differentiating squared distance toward any vertex. For an empty list there are no inequalities. Conversely a convex combination equal to zero excludes a strict normal. Rational approximation and clearing denominators give the integer witness. A minimal convex combination uses affinely independent vectors, since any dependence permits decreasing one positive coefficient to zero while preserving nonnegativity and the sum. This proves the size bound, also a form of Carath\'eodory's theorem \cite{rootConvex}. Empty menus or allocations with no rows follow by the empty quantifier conventions.
\end{proof}

For $d\ge1$ the failing choice can itself be sent to the graph of Proposition~\ref{root:colors}. Introduce one bit per option and require exactly one per allocation, by an at-least-one clause and pairwise exclusions. Forbid any partial choice whose negatives together with coordinate vectors already certify zero using at most $d+1$ vectors. Test these small systems exactly by rational linear algebra on affinely independent sublists. A surviving assignment gives a strictly failing normal by the proposition. The number of sublists is polynomial in the explicit menu size for fixed $d$. The graph therefore counts bad choices up to the factor six. It does not count valuations, and the number of allocations in a succinct fair-division problem may itself be exponential. This is why quantifier order and the size convention for the menu are part of the assertion.

\clearpage
\section{From observable differences to computation}\label{eng:start}

Suppose an experiment returns the determinant of two hidden columns
\[
           (x,ax)^{\mathsf T},\qquad (y,by)^{\mathsf T}.
\]
Its output is $(b-a)xy$. At $a=b$ the instrument is useless. At any
other fixed integer pair the equation saying that the output equals
$(b-a)z$ defines multiplication on the original integers. A
second instrument reading $x\bmod 2$ supplies a binary choice at
\emph{every} setting. Its graph belongs to Presburger arithmetic. No
number of uses of that graph and affine integer equations will define
multiplication, even if arbitrary first-order quantifiers are allowed.

Three distinctions in this example will matter throughout.
\begin{enumerate}
\item A multiplication in the mechanism can cancel before reaching the
observer. A classification by the names of the internal instructions
would miss the diagonal.
\item A nonaffine output can support all finite Boolean constraints
while remaining too weak for Diophantine universality.
\item Replacing $b-a$ by $(b-a)^2$ leaves the classification at every
integer pair unchanged. It changes what is observable to first order
at the diagonal.
\end{enumerate}
We will decide the first two issues over an entire family of experiments
of unbounded depth and give a finite description that retains the third.
The decision concerns the expressive power of the family. In one of
the cases recognized by the algorithm, deciding individual systems
of equations in the resulting language is impossible.

\subsection{The interface}

Fix $m\ge1$ and a resource dimension $d\ge0$. A library consists of
a finite many-sorted tree grammar. Each sort carries a tuple of integer
registers of fixed length and a control label from a fixed finite set.
A production has a list of child sorts, a parent sort, and access to
three kinds of integers besides the child registers.
\begin{enumerate}
\item A tuple of fresh inputs, local to this occurrence of the production.
\item A tuple $p$ of variable inputs shared across the entire tree.
\item An external tuple $a$ of parameters fixed throughout an instance
of the classification.
\end{enumerate}
The arities of these tuples are fixed in the finite description, the
first possibly depending on the production. The rule selects a branch
by the child labels and residues modulo $m$ of the available integers.
In every branch it supplies a fixed parent label and polynomial register
updates with integer coefficients. The rule is total. Nullary rules are
permitted. A scalar root readout has the same format and may be included
as a last rule. Additional regular restrictions on tree shapes can be
incorporated by a product with a finite tree automaton. Admissibility of
a tree is independent of the values presented to it.

A production has a fixed cost in $\mathbb N^d$, where $\mathbb N$ includes
zero. Add costs over occurrences. An inventory $s$ enables an experiment
$T$ when its cost $b(T)$ is at most $s$ coordinatewise. We permit
infinite entries of $s$ by omitting those bounds. Once enabled,
an experiment can be used as many times as desired in a formula.
The inventory pays for access to a readout. A total-cost bound on
a whole formula would give a different problem.

At a fixed $a$, a legal tree defines a scalar map
$f_T:\mathbb Z^{n(T)}\to\mathbb Z$. Its list of arguments counts $p$
only once. The visible language has integer affine equations, constants,
and graph atoms $y=f_T(x)$ for the enabled experiments. Only the
input and output ports are available. A formula can identify ports,
including those on distinct atoms. Each graph atom specifies its tree
explicitly. We use \emph{feasibility} for existence of a solution of
a finite conjunction of these atoms. An existentially quantified
conjunction used to define a relation is also called a primitive
positive definition. Internal existential variables of one definition
are renamed when it is used at several places.

The distinction between $p$ and $a$ is essential. For a readout
$p x$ with two variable arguments, multiplication is already present.
For $a x$ at fixed $a$, the operation is linear for every specialization.
Likewise, replacing a shared variable by many independent ones changes
the function being classified.

\subsection{Two tests}

Write
\[
 D_f(r;x,y)= f(r+x+y)-f(r+x)-f(r+y)+f(r).
\]
We call $D_f(0;x,y)$ the global test and $D_f(r;mx,my)$ the local test.
The term local here means within a residue class. All displayed
arguments are integer vectors of the appropriate length. Denote the
two tests by $G,L$, respectively. A test is active at a stock if some
affordable experiment and some choice of its test arguments give a
nonzero answer. The identity
\begin{equation}\label{eng:nesting}
 D_f(r;mx,my)=D_f(0;r+mx,my)-D_f(0;r,my)
\end{equation}
implies that $L$ can be active only when $G$ is active.

\begin{theorem}[Visible arithmetic]\label{eng:activation}
Fix a library and an integral specialization. At every stock exactly
one of the following descriptions applies.
\begin{enumerate}
\item If $G$ is inactive, the visible graph equations reduce to affine
integer equations. Feasibility is decidable and every unary set defined
by a primitive positive formula is empty or a coset of a subgroup of
$\mathbb Z$.
\item If $G$ is active and $L$ inactive, every finite Boolean relation
has a primitive positive definition on a definable copy of
$\{0,1\}$. The whole language translates to Presburger arithmetic.
Feasibility is decidable and NP-hard.
\item If $L$ is active, multiplication on $\mathbb Z$ has a primitive
positive definition. Feasibility is complete for the computably
enumerable sets under computable many-one reductions. First-order
truth is computably many-one equivalent to true arithmetic.
\end{enumerate}
For the explicit size convention of Section~\ref{eng:size}, the first
two feasibility problems are in P and NP-complete, respectively.
There is an algorithm computing the two antichains of minimal enabling
stocks, with witnessing trees and arguments. In fact a single finite
pool of experiments suffices for all integral specializations, using
polynomial tests on the residue branches of $a$.
\end{theorem}

We first prove the interpretation assertions. The algorithmic assertion
will follow from Theorem~\ref{eng:ideals}, which computes more than
the classification requires.

\begin{lemma}[Affine pieces]\label{eng:pieces}
A readout is polynomial on each residue class in the quotient
coordinates. Its global test vanishes identically precisely when it is
affine over the integers. Its local test vanishes identically precisely
when each residue piece is affine.
\end{lemma}

\begin{proof}
Fix all input residues, including those of the shared tuple. By
induction every control label and every intermediate register residue
is determined. On substituting $r+mx$ for the arguments, every update
is consequently a fixed integral polynomial applied to integral
polynomials. For any function on $\mathbb Z^n$, vanishing of the global
test says exactly that $f-f(0)$ is additive. An additive map is given
by its values on the standard basis. Apply the same argument to
$x\mapsto f(r+mx)$ for each representative $r$. An affine function
on that entire grid determines its representing polynomial uniquely,
since a polynomial in characteristic zero vanishing on the integer
grid vanishes identically by induction on the number of variables.
\end{proof}

\begin{proof}[Interpretations in Theorem~\ref{eng:activation}]
In the first case recover the affine map of each tree by evaluating
at zero and the basis vectors. Smith normal form solves integer linear
systems. Their solution sets are empty or translates of kernels, and
the image of a coset under a coordinate projection is again a coset.
In particular a nonempty finite unary set so obtained is a singleton.
Arbitrary first-order formulas translate to Presburger arithmetic.

In the second case, listing the finitely many residue branches gives
a Presburger definition for each graph. On the branch $x=r+mu$ use
an affine equation for $f(x)$ in $u$. Decidability follows from
Presburger's theorem \cite{engPresburger}. Multiplication would define
the set of squares by projection. Its restriction to the nonnegative
integers is infinite and has arbitrarily large gaps, whereas every
one-dimensional Presburger set is ultimately periodic on that ray
\cite{engGinsburg}.

For the lower bound take one nonaffine readout. Write
\[
                 f(r+mu)=b_r+A_r u
\]
on standard residue representatives. If two rows $A_r$ differ in
coordinate $i$, then $f(x+me_i)-f(x)$ has nonconstant finite range.
If all rows agree with $A$, the expression $m f(x)-A x$ has finite
range and cannot be constant, by global nonaffinity. In the latter
case constancy would imply rational affineness and hence integer
affineness by evaluation at zero and the basis vectors.

In either case the range $B$ is a finite set of at least two elements
defined by an existential conjunction. Compute its two smallest
elements $u_0<u_1$ by enumerating residue representatives. The formula
\[
  u,v\in B,\qquad u+v=u_0+u_1,\qquad
                    u=u_0+(u_1-u_0)z
\]
with $u,v$ existential defines precisely $z\in\{0,1\}$. If both $u,v$
exceeded $u_0$, their sum would be at least $2u_1$. Hence one is
$u_0$ and the other $u_1$, in either order.
For a finite Boolean relation $R$ use an indicator bit $q_t$ for each
$t\in R$, require $\sum q_t=1$, and set the output tuple to $\sum t q_t$.
This also treats the empty relation. In particular a fixed clause
relation suffices for the usual reduction from satisfiability
\cite{engCook}. Each occurrence uses only a fixed number of copies of
one fixed readout.

For the last case take a residue piece of degree $D\ge2$. Choose an
integer vector $v$ on which the top homogeneous part does not vanish.
The grid argument proves existence, and enumeration finds such a
vector. Put $P(t)=f(r+mtv)$ and $\Delta P(t)=P(t+1)-P(t)$. Each
difference reduces positive degree by exactly one in characteristic
zero. Thus
\[
              g(t)=\Delta^{D-2}P(t)=A t^2+B t+C,\qquad A\ne0.
\]
Finitely many calls on affine inputs and an integer linear combination
implement $g$. The equation
\[
               g(x+y)-g(x)-g(y)+g(0)=2A z
\]
defines $xy=z$ exactly, by cancellation in $\mathbb Z$. No division
operation or divisibility oracle is required.

Conversely one can describe every branch of every explicit tree by
integer polynomial equations. A residue condition uses a new quotient
variable and an affine equality. A conjunction can be compressed by
summing squares, and a finite disjunction by taking a product, moving
auxiliary existential variables outside after renaming. This gives the
required translations for feasibility. Computable enumerability follows
also by direct search. Hardness follows from the
Davis--Putnam--Robinson--Matiyasevich theorem
\cite{rootDPR,rootDPRM}, representing nonnegative integers by sums of four
integer squares. For the first-order statement interpret the naturals
in the integers by that same definition, and represent signed integers
in the naturals by differences, with equality by cross addition. These
are effective translations on sentences.
\end{proof}

\subsection{Charging for arithmetic size}\label{eng:size}

The cost of buying an experiment and the number of bits used by its
execution are separate parameters. In particular a sequence of squarings
can generate a number whose expansion is exponentially longer than the
sequence. Totality of the hidden program alone gives no polynomial
bit bound.

Fix the library and the external tuple. For each production $p$ choose
integers $c_p,d_p\ge1$ with $d_p$ at least its maximum total degree, so
that arguments of absolute value at most $2^B$ give outputs of absolute
value at most $2^{c_p+d_p B}$. One can first absorb the fixed external
tuple into the coefficients and then use the maximum sum of absolute
coefficients over branches. For a node with child bounds $H_i$ define
\[
                 H=c_p+d_p\max(1,H_1,\ldots,H_k).
\]
Charge the root bound in unary in addition to the explicit tree and
the ordinary binary description of coefficients and constants in
the surrounding affine equations. A declaration can be checked by
saturating the recursion one above the declared bound. This convention
defines an encoding on all inputs, with malformed declarations rejected.

On arguments of bit length at most $L\ge1$ the absolute values throughout
the subtree are at most $2^{(1+L)H}$, by induction. In the affine case
the zero and basis evaluations therefore take polynomial time, including
the bit cost of all intermediate values. Solve the resulting integer
system by the polynomial algorithms for normal forms
\cite{engKannan}. In the second case guess the input residues in each
atom and enforce all guesses by affine equations. Evaluate at $r$ and
$r+me_i$ to recover the affine pieces. This takes polynomial time for
the guessed branches and leaves an integer linear system. The lower
bound above uses a fixed tree whose extra size is constant. This proves
the claimed P and NP bounds under the specified encoding.

The distinction between a fixed finite language and an effectively
presented family matters here. Bodirsky, Martin, Mamino and Mottet
\cite{engBodirsky} treat finite-signature constraint languages first-order
definable in the additive integers with one and containing addition.
Their dichotomy gives the relevant context for fixed Presburger
relations. Here the graph symbols themselves arrive as arbitrary legal
trees. We need both a test for the entire generated family and an
effective way of obtaining affine pieces on demand. The fixed-language
NP-hardness argument uses only a single offending symbol. The positive
existential definitions do not count solutions parsimoniously. The
auxiliary variables defining a bit, for instance, may have infinitely
many witnesses.

\begin{example}[A hidden interaction with no visible effect]\label{eng:swap}
Suppose a word $w$ drives two hidden registers by the same letters,
starting from $x u$ and $y v$. A letter $\sigma$ multiplies the columns
by integral matrices $L_\sigma,R_\sigma$, and the readout is the
bilinear pairing with matrix $B$. The resulting function is
\[
       xy\,(L_w u)^{\mathsf T}B(R_w v).
\]
Over $\mathbb Q$ start with the span of $u\otimes v$ and repeatedly
adjoin its images under every $L_\sigma\otimes R_\sigma$, retaining
the old span. After $j$ steps this is the span of reachable tensors
for words of length at most $j$. Equality in two successive steps gives
invariance and terminates the process. In dimension $D$ of the tensor
product and for nonzero initial tensor, length $D-1$ thus suffices.
The zero initial tensor gives the zero function. The local test is active
precisely when the linear functional corresponding to $B$ is nonzero
on the final span. This is the reachable-space argument familiar from
weighted automata \cite{engTzeng}.

With a single simultaneous swap of the two coordinates in each register,
$u=v=e_1$ and $B$ supported at $(1,2)$, the observable scalar is always
zero. Independent words in the two registers would allow the mismatch
$e_1\otimes e_2$ and a spurious positive answer. The next section gives
the nonlinear version of the same synchronization requirement.
\end{example}

\section{A finite list for every budget and specialization}\label{eng:finite}

Fix a residue branch of the external parameters $a$. In any experiment,
fix all the test inputs at integers, including the shared tuple and its
increments. The output of either difference test is now a polynomial
$g(a)$ on the chosen parameter branch. To obtain it, compute the
control decisions using the specified residues and carry the symbolic
parameters through the updates. This polynomial can subsequently be
evaluated in a rational algebra. Such an evaluation does not rerun the
residue decisions. It is the algebraic continuation of a frozen branch.

Set $R=\mathbb Q[a]$. For $\ell=G,L$, let $E_\ell$ be the set of pairs
$(b,g)$ from actual tests with tree cost $b$. Use a new tuple of
indeterminates $z=(z_1,\ldots,z_d)$ and put
\begin{equation}\label{eng:costideal}
 I_{\ell,s}=(g:(b,g)\in E_\ell,\ b\le s)\subseteq R,\qquad
 \mathcal I_\ell=(z^b g:(b,g)\in E_\ell)\subseteq R[z].
\end{equation}
Here $z^b=\prod z_i^{b_i}$. When $s$ is finite, the coefficient ideal
in multidegree $s$ is precisely $I_{\ell,s}$. Indeed a coefficient of
$z^s$ in a multiple of $z^b g$ belongs to $(g)$ when $b\le s$ and
vanishes otherwise, and $z^{s-b}$ realizes each eligible generator.
We call these the interaction ideals. We give each $z_i$ its own
degree and put $R$ in degree zero.

\begin{theorem}[Finite experiment theorem]\label{eng:ideals}
From the finite library, on every parameter branch, one can compute
finite subsets $F_\ell\subseteq E_\ell$ with the following properties.
\begin{enumerate}
\item The actual tests in $F_\ell$ generate $\mathcal I_\ell$ with the
indicated monomial factors. For every stock, the affordable sublist
generates $I_{\ell,s}$. Both statements persist after extending the
ideals by any ring homomorphism $R\to A$ into a commutative rational
algebra.
\item We have $\mathcal I_L\subseteq\mathcal I_G$. Conversely, every
such pair of multihomogeneous ideals occurs, independently on the
finitely many residue branches up to common refinement of the modulus.
\item At any integral specialization on the branch, the minimal
inventories enabling test $\ell$ are the minimal costs of the listed
experiments for which $g(a)\ne0$. The list contains the experiments
themselves, including the input tuples.
\end{enumerate}
\end{theorem}

Finite generation alone is immediate from Noetherianity. The
algorithmic difficulty is certifying when an initial finite collection
of tests suffices. There is no reason to stop simply because no new
ideal generator has appeared at a particular tree depth.

\subsection{Universal zeroness of a polynomial grammar}

We recall the Hilbert method in the form needed here. The use of
polynomial invariants to decide transducer equivalence is developed
by Seidl, Maneth and Kemper \cite{engSeidl} and surveyed by
Boja\'nczyk \cite{engHilbert}. Polynomial grammars with substitution
have their own decidability issues \cite{engSchmude}. We use ordinary
polynomial grammars over a coefficient field in this step. In particular
the external parameters are never changed by an endomorphism when a
child polynomial is passed to a parent.

An effective countable field $K$ here has an enumeration and computable
arithmetic and equality. A polynomial grammar over $K$ has a finite set
of sorts $A$ of dimensions $n_A$, and a finite list of productions
\[
  A\longleftarrow P(A_1,\ldots,A_k),\qquad
  P:\prod_i K^{n_{A_i}}\longrightarrow K^{n_A}
\]
given by polynomials. A nullary production contributes a fixed tuple.
Generated tuples are values of finite derivations. Two occurrences of
the same sort in a production allow independent child derivations.

\begin{lemma}[Hilbert method]\label{eng:hilbert}
For a designated sort and a polynomial $H$ on its tuples one can decide
whether $H$ vanishes on every generated tuple. Either a witnessing
derivation or finite lists of inductive polynomial equations with
pullback identities can be produced.
\end{lemma}

\begin{proof}
For every sort let $S_A$ be its set of generated tuples and $J_A$ the
ideal of polynomials vanishing on $S_A$. An empty set gives the unit
ideal. For any production the pullback of every member of $J_A$
belongs to the sum of the child ideals in disjoint variable blocks.
We supply the point that needs care when the field is not algebraically
closed.

The quotient by that sum is the tensor product of the coordinate
rings $K[X_i]/J_{A_i}$. Each factor injects into the ring of
$K$-valued functions on $S_{A_i}$. The tensor product injects into
the functions on the product of these sets. In the two-factor case,
write a finite tensor as a sum $\sum f_i\otimes g_i$ with the $f_i$
linearly independent. If the represented function is zero, fixing
any argument of the second factor shows that every $g_i$ vanishes
there, hence vanishes identically. Iterate for more factors. Empty
sets give the zero ring, as required. Since the pullback vanishes
on the product of the child sets, this proves membership. For a nullary
production the corresponding assertion is evaluation at the supplied
constant.

Choose finite generating sets of the $J_A$ by the Hilbert basis
theorem. When $H$ vanishes, these lists witness the following finite
conditions. The target polynomial belongs to its sort ideal and each
listed generator pulls back into the sum of child ideals for every
production with that parent. Conversely \emph{any} finite lists
satisfying these tests certify vanishing by induction on derivations.
One can enumerate lists and explicit polynomial combinations witnessing
the inclusions and check the identities by arithmetic in $K$. In
parallel enumerate finite derivations in search of a nonzero value.
Exactly one of these searches succeeds.
\end{proof}

The proof uses the existence of full vanishing ideals only to ensure
completeness of a search for sufficient inductive equations. Computing
the strongest invariant would be a different task, as emphasized by
the hardness results for polynomial programs in
\cite{engStrong}. In the present application we compute the ideal
\emph{generated by observed values} in a fixed parameter ring. The
state-space ideal of all relations on reachable tuples need never be
computed.

\subsection{Testing membership in an arbitrary ideal}

\begin{lemma}[All experiments modulo an ideal]\label{eng:primary}
Given an ideal $J\subseteq R$ by a finite list of generators, a test
label and an inventory, one can decide whether every affordable test
polynomial lies in $J$. On failure a single actual experiment outside
$J$ can be returned.
\end{lemma}

\begin{proof}
The unit ideal is immediate. Take a primary decomposition of $J$
over $\mathbb Q$ using effective primary decomposition
\cite{engGTZ}. It suffices to test each primary component $Q$.
This use of the primary components, including their multiplicities,
is important. Testing at the points of the associated variety
would decide membership in the radical.

\paragraph{A finite-dimensional coefficient algebra.}
Choose a maximal subset $t$ of the parameter variables algebraically
independent modulo $\sqrt Q$. This is effective by elimination.
Indeed a nonzero polynomial relation in the radical has a nonzero
power in $Q$, so one can use the elimination intersections with $Q$
itself. Put $K=\mathbb Q(t)$ and form
\[
 R/Q\ \longrightarrow\ B=K\otimes_{\mathbb Q[t]}(R/Q).
\]
This map is injective. Every nonzero polynomial in $t$ lies outside
$\sqrt Q$ and acts injectively by the primary property. Every other
parameter variable is algebraic over $K$ modulo the localized radical
by maximality of $t$. A monic polynomial in it vanishes modulo that
radical and a power of this monic polynomial therefore vanishes in
$B$. Reducing the powers of each remaining variable bounds the dimension
of $B$ over $K$. In practice a Gr\"obner basis over $K$ supplies the
standard monomial basis and the multiplication table
\cite{engCLO}. The cases of no independent variables or of no
remaining variables require no changes to the argument.

\paragraph{Synchronization.}
For the global test run four copies on the same tree with corresponding
inputs
\[
                      x+y,\quad x,\quad y,\quad 0.
\]
For the local test the rows use
\[
                  r+mx+my,\quad r+mx,\quad r+my,\quad r.
\]
Here $r,x,y$ refer to the free test arguments, distributed into their
shared and local positions. In particular, an occurrence cannot use
different production choices in its different rows. The same positions
of the shared tuple refer to the same free arguments at all nodes.

Fix the residues of all shared base and increment entries, iterating
over the finitely many choices. Express each entry as its chosen
residue plus $m$ times an indeterminate, with tuple of indeterminates
$u$. Use the common coefficient field $K(u)$ throughout the grammar.
Each register in each row is a vector in the chosen basis of
$B\otimes_K K(u)$. Polynomial updates are polynomial maps in these
coordinates because the multiplication table is bilinear. The shared
entries are scalars in the common field, and the external parameters
use their images in $B$.

\paragraph{Finite control.}
Refine each sort by the four control labels, the residues of every
register in the four rows, and the costs in all coordinates having
finite bounds. For a finite bound $s_i$ record sums saturated at
$s_i+1$. Accept only roots within the bounds. Each production chooses
the residues of the fresh local base and increment arguments. These,
together with the shared residues, parameter branch and refined child
sorts, determine all branches and all resulting residues by integrality.
The residues are recorded independently of the coordinates in $B$.
Reducing a rational element of $B$ modulo $m$ would make no sense here.
For each local quotient coordinate use a fresh occurrence of an
auxiliary sort generated by zero, successor and predecessor. These
auxiliary rules have cost zero and generate exactly the integer
multiples of the unit.

This gives a finite polynomial grammar over the effective field $K(u)$.
At the target take the signed difference of the four scalar outputs
in coordinates of the finite algebra. Apply Lemma~\ref{eng:hilbert}
to each coordinate. Different child occurrences can be chosen
independently because all shared arguments were fixed symbolically.

\paragraph{Returning to integer arguments.}
For each generated test, its coordinate expressions before passing to
the fraction field are polynomials in $u$ over $K$. A nonzero polynomial
in these coordinates survives on some integer tuple by the grid
argument in Lemma~\ref{eng:pieces}. Conversely every actual test is a
specialization of one of the generated expressions. The injection of
$R/Q$ into $B$ now gives exactly the required membership test modulo
$Q$. If some component fails, enumerate affordable trees and integer
arguments until an actual polynomial outside $J$ is found, using
ordinary ideal membership. The established failure guarantees
termination.
\end{proof}

\subsection{Certification across all inventories}

\begin{proof}[Proof of Theorem~\ref{eng:ideals}]
Work separately on each parameter branch and each label. Start with
an empty list of actual pairs. For each stock coordinate use zero
and every listed cost in that coordinate as thresholds. The resulting
finitely many boxes of integer stocks have constant affordable
sublists. The final interval in a coordinate extends to infinity.

In each box let $J$ be the ideal of its affordable listed polynomials.
Run Lemma~\ref{eng:primary} at the upper corner, ignoring infinite
coordinates. Every tree affordable somewhere in the box is affordable
there. Conversely a tree affordable at that corner is affordable at
some finite stock of the box, by taking a sufficiently large value
in each unbounded interval. We are testing a fixed ideal $J$
throughout the box.

If a test fails, append the resulting pair $(b,g)$ and repeat with the
new list. This strictly increases the generated ideal of $R[z]$. In
fact every earlier entry with cost at most $b$ was affordable at the
tested corner. If $z^b g$ were generated by the earlier terms,
comparison of coefficients in degree $b$ would imply $g\in J$.
The ascending chain condition forces termination. At termination
every experiment lies in the listed ideal at its own cost, which
implies the assertion at every larger stock, including stocks with
infinite coordinates. All the expressing identities persist after
any substitution into a rational algebra, without a flatness condition.

Nesting follows from \eqref{eng:nesting} at the same tree cost.
Conversely take finite multihomogeneous generating lists. Such lists
exist since a multihomogeneous ideal is generated by its homogeneous
elements and the ring is Noetherian. Every homogeneous element here
has the form $z^b g(a)$. Clear rational denominators, which changes
neither ideal. For each global generator supply an isolated experiment
of cost $b$ with readout
\[
                         g(a)(x\bmod 2).
\]
For each local generator supply one of cost $b$ with readout
$g(a)xy$. Refine the modulus to a common even multiple and return
zero outside the chosen parameter branch. No composition rules
between these experiments are installed inside the grammar.
The parity readout gives $-2g$ at unit global increments and has zero
local test. The product gives $g$ on the two coordinate increments
in the global test and $m^2g$ on the scaled coordinate increments
in the local test, writing $m$ for the refined modulus. All differences
are multiples of $g$. The integer scalars are rational units. Nesting
ensures that the additional global contributions of the product
experiments change nothing.

Finally at an integer setting an affordable test can be nonzero exactly
when some member of the affordable sublist is nonzero. Discard the
vanishing entries and take the minimal costs under coordinatewise
order. This proves the last assertion and finishes
Theorem~\ref{eng:activation}.
\end{proof}

\begin{example}[An exceptional locus of arbitrary shape]\label{eng:locus}
Use the determinant from the start of Section~\ref{eng:start} at cost
$(0,1)$, a parity readout at $(1,0)$ and the first-coordinate product
$xy$ at $(2,0)$. With cost variables $z,w$ the two ideals are
\[
          \mathcal I_G=(z,w(b-a)),\qquad
          \mathcal I_L=(z^2,w(b-a)).
\]
At $a=b$ the minimal arithmetic stock is $(2,0)$. Away from that
diagonal there is a second incomparable choice $(0,1)$. At stock
$(1,0)$ the system admits Boolean constraints at every parameter.
Replacing the second slope by $a+P(a,b)$ changes $b-a$ to $P$.
Allowing additional parameters gives any prescribed integral
polynomial zero locus as the exceptional locus. Thus deciding whether
\emph{some} integral setting eliminates the second choice, with the
polynomial and parameter dimension variable, is already as hard as
Hilbert's tenth problem. Computing a finite rule that works at each
setting never requires that existential decision.
\end{example}

\subsection{An exact comparison with explicit certificates}

The next statement compares what two families of experiments detect.
The direction of the implication is worth making explicit. If the
target operations suffice to detect every source defect, then
\emph{vanishing} at the target implies vanishing at the source.

\begin{theorem}[Uniform comparison]\label{eng:compare}
Use two frozen libraries $X,Y$ with parameter rings $R_X,R_Y$.
Fix a polynomial substitution $\phi:R_X\to R_Y$ and an order-preserving
map $u:\mathbb N^{d_X}\to\mathbb N^{d_Y}$. For either label or both,
the following are equivalent.
\begin{enumerate}
\item For every stock $s$ and homomorphism $\psi:R_Y\to A$ to a
commutative rational algebra, vanishing of the affordable $Y$ tests
at $u(s)$ under $\psi$ forces vanishing of the corresponding $X$ tests
at $s$ under $\psi\phi$.
\item For all stocks and labels under consideration,
\[
                  R_Y\phi(I^X_{\ell,s})\subseteq I^Y_{\ell,u(s)}.
\]
\item For each listed source pair $(b_i,g_i)$ of label $\ell$ one
has an identity
\[
     \phi(g_i)=\sum_{j:\,c_j\le u(b_i)} h_{ij} f_j,\qquad h_{ij}\in R_Y,
\]
where $(c_j,f_j)$ range over the listed target pairs of that label.
\end{enumerate}
Given effective evaluation of $u$, under the monotonicity hypothesis,
the comparison is decidable. On success one can compute the identities.
On failure one can return a listed source test and a finitely presented
rational algebra detecting failure.
\end{theorem}

\begin{proof}
At any stock take the quotient of $R_Y$ by $I^Y_{\ell,u(s)}$. It kills
all target tests and kills precisely the corresponding ideal. This
gives the second assertion from the first, the case of the unit ideal
being automatic. The second gives the third by testing each generator
at its own cost. For the converse take a source experiment at cost
$b\le s$. It is a polynomial combination of the listed source generators
affordable at $b$. Apply $\phi$ and use the identities. Every target
term introduced is affordable at $u(s)$ by monotonicity. This proves
the second assertion, which gives the first by applying $\psi$.
Gr\"obner reduction recording expressions in the original generators
computes the identities \cite{engCLO}. If a membership fails, use the
corresponding quotient at $u(b_i)$.
\end{proof}

For composable comparisons $(\phi,u)$ and $(\rho,v)$ multiply the
coefficient arrays after applying $\rho$ to the first one and extending
rows by zeros at unused indices. Indeed a target term of cost $c_j$
in row $i$ gives terms of costs at most $v(c_j)\le v(u(b_i))$. The
new comparison has substitution $\rho\phi$ and resource map $v u$.
Identity substitutions and identity matrices give identity comparisons.
The composition concerns polynomial consequences of tests. A polynomial
combination need not be a permitted readout of the target library, and
this theorem alone gives no complexity bound for a reduction between
the two original feasibility problems.

\begin{corollary}[Synthesis of all resource transfers]\label{eng:synthesis}
Fix the substitution and write $u(s)=Ms+h$, where $M$ and $h$ have
nonnegative integer entries. One can compute all minimal successful
pairs $(M,h)$ in entrywise order. The same holds when any prescribed
entries are fixed. More generally if a family of monotone maps
$u_\theta$ has a given Presburger definition of its graph, the set
of successful integer parameters $\theta$ is effectively Presburger
definable.
\end{corollary}

\begin{proof}
For each row $i$ enumerate all subsets $J$ of the finite target
list of the same label with
$\phi(g_i)\in(f_j:j\in J)$. The condition for that row is exactly
\[
             \bigvee_J\ \bigwedge_{j\in J} c_j\le u_\theta(b_i).
\]
The empty conjunction is true. Conjoin these formulas over all rows.
This gives the Presburger claim. In the affine case these are
nonnegative linear covering inequalities with constant right sides.
Let $C$ be the largest entry in any target cost, using zero if there
are none. Truncating any free entry of $M,h$ greater than $C$ to $C$
preserves the truth of each inequality. Its coefficient is either
zero or at least one, in which case the truncated contribution alone
already suffices. Test the finite box and retain the minimal successes.
\end{proof}

In particular this computes minimal reserves for a fixed transport
matrix. It can also design the rescaling and the reserve simultaneously.
Consider one source test of value $a$ and cost $(1,2)$ and one target
test of value $a$ and cost $3$ with identical parameter and test label.
For a row matrix $(u,v)$ and reserve $h$ the answer is
$u+2v+h\ge3$. The minimal triples have $v=0$ and $u+h=3$, or
$v=1$ and $u+h=1$, or $(u,v,h)=(0,2,0)$. The last point illustrates
why taking only exact equalities instead of covering inequalities
can discard minimal comparisons.

\subsection{Which infinitesimal observations suffice?}

A family of field-valued specializations over all extensions of
$\mathbb Q$ detects precisely radical containment. The proof uses
the same quotient argument followed by passage to fields of fractions
of prime quotients. Every element outside the radical lies outside
some prime containing the ideal. Theorem~\ref{eng:compare} retains
more information than these tests. In fact the failure algebra can
always be chosen finite dimensional over $\mathbb Q$.

\begin{proposition}[Finite local counterexamples]\label{eng:jets}
If a comparison in Theorem~\ref{eng:compare} fails, it fails at a
listed cost under a map into a finite-dimensional local rational
algebra with number field residue field. One can find such a map
effectively.
\end{proposition}

\begin{proof}
Let $C=R_Y/J$ be a quotient detecting failure and $\bar g\ne0$ the
offending image. Choose a maximal ideal $\mathfrak m$ containing
$\operatorname{Ann}(\bar g)$. Then $\bar g$ stays nonzero in
$C_{\mathfrak m}$. Krull intersection in this Noetherian local
ring gives an integer $q\ge1$ with $\bar g$ nonzero modulo
$\mathfrak m^q C_{\mathfrak m}$ \cite{engAtiyah}. The quotient
$C/\mathfrak m^q$ is already local. Its residue field is a finite
extension of $\mathbb Q$ by the field form of the Nullstellensatz,
and successive powers of the maximal ideal have finite-dimensional
successive quotients over that field. This proves existence.

For effectivity enumerate finite extensions by irreducible rational
polynomials and tuples in them as images of the variables of $R_Y$.
Retain substitutions annihilating $J$. Compute each kernel by
eliminating a primitive element with its defining polynomial. Such
kernels are maximal since the image is a finite-dimensional domain
over $\mathbb Q$. Every maximal ideal over $J$ occurs by the primitive
element theorem. Dovetail over powers and use ideal membership modulo
the sum of $J$ and the kernel power to find a witness.
\end{proof}

For a formal arc in the parameter space over a characteristic-zero field
the smallest order of an affordable response equals the smallest order
among the affordable listed responses. The order of a sum is at least
the least order of its terms, and the coefficients after substitution
have nonnegative order. This proves the assertion with value infinity
for an empty list or all zero responses. In particular $axy$ and
$a^2xy$ have the same ordinary activation, but at $a=t$ modulo $t^2$
only the former has a surviving interaction. The $n$th power first
survives at truncation modulo $t^{n+1}$.

Even testing every single-parameter arc at every order need not give
the full comparison. Consider a source coefficient $ab$ and target
coefficients $a^2,b^2$, all at the same cost. Along every arc,
\[
    \operatorname{ord}(ab)\ge
       \min(2\operatorname{ord}(a),2\operatorname{ord}(b)).
\]
Thus vanishing of both target coefficients modulo any power of $t$
forces vanishing of the source there. Yet $ab\notin(a^2,b^2)$.
The local algebra $\mathbb Q[a,b]/(a^2,b^2)$ separates them. These
coefficient tests are realized by multiplying each coefficient by
$xy$ as in Theorem~\ref{eng:ideals}. The distinction between ideal
containment and valuation tests is familiar from integral closure
\cite{engIntegral}. Here it changes the comparison between actual
families of computations. The geometric arguments of
Section~\ref{geom:mainsection} also require equations over nonreduced rings,
for a different purpose. They retain the scheme structure as one
changes the presentation of a geometric problem.

\subsection{Recursion and resource sharing}

The resource used to expose a parent need not equal the sum of all
child costs. A resource that can be reused may have to meet just the
largest child's demand. The finite representation works in either
case and allows distinct conventions at different nodes.

\begin{theorem}[Recursive products]\label{eng:feedback}
Consider finitely many sorts. Each sort may receive finitely many
leaf families represented by actual finite generating lists as in
Theorem~\ref{eng:ideals}. A production with $k$ independently selected
children of values $g_i$ and costs $b_i$ returns
\[
          q(a)\prod_{i=1}^k g_i,\qquad
          c+F(b_1,\ldots,b_k),
\]
where $q\in R$, $c\in\mathbb N^d$ and $F$ is a fixed computable
coordinatewise nondecreasing map into $\mathbb N^d$. Alternatives take
unions. Cycles are allowed, with the semantics of all finite derivations.
One can compute finite generating lists consisting of actual derivations
for every sort. The comparison and specialization assertions continue
to hold.
\end{theorem}

\begin{proof}
Choose finite lists for the child ideals. For a given child value $g_i$
at cost $b_i$, write $g_i$ as a linear combination of listed values with
costs at most $b_i$. Expanding the parent product gives terms indexed
by tuples of listed children. Each term is affordable at the stated
parent cost by monotonicity of $F$. Conversely every such tuple is
a legal production instance, by independence. Thus applying the rule
to all tuples of generators computes exactly the parent ideal.

For clarity, the resulting operation is monotone in the tagged ideals.
An inclusion supplies the same expressions at no greater cost even
when there is no inclusion between the underlying sets of derivations.
Start all sorts with zero ideals, adjoin the prescribed leaves, and in
each round adjoin all new rule values computed from the current lists.
The preceding calculation proves by induction that this computes exactly
the ideals for the successive derivation height bounds. Keep actual
derivations for all listed entries. The increasing sequence stabilizes
for all sorts simultaneously by Noetherianity and finiteness of the
sort set. Equality of consecutive rounds is decidable by polynomial
ideal membership. Once equality holds, all further finite rounds give
the same ideals. The identities persist after change of coefficients,
and the proof of Theorem~\ref{eng:compare} applies verbatim.
\end{proof}

For additive cost the rule on the tagged ideals is multiplication
followed by multiplication by $qz^c$. For componentwise maximum and
stock $s\ge c$, the coefficient ideal is
\[
                       q\prod_{i=1}^k I_{i,s-c}.
\]
For smaller stocks it is zero. In a field the product of several
responses is nonzero if and only if every factor is nonzero. The
alternative and product operations therefore realize disjunction and
conjunction of activation conditions there. Over a quotient containing
nilpotents the ideal calculation is still valid. The two children
may both produce the class of $t$ modulo $t^2$ while their product
is zero. One cannot first reduce all intermediate calculations to
Boolean truth values. The familiar semiring interpretation of union
and combination of derivations in provenance and fixed point computations
provides useful context \cite{engProvenance,engParikh}. The particular
termination argument here uses the ascending chain condition on the
cost-graded ideals and retains actual derivations at every stage.

\begin{example}[A change of the charging rule]
Let the only two leaves have costs $(1,1),(2,0)$ and values $a,b$.
A parent returning their product costs $(3,1)$ under summation and
$(2,1)$ under componentwise maximum. Give it an alternative leaf of
cost $(2,1)$ and value $a^2$. At stock $(2,1)$ the respective
coefficient ideals are $(a^2)$ and $(a^2,ab)$. These ideals agree in
their vanishing at all field points but are separated at $a=t,b=1$
modulo $t^2$. Thus the way costs are charged can change what one
detects under infinitesimal specialization without changing field
activation at that stock.
\end{example}

The independence requirement in Theorem~\ref{eng:feedback} is
substantive. Suppose the two child values must come from the same
choice between $(1,0)$ and $(0,1)$, with product as parent. Both
individual ideals are unit ideals, yet the synchronized product is
always zero. For a synchronized computation the right procedure is
to carry the required tuple through a single grammar, as in
Lemma~\ref{eng:primary}. Shared costs and shared choices are different
operations.

\section{Finite generators, removals and succinct computation}\label{eng:generatorsection}

The preceding diagrams arise from integer readouts. There is a
complementary classification for finite algebras. Here a test specifies
a truth table that a term must reproduce internally. We first fix
the algebra and price successful deletions. We then solve the inverse
problem of building a single operation with a prescribed diagram.
Finally we determine the complexity of evaluating arbitrary succinct
trees over that construction, including trees not deliberately written
as simulations.

\subsection{Deletion by a preserved set of columns}

Let $D$ be a finite set carrying operations of given finite arities,
including possibly constants. Some operations are permanent. Each
other operation has one permission among $[n]=\{1,\dots,n\}$, and a
stock $S\subseteq[n]$ enables those operations whose permissions are
present. The same permission may enable several operations. Permissions
can be reused. An experiment is a finite term over the enabled
operations and a fixed list of variables.

Choose $h$ test rows assigning values in $D$ to the variables, and
a target set $T\subseteq D^h$. Every term gives a column of its values
on these rows. We say that $T$ is reached if some such column belongs
to $T$. Each operation acts on columns coordinatewise. A nullary
operation gives a constant column.

\begin{proposition}[Exact deletion cost]\label{eng:deletion}
Let $\mathcal B$ consist of all subsets of $D^h$ containing the
variable columns, disjoint from $T$, and closed under the permanent
operations. For $B\in\mathcal B$ let $\partial B$ consist of the
permissions enabling some operation that takes a tuple of columns
of $B$ outside $B$. For nullary operations this means that their
column lies outside $B$. With nonnegative prices $w_i$, the least
cost of deletions from $S$ making $T$ unreachable is
\[
                       \min_{B\in\mathcal B}
                       \sum_{i\in S\cap\partial B} w_i ,
\]
with empty minimum infinity. The minimal successful deletion sets
are exactly the inclusion-minimal members among the $S\cap\partial B$.
The minimal enabling stocks are the minimal hitting sets of the
family of all $\partial B$.
\end{proposition}

\begin{proof}
Deleting $S\cap\partial B$ leaves all variable columns in $B$ and
all remaining operations preserve $B$. Induction on terms proves that
the deletion succeeds. Conversely after any successful deletion, take
$B$ to consist of all remaining term columns. Composition of terms
makes $B$ closed under all remaining operations, so the deletion
contains $S\cap\partial B$. This proves both assertions on deletion.
A stock fails exactly if it misses some boundary, giving the last
claim.
\end{proof}

This is the finite-row subalgebra test for term realization, closely
related to the separation of operations by preserved relations
\cite{engGeiger}. The explicit row set avoids the need to compute a
full clone. We include the quantitative consequences because the size
of a diagram as a list of minimal stocks can be exponentially larger
than the table realizing it.

For fixed $h$ one obtains a monotone Boolean circuit in the permission
bits. Put one wire at every column in $D^h$, initially true for the
variable columns only. At each round keep the old wires and add every
operation output for which all arguments and the required permission
are true. Permanent permissions count as true, and empty conjunctions
as true. There are at most $|D|^h$ strictly increasing rounds.
Induction on depth identifies the final wires with the reachable
columns. Take the OR over $T$. For an operation of arity $r$, the number
of tuples examined per round is $(|D|^r)^h$, the $h$th power of the
number of entries in its explicit table. Charging also for argument
lists and the domain gives a polynomial bound at fixed $h$, even
when arities vary. The use of monotone circuits to measure succinctness
of constraint propagation has a precedent in
\cite{engBessiere}. Here the Boolean inputs are permissions to perform
internal operations and the output is a term test.

\subsection{Which three gate diagrams can occur?}

Distinguish two elements $0,1$ available as permanent constants. Say
that a binary Boolean gate is realized if a term in variables $x,y$
has precisely its prescribed values on the four rows
$(0,0),(0,1),(1,0),(1,1)$. The outputs must be the same two elements
on which further terms operate. Representing the two answers by new
states without a way to use them again would not suffice.

\begin{theorem}[One commutative operation]\label{eng:gates}
Write $a(S),b(S),c(S)$ for the realization predicates of AND, OR and
XOR, respectively. Their possible triples are exactly the monotone
triples on subsets of $[n]$ satisfying
\[
          c\land a\ \Longrightarrow\ b,\qquad
          c\land b\ \Longrightarrow\ a .
\]
Every such triple has a realization by one permanent commutative
binary operation, five permanent constants including the bits, and
one optional constant per permission. A fan-in-two monotone circuit
of size $s$ for the triple, counting input and constant nodes, gives
$O(s)$ states and $O(s^2)$ table entries. Conversely polynomial-size
explicit tables, even with many operations, imply polynomial-size
monotone circuits for the triple.
\end{theorem}

\begin{proof}
Keeping old terms gives monotonicity. Composition gives both implications
since
\[
 x\lor y=x\oplus y\oplus(x\land y),\qquad
 x\land y=x\oplus y\oplus(x\lor y).
\]
The four-row construction proves the final size implication. To prove
sufficiency, write any prescribed monotone triple as a monotone circuit,
using the disjunction of all minimal stocks if necessary. Include one
node per permission, even for an unused one.

\paragraph{Markers.}
Allocate as many marker states $m_1,\ldots,m_M$ as needed and use
\[
              m_i*d_\epsilon=m_{2i+\epsilon}
       \qquad (2i+\epsilon\le M,\ \epsilon\in\{0,1\}).
\]
The binary expansion of $i$ after its leading one gives a term for
$m_i$. A fresh marker always means a marker allocated for that use
alone. The two $d$ states have no producing rules. The permanent
constants are $0,1,d_0,d_1,m_1$. All state names are distinct except
where explicitly reused. Products are on unordered pairs with default
value the bit zero.

\paragraph{Constructing the controls.}
Every input node has its own state, supplied as its optional constant.
Every other circuit node has a new control state. A true node is
produced by the product of two fresh markers, a false node has no
producing rule. For an OR node with inputs $u,v$ and result $w$ set
\[
                  u*m_i=w,\qquad v*m_j=w
\]
with distinct fresh markers. For an AND node put
\[
                  u*m_i=u',\qquad v*m_j=v',\qquad u'*v'=w
\]
with new intermediate states and markers. The fresh intermediates
prevent a pair of coincident circuit inputs from creating an unintended
production. For each of the three output nodes multiply its state by
a fresh marker to make a separate trigger $t_g$ for the corresponding
gate $g$, even if two outputs use the same circuit node.

All these rules are acyclic, in the order of marker creation followed
by the topological order of the circuit, putting intermediates before
their output and triggers last. They use linearly many states. The
only preimages of a control state are precisely the stipulated pairs
or its availability as a constant. It follows by induction that a
trigger is obtainable by a closed term exactly when its Boolean
circuit output is true.

\paragraph{Using the controls.}
For each trigger introduce two data states $u_{g,0},u_{g,1}$. The
payload function $\beta$ is the identity on bits, sends $u_{g,i}$ to
$i$, and is zero on all remaining states. Add the rules
\[
          t_g*z=u_{g,\beta(z)}\quad(z\text{ not a trigger}),\qquad
          u_{g,i}*u_{g,j}=g(i,j).
\]
Two triggers multiply to the default bit zero. There is no conflict
between these rules and any previous pair, since no trigger or data
state was used as a control input. For a prepared trigger the term
\[
                         (t_g*x)*(t_g*y)
\]
implements $g$ on the distinguished bits. Commutativity holds because
all rules concern unordered pairs and the three gates are symmetric.

\paragraph{Excluding unintended gates.}
Give the two bits a common tag and the two data states for each gate
a common tag specific to that gate. Give each other state its own tag.
The tag of a product depends only on the tags of the factors. Thus
on the four bit rows every subterm has a tag independent of the row.
Any trigger appearing on those rows is obtainable by a closed term,
for one can substitute the constant zeros for the variables. At the
payload level each product is a constant, a projection or an enabled
gate. Indeed a trigger paired with a nontrigger copies the latter
payload, two data states of the same tag use their enabled operation,
and every other product has constant payload.

With no gates this gives only constants and projections. With AND
alone it gives conjunctions of subsets of the inputs or constants,
and with OR alone the dual description holds. XOR alone gives affine
functions over $\mathbb F_2$. With AND and OR only monotone functions
are obtainable, which excludes XOR. With all three there is nothing
to exclude. These cases exhaust the admissible triples and prove the
theorem.
\end{proof}

\subsection{An evaluation model that distinguishes the gates}

Fix a finite signature with constants and binary operations, and fix
a stock. An input consists of a unary depth bound $h$ and a Boolean
address circuit. On an address of length at most $h$, represented
by its length and padded address bits, the circuit specifies either an
available constant or an installed binary operation. Use a fixed total
decoding of bit strings into the allowed choices. At depth $h$ always
decode a leaf, and ignore descendants of leaves. The resulting tree
may have exponentially many nodes. Each address is interpreted
independently of any computed value. We ask whether the root is the
distinguished bit one. Call this the succinct tree evaluation problem.

\begin{theorem}[Evaluation on the constructed tables]\label{eng:eval}
For the algebras in Theorem~\ref{eng:gates}, the following bounds
and completeness assertions hold at every fixed stock under polynomial
time many-one reductions.
\begin{center}
\begin{tabular}{ll}
\toprule
Realized among AND, OR, XOR & Succinct tree evaluation\\
\midrule
None & in $\mathrm P$\\
AND alone & $\mathrm{coNP}$-complete\\
OR alone & $\mathrm{NP}$-complete\\
XOR alone & $\oplus\mathrm P$-complete\\
Both AND and OR, with or without XOR & $\mathrm{PSPACE}$-complete\\
\bottomrule
\end{tabular}
\end{center}
The assertions do not depend on separations between the displayed
classes.
\end{theorem}

\begin{proof}
First we show that the tag and the payload instruction of any subtree
are locally readable in polynomial time. This is essential because
the input need not follow an intended template. To recognize a particular
control state, inspect the root of the subtree. For a leaf compare the
constant. For an internal node try each control rule producing that
state, in each order of the two arguments, checking the prescribed
child states recursively. All such child states are strictly earlier
in the acyclic control list. Thus for the fixed algebra only bounded
depth is needed, even for triggers. Having recognized trigger status,
one more layer suffices to recognize the data tag of a node by testing
for one trigger child and one nontrigger child. All other nodes not
recognized as controls have ordinary bit tag. Looking up these tags at
the children determines the payload instruction. The number of address
queries depends only on the algebra, and each query costs polynomial
time.

Reject a nonordinary root. Without gates follow a projection path to
a constant. With OR alone a path through OR and projection nodes
to a contributing one certifies acceptance. With AND alone and ordinary
root the dual path to a zero certifies rejection. A nonordinary root
also has a deterministic test for rejection. With XOR alone branch
into exactly two paths at each XOR, follow projections deterministically,
and accept at constant one. The parity of accepting paths equals the
payload by induction on subtree depth, which gives the
$\oplus\mathrm P$ bound. In every case paths have polynomial length.
General evaluation uses polynomial space by depth-first recursion with
one child evaluated at a time.

For the lower bounds take a polynomial-size Boolean circuit on a
polynomial-length witness string. At the addressed leaves of a complete
binary tree compute its value on the string given by the address.
Folding by OR, AND or XOR computes existential truth, universal truth
or parity of the number of accepted strings. Each is complete for the
respective class by the polynomial witness characterizations. For
parity one can encode accepting paths of a binary nondeterministic
machine by the bits used at actual choices and require a zero suffix
at early termination, preserving exactly the number of paths.
With both AND and OR use universal and existential folds in the
quantifier order of a quantified Boolean formula. This gives
$\mathrm{PSPACE}$-hardness by the quantified Boolean formula theorem
\cite{engStockmeyer,engCKS}.

To implement a fold use a fixed realizing term, including all the
control terms preparing its trigger. Replacing logical nodes by
fixed-depth templates increases depth by at most a constant factor,
allowing a constant additive term. An address can be parsed from the
root by tracking the current position in the template. On reaching a
variable port, record its logical child bit and restart the appropriate
template for the next level. Occurrences of the same port produce the
same bit. At a logical leaf run the original circuit on the recorded
string. This deterministic polynomial-time parser unrolls to a
polynomial-size address circuit constructible in polynomial time.
Thus the reduction never has to output the expanded tree.
\end{proof}

A term for preparing a control can be very large if its defining
monotone circuit shares gates. For any one algebra this is a fixed
overhead. With the table varying, choose one successful production
per reachable control and keep it as a directed acyclic expression.
This takes linear size in the number of control states, but unfolding
may lose this bound. Theorem~\ref{eng:eval} fixes the table for exactly
this reason.

\subsection{The special case of a Boolean alphabet}

Over the two-element domain and with the two constants freely available,
the same classification is particularly direct. The conclusion uses
the allowed arities and the representation of the tree. Post's clone
theory \cite{engPost} supplies a much broader account of generation
of Boolean operations. We give the elementary argument needed for
this application. In particular the five rows of
Theorem~\ref{eng:eval} should not be identified with the five maximal
proper Boolean clones.

\begin{corollary}[All binary Boolean alphabets]\label{eng:bool}
Take any subset of the sixteen binary truth tables on $\{0,1\}$
as internal labels, with both bits available as leaves. In the
succinct tree model the five rows of Theorem~\ref{eng:eval} hold
according to the term-realizable gates. This covers all $2^{16}$
choices of alphabet.
\end{corollary}

\begin{proof}
An operation depending on at most one input is a constant, projection
or negated projection. The binary operations depending on both inputs
are XOR and its complement, and the eight functions with exactly one
exceptional truth-table entry. Indeed among the functions with two
ones the ones sharing a row or column depend on only one input, and
the other two patterns are the diagonal and antidiagonal.

Either parity gate gives XOR, since fixing a bit in its complement
provides negation. Of the eight exceptional functions, AND and OR
are monotone, and every other one provides negation by fixing an
input. Once negation is available, changing the signs of the inputs
and output of any exceptional function supplies AND and OR. These
facts describe all combinations. Without a binary operation depending
on both arguments a gate cannot arise. Without an exceptional operation
all terms are affine over $\mathbb F_2$. With AND and OR but no
negation or parity, all terms are monotone. With only one of AND
or OR and constants and projections, all terms remain conjunctions
or disjunctions of subsets of the variables, with constants allowed.

The lower bounds use the same fixed templates as before. For the
upper bounds one follows one input and a sign with only unary
dependencies. In the parity case the node formula over $\mathbb F_2$
is $c+\alpha x+\beta y$. A path machine makes a separate accepting
branch for a constant one and recurses once for each child with
coefficient one. Up to three branches can be implemented with two
binary choices and rejection of unused outcomes. Induction gives
the correct parity. For AND and OR alone the path tests and for
general trees the space bound are as before.
\end{proof}

For example NAND realizes negation on the diagonal. Applying that
negation after NAND gives AND, and applying it to the two inputs
before NAND gives OR. The internal identity of these operations
already explains both kinds of quantifier folds. It does not prove
that the complexity classes indexing the rows are distinct. Nor
does failure of a term test on two specified elements imply a general
upper bound on evaluation in a larger arbitrary algebra. A separate
copy of the bit algebra on two other elements, with gates acting on
that copy and a final output decoder, could supply hardness even when
the advertised inputs cannot be used in that simulation. For example
take $D=\{0,1,a,b\}$, make $a,b$ constants, put NAND on $\{a,b\}$
with $b$ true and default output $a$ for every other pair, and use
a unary decoder sending only $b$ to $1$ and all other states to $0$.
With $0,1$ also available, a variable restricted to the advertised
bits is annihilated at its first application of either operation.
All nonvariable terms are constant there by induction. Yet a final
decoder above a hard NAND tree on $a,b$ gives PSPACE-completeness in
the same model with unary nodes, or with the decoder made binary by
ignoring one argument. This explains the need for the local tag
argument in Theorem~\ref{eng:eval}.

\subsection{Pricing and compressing complexity diagrams}

\begin{corollary}[A prescribed transition]\label{eng:circuit}
Let $f$ be any monotone predicate on $n$ permissions. One can realize
simultaneous AND and OR exactly at the true stocks of $f$, with
neither gate at the false stocks, using the commutative table above.
Evaluation is in P at every false stock and PSPACE-complete at every
true stock. As $n$ varies, a polynomial-size family of explicit
algebras realizing simultaneous availability exactly at $f$ exists
if and only if $f$ has polynomial-size monotone circuits.
\end{corollary}

\begin{proof}
Take $a=b=f$, $c=0$, and apply the two theorems above. Conversely
compute the two four-row closure predicates and take their conjunction.
\end{proof}

For example consider the predicate that at least $k$ permissions are
present, with $1\le k\le n$. For the first $i$ inputs let $A_{i,j}$ mean at least $j$ are
present. Use the recurrence
\[
   A_{i,j}=A_{i-1,j}\lor(s_i\land A_{i-1,j-1})
\]
for $i,j>0$, with true zero threshold and all positive thresholds
false at $i=0$. This gives $O(nk)$ states, whereas the number of
minimal enabling stocks and the number of minimal deletions from
the full set are respectively
\[
                         \binom nk,\qquad \binom n{n-k+1}.
\]
Both can be exponential. Thus enumerating minimal combinations
may require much more space than storing the operations themselves.

For the converse direction take one permission for each edge of a
graph on $v$ labelled vertices, and use the predicate that there is
a perfect matching. Recognition given the graph is polynomial-time
by Edmonds' algorithm \cite{engEdmonds}. But the lower bound of
Cavalar, G\"o\"os, Riazanov, Sofronova and Sokolov
\cite{engCavalar} on monotone circuit size implies that explicit
tables realizing this threshold of simultaneous availability require
size $2^{v^{\Omega(1)}}$ along even $v$. Indeed the four-row closure
has size bounded by a fixed polynomial in the description size,
including the permission list. The lower bound concerns actual gate
availability. Observing complexity labels alone, especially if
complexity classes coincide, does not give the monotone simulation
used in the proof.

\begin{corollary}[Optimal removal]\label{eng:cover}
Given the explicit algebra and a bound $k$, it is NP-complete to
decide whether deleting at most $k$ optional constants from full stock
destroys simultaneous availability of AND and OR. This holds for a
single commutative binary operation with the five permanent constants
of Theorem~\ref{eng:gates}.
\end{corollary}
\begin{proof}
Guess a deletion and run the two four-row closures. For hardness,
given a simple graph use the monotone predicate
\[
                    f(S)=\bigvee_{\{i,j\}\in E}(s_i\land s_j).
\]
Use the circuit construction of Corollary~\ref{eng:circuit}.
A deletion succeeds exactly if the deleted vertices form a vertex
cover, giving the reduction from \cite{engKarp}. The construction
also preserves arbitrary nonnegative vertex prices exactly.
\end{proof}

This is an optimization of operations that can be generated, irrespective
of any possible collapse of complexity classes. The separate evaluation
proof guarantees a polynomial-time algorithm for each fixed residual
algebra after successful deletion. This wording does not assert a
uniform polynomial bound whose exponent and constants are independent
of a variable table.

\subsection{One stock, two interfaces}

Give a combined system a stock in $\mathbb N^d$ and let permission $i$
be enabled when the $i$th coordinate is positive. Use separate sorts
for the finite algebra and the arithmetic grammar, with no mixed
operations. Given any nested pair of tagged ideals and any admissible
triple of monotone predicates on the support of the stock, the two
realization theorems implement them simultaneously. The proof is
simply to take the two finite descriptions side by side. Since there
are no conversions between sorts, induction on terms shows that
neither component acquires new readouts. This product assertion is
useful precisely because it isolates which additional identifications
would require a new proof.

For example let there be two permissions. Use $a(S)$ equal to the
first permission, $b(S)$ equal to the second and $c(S)=0$ in the
finite algebra. At the four binary stocks the table gives the P
upper bound, coNP-completeness, NP-completeness and PSPACE-completeness
in the order $(0,0),(1,0),(0,1),(1,1)$. On the arithmetic side put a
parity experiment at $(1,0)$ and $xy$ at $(1,1)$. Then both $(0,0)$
and $(0,1)$ have only affine equations, $(1,0)$ permits Boolean
constraints but remains Presburger, and $(1,1)$ supports integer
multiplication. At the same inventory the problems ask different
questions. One evaluates a succinct tree and the other asks for
existence of values in a finite system. A list of primitive gates
alone would not specify which classification to use.

\section{Integral comparison and finite arithmetic tests}\label{eng:integral}

In Theorem~\ref{eng:ideals} rational coefficients permit clearing
all nonzero integer factors. For example the local test on $xy$ at
modulus $m$ generates the unit ideal over $\mathbb Q$ and the ideal
$(m^2)$ over $\mathbb Z$. An instrument taking measurements modulo
powers of a prime can distinguish these answers. We now retain the
integer coefficients, including in the certificates expressing an
omitted test through the listed ones.

\begin{theorem}[Integral experiment theorem]\label{eng:Z}
Replace $R$ in \eqref{eng:costideal} by $\mathbb Z[a]$. The two tagged
ideals admit computable finite generating lists of actual experiments,
simultaneously for all inventories. The lists remain valid after
every change of coefficients to a commutative ring. The comparison,
resource synthesis and recursive product results
\ref{eng:compare}, \ref{eng:synthesis} and \ref{eng:feedback} hold
over these integer polynomial rings with integral polynomial
certificates. Moreover, in the comparison test it suffices to quantify
over finite local rings.
\end{theorem}

The integer version has a different converse. We state it separately
because the modulus is part of its conclusion.

\begin{theorem}[Exact integral realization]\label{eng:Zconverse}
Fix $m\ge1$. A pair $(J_G,J_L)$ of multihomogeneous ideals in
$\mathbb Z[a,z]$ occurs as $(\mathcal I_G,\mathcal I_L)$ precisely
under the following conditions.
\[
\begin{array}{ll}
 m=1 & J_G=J_L,\\[2pt]
 m>1 & J_L\subseteq J_G\cap(m^2).
\end{array}
\]
For $m>1$ the choices can be independent on all residue branches of
the parameters. One layer of readouts with two integer inputs suffices.
From homogeneous generators one can construct these readouts without
changing the cost dimension or the modulus.
\end{theorem}

\begin{proof}
Nesting is integral by \eqref{eng:nesting}. When $m=1$, every global
difference is a local difference at base point zero. For any $m$
the same polynomial branch is taken at all four arguments in a
local test. In its expansion every surviving term has a factor
from each of the two increments, so each local difference belongs
to $m^2\mathbb Z[a]$.

For sufficiency, at $m=1$ give each generator $z^b g(a)$ the readout
$g(a)xy$ of cost $b$. Now suppose $m>1$. Write $\bar x$ for the
representative of $x$ modulo $m$ in $\{0,\ldots,m-1\}$. For each
generator $z^b g(a)$ of $J_G$ use the cost-$b$ readout
\[
                  g(a)\mathbf 1_{\{(\bar x,\bar y)=(1,1)\}}.
\]
Its global difference at the two coordinate increments equals
$g(a)$, all its differences are multiples of that value, and
its local differences vanish. For a generator of $J_L$ write
it as $z^b m^2 h(a)$ by the divisibility condition. Use the
cost-$b$ readout
\[
                     h(a)(x-\bar x)(y-\bar y).
\]
Every value is divisible by $m^2 h(a)$ in the parameter ring.
Both the local and global differences at base point zero with
increments $(m,0),(0,m)$ equal $m^2 h(a)$. The local ideal thus
has exactly its specified generators. The corresponding extra
global terms already belong to $J_G$. Restrict each readout to
its intended parameter branch and set it equal to zero elsewhere.
All formulas are integral polynomial rules on the prescribed
branches, and there are no internal composition rules.
\end{proof}

The ability to center both arguments in the second construction
is significant. The uncentered product would expose $h$ globally,
forcing a stronger containment than the correct one. At every
$m>1$ scalar constraints of arbitrary finite type can now be read
directly as global test ideals. For instance take $d=0$ and
$J_L=0$. Any finite presentation $\mathbb Z[a]/J_G$ then arises
as the universal ring killing all global differences. Every
individual feasibility problem at a fixed integral specialization
of this particular family remains Presburger definable. The
geometry of a locus of parameter settings and the expressive power
at any one of those settings are distinct issues.

The main issue is the universal membership test of
Lemma~\ref{eng:primary}. In a primary quotient of mixed characteristic
there may be no coefficient field, and simply reducing to the residue
field discards the order of vanishing. We give the reduction to
polynomial grammars over fields in detail. The only facts about Witt
vectors needed below are included to make the effective content
precise.

\subsection{A finite-coordinate model for mixed characteristic}

For a prime $p$ and indeterminates $t=(t_1,\ldots,t_h)$ let
\[
       D=\mathbb Z[t]_{(p)},\qquad
       k=\mathbb F_p(t).
\]
The localization inverts every polynomial with at least one coefficient
not divisible by $p$. Every nonzero element is a unit times a power
of $p$ by extracting the maximal such power from the numerator.
Thus $D$ is a discrete valuation ring with residue field $k$. It is
effectively enumerable by fractions and one can test congruences
modulo powers of $p$ by clearing denominators.

\begin{lemma}[Truncated coordinates]\label{eng:witt}
For each positive $e$ there is an explicit injective ring map
\[
                     D/(p^e)\longrightarrow W_e(k),
\]
where the underlying set of $W_e(k)$ is $k^e$ and its addition,
subtraction and multiplication are given by computable polynomials
over $k$. These maps respect projections from higher lengths to lower
lengths obtained by discarding trailing coordinates.
\end{lemma}

\begin{proof}
Use the $p$-typical Witt polynomials
\[
       w_j(X)=\sum_{i=0}^j p^i X_i^{p^{j-i}}
                   \quad (0\le j<e)
\]
as in \cite{engWitt}. For a sum, a product or a negative, determine
the output coordinates $C_j$ recursively by requiring $w_j(C)$
to be $H_j$ where the same operation is applied to the input
$w_j$'s. These equations determine rational polynomials uniquely.
We verify integrality. On the integer polynomial ring in all input
variables write $\sigma$ for substitution of each variable by its
$p$th power, fixing coefficients. Then
\[
             H_j\equiv \sigma(H_{j-1})\pmod{p^j}\quad(j\ge1)
\]
by the formula for $w_j$. Every integer polynomial $f$ satisfies
$f^p\equiv\sigma(f)\pmod p$. If $u\equiv v\pmod{p^a}$ with $a\ge1$,
then $u^p\equiv v^p\pmod{p^{a+1}}$ by binomial expansion. Consequently
for $i<j$ and already integral $C_i$,
\[
       p^i C_i^{p^{j-i}}\equiv
       p^i \sigma(C_i)^{p^{j-1-i}}\pmod{p^j}.
\]
The sum over $i<j$ is therefore congruent to $\sigma(H_{j-1})$.
The recursion divides their difference from $H_j$ by $p^j$, proving
integrality inductively from $C_0=H_0$.

The ring identities and the identity element $(1,0,\ldots,0)$ can
be checked over the rational polynomial ring where the triangular
map to the $w_j$ is invertible. They are then integer polynomial
identities, so reduction to $k$ gives the asserted ring structure.
In the multiplication formula for coordinate $j\ge1$, the coefficient
of the second argument's $j$th coordinate is $w_j(X)$, reducing to
$X_0^{p^j}$. All other terms involve only earlier coordinates of that
argument. Thus a vector with nonzero first component has an effectively
computable inverse by solving successively for its entries. A vector
with first component zero cannot be a unit.

For completeness, multiplication by the integer $p$ in characteristic
$p$ sends $X$ to $(0,X_0^p,X_1^p,\ldots,X_{e-2}^p)$, truncated
to length $e$. To see this, let $C$ represent $p$ times $X$ in the
integer polynomial ring. Then $C_0=pX_0$. For $j\ge1$ the recursion
$w_j(C)=p w_j(X)$ reduces modulo $p^{j+1}$ as follows. The term
$C_0^{p^j}$ vanishes modulo $p^{j+1}$ since $p^j\ge j+1$.
By induction $C_i\equiv X_{i-1}^p\pmod p$ for $1\le i<j$.
Hence those terms cancel the terms of $p w_j(X)$ indexed by
$0,\ldots,j-2$, using the same power congruence as above. We obtain
$p^j C_j\equiv p^j X_{j-1}^p\pmod{p^{j+1}}$, proving the assertion.
In particular $p^e$ kills the ring and $p^{e-1}$ does not kill one.

Send $t_i$ to $(t_i,0,\ldots,0)$ and use the unique unital map on
the integers. Every denominator allowed in $D$ goes to a unit by
its nonzero first coordinate in $k$. The decomposition of elements
of $D$ into units times powers of $p$ now gives kernel exactly
$(p^e)$. The formulas use no later coordinates when computing an
earlier one. This proves compatibility with truncation.
\end{proof}

\subsection{The effective reduction of a primary component}

\begin{lemma}[Zeroness over a finitely presented ring]\label{eng:ringzero}
For a polynomial grammar over any explicitly presented
$\mathbb Z[a]/J$, with ordinary finite derivations and polynomial
updates, one can decide whether the designated scalar output is
identically zero. The presentation includes a finite generating
list for $J$.
\end{lemma}

\begin{proof}
Primary decomposition and ideal membership over integer polynomial
rings are effective, for example by the methods in
\cite{engPSS,engIPS}. Treat the zero ring separately. It suffices
to decide zeroness modulo each primary component $Q$. Determine
$Q\cap\mathbb Z$ by elimination. If it is zero, extension to the
rationals embeds the primary quotient, since every nonzero integer
is outside the radical. The characteristic-zero argument of
Lemma~\ref{eng:primary} embeds this algebra into a finite-dimensional
algebra over a rational function field. Use coordinates and apply
Lemma~\ref{eng:hilbert}.

Otherwise $Q\cap\mathbb Z=(p^e)$ for some prime $p$ and $e\ge1$.
Write $P=\sqrt Q$. Choose a maximal subset $t$ of the parameter
variables algebraically independent over $\mathbb F_p$ modulo $P$.
One can compute $P$ from primary decomposition with associated primes,
or compute the radical over $\mathbb F_p$ after reducing $Q$ modulo
$p$. For the independence test it also suffices to use elimination
on that reduction, since taking a power preserves a nonzero relation
over the polynomial ring over $\mathbb F_p$. All denominators of
$D=\mathbb Z[t]_{(p)}$ lie outside $P$. Thus primariness gives an
injection
\[
     \mathbb Z[a]/Q \ \hookrightarrow\
     B=D\otimes_{\mathbb Z[t]}(\mathbb Z[a]/Q).
\]
The remaining variables are algebraic over $k=\mathbb F_p(t)$
modulo the localized prime. Lift their monic equations over $k$
to monic equations with coefficients in $D$. Powers of these
polynomials vanish in $B$ because their values belong to its
nilradical. Reduction of each high power therefore proves that $B$
is a finite $D$-module killed by $p^e$.

\paragraph{Constructing the table.}
The structure theorem for finitely generated modules over a principal
ideal domain gives a module presentation
\[
                 M=\bigoplus_{i=1}^r D/(p^{e_i}),\qquad
                  1\le e_i\le e,
\]
isomorphic to $B$. We justify that the decomposition and multiplication
can be obtained effectively without an assumed oracle for data in
the localized algebra. Enumerate such lists, candidate multiplication
tables on the displayed generators, a unit, and candidate images
of the remaining parameter variables. All entries are represented
by fractions in $D$. Check that the table respects the cyclic
annihilators and defines a commutative associative unital $D$-algebra
by the finite bilinear and trilinear tests on generators. Check that
the parameter images satisfy the generators of $Q$. These equalities
are coordinate congruences and give a map $B\to M$.

In the opposite direction enumerate representatives of the generators
of $M$ in the polynomial algebra over $D$ on the remaining variables.
Require that they satisfy the cyclic annihilators, multiplication
table, and unit identity modulo the extended $Q$. Require that both
composites fix the displayed module generators and the polynomial
generators over $D$, respectively. An equality in $B$ can be
certified by a polynomial combination of the given generators of
$Q$ over $D$. Enumerate these certificates together with the candidate
tables, so an incorrect guess cannot block the search. A successful
description exists by the module decomposition, transporting
multiplication and taking any representatives. Thus the search
terminates with an isomorphism.

\paragraph{Simulating each update.}
Represent a register of $B$ by the vectors of
Lemma~\ref{eng:witt} for its cyclic coordinates. Addition and negation
are polynomial. To multiply, pad each coordinate by zeros to length
$e$, use the table coefficients represented at length $e$
and the Witt operations, then truncate the $i$th output to length
$e_i$. Here the table coefficients are lifts in $D$, which may involve
the $t$ variables. Padding a coordinate is only a polynomial section
of truncation. It need not preserve the image of $D$. We verify that
the choice of lift has no effect.

In a Witt ring over the possibly imperfect $k$, the kernel of
length-$j$ truncation consists of vectors whose first $j$ coordinates
are zero. This kernel is killed by $p^{e-j}$ in length $e$, by the
shift formula. More precisely multiplication by $p^u$ sends it
into the kernel of length $\min(e,j+u)$ truncation. A structure
constant for the product of generators $j,l$ in output coordinate $i$
is divisible in $D$ by $p^{\max(0,e_i-e_j,e_i-e_l)}$, since it
respects both cyclic annihilators. A change of lift of coordinate
$j$ therefore makes zero contribution after truncating to $e_i$,
also after multiplying by the other argument, because truncation
kernels are ideals. The same holds for $l$. We may consequently
check correctness using lifts from $D$, where it is the multiplication
table by construction. This proves that the padded polynomial
calculation is correct on every represented pair.

We now have polynomial updates over the effective field $k$ with
fixed finite coordinate dimensions. Constants can be represented
by the table and parameter images. No arbitrary field-valued input
has been introduced, so induction on derivations keeps every tuple
in the intended image. A scalar is zero just when all its coordinate
outputs vanish. Apply Lemma~\ref{eng:hilbert} to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eng:Z}]
The box argument of Theorem~\ref{eng:ideals} applies over
$\mathbb Z[a,z]$, which is Noetherian and has effective ideal
membership. We only need the universal membership test for synchronized
readouts, with shared integer arguments. Use the primary components
in the preceding proof. In characteristic zero retain the shared
quotients as independent indeterminates exactly as in
Lemma~\ref{eng:primary}. For a component containing $p^e$, freeze
the shared residues modulo $m$ as before, and enumerate the values
of each shared quotient modulo $p^e$. This is sufficient because,
with the residue choices fixed, the updates are integral polynomials
and the quotient algebra is killed by $p^e$. Every enumerated choice
lifts to an actual shared integer tuple by taking the chosen residue
plus $m$ times that quotient. No simultaneous choice across primary
components is required, since a single failure suffices. Using a
formal indeterminate over a finite field instead of this finite
enumeration would be incorrect. For example, $u^p-u$ vanishes on
integer assignments modulo $p$ without vanishing as a polynomial.

The remaining refinements, including the cost counters, local input
generators and four simultaneous executions, use only finite control
and polynomial rules. Lemma~\ref{eng:ringzero} now decides the component
tests. Actual integer witnesses on failure are found by enumeration
as before. This proves finite generation by an effective list in the
integral version. The proof of comparison by testing a universal
quotient and the proofs of synthesis and recursion use only ideal
arithmetic and the ascending chain condition, and so apply unchanged.

If comparison fails, in a finitely generated integer algebra $C$ take
a nonzero offending image and a maximal ideal containing its
annihilator as in Proposition~\ref{eng:jets}. The same Krull
intersection argument supplies a quotient by a power of that maximal
ideal. Here the residue field is finite. Indeed a field finitely
generated as a ring cannot have characteristic zero. In that case
it would also be a finite extension of $\mathbb Q$ by the field form
of the Nullstellensatz. The finitely many ring generators would be
integral over $\mathbb Z[1/N]$ for some $N$, by clearing denominators
in their monic equations over $\mathbb Q$. The resulting field would
be integral over $\mathbb Z[1/N]$, forcing the latter to be a field,
which is impossible. In positive characteristic the residue field is
a finite extension of a finite prime field by the same Nullstellensatz.
The maximal ideal power quotient is therefore finite by its finite
filtration. It is local, as its sole maximal ideal is the image of
the chosen one. One can enumerate finite local ring tables and
parameter images until this failure is found. This proves the last
assertion.
\end{proof}

\begin{example}[A comparison changed by the coefficient ring]
With identical stocks and modulus one, compare the readouts $xy$
and $2xy$. For either label their rational ideals agree, as do their
expressive classifications over the integers, since doubling cancels
in an equality over $\mathbb Z$. The integral ideals are $(1)$ and
$(2)$. Reduction modulo two kills exactly the second of the two
unit-input interactions. Comparing $2xy$ with $4xy$ instead requires
more care. The vanishing comparison agrees in every field, but
reduction modulo four separates them. In fact $(2^j)$ for $j\ge1$
gives a strict descending chain of integral tests even though all
field observations of vanishing are identical.
\end{example}

\subsection{Two ways to compute the finite list}

The proofs give parallel conceptions of the output. The first starts
from actual experiments and adds a counterexample at each failed
membership check. The second searches for a complete certificate.
A certificate consists of the proposed finite lists with their trees,
the finite boxes of affordable sublists, and evidence that every
affordable experiment in each box belongs to the indicated ideal.
For the last check one can run the decisions just proved. Success
can also be recorded via the component computations and inductive
polynomial equations. The resulting test is exact without a useful
general small bound on certificate size.

There is an elementary reason for the possible discrepancy between
description size and witness size. A grammar of $r+1$ sorts can have
one leaf of sort zero and, for each $i>0$, a single binary production
of sort $i$ with both children of sort $i-1$. Let the leaf carry one
fresh integer, pass the sum of the children upward, and at the root
square that sum. With modulus one the unique shape has active local
difference, yet it has $2^r$ leaves. If leaves cost one and all other
rules are free, even the minimum cost is $2^r$. A derivation with
shared shape data would be smaller, but the arithmetic classification
in Section~\ref{eng:start} explicitly gives distinct input positions
to the different occurrences.

\begin{remark}[Scope]
The integral refinement concerns identities among polynomial test
values after branch choices have been frozen. A finite-ring
counterexample to such an identity need not be an integer
counterexample to ordinary feasibility. Conversely, integer
nonexistence need not be detected in any single finite quotient.
The two systems under comparison record \emph{polynomial consequences}.
Existence of integral points on arbitrary schemes is a separate question. This difference
is why finite local detection here can coexist with undecidability
for systems satisfying simultaneous local promises.
\end{remark}

\subsection{A coefficient-independent finite test for transducers}

There is a consequence in automata theory for which retaining the
integer coefficients has a concrete advantage. Boja\'nczyk and
Schmude \cite[Theorem 15]{engBS} establish equivalence of register
transducers over a computable commutative ring without zero divisors.
We give a version allowing arbitrary zero divisors. It produces a
finite test set before the coefficient ring is specified. We also
retain the resource indices. We explain the model to specify which
part of a transducer may use the ring.

An input is a finite tree over a finite ranked alphabet. At a node,
a bottom-up rule reads its symbol and the finite control states of
the children. It specifies a new control state and a tuple of registers
given by polynomials in the child registers. At nullary symbols the
rules specify constants. At the root, final states give scalar
polynomial outputs. There can be several applicable rules in a
nondeterministic transducer. Only final runs give outputs. Whether
a rule may be chosen depends only on the finite control data.
In particular no test of equality of registers is used as a guard.

We allow all coefficients to be polynomials over $\mathbb Z$ in a
fixed finite tuple of names $a$. A specialization assigns elements
of a commutative ring with identity to these names. The rules are
unchanged as syntactic instructions. For resource bounds use any
nonnegative vector cost per rule and sum over the run. When
comparing two runs one can concatenate their cost tuples or use
a common cost per input symbol and charge it just once.

\begin{theorem}[Uniform equivalence tests]\label{eng:transducers}
For two such transducers one can compute a finite list of input
trees with specified pairs of accepting runs such that, for
\emph{every} commutative coefficient ring, every specialization, and
every stock, the following tests are equivalent.
\begin{enumerate}
\item Every affordable pair of accepting runs on the same input,
one for each transducer, gives equal outputs.
\item The affordable pairs in the finite list give equal outputs.
\end{enumerate}
This also holds on restricting the inputs to a given regular tree
language. In particular equivalence of deterministic transducers
and functionality of nondeterministic transducers are decidable
over any computable commutative ring. Functionality here may include
the requirement of at least one output on every input.
\end{theorem}

\begin{proof}
Take product states with one state per transducer and, if needed,
a state of the tree automaton recognizing legal inputs. Use only
rules with a common input symbol, and carry both register tuples.
The scalar at the target is the difference $g(a)$ of the outputs.
Finite derivations of this grammar correspond to the specified
pairs with the input and control choices recorded. All derivations
are independent of the coefficient interpretation.

At modulus one give a final readout two fresh integer arguments
$x,y$ and return $g(a)xy$. It costs zero. For each derivation its
global differences are integer multiples of $g(a)$, including $g(a)$
itself. Theorem~\ref{eng:Z} thus gives a finite list of actual
derivations such that at every stock their affordable differences
generate the ideal of all affordable differences. In this list
we may replace the difference for each derivation by its $g(a)$.
This enlarges the generated ideal only within the ideal of all
differences, so preserves equality. Apply the specialization
homomorphism to the identities expressing the other differences.

For deterministic partial transducers compare input domains as well.
For functionality compare the transducer with itself, and test
universality of the input domain if required. These domain questions
use finite tree automata. To see this directly, at each node retain
the subsets of control states achievable by some runs, computing the
new subsets by the finite rule table. The combinations of subsets
reachable at roots are obtained by closing the nullary combinations
under all symbol transitions on this finite set. Acceptance by one
machine and failure of the other, or failure of totality, can now be
tested on the reachable combinations. For a fixed finite stock
one may first use saturated counters in the states. Finally each
displayed pair is evaluated by the supplied arithmetic and equality
algorithms in the ring.
\end{proof}

In particular, the procedure needs no presentation of the subring
generated by the actual coefficients and no decision method for
ideal membership in that subring. Give a distinct formal name to
each of the finitely many constants in the machines and perform
the finite comparison over $\mathbb Z[a]$. Specialize those names
only in the last, finite test. For a ring given by an arithmetic
interface with equality, this is an algorithm relative to those
operations. The finite test property itself does not require a
computability assumption on the ring.

\begin{corollary}[Polynomial automata with fixed shape]\label{eng:automata}
For a fixed ranked alphabet and fixed bounds on the numbers of states,
rules and registers and on total degree in the register variables,
there is a computable height bound for distinguishing unequal
deterministic machines over any commutative ring. An analogous bound
holds for witnessing failure of functionality. No restriction on the
number of distinct coefficient values or their bit complexity beyond
the fixed machine shape is needed.
\end{corollary}

\begin{proof}
There are finitely many discrete control tables within the bounds.
For each polynomial position use the full monomial list of the
allowed degree with an independent coefficient name for each term.
This includes constants and output rules. Any actual polynomial in
the indicated variables has this form after specialization. Apply
Theorem~\ref{eng:transducers} without cost bounds to every pair of
control tables and take the maximum listed height, including finite
witnesses for domain discrepancies found by the subset construction.
The empty maximum can be set to zero.
\end{proof}

\begin{corollary}[Additive cancellation]\label{eng:semiring}
For machines using addition, multiplication and constants, the same
finite test list works uniformly over all commutative semirings with
cancellative addition.
\end{corollary}
\begin{proof}
For such a semiring $S$, form the ring of formal differences, using
\[
 (a,b)\sim(c,d)\ \Longleftrightarrow\ a+d=c+b,\qquad
 (a,b)(c,d)=(ac+bd,ad+bc)
\]
and componentwise addition. Cancellation gives transitivity, and
distributivity gives compatibility with multiplication. Negation
exchanges the entries. The map $a\mapsto(a,0)$ is an injective
semiring map. Run both transducers inside this ring. Every output
remains the image of its semiring value, so equality is reflected.
\end{proof}

There is no such uniform list for all commutative semirings. In
the min-plus semiring on $\mathbb N\cup\{\infty\}$ take unary trees
of length $n$ and one register, initially the ordinary number zero.
At each step add the ordinary number one by semiring multiplication.
Compare the final outputs $n$ and $\min(n,K)$, the latter given
by semiring addition with a named constant. No fixed finite list
distinguishes them for every $K$, since one may choose $K$ above
the largest tested length. In another direction Krob's undecidability
theorem for tropical rational series \cite{engKrob} shows that even
decidability of equivalence fails in general in the tropical setting.
Indeed a weighted word automaton with initial row $v$, letter matrices
$A_i$ and terminal column $w$ can be evaluated by deterministic
polynomial register updates $v\mapsto vA_i$ and final output $vw$
on unary trees, using the semiring operations. Thus it is important to
specify the coefficient laws even in word computations without
branching at the register level.

\begin{example}[Comparing series over a ring with nilpotents]
Fix a finite tuple $t$ of commuting variables. Allow a transducer to
compute formal power series by addition, subtraction, multiplication
and the operation $U\mapsto U/(1-U)$ on series with zero constant
term. Initial series are polynomials. Require the indicated constant
term condition on all applications. For example a specification may
enforce it by multiplying the argument by $t_1$. This operation sums
the positive powers of its argument. It is well defined over any
commutative coefficient ring, since only finitely many powers
contribute to each coefficient.

Use pairs $(P,Q)$ of polynomials in the $t$ variables with $Q(0)=1$.
The updates for sum and product are the usual polynomial fraction
formulas, and the last operation sends $(P,Q)$ to $(P,Q-P)$.
Every denominator is a unit in the series ring. Hence equality
of two final outputs is exactly polynomial vanishing of
$P_1Q_2-P_2Q_1$, without a domain hypothesis. Use the variables $t$
as additional coefficient names and specialize into the polynomial
ring over the chosen coefficient ring. The same product-grammar
proof, with this polynomial as scalar, gives a finite list of trees
valid over every specialization satisfying the constant term
conditions. Moreover, the total degrees of the finitely many listed
cross products give one bound on the series orders that need be
compared on those trees. Multiplication by a denominator with constant
term one preserves the first nonzero homogeneous part. This is the
rational series representation used for walk comparisons in
\cite[Section 4]{engBS}, applied now with a uniform choice of test
trees, including over truncated coefficient rings.
\end{example}
\subsection{Simultaneous tensor observations}

One can use the same algorithm before choosing how the final object
is to be observed. We make this precise for contractions on a tree.
At each sort fix a finite list of open tensor indices and the range
of each index. A production takes tensors from its children and a
fixed supply of named local tensors, and uses any specified finite
expression built from tensor product, permutations, contracting
paired indices, entrywise addition and scalar coefficients.
Expressions may use several copies of the same child. Use a fixed
finite number of such expressions at each sort, allowing tuples
of tensors. Closed subexpressions are scalars. All tensors have
entries in a common commutative ring. The shapes and contraction
instructions are fixed independently of those entries.

At the root, flatten the output tuple into a column of length $r$.
One can equally use a difference of two such columns for two
constructions on the same input. Write $v_T$ for the output, $b_T$
for the cost. For a stock $s$ define the reachable submodule
\[
       M_s=\sum_{T:\,b_T\le s} A v_T\ \subseteq\ A^r
\]
over the chosen coefficient ring $A$. Here the module records linear
combinations of outputs. The combinations need not themselves be
derivable tensors.

\begin{theorem}[Universal generators of tensor outputs]\label{eng:modules}
One can compute a finite list of actual derivations whose affordable
members generate $M_s$ for all stocks, simultaneously over every
commutative ring and every interpretation of the named tensors and
coefficients. For any choice of $A$-module $N$ and linear map
$A^r\to N$, the images of this same list suffice to test vanishing
of the observed output. In particular one need not choose a basis
of observations, a field, or a final quotient of the output space
before computing the list.
\end{theorem}

\begin{proof}
Use indeterminates $a$ for all entries of named tensors and for all
scalar parameters. Repeated names use the same indeterminates.
In the fixed shapes, every permitted operation is polynomial in
coordinates. For instance contraction sums products over finite
index ranges. Reuse of a child simply repeats its tuple of variables
in the expression. Thus the computation is a polynomial grammar
with outputs $v_T\in\mathbb Z[a]^r$.

Introduce independent variables $\lambda_1,\ldots,\lambda_r$ and
the scalar polynomial $g_T=\sum_j\lambda_j(v_T)_j$. As in
Theorem~\ref{eng:transducers}, apply Theorem~\ref{eng:Z} to the
final readout $g_Txy$. Obtain a finite list of derivations $T_i$
such that for every $T$ there is an identity
\[
    \sum_j\lambda_j(v_T)_j
      =\sum_{i:\,b_{T_i}\le b_T}
          h_i(a,\lambda)\sum_j\lambda_j(v_{T_i})_j .
\]
Take degree one in the $\lambda$ variables. Only $h_i(a,0)$
contributes, so comparison of coefficients gives the vector identity
\[
             v_T=\sum_{i:\,b_{T_i}\le b_T} h_i(a,0)v_{T_i}.
\]
It specializes over every ring. Applying a linear map preserves
the identity, proving the rest.
\end{proof}

A useful variant allows simultaneous tests of all polynomial
observations up to a specified degree $D$. First add to the output
the column of all monomials of degree at most $D$ in its entries,
including the constant monomial. The resulting list works for every
linear functional on that column, hence every such polynomial.
For instance a single list tests every minor of size at most $D$
in every matricization of a given shape under all coefficient
specializations. It also tests polynomial identities describing
membership in any prescribed closed subscheme cut out in those
degrees. This says precisely when \emph{all} affordable outputs
obey the equations. Deciding whether \emph{some} output realizes
a specified tensor is a different quantifier problem.

For a noncommutative example, let registers be square matrices of
fixed size, with matrix multiplication, addition and transpose
among the update operations. These have polynomial formulas over
the commutative ring of entries. The theorem computes one list
before a matrix substitution is chosen, and before the choice of
an output linear functional such as a trace pairing. The same
argument works for every algebra free of fixed finite rank over
the base ring with specified bilinear multiplication, by including
its structure constants among the parameters. Associativity of
the multiplication is unnecessary when parentheses are part of
the syntax. The finite-dimensional coordinate description is the
substantive restriction here. A contraction with open indices
of unbounded range would require a further argument.
\subsection{The unavoidable size of a test tree}

The existence of a computable test height raises a quantitative
question. Even the special case of words puts a severe constraint
on any possible answer. We use the Ackermann hardness theorem of
Benedikt, Duff, Sharad and Worrell \cite[Theorem 1]{engBDSW} for
zeroness of polynomial automata over the rationals. The consequence
we need is that this problem admits no primitive recursive time
bound. This is the decision problem on the \emph{description} of
an automaton, as distinct from evaluating it at one given word.

\begin{proposition}\label{eng:large}
There is no primitive recursive upper bound in the library description
length on the least height witnessing an active global test. This
holds already for modulus one, zero costs, no parameters, two integer
arguments at the final readout and unary rules below it. The same
conclusion holds for the local test, and for distinguishing the
outputs of two deterministic polynomial register machines over
$\mathbb Z$.
\end{proposition}

\begin{proof}
A rational polynomial automaton starts at a rational tuple,
uses one polynomial tuple update per letter, and ends with a
scalar polynomial output. Store a rational register $r$ as an
integer pair $(u,v)$ with $v\ne0$ and $r=u/v$. Simulate every
polynomial expression using the pair operations
\[
  (u,v)+(w,z)=(uz+vw,vz),\qquad (u,v)(w,z)=(uw,vz).
\]
Rational constants come with fixed denominator choices. These
operations preserve nonzero denominators by induction. Written as
integer polynomial rules, even full expansion of the expressions
has a primitive recursive bound in the original finite description
length. One nullary rule supplies the initial registers and one unary
rule per letter gives the simulation. Every word is represented,
including the empty word.

If $(U,V)$ is the simulated final output, use the single readout
$Uxy$. Both tests are active on this word exactly when $U\ne0$,
as the coordinate increments show. To compare two machines use $U$
in one and zero in the other. In either construction an assumed
primitive recursive height bound would give a primitive recursive
bound on the length of a witnessing word. Enumerating all words
through that length and evaluating the polynomial updates exactly
takes primitive recursive time, by bounded iteration of primitive
recursive arithmetic. This contradicts the cited lower bound.
\end{proof}

Consequently, even a procedure asked only for a single actual
witness at the unique minimal stock cannot guarantee a primitive
recursive height bound across varying libraries. The unary size
charge in Section~\ref{eng:size} concerns a different problem.
There the library is fixed and a tree has already been supplied.

\clearpage

\section{Bilinear arithmetic without named input vectors}\label{root:bilinear}

Suppose we know how to measure a pairing but can only compare two readings. Can we recover the arithmetic inside the pairing without naming any of the inputs? This question matters in a geometric application. A basis used to describe a space need not be available as a list of constants in the problem on that space.

Fix an integral bilinear map
\[
 B:\mathbb Z^m\times\mathbb Z^n\longrightarrow\mathbb Z^p .
\]
The two argument positions are separate sorts. An instance is a conjunction of equations, and a solution means an integral assignment unless a different ring is specified. Manin connected the decision problem for bilinear systems with extension of maps and stated Conjecture 7.2 in \cite{rootManin}. The classification for integral pairings and the interpretation via adjoints are from \cite[Theorem 2.7]{rootGanz}. For the wider theory of interpretations via bilinear maps and equations in groups see \cite{rootGMO1,rootGMO2}. Here we impose three restrictions simultaneously, on the measurements, the layout of the equations and the local tests available to a solver.

\begin{theorem}[Differences with local solutions]\label{root:diff}
Let $B\ne0$. There is a finite set $\mathcal C$ consisting of zero and the entries of one pairing table with the following property. For every computably enumerable $E\subseteq\mathbb N$ one can construct from $n$ a system of rows
\[
                   B(x,y)-B(x',y')=c,\qquad c\in\mathcal C ,
\]
integrally soluble exactly when $n\in E$. Every output is soluble over both $\mathbb Z[1/2]$ and $\mathbb Z[1/3]$, hence over the reals and compatibly modulo every integer. No vector in either argument sort is named. The numbers of rows and unknowns are $O(1+\log(n+1))$. Occurrences of each variable and the pathwidth of the primal graph are bounded independently of $n$. The construction takes polynomial time in binary notation for $n$, with $B$ and $E$ fixed.
\end{theorem}

The primal graph joins distinct unknowns in any one row. A path decomposition covers the vertices and edges by an ordered list of bags, with each vertex occurring on an interval. The width is the largest bag size minus one. Splitting a vector into its fixed number of coordinates has bounded cost. Compatibility of the local answers means that the modular solutions form an element of the inverse limit. We do not require the real and integral-adic witnesses to agree.

For $B=0$ one need only test the right sides. Already $B(x,y)=xy$ admits the hard instances with $\mathcal C=\{0,1\}$. Taking $E$ complete shows that no algorithm can decide all the promised inputs. Conversely an integral witness can be found by enumeration on every affirmative input.

\subsection{Recovering a frame from relative measurements}

Pass to the quotients $U,V$ by the left and right radicals. They are free since the radicals are kernels of homomorphisms to torsion-free groups of linear maps. They split off as abelian groups, so one may lift each assignment once for all occurrences of a variable, also after localization. We continue to write $B$ for the nondegenerate pairing. It need not be perfect or scalar-valued.

Choose bases $e_i,f_j$, augmented by $e_0=f_0=0$. Let $\mathcal C$ consist of the readings $B(e_i,f_j)$ on this table. Introduce unknowns $a_i,b_j$ and impose
\begin{equation}\label{root:frametable}
               B(a_i,b_j)-B(a_0,b_0)=B(e_i,f_j)
                       \qquad (i,j\ge0).
\end{equation}
The redundant zero row and column recover the origin, which otherwise could be lost in the differences.

\begin{lemma}[Frame recovery]\label{root:frame}
In every integral solution $a_0=b_0=0$ and the positive-index vectors are the images of the bases under integral automorphisms $P,Q$ with $B(Pu,Qv)=B(u,v)$.
\end{lemma}
\begin{proof}
If $w=B(a_0,b_0)$ is nonzero, choose a rational functional $\lambda$ nonzero on it. Let $M$ represent the scalar pairing $\lambda B$ in the positive-index bases. The evaluation table on all the unknown vectors factors through $M$. Subtract its zeroth row from the other rows, then its zeroth column from the other columns. The result has diagonal blocks $\lambda w,M$, impossible by rank. Thus $w=0$.

The positive columns now specify endomorphisms $P,Q$ preserving the pairing jointly. Nondegeneracy makes both invertible over $\mathbb Q$. Over an algebraic closure take an eigenvector $u$ of $P$ of eigenvalue $\alpha$. The vector-valued linear map $B(u,-)$ has a nonzero scalar component and
\[
                       B(u,Qv)=\alpha^{-1}B(u,v).
\]
Hence $\alpha^{-1}$ is an eigenvalue of the integral matrix $Q$. Taking products with multiplicities shows that $(\det P)^{-1}$ is a rational algebraic integer, therefore integral. The same argument applies to $Q$. The zeroth readings against these bases vanish, so the zeroth vectors vanish as well.
\end{proof}

Apply $(P^{-1},Q^{-1})$ simultaneously to all unknowns. Every difference equation survives with the same offset. Thus calculations can use the frame as though it had been named. For the local existence assertions we will choose the intended frame directly. The integral normalization lemma need not hold over the local rings.

\subsection{From columns to a commutative ring}

A wire consists of all columns of endomorphisms $(X,Y)$ linked by
\begin{equation}\label{root:adj}
                     B(Xe_i,f_j)=B(e_i,Yf_j).
\end{equation}
The symbols $e_i,f_j$ in the rows stand for normalized frame unknowns. The readings determine $X$ by nondegeneracy, and $X$ determines $Y$. Such pairs form a ring $\mathcal A$ inside the product of an endomorphism ring and an opposite endomorphism ring. Its product is $(XX',Y'Y)$. To require the product of wires $A,B'$ to be $C$, impose
\[
                B(X_C e_i,f_j)=B(X_{B'}e_i,Y_A f_j).
\]
Moving the right adjoint to the left proves necessity. Equality of all readings proves sufficiency. In particular different appearances of a wire really do use the same endomorphism.

To install a fixed wire, prescribe a column $\sum n_k e_k$ by walking from zero to its reading against each $f_j$ in steps $\pm B(e_k,f_j)$. Use fresh left arguments for intermediate readings, and the desired column as the final argument. Partial sums realize the walk. Reversing a difference supplies a negative step. For zero use the recovered zero reading. The readings together force the column exactly. Equation~\eqref{root:adj} then fixes its partner.

Choose an additive basis of $\mathcal A$, a subgroup of a finite free lattice. Install its members and require each arithmetic wire to commute with them by comparing the two product readings. This cuts out exactly $R=Z(\mathcal A)$, a commutative finite free abelian ring containing the scalar integers. Successor adds $B(e_i,f_j)$ to the corresponding reading. To impose $x+y=z$ use the equation
\[
                    (zx+1)(zy+1)=z^2(xy+1)+1
\]
and the same equation at $(x+1,y,z+1)$. They say that both $z$ and $z+1$ annihilate $x+y-z$. Subtracting proves the desired equality even when $R$ has zero divisors. We can impose negation using addition to zero. A fixed polynomial system over $R$ now uses just the advertised rows.

\subsection{Integral witnesses and local alternatives}

Let $K$ be a residue field at a maximal ideal of $R\otimes\mathbb Q$. This is a number field. The image of $R$ lies in $\mathcal O_K$ by integrality of the multiplication matrices. It may be a proper order. The full ring of integers is still available by an existential interpretation.

In fact let $\omega_1,\ldots,\omega_d$ be an integral basis of $\mathcal O_K$ and let $\pi:R\to\mathcal O_K$ be the map just constructed. The map
\[
              R^d\to\mathcal O_K,\qquad
                       (a_i)\longmapsto\sum_i\pi(a_i)\omega_i
\]
is onto because integer coefficients are available. Its kernel is finitely generated as an $R$-module, since even an additive generating list suffices. Use tuples for elements, membership of a difference in the kernel for equality and the integral structure constants for products. Kernel membership introduces one existential coefficient per generator. All chosen constants have fixed lifts. This interpretation remains exact after inverting an integer by localization. No ring section of $\pi$ is required.

The theorem of Davis, Putnam, Robinson and Matiyasevich \cite{rootDPR,rootDPRM,rootDPRMbook} gives a fixed existential polynomial test over the integers for $n\in E$. Nonnegative witnesses can be imposed by four squares. Koymans and Pagano \cite[Theorem 1.2]{rootKP} prove that $\mathbb Z$ is Diophantine over $\mathcal O_K$. For a second approach to the number-field problem see \cite{rootABHS}. The definability theorem is the substantial external arithmetic input for general $B$. Thus there is a finite list $F_j(n,\mathbf t)=0$ over $\mathcal O_K$ testing membership. Keep the whole list, including all the equations introduced to impose integrality. Replace each row by
\begin{equation}\label{root:guards}
                       (2v-1)(3v-1) F_j(n,\mathbf t)=0 .
\end{equation}
One new $v$ serves all rows. Over the domain $\mathcal O_K$ neither factor can vanish because rational algebraic integers are integers. Over $\mathcal O_K[1/q]$, $q=2$ or $3$, set $v=1/q$ and take arbitrary $\mathbf t$. The tuple construction lifts these solutions. Use the standard frame and the corresponding wires over $R[1/q]$, which satisfy all prescribed commutations. This proves local existence in the original variables.

Each prime power admits reduction from one of the localizations. Keep the same choice for all powers of a given prime and combine by the Chinese remainder isomorphism. The resulting modular solutions are compatible. After returning to lattice coordinates the solutions are over $\mathbb Z[1/2]$ and $\mathbb Z[1/3]$, each of which embeds in the reals. No real embedding of $K$ is required.

\subsection{The cost of a constant}

The only varying constant is the scalar $n$. Use successive doublings and bit additions from zero, with a fresh copy of the frame in each stage. The final stage is the entire fixed system. Identify the new left frame vectors with the old by comparing against all old right vectors and conversely for the other side. Lemma~\ref{root:frame} forces equality in the quotient lattices. Identify the outgoing and incoming readings at each step. Thus the same normalization applies throughout. Each stage uses boundedly many wires, and pairs of consecutive stages form a path decomposition of bounded width. Each variable occurs only locally. This proves Theorem~\ref{root:diff}.

\begin{remark}
A bounded separator in the primal graph does not bound the alphabet transmitted across it. The accumulated integer in the digit chain is already unbounded. More importantly, one bounded final block can support the fixed Diophantine representation. A finite-domain algorithm cannot be imported on the strength of pathwidth alone.
\end{remark}

\section{One word in a group of polynomial growth}\label{root:groups}

The preceding construction has a useful feature beyond its arithmetic content. The inputs of the pairing need only be \emph{covered} by a system of parameters. Different lifts of the same input can be ignored if all readings factor through the projection. This makes it possible to work directly in a group, without defining a preferred copy of its nilpotent subgroup in the language of equations.

\begin{theorem}[Equations undetected by finite quotients]\label{root:growth}
Fix a finitely generated group $G$ of polynomial growth. For virtually abelian $G$ the solvability of finite systems of word equations with constants is decidable. For every other $G$ there is a fixed constant-free word $w(X,Y)$ on two blocks such that the systems
\[
                  w(X,Y)w(X',Y')^{-1}=g
\]
are computably enumerable complete, even by reductions giving soluble systems in every finite quotient. The right sides come from a fixed finite set. Occurrences and primal pathwidth are bounded on the hard family.
\end{theorem}

The conclusion concerns systems in a fixed group. It requires neither a group presentation as input nor a uniform way of detecting polynomial growth. The distinction from one equation in a nilpotent group is material, as is the additional promise on all finite quotients. The unrestricted dichotomy already follows from Garreta, Miasnikov and Ovchinnikov \cite[Theorem 4.16 and Corollary 4.29]{rootGMO1} combined with \cite{rootKP}. Compare also \cite{rootLevine}. We retain the fixed word pattern, finite offsets, layout bounds and simultaneous finite quotient promise. Taking the difference version of Theorem~\ref{root:diff} avoids a separate row of auxiliary group slack variables.

\begin{proof}
A virtually abelian $G$ has a normal free abelian subgroup of finite index. Take a free abelian subgroup of finite index and intersect its finitely many conjugates. Fix a coset table, lifts and the action matrices. With cosets specified, multiplication of elements in normal form adds the first vector, a fixed matrix times the second vector and a fixed correction vector. Inversion is affine as well. Enumerate the cosets of the unknowns, test the finite quotient and solve the remaining integer linear systems.

Otherwise Gromov's polynomial growth theorem \cite{rootGromov} gives a nilpotent subgroup of finite index. By the standard structure theory of finitely generated nilpotent groups \cite{rootSegal}, passage to finite index and then the core gives a normal torsion-free nilpotent subgroup $N$. Write $m=[G:N]$ and
\[
                         H=\langle g^m:g\in G\rangle\le N.
\]
Then $N/H$ is finitely generated nilpotent of bounded exponent, hence finite by its lower central series with finitely generated abelian factors. Thus $H$ has nilpotency class $c\ge2$. Write
\[
                 L=H_{\rm ab}/\mathrm{torsion},\qquad W=\gamma_c H .
\]
The latter is free abelian, being finitely generated, torsion-free and central in $H$. The left-normed commutator of length $c$ induces a nonzero multilinear map $L^c\to W$. Indeed, expanding a product in any position by the commutator identities makes the correction terms have weight at least $c+1$. Replacing any entry by an element of the derived group also raises the weight. Torsion in the abelianization maps to zero since the target is torsion-free. The values generate $W$ by the definition of the lower central series. Flatten the last $c-1$ arguments to obtain a nonzero bilinear map
\[
                         L\times L^{\otimes(c-1)}\to W .
\]

It is essential to allow all tensors in the second argument. Choose $g_1,\ldots,g_r$ such that the images of their $m$th powers generate $L$. There is a finite list because the collection generates and $L$ is finitely generated. Put $P(X)=X_1^m\cdots X_r^m$. Its values lie in $H$ and cover $L$ after projection. For coefficients $n_i$ use $X_i=g_i^{n_i}$. Put $d=(\operatorname{rank}L)^{c-2}$. Expanding in bases on the first $c-2$ tensor factors leaves arbitrary vectors in the last factor. Every tensor is thus a sum of $d$ simple tensors with zeros allowed. Consequently the required word is
\[
              w(X,Y)=\prod_{j=1}^{d}
                   [P(X),P(Y_{j,2}),\ldots,P(Y_{j,c})].
\]
The $Y$ blocks are independent and the first block is shared. A block produces exactly one lattice argument, and every lattice argument has a lift. Reusing the block throughout the system preserves and reflects integral solutions. Write the finite list of offsets in $W$ as fixed group elements. Constant-size replacement of variables preserves both graph bounds.

Let $G\to D$ be any finite quotient and let $l$ be the exponent of the image of $W$. Choose a modular solution of the lattice system modulo $l$, lift its coordinates arbitrarily to integers, and then lift the lattice arguments to the group blocks just constructed. The errors are in $lW$ and hence die in $D$. No surjectivity from a group quotient onto a prescribed lattice quotient is needed. Solubility in every finite quotient also gives solubility in the profinite completion by compactness, using common refinements of finitely many quotients. Finally the word problem is decidable by nilpotent normal forms and a finite coset table, so genuine solutions can be enumerated.
\end{proof}

\subsection{An explicit scalar example}

In the integral Heisenberg group with product
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy')
\]
the commutator in the convention $g^{-1}h^{-1}gh$ has central coordinate $\Delta((x,y),(x',y'))=xy'-x'y$. A single commutator serves as the word. One can see the arithmetic without using number fields. Require $\Delta(e,f)=1$. For each wire use a pair of vectors with
\[
       \Delta(u_x,e)=\Delta(v_x,f)=0,\qquad
                        \Delta(u_x,f)=\Delta(e,v_x).
\]
The unimodular frame forces $u_x=xe$ and $v_x=xf$. The scalar is read as $\Delta(u_x,f)$, and $\Delta(u_x,v_y)$ reads the product. Sums of signed readings are products of commutators with inverses. The vertical coordinates may be chosen freely.

For this enlarged row language a fixed list of equations suffices with only one varying central right side. Use the guarded integer polynomial system \eqref{root:guards} over $\mathbb Z$, decomposed into addition and multiplication gates. Set one wire to $n$ by its reading. In the two localizations take the standard frame and lift the wire assignment gate by gate. This gives the profinite promise with a fixed list, at the price of permitting an unbounded offset. The fixed-offset version instead transmits the bits in stages. The two descriptions distinguish a restriction on syntax from a restriction on arithmetic range.

\clearpage
\section{What a tensor reduction has to preserve}\label{trn:start}

A graph colouring gives a useful first test of a reduction into geometry.
Suppose that each colouring gives a decomposition of a tensor, and
every decomposition of the prescribed length gives a colouring.
The equivalence can still fail for border rank. A sequence of
decompositions can approach the specified tensor while every
individual summand escapes to infinity. Asking for the limit of a
summand in an affine chart loses precisely the instances one has to
exclude.

We give three ways of transporting a finite computation. In the first,
a low-cost realization forces a subspace of a specified dimension.
Compactness transports this subspace, and a basis of coordinate
restrictions recovers a discrete certificate. In the second, a shared
bit in a diagonal completion survives deletion at an explicit price.
This produces a constant hardness gap even among smooth hypersurfaces.
In the third, local arithmetic information selects the pivots of an
integral decomposition. The question becomes who can recover those
pivots, even when the value of the rank is known in advance.

\subsection{Scope of the reductions}

Here is a guide to the quantities tracked below. One term means one
product across the specified grouping of the slots. Erasure refers
only to the auxiliary label spaces in Theorem~\ref{trn:erasure}.

\begin{center}
\begin{tabular}{@{}p{.25\linewidth}p{.29\linewidth}p{.36\linewidth}@{}}
\toprule
Question & Preserved object & Readout\\
\midrule
Three-colourability & Independent coordinates on a limiting plane
 & An exact rank threshold\\
Clause violations & One covering vertex per correction
 & The defect in four ranks\\
Smooth hypersurfaces & One bit per low-cost diagonal block
 & A fixed ratio between two rank thresholds\\
Tensor placement & Spaces of partial contractions
 & Every tree edge cost, even when global rank is hard\\
Distributed erasure & Independent labels after successive restrictions
 & The optimal residual rank at each budget\\
Integral spanning & A primitive pivot and its two normalizations
 & Two-way communication at prescribed width\\
\bottomrule
\end{tabular}
\end{center}

The historical and mathematical roles of the inputs differ.
H{\aa}stad proved hardness for ordinary tensor rank
\cite{trnHastad}. Hillar and Lim give a broad account of related
hardness problems \cite{trnHillar}. Shitov and Schaefer--{\v S}tefankovi{\v c}
give universality results for rank and polynomial feasibility
\cite{trnShitov,trnSchaefer}. These results explain the usefulness of
a tensor as a system of simultaneous equations. Taking the closure
of its feasible locus introduces an additional quantifier.

The binary complex border-rank hardness theorem appears in the
preprint \cite[Theorem 1.1]{trnGanzBorder}, using
three-colourability. The graph formula and common-subspace method
used here are from the subsequent preprint
\cite[Theorems 2.3 and 3.1]{trnGanzGap}. We use the later method
to give a short route back to the original problem. It also gives
an exact clause-count identity and an erasure calculation. Our
bounded-occurrence argument targets a qualitative constant gap.
The numerical factors and the graph hardness construction in
\cite{trnGanzGap} require separate estimates. The integral construction
later in the paper uses the arithmetic coordinates and change of
basis method of \cite{trnGanzInteger}. We give the details needed
to keep the two outputs separate throughout the construction.

\subsection{Four costs and a closed obstruction}\label{trn:four}

For a complex trilinear form $T$ write $R(T)$ for the least number
of products of three linear forms summing to $T$, and
$\underline R(T)$ for the minimum length allowed in a sequence of
such sums converging to $T$. The latter is the usual complex border
rank. Indeed the image of the polynomial summation map is
constructible by Chevalley's theorem \cite[Tag 054K]{geomStacks}.
A dense constructible subset contains a dense open subset,
which is Euclidean dense by applying \cite[Lemma 20]{trnKumar}
on each irreducible component. Thus the two closures agree. We also use $R_{\rm c}(T)$, the minimum length of
a finite subscheme of the Segre variety whose linear span contains
the projective point of $T$, and its border version
$\underline R_{\rm c}(T)$, taking the closure of the length-at-most
locus. For zero set all four costs equal to zero. See
\cite{geomBB,trnCactus} for the apolar viewpoint. The immediate
comparisons are
\[
 \underline R_{\rm c}\le \underline R\le R,\qquad
 \underline R_{\rm c}\le R_{\rm c}\le R .
\]
We will prove upper bounds on the right and lower bounds on the
left. A bound on $R_{\rm c}$ alone would leave a further limiting
step.

\begin{lemma}[Algebra representation]\label{trn:algebra}
For $q\ge1$, the locus $\underline R_{\rm c}(T)\le q$ is the Euclidean closure of
the forms
\[
 (x,y,z)\longmapsto\lambda\bigl(A(x)B(y)C(z)\bigr)
\]
with $A,B,C$ linear maps to a common finite-dimensional commutative
unital complex algebra $D$ of dimension at most $q$ and
$\lambda\in D^*$. In particular this closed locus is preserved by
arbitrary linear restrictions in the three factors.
\end{lemma}

\begin{proof}
A finite subscheme has finite support. In each projective factor
choose one hyperplane missing that support, and trivialize the
corresponding line bundle on the scheme by its defining section.
The restrictions of linear forms give $A,B,C$ in the coordinate
algebra of the resulting affine scheme. Membership in the linear
span of the scheme means that the tensor vanishes on the kernel of
restriction in multidegree $(1,1,1)$. The resulting functional on
the image extends linearly to $D$.

Conversely, perturb each slot map so that some element of its image
is a unit. This can be done by adding arbitrarily small multiples of
a linear functional times $1_D$, since the determinant of multiplication
by $a+t1_D$ is monic in $t$. The maps now define a morphism from
$\operatorname{Spec}D$ into the three projective factors. Its
scheme-theoretic image lies in an affine chart and has coordinate
algebra a subalgebra of $D$. Its length is at most $\dim D$.
Every trilinear equation of the image evaluates to zero under the
functional, so the perturbed tensor belongs to its span. The images
of the factorizations in the statement are constructible, using
structure constants, a unit, and the polynomial equations of
commutativity, associativity and the unit law. This also verifies
that the closure used in the argument is the algebraic one.
Precomposition of the three maps proves the last assertion.
\end{proof}

The obstruction below uses a pencil in the first argument, with
$m$ distinguished rows and a single additional row. Write it as
\[
             T(x)=\begin{pmatrix}M(x)\\ w(x)\end{pmatrix},
       \qquad x\in\mathbb C^n,
\]
where $M(x)$ is square of size $m$. The row $w(x)$ is allowed
to take any value at the reference vector.

\begin{lemma}[Common plane]\label{trn:plane}
Suppose $M(u)=I_m$ and $\underline R_{\rm c}(T)\le m+k$.
Then $k\ge0$ and there is a subspace $S\subseteq\mathbb C^n$ of
codimension at most $k$ on which
\begin{equation}\label{trn:comm}
                 w(x)M(y)=w(y)M(x)\qquad(x,y\in S).
\end{equation}
\end{lemma}

\begin{proof}
The reference contraction has matrix rank at least $m$, and an algebra
of dimension $q$ factors each contraction through a $q$-space. Matrix
rank bounds are closed. We can assume $k<n$.

Take approximating algebra representations from
Lemma~\ref{trn:algebra}. Each pencil has the form
\[
                     \binom{P}{p}D(x)C_0 ,
\]
where $D(x)$ denotes multiplication by the first slot value and all
these matrices commute. The rows of the vertical stack of $P,p$
represent the linear forms obtained from $\lambda$ by multiplication
by the second slot values. The columns of $C_0$ are the third slot values.
By a further arbitrarily small perturbation of the first slot map
make $D(u)$ invertible. The coefficients in a given approximation
are finite, so one may choose the perturbation separately at every
step. Replace $D(x)$ by $D(x)D(u)^{-1}$ and absorb $D(u)$ into $C_0$.
The new matrices commute and $D(u)=I$. The top block at $u$ tends
to $I_m$. Multiply only the top rows on the left by its inverse,
giving $PC_0=I_m$ in each sufficiently late approximation.

The idempotent $I-C_0P$ has rank $q-m\le k$. Hence the kernel of
\[
                 x\longmapsto pD(x)(I-C_0P)
\]
has codimension at most $k$. On that kernel
$pD(x)=pD(x)C_0P$. For any two vectors in it, the left side
of \eqref{trn:comm} for this approximating pencil is
$pD(x)D(y)C_0$, symmetric in $x,y$. Choose an $(n-k)$-plane in
each kernel and pass to a convergent subsequence in the complex
Grassmannian. For instance, use the compact space of orthogonal
projections of fixed rank. Project each pair in the limiting
plane onto the approximating planes and pass to the limit in the
bilinear identity. This gives \eqref{trn:comm}.
\end{proof}

The individual algebras can change and their structure constants
can diverge. The only auxiliary data taken to a limit were the
planes. The proof explains the role of commutation, which converts
a dimension deficit into simultaneous identities on all pairs in a
single subspace. Allowing a different plane for each coordinate of
the last row would destroy the graph argument below.

\subsection{From the plane back to a discrete witness}

Let $G$ be a finite simple graph with $n$ vertices, $m$ edges, and
an arbitrary ordering $a_i,b_i$ of the endpoints of edge $i$.
Let $\alpha(G)$ be its independence number and $\tau(G)$ its
minimum vertex-cover size. Use independent coordinate families
$e_v$ for vertices, $f_i$ for edges together with one extra vector
$z$, and $c_i$ for edges. Define
\begin{equation}\label{trn:graphformula}
 T_G=\sum_{i=1}^m
 \big((e_{a_i}+e_{b_i})\otimes f_i+e_{b_i}\otimes z\big)
 \otimes c_i .
\end{equation}
Thus an edge uses three ones, with the two entries in the same
edge row recording its incidence and the third breaking the
symmetry of the endpoints. A repeated row $z$ lets different edges
share corrections.

\begin{theorem}[Graph identity, {\cite[Theorem 3.1]{trnGanzGap}}]
\label{trn:graph}
All four complex costs of $T_G$ equal $m+\tau(G)$. More precisely,
a vertex cover of size $k$ supplies an ordinary decomposition of
length at most $m+k$. Border cactus rank at most $m+k$ implies the
existence of a vertex cover of size at most $k$.
\end{theorem}

\begin{proof}
Give each edge one covering endpoint. For a chosen $b_i$, keep
the displayed summands. For a chosen $a_i$, instead write its
matrix as
\[
 (e_{a_i}+e_{b_i})\otimes(f_i+z)-e_{a_i}\otimes z .
\]
Collect all corrections with the same chosen endpoint by combining
their signed third factors. There are $m$ principal terms and at
most $k$ corrections.

For the reverse implication suppose $m>0$, since the case of no
edges is immediate. The top pencil is diagonal, with entries
$x_{a_i}+x_{b_i}$. Divide it by two, leaving the last row $x_{b_i}$
unchanged, so the all-ones reference gives identity on top.
Lemma~\ref{trn:plane} gives a subspace of dimension at least $n-k$
on which, simultaneously for every edge,
\[
                     x_{b_i}y_{a_i}=y_{b_i}x_{a_i}.
\]
The two endpoint coordinates are linearly dependent as linear
forms on that subspace. Restricted coordinates span its dual, so
extract a basis from them. No adjacent pair can occur in the basis.
The corresponding vertices are independent and their complement
has at most $k$ vertices. This proves the assertion by the two
comparisons of ranks.
\end{proof}

A plane meeting the equations is itself a certificate from which
Gaussian elimination recovers a cover. The proof of existence of
such a plane used compactness. It does not promise to extract an
exact plane efficiently from approximate tensor entries.

\paragraph{Three colours, and deletion of vertices.}
For a graph $H$ with $v$ vertices and $e$ edges form a graph $G$
whose vertices are all $(u,i)$ with $u$ a vertex of $H$ and
$1\le i\le3$. Join the three vertices for each $u$ in a triangle.
Join $(u,i)$ to $(w,i)$ whenever $uw$ is an edge of $H$. The
construction has $3v$ vertices and $3v+3e$ edges. An independent
set is exactly a proper colouring on a subset of vertices of $H$,
with a single colour for each retained vertex. Write $\delta_3(H)$
for the least number of vertices whose deletion makes $H$
three-colourable. We have proved
\[
 \alpha(G)=v-\delta_3(H),\qquad
 \underline R_{\rm c}(T_G)=R(T_G)=5v+3e+\delta_3(H).
\]
Thus the target threshold $5v+3e$ separates three-colourability,
and the excess in rank counts the optimal repairs. The tensor has
polynomially many entries even when listed densely. By the
classical hardness of three-colourability \cite{trnGJS},
this proves NP-hardness for the binary inputs of each of the four
rank problems. The reduction has a deterministic forward direction
and a discrete reverse certificate. It makes no upper complexity
claim about deciding arbitrary instances of border rank.

As a small example, a triangle and a single isolated vertex form a
graph $H$ with $(v,e)=(4,3)$. The rank is $29$. A complete graph
on four vertices has $(v,e)=(4,6)$, so the reference cost is $38$.
Every proper three-colouring omits at least one vertex and a
triangle can be retained. The cost is $39$. This one-unit change
survives passage to the closure even if arbitrary finite schemes
are used in the approximation.

\paragraph{The constraint form of the same calculation.}
Let each of $h$ sites have a nonempty list of finitely many local
choices. Specify incompatible pairs at different sites. The problem
is to pick a consistent choice at every retained site and maximize
the number retained. Make a clique on each list and add precisely
the incompatibility edges. If the graph has $n$ vertices and $m$
edges and $u$ sites must be discarded optimally, the answer in
each rank is
\begin{equation}\label{trn:constraints}
                            m+n-h+u .
\end{equation}
In particular, a constraint on a fixed finite alphabet can be
represented by the list of all its satisfying local assignments,
with incompatibility on common variables. An independent choice
extends to a global assignment because all values on common
variables agree. Unassigned variables are arbitrary. Conversely
each global assignment realizes a compatible choice at every
constraint it satisfies. This uses space linear in the total list
size for the vertices, and quadratic in that size for the possible
edges. If lists are supplied implicitly, the cost of producing them
has to be charged. This is one point where the same local test can
give different computational complexities in different languages.

\subsection{A constant gap with exact affirmative rank}
\label{trn:clauses}

For a numerical gap, we use the bounded-occurrence satisfiability
gap for MAX 3SAT-5 in the form of
\cite[Proposition 2]{trnFeige}. There is a fixed rational $\eta>0$
such that it is NP-hard to distinguish satisfiable instances from
those in which every assignment violates at least $\eta h$ of the
$h$ clauses. Each clause contains three distinct variables and
each variable occurs in exactly five clauses. One may reduce the
constant to make it rational.

\begin{theorem}[Clause count]\label{trn:clause}
There is a polynomial-time construction of a binary three-tensor
and an integer $r$ from such a formula for which each of the four
ranks is exactly $r+u$, where $u$ is the least number of violated
clauses. The threshold is readable from the dimensions. In
particular distinguishing rank exactly $r$ from border cactus rank
at least $(1+5\eta/43)r$ is NP-hard.
\end{theorem}

\begin{proof}
Use the three literal occurrences of each clause as the alternatives
at its site. Opposite literals of the same variable are incompatible.
A consistent choice extends to an assignment making the chosen
literals true. An assignment permits choosing one true literal at each
satisfied clause. The underlying graph has maximum degree at most
six, since two neighbours occur within the triangle and at most
four opposite occurrences outside it. A variable with $p$ positive
occurrences contributes $p(5-p)\le6$ incompatibilities. Thus
\[
              n=3h,\qquad m\le 3h+6(3h/5)=33h/5.
\]
Apply \eqref{trn:constraints} with $r=m+2h\le43h/5$. Both $3h$ and
$m$ are tensor dimensions in \eqref{trn:graphformula}. The
negative case has $u\ge\eta h\ge5\eta r/43$.
\end{proof}

This reduction uses two separate choices. First choose
a local representation for which compatibility is pairwise.
Then choose an observation of that compatibility which makes
the number of missing sites visible after taking limits. The
first step alone would suffice for a reduction to independent
set. It is the plane certificate that makes the same count visible
to border rank.

\subsection{How much perturbation can the certificate tolerate?}
\label{trn:perturb}

The graph tensor has a further useful property. Isolating unstable
directions in a contraction costs a number of dimensions bounded
by a squared norm. The following proof of a quantitative bound uses
the rounding argument of \cite[Lemma 14.2]{trnGanzGap} and normalizes
only the top block of the pencil. All norms on vector spaces in this
subsection are Hermitian. Multilinear products are complex bilinear.
The Frobenius norm of a multilinear map is the Euclidean norm of its
coefficient array in orthonormal bases.

\begin{theorem}[Stability of the graph obstruction]\label{trn:stability}
If $\Delta$ is the maximum degree of $G$, $X$ has the format of
$T_G$, $r=\underline R_{\rm c}(X)$ and
$\epsilon=\|X-T_G\|_F$, then
\[
                   m+\tau(G)-r\le 2200(1+\Delta)\epsilon^2 .
\]
If $b_v$ counts edges with designated second endpoint $v$, then
for every integer $j\ge0$ the right side may instead be taken as
\[
                  |\{v:b_v>j\}|+2200(1+j)\epsilon^2.
\]
\end{theorem}

\begin{proof}
Write the pencil of $X$ as the stack of $D+E$ and $w+e$,
where $D$ is diagonal with entries $x_{a_i}+x_{b_i}$ and
$w_i=x_{b_i}$. Suppose $m>0$. Take a vector $u$ of independent
uniform cube roots of unity. The diagonal entries of $D(u)$ have
absolute value between one and two, for every outcome. The zero mean
and independence give
$\mathbb E\|E(u)\|_F^2=\|E\|_F^2\le\epsilon^2$.
Fix an outcome with $\|E(u)\|_F\le\epsilon$ and write $D_0=D(u)$.

Let $J$ be an isometry onto the right singular space of $E(u)$
for singular values at most $1/2$. Its column count $l$ satisfies
$m-l\le4\epsilon^2$. Put
\[
 H=I+J^*D_0^{-1}E(u)J,\qquad L=H^{-1}J^*D_0^{-1},
 \qquad B=JL.
\]
Since $\|H-I\|_{\rm op}\le1/2$, we have
\[
 L(D_0+E(u))J=I_l,\quad \|B\|_{\rm op}\le2,\quad
 \|B-D_0^{-1}\|_F\le2\epsilon+\sqrt{m-l}\le4\epsilon .
\]
The last inequality follows on writing the difference as
$J(H^{-1}-I)J^*D_0^{-1}-(I-JJ^*)D_0^{-1}$.

Form $M(x)=L(D(x)+E(x))J$ and $v(x)=(w(x)+e(x))J$.
These are obtained by linear restrictions. By Lemma~\ref{trn:plane}
we have $r\ge l$ and $v(x)M(y)=v(y)M(x)$ on a subspace of
codimension at most $r-l$. If $l=0$, use the whole domain for the
vacuous equality. Intersect with the right singular space of $e$
for singular values at most one to get a subspace $S$ with
\[
              \dim S\ge n-r+l-\epsilon^2,\qquad
              \|(w+e)|_S\|_{\rm op}\le\sqrt{\Delta}+1 .
\]
The dimension loss follows by summing squared singular values, and
$\|w\|_{\rm op}^2=\max_v b_v\le\Delta$.
For the second bound of the theorem also intersect with the
coordinate subspace where $x_v=0$ whenever $b_v>j$. This incurs
the stated extra dimension loss and replaces $\Delta$ by $j$ in
all the remaining norm bounds.

On $S\times S$ compare $v(x)M(y)$ with
$w(x)D_0^{-1}D(y)J$. Before the final multiplication by $J$ the
difference is a sum of three terms,
\[
 \begin{aligned}
 &e(x)D_0^{-1}D(y),\\
 &(w+e)(x)(B-D_0^{-1})D(y),\\
 &(w+e)(x)B E(y).
 \end{aligned}
\]
Their respective coefficient norms are at most
\[
 \sqrt2\,\epsilon,\qquad
 4\sqrt2(\sqrt\Delta+1)\epsilon,\qquad
 2(\sqrt\Delta+1)\epsilon .
\]
For the first two estimates multiplication on the right by $D(y)$
contributes at most $\sqrt2$, since each diagonal linear form has
that norm and restriction only decreases it. For the third estimate,
fix each basis vector $y$ of $S$ in turn, apply the operator norm bound
for $w+e$ to each column of $BE(y)$, and sum squares. Transposition
without conjugation causes no change to a matrix operator norm.

Write $F$ for the difference between $w(x)D_0^{-1}D(y)$ and the
same expression with $x,y$ exchanged. Its entries are the signed edge
determinants divided by the corresponding entries of $D_0$. The norm
of $FJ$ on $S\times S$ is at most twice the sum of the previous
bounds. The full coefficient columns of $F$ are orthogonal and
have norms at most $\sqrt2$, since the graph is simple. Thus the
missing part $F(I-JJ^*)$ costs at most $\sqrt{2(m-l)}$. Altogether
\[
 \|F|_{S\times S}\|_F\le
 [4\sqrt2+(8\sqrt2+4)(\sqrt\Delta+1)]\epsilon .
\]

It remains to replace small determinants by an independent set.
Let $s=\dim S$ and let $Z$ have orthonormal columns spanning $S$.
Sample an $s$-element set $I$ of vertices with probability
$|\det Z_I|^2$. The total is one by Cauchy--Binet.
For two vertices $a,b$ the probability that both occur is the
squared norm of the exterior product of their two rows. To see this,
in the identity
\[
          \det(Z^*\operatorname{diag}(t)Z)
             =\sum_I |\det Z_I|^2\prod_{i\in I}t_i
\]
set $t_a=1+x,t_b=1+y$ and all other variables to one.
The two-row determinant lemma gives the coefficient of $xy$ as
the Gram determinant of the two rows. This is projection
determinantal sampling, for which see also \cite{trnDPP}.

The squared coefficient norm of each restricted edge determinant
is twice this inclusion probability. Since the denominator in $F$
has modulus at most two, the expected number of induced edges is
at most $2\|F|_{S\times S}\|_F^2$. Some sample has no more than
this many edges. Deleting a vertex from each such edge gives an
independent set, so
\[
        m+\tau(G)-r\le 5\epsilon^2+2\|F|_{S\times S}\|_F^2.
\]
Apply Cauchy--Schwarz to the linear function of $\sqrt\Delta$
in the preceding bound. The numerical inequality
\[
  5+2\big((12\sqrt2+4)^2+(8\sqrt2+4)^2\big)<2200
\]
suffices. The extra intersection gives the variant with $j$.
\end{proof}

\begin{corollary}\label{trn:ball}
There are constants $\theta>0$ and $\gamma>1$ for which the following
promise is NP-hard on explicit binary three-tensors $T$ and integers
$r$. In the first case $R(T)=r$. In the second every complex $X$
with $\|X-T\|_F\le\theta\|T\|_F$ has
$\underline R_{\rm c}(X)>\gamma r$.
\end{corollary}

\begin{proof}
Use the clause graph. It has $\Delta\le6$, $m\le33h/5$,
$\|T\|_F^2=3m$, and the lower gap is $\eta h$.
Choose $\theta>0$ such that
$2200\cdot7\cdot3\cdot(33/5)\theta^2<\eta/2$.
Then the loss is strictly less than $\eta h/2$.
Any $1<\gamma<1+5\eta/86$ works.
\end{proof}

There is also a uniform statement over all simple graphs. For
$\epsilon>0$ set $j=\lceil\sqrt m/\epsilon\rceil$ in the second
estimate and use $\sum_v b_v=m$. For $m>0$ this gives
\[
          m+\tau(G)-r\le2201\sqrt m\,\epsilon+4400\epsilon^2.
\]
Consequently at a relative Frobenius perturbation $\theta$ the
fraction of the original rank that can be lost is at most
$2201\sqrt3\,\theta+13200\theta^2$, independently of the maximum
degree and the orientation. Bounded degree gives the stronger
quadratic behaviour.

\subsection{Exact transfer through a distributed erasure}
\label{trn:erase-intro}

A numerical perturbation costs Frobenius norm. A dimensional erasure
can delete an arbitrarily large coefficient at unit cost. For the
latter problem the geometry of the label factors is essential.

Take $D$ instances $T_i$ of \eqref{trn:graphformula}, padding the
three payload spaces by zero coordinates as necessary. In each of the
three factors add a label space of dimension $D$ by tensor product.
Let
\[
                  Y=\sum_{i=1}^D e_i\otimes e_i\otimes e_i
                                  \otimes T_i
\]
with the label and payload at each location grouped. Allow linear
quotients of the three label spaces with sum of kernel dimensions
at most $t<D$. Write $a_i=m_i+\tau(G_i)$.

\begin{theorem}[Erasure curve]\label{trn:erasure}
For any of the four ranks, the least residual rank of $Y$ under
these quotients is the sum of the $D-t$ smallest $a_i$.
For $D$ copies of a clause instance the minimum is $(D-t)(r+u)$
with the notation of Theorem~\ref{trn:clause}.
\end{theorem}

\begin{proof}
Without erasure, the lower bound follows by a restriction to the
graph tensor of the disjoint union. Retain separate vertex and edge
coordinates, identifying all the private $z$ coordinates by one
linear map. This yields exactly \eqref{trn:graphformula} on that
union. The edge and minimum cover counts add. For the upper bound
sum ordinary decompositions. This proves additivity here even for
mixed decompositions. In general, tensor rank need not be additive
on direct sums \cite{trnDirect}.

Choose sections of the three quotients, giving idempotents
$P_1,P_2,P_3$ on the original label spaces. The tensor after taking
sections differs from $Y$ by
\[
                (I-P_1)Y+P_1(I-P_2)Y+P_1P_2(I-P_3)Y .
\]
Each error lies in a subspace of the designated label factor of
dimension at most the corresponding kernel dimension. A section
and its left inverse are both allowed restrictions. It suffices
to lower-bound border cactus rank after taking sections.

Here is the extraction step. Suppose the intended part has $d$
diagonal labels and one error is supported in a subspace of dimension
$h$ on the first label. Quotient that label by the support of this
error. At least $d-h$ linearly independent images of the intended
coordinate vectors remain. Choose such a subset. Project the second
and third labels onto the corresponding coordinates and map the
independent images in the first label to a coordinate basis.
The intended part is diagonal again, now with at least $d-h$
terms. The other errors have no larger support dimensions on their
designated labels, since all maps used were separate label maps.
The same step applies to either of the other factors. After three
steps at least $D-t$ intact terms have been extracted. This
successive procedure is needed because a coordinate projection on
the original space need not descend to a quotient.

The no-erasure lower bound on the extracted sum applies. To attain
the minimum, kill the $t$ most costly labels on a single factor
and use the ordinary upper bound on the others.
\end{proof}

The complete curve contains the sorted costs. Indeed as $t$
increases each drop is the largest surviving cost. For identical
formulas, even an optimal erasure of total dimension $D-1$ leaves
the original decision gap. The theorem computes the optimal value
for a family indexed by the actual clause defects. Computing that
value from the original clauses is itself hard.

\subsection{A second tensor with the same optimum in every characteristic}
\label{trn:crossgraph}

The number in Theorem~\ref{trn:graph} also controls the dimension
of a bilinear zero set. This uses a different tensor. We explain
the link because one can pass between the two representations
before knowing the optimum, and even their entire erasure curves
correspond.

For a trilinear form $B(x,y,z)$ over a field define its geometric
rank $\operatorname{GR}(B)$ to be the codimension, over an algebraic
closure, of
\[
                 \{(x,y): B(x,y,\,\cdot\,)=0\}.
\]
A slice is a linear form in one argument times a bilinear form
in the other two. Slice rank is the least number of these needed
in a sum. In order three it agrees with partition rank, which
allows products across any nontrivial bipartition.
Kopparty, Moshkovitz and Zuiddam \cite{trnKMZ} compare geometric
and slice ranks. Shitov \cite{trnShitovGeom} proved hardness of
geometric rank. We use the three-colour graph construction and
subdivision method of \cite{trnGanzGeom}, giving the details that
identify the objective with the preceding border-rank problem.

\begin{proposition}[Exact change of rank problem]\label{trn:GR}
Given $G$ as in Theorem~\ref{trn:graph}, there is a binary
three-tensor $B_G$ constructible in polynomial time with
\[
          \operatorname{GR}(B_G)
               =\operatorname{slice\,rank}(B_G)
               =m+\tau(G)=\underline R_{\rm c}(T_G).
\]
The first two quantities may be taken over any field, the last
over $\mathbb C$. For any list of such graphs, replacing the
payloads $T_{G_i}$ by $B_{G_i}$ in Theorem~\ref{trn:erasure}
gives the same minimum at every budget for geometric and slice
rank.
\end{proposition}

\begin{proof}
Replace every edge $uv$ of $G$ by a path $u,p,q,v$ with fresh
internal vertices. The resulting graph $H$ has a proper colouring
with classes $X$ of old vertices, $Y$ of first new vertices and
$Z$ of second new vertices. For any selected subset $S$ of old
vertices one can add a single internal vertex from each path
except where both endpoints were selected. In that case neither
internal vertex is available. Thus
\[
                 \alpha(H)=m+\max_{S\subseteq X}
                         \bigl(|S|-|E(G[S])|\bigr)=m+\alpha(G).
\]
The last equality follows by deleting one vertex per induced edge,
or taking $S$ independent. Therefore $\tau(H)=m+\tau(G)$.

For any such three-coloured $H$, assign one variable per vertex
in its colour class. Assign a further private variable to each
edge in the missing colour. Write $E_{XY}$ and similarly for the
edge classes. Define
\[
 B_G=\sum_{uv\in E_{XY}}x_u y_v z_{uv}
    +\sum_{uw\in E_{XZ}}x_u y_{uw} z_w
    +\sum_{vw\in E_{YZ}}x_{vw} y_v z_w .
\]
Assigning each edge to a covering endpoint and factoring its
variable gives slice rank at most $\tau(H)$. Geometric rank is
at most slice rank. Indeed for a decomposition first set to zero
the linear forms of all $x$- and $y$-slices, then impose one
bilinear equation per $z$-slice. The common zero set lies in
the required kernel, contains the origin, and has codimension
at most the number of equations by the height theorem.

Stratify the bilinear kernel by the exact support $S\subseteq
X\cup Y$ of the vertex variables. The equations at $z_{uv}$ say
exactly that $S$ is independent there. At $z_w$ the equation is
linear in private edge variables, nontrivial precisely if
$w\in N_Z(S)$, the neighbours of $S$ in $Z$. Different $w$
use disjoint sets of these variables. For every such $w$ choose
one neighbour in $S$ and solve for that edge variable by division
by the corresponding nonzero vertex coordinate. This identifies
the stratum with a torus times affine space. Its codimension is
\[
          |X|+|Y|-|S|+|N_Z(S)|
            = |V(H)|-\bigl(|S|+|Z\setminus N_Z(S)|\bigr).
\]
The expression in parentheses is the largest independent extension
with prescribed intersection $S$ with $X\cup Y$. Minimizing the
codimension gives $\tau(H)$, as needed. This proof also identifies
the top-dimensional irreducible components with the minimum
covers of $H$. Each optimal stratum has irreducible closure of
maximal dimension, and distinct disjoint locally closed strata
cannot both be dense in one irreducible component. Every such
component must contain a dense stratum because the stratification
is finite. The optimal extension is unique for each optimal $S$.

For the erasure assertion geometric rank is additive on direct sums
because the two kernels form a Cartesian product. It is monotone
under linear restrictions. Restricting $z$ removes equations,
and intersecting the kernel with a linear subspace of the other
inputs increases ambient codimension by at most the number of
imposed linear conditions, by the height theorem at the origin
on a maximal-dimensional component. All components of the kernel
contain the origin since it is a cone. Pulling back by a
surjective linear map preserves codimension. Slice rank is
monotone by substitution and subadditive on direct sums.
Consequently the two ranks agree with the sum of the individual
optima on every retained direct sum. The extraction step of
Theorem~\ref{trn:erasure} uses only linear restrictions on labels,
so the proof gives the same answer for both ranks.
\end{proof}

For the bounded-occurrence inputs the two encodings therefore
have identical integer cost $r+u$ from Theorem~\ref{trn:clause},
including every additive unit of the optimum. The identification
uses graph descriptions. It gives no reduction in either direction
for general tensors without that description.

\section{Hard symmetric tensors on smooth hypersurfaces}
\label{trn:symm}

The graph pencil assigns different tasks to three groups of indices.
Symmetrizing it naively can create additional decompositions. We
instead move the discrete choice into a diagonal matrix completion,
then arrange that one fixed grouping of a symmetric tensor tests that
completion. The same example will distinguish local cut costs from
a shared global label.

In characteristic zero identify a symmetric $d$-tensor $T$ with
$F(x)=T(x,\ldots,x)$. Its array entry for a multiset of slots
is the coefficient of the corresponding monomial divided by its
multinomial coefficient. Binary in this section refers to the
\emph{array}. We write $\underline R_{\rm sym}$ for symmetric
border rank using powers of linear forms. All ranks are over
$\mathbb C$ unless marked real, in which case we use Euclidean
closure of the real decompositions. Only odd $d$ is considered,
so real scalar weights can be absorbed in real powers.

\begin{theorem}[Smooth symmetric gap]\label{trn:smooth}
For every fixed odd $d\ge3$ there is a rational $\gamma_d>1$
such that the following distinction is NP-hard. The input is a
fully specified binary symmetric tensor of order $d$ and an integer
$r$. The alternatives are
\[
       \underline R_{\rm sym}(T)\le r
                \quad\text{or}\quad
       \underline R(T)>\gamma_d r.
\]
All diagonal entries are one. The number of nonzero entries is at
most a constant depending on $d$ times the dimension of a single
mode. In both cases the associated projective hypersurface is smooth
over $\mathbb C$ and has smooth reduction modulo two. For cubics
the positive bound even holds for real symmetric border rank.
For every such $d$, this stronger positive bound holds on replacing
the binary alphabet by a fixed finite set of nonnegative integers.
\end{theorem}

The two costs being separated have the order
$\underline R\le\underline R_{\rm sym}$. Thus the promise gives
hardness separately for either cost. It needs no hypothesis of
equality between them. In particular the lower bound permits arbitrary
nonsymmetric approximations. The theorem concerns a variable rank
threshold. For comparison, \cite[\S9]{trnGanzConcise} studies
minimal border rank and smoothability. The smoothness here concerns
a hypersurface cut out by the input form, independently of whether a
finite scheme in a decomposition is smoothable. The common-plane
argument below is a specialization of Lemma~\ref{trn:plane}.
The six-row construction draws on the two-solution phenomenon in
factor analysis \cite{trnBekker}. For hardness of related diagonal
decomposition problems with positivity constraints see
\cite{trnTuncel}. Our lower bound will allow complex diagonal
changes and deletions, including in the real version of the theorem.

\subsection{A completion with a deletion budget}

For a symmetric $n$ by $n$ matrix $A$ over a field $K$ put
\begin{equation}\label{trn:diag}
   b_K(A)=\min_{S\subseteq\{1,\ldots,n\},\ D\text{ diagonal}}
       \left(n-|S|+\operatorname{rank}_K(A_{SS}-D)\right).
\end{equation}
The cost is unchanged by changing diagonal entries in advance or
by multiplying by a nonzero scalar. It is additive on block
diagonal sums, since a retained index set splits by blocks and both
costs add. Geometrically, $n-b_K(A)$ is the largest dimension of a
subspace of a coordinate subspace $K^S$ on which each retained
linear form $(Ay)_i$ is a scalar multiple of $y_i$.
One direction follows by taking a kernel. In the other direction
put the scalars on the diagonal and restrict to $S$.
The deletion term will pay for coordinates that vanish identically
on a limiting plane.

Let $d=2s+1$. Choose moments $\mu_j$, $0\le j\le2s-2$,
equal to one for $j\in\{0,s-1\}$ and zero elsewhere. The matrix
$H=(\mu_{i+j})_{0\le i,j<s}$ is invertible, as one sees by
reversing its columns. For the real variant keep
$\mu_0=1$ and all odd moments fixed. Successively for
$j=1,\ldots,s-1$, increase $\mu_{2j}$ by a sufficiently large
even integer to make the leading block of order $j+1$ positive
definite. Indeed only its last diagonal entry changes at this
step, and positivity of its Schur complement suffices by induction.
All these choices depend only on $s$.

For a simple graph with adjacency matrix $A$ define a form in
$n+1$ variables by
\begin{equation}\label{trn:moment}
 F_A(x,z)=z^d+\sum_{i=1}^n\sum_{j=0}^{2s-2}
              \binom dj\mu_j x_i^{d-j}z^j
           +\binom d2 z^{d-2}x^{\mathsf t}Ax .
\end{equation}
Denote the corresponding tensor by $T_A$. Since $A$ is symmetric
with zero diagonal, an entry with $d-2$ copies of $z$ and two
different remaining indices $i,j$ is exactly $A_{ij}$. A moment
monomial has at least three copies of its single non-$z$ letter.
The two kinds of entries therefore do not overlap. For fixed $d$
the array has $O_d(n+|E|)$ nonzero entries where $E$ is the graph
edge set.

\begin{lemma}[Smoothness]\label{trn:smoothness}
The projective hypersurface \eqref{trn:moment} is smooth over
$\mathbb C$ and modulo two for both sets of moments.
\end{lemma}
\begin{proof}
Modulo two, the graph term of the polynomial vanishes by symmetry
and the zero diagonal. The extra even multiples in the real version
also vanish. The possible mixed moment has $j=s-1>0$ and its two
derivative coefficients are
\[
            d\binom{2s}{j},\qquad d\binom{2s}{j-1}
\]
for $x_i$ and $z$, respectively. All odd lower indices give zero
by $(1+t)^{2s}=(1+t^2)^s$ in characteristic two. If $j$ is odd,
the derivatives in $x_i$ are $x_i^{2s}$ and their simultaneous
vanishing leaves $z^{2s}$ in the last derivative. If $j$ is even,
the derivative in $z$ is $z^{2s}$, and after $z=0$ the others are
$x_i^{2s}$. When $s=1$ no mixed moment is present. The derivatives
have no common projective zero over the algebraic closure of the
residue field. Their integral resultant is odd, hence nonzero in
characteristic zero.
\end{proof}

\begin{proposition}[Two bounds from the same completion]\label{trn:two}
The grouped tensor with slot counts $1,s,s$ satisfies
\[
       \underline R_{\rm c}(T_A^{[1,s,s]})\ \ge\ ns+b_{\mathbb C}(A).
\]
If $A-D$ has rank $b$ for a real diagonal $D$ without deletions,
then
\[
                   \underline R_{\rm sym}(T_A)\le ns+b+2.
\]
The upper bound is real when the moment matrix is positive definite.
\end{proposition}

\begin{proof}
In the singleton slot contract by $(y,0)$, omitting the $z$
coordinate. In each large group retain $ns$ coordinates, using
one ordered tuple of type $x_i^{s-j}z^j$ for each $i$ and
$0\le j<s$. In the row group retain also $z^s$. The leading
block is $\operatorname{diag}(y)\otimes H$, since every such
entry has at least three non-$z$ slots. In the last row, block $i$,
the result before normalization is
\[
                    y_i c^{\mathsf t}+(Ay)_i e^{\mathsf t},
\]
where $e$ is the last coordinate vector of length $s$,
$c_j=\mu_{s+j}$ for $0\le j<s-1$, and $c_{s-1}=0$.
Right multiply by $I_n\otimes H^{-1}$. The top block becomes
$\operatorname{diag}(y)\otimes I_s$. Apply
Lemma~\ref{trn:plane} at the all-ones vector, writing the cost as
$ns+k$. The terms involving $c$ cancel, leaving
\[
          (Ay)_i t_i=(At)_i y_i
\]
for each $i$ and all $y,t$ in a single plane of dimension at least
$n-k$. Here we used that $e^{\mathsf t}H^{-1}$ is nonzero. On its
support $S$, each $(Ay)_i$ is proportional to $y_i$ on the plane.
The interpretation of \eqref{trn:diag} gives $b_{\mathbb C}(A)\le k$.
All maps used were linear on the grouped factors.

For the upper bound fix an axis $i$ and append the moment
$\mu_{2s-1}=D_{ii}$, which now depends on the axis. On the
polynomials in $X$ of degree below $s$ use the symmetric bilinear
form with matrix $H$ in the monomial basis. There is a unique
self-adjoint operator $B$ such that
\[
             \langle X^j,BX^\ell\rangle=\mu_{j+\ell+1}
                     \qquad(0\le j,\ell<s).
\]
For $\ell<s-1$, $BX^\ell=X^{\ell+1}$. By distributing powers
between the two sides of the pairing, retaining a middle $B$ for
the last moment, we obtain $\langle 1,B^j1\rangle=\mu_j$ for
$0\le j\le2s-1$. Use this formula to extend the moments up to $d$.
In the positive definite case orthogonal diagonalization gives
$\mu_j=\sum_{\nu=1}^s a_\nu u_\nu^j$ for these extended moments.
Over $\mathbb C$ with simple spectrum the eigenvectors are
orthogonal and have nonzero norms by nondegeneracy, giving the
same argument for the complex bilinear form. Simple spectrum is
dense among self-adjoint operators for this form, since the
discriminant polynomial does not vanish identically, as is seen
by diagonalizing the form by congruence. Approximate $B$ by such
operators and take limits of their moments. The approximants need
not preserve the initially prescribed moments exactly.

The extended polynomial on each axis is consequently a limit of
$s$ weighted powers $(x_i+u_\nu z)^d$. After subtracting the
extended polynomials the remainder has the form
\[
         \binom d2 z^{d-2}q + d z^{d-1}L+c z^d,
                  \qquad q=x^{\mathsf t}(A-D)x,
\]
for a linear form $L$ and a scalar $c$. If $q$ has positive and
negative indices $p_+,p_-$, choose $b+1$ nonzero real numbers
$a_j$ summing to one with $p_++1$ positive and $p_-$ negative.
The weighted diagonal form on the hyperplane $\sum a_jv_j=0$
has inertia $(p_+,p_-)$ because the complementary all-ones line is
positive. Congruence, allowing the kernel of $q$, gives linear
forms $v_j$ with $\sum a_j v_j=0$ and $\sum a_jv_j^2=q$.
The remainder is the limit as $\epsilon\to0$ of
\[
 \epsilon^{-2}\sum_{j=1}^{b+1}a_j(z+\epsilon v_j+\epsilon^2 L)^d
                           +(c-\epsilon^{-2})z^d .
\]
Indeed the constant divergence cancels, the linear divergence is
zero, and the degree-two coefficient in $\epsilon$ supplies the
two required mixed terms. This also works for $b=0$. The odd
degree permits absorption of the weights. The upper bound follows
by adding the approximations.
\end{proof}

\subsection{A shared binary choice that survives deletion}
\label{trn:bit}

Let $U$ have the six rows $u_i=(1,i,i^3)$, $1\le i\le6$, and put
\[
             P=U(U^{\mathsf t}U)^{-1}U^{\mathsf t}
               =\begin{pmatrix}B&v\\v^{\mathsf t}&\lambda\end{pmatrix}
\]
with $B$ of order five. All data are rational. Each three rows
are independent, since a nonzero polynomial in the span of
$1,X,X^3$ cannot have three distinct positive roots. The six
matrices $u_i^{\mathsf t}u_i$ form a basis of symmetric matrices
of order three. Indeed their evaluation matrix uses the powers
$0,1,2,3,4,6$, and a degree-six polynomial vanishing at the six
specified numbers must either vanish identically or have nonzero
degree-five coefficient.

\begin{lemma}\label{trn:choice}
The minimum in \eqref{trn:diag} for $P$ is three. The only
completions at this cost, even over $\mathbb C$, retain all six
indices and are $P$ and $P-I$. The matrix $B$ also has cost three.
In a cost-three completion of $B$, if the retained portion of $v$
belongs to the column space, there are no deletions. Extending by
this column and its transpose at no extra rank forces the sixth
diagonal to equal $\lambda$ or $\lambda-1$. Both choices have real
realizations.
\end{lemma}

\begin{proof}
Suppose $j$ indices of $P$ have been deleted and the remaining
matrix, altered on its diagonal, has rank at most $3-j$. Let $q_0$
retained diagonal entries be unchanged. Every principal submatrix
of size at most three is nonsingular by the real Gram representation
and row independence. If $q_0\ge3$, the rank is already at least
three, so $j=0$. Eliminating three unchanged indices forces the
entire remaining block by Schur complementation. The result is $P$.

For $0<q_0<3$ eliminate the unchanged block in both the retained
original matrix and its completion. The resulting Schur complements
differ by an invertible diagonal of order $6-j-q_0$, whereas their
ranks sum to at most $6-j-2q_0$. This is impossible. For $q_0=0$
write $D'$ for the invertible diagonal change and $S$ for the
retained set. The kernel dimensions of
\[
 D'+U_S(U^{\mathsf t}U)^{-1}U_S^{\mathsf t},
              \qquad U^{\mathsf t}U+U_S^{\mathsf t}(D')^{-1}U_S
\]
are equal, by eliminating either diagonal block in the bordered
matrix with diagonals $D'$ and $-U^{\mathsf t}U$ and off-diagonal
block $U_S$. The first nullity is at least three, so the second
matrix is zero. Comparing coefficients of the six independent
outer products forces $S$ full and $D'=-I$. Both stated completions
have rank three by idempotence of $P$.

Deleting the sixth index would turn any cost at most two for $B$
into a forbidden cost at most three for $P$. The original $B$ has
rank three. If $v_S=A t$ for a retained symmetric completion $A$
of $B$, append $v_S$, its transpose and the scalar $t^{\mathsf t}At$.
This is a rank-preserving extension and the scalar does not depend
on the choice of $t$. The first assertion then gives the conclusion.
Conversely in $P$ and $P-I$ the leading five by five block has
rank three by the cost bound and restriction. Both extensions
therefore have the required property.
\end{proof}

The choice is shared because all multiples of $v$ use the same
bilinear pairing in the inverse on the image. In particular one
cannot assign a different bit at each occurrence of a variable while
keeping the local block at its minimum cost.

\subsection{From violations to a diagonal cost}

Start again with a MAX 3SAT-5 instance with $h$ clauses.
Write the literals as $b_i$ or $1-b_i$ for bits $b_i$. Equate the
sum of the three literals of each clause to $1+s'+t'$ for two fresh
bits $s',t'$ per clause. This is feasible exactly when that clause is
true. Moving constants and variables to opposite sides gives
\[
                  \sum_i a_{ji}b_i=t_j
\]
with bounded integer coefficients, bounded support, and an
absolute occurrence bound $D_0$ for each bit. Remove unused bits.
In the negative case every assignment to all bits still violates at
least $\eta h$ equations.

For each bit use one original block $B$. For equation $j$ introduce
two more indices $X_j,Y_j$, called probes. For $a_{ji}\ne0$ their
columns at the block of bit $i$ are $v,a_{ji}v$, respectively.
For $a_{ji}=0$ both vanish. Denote the multipliers in all such
columns by $c_{ip}$. Set the entry between $X_j,Y_j$ to
$\lambda\sum_i a_{ji}-t_j$.

For every other unordered pair of distinct probes $p,q$ and each
original block $i$ with $a=c_{ip}c_{iq}\ne0$, use a private copy
of $B$ with multipliers $1,a$ at $p,q$ and zero elsewhere.
Set the entry between those probes to
\[
                 (2\lambda-1)\sum_{i\ {\rm original}} c_{ip}c_{iq}.
\]
All blocks are mutually uncoupled. The diagonals of the probes
can be set arbitrarily. Denote the full rational symmetric matrix
by $Q$ and its number of five-row blocks by $M$. A bit has bounded
occurrence, so its block has only a bounded number of neighbouring
probes and contributes only boundedly many private blocks. Each
probe touches a bounded number of original blocks, hence also of
private blocks. Consequently $M=O(h)$, every row has bounded
support, and the coefficients are drawn from a fixed finite set.

\begin{proposition}\label{trn:diaggap}
In the satisfiable case $Q$ admits a real diagonal completion of
rank $3M$ with all indices retained. In the negative case
$b_{\mathbb C}(Q)\ge3M+c_0 h$ for a constant $c_0>0$ independent
of the formula.
\end{proposition}

\begin{proof}
Given a satisfying bit assignment, use the extension with sixth
diagonal $\lambda-b_i$ on each original block. On each private
block corresponding to bit $i$ use the complementary choice
$\lambda-(1-b_i)$. In the direct sum of the completed blocks,
every probe column lies in the image. The bilinear value induced
between each equation pair equals
$\sum_i a_{ji}(\lambda-b_i)$, exactly the prescribed coefficient.
For every other pair, the two contributions per bit add to
$c_{ip}c_{iq}(2\lambda-1)$. No private block contributes to any
other pair of distinct probes. Choose probe diagonals to be the
induced values as well. Concretely, if $A$ is the block sum and
the probe columns are $A W$, take the bottom block to be
$W^{\mathsf t}A W$. This completion has rank $3M$.

Conversely consider any complex solution of cost $3M+g$. Write
the retained completed matrix as
\[
                       \begin{pmatrix}A&L\\ L^{\mathsf t}&C\end{pmatrix}.
\]
The sum of the local costs of $A$, including local deletions,
is at least $3M$. Thus at most $g$ blocks exceed their floor
and at most $g$ probes have been deleted. By congruence in each
block split off its nonsingular part. Let $G$ be the symmetric
generalized inverse obtained by inverting those parts and using
zero on the remaining coordinates, transported back by the same
choice of basis. In particular $AGA=A$. Elimination leaves a
matrix
\[
                       \begin{pmatrix}0&L'\\ (L')^{\mathsf t}&C'\end{pmatrix},
          \qquad C'=C-L^{\mathsf t}GL ,
\]
of rank at most $g$. A zero column in $L'$ means the corresponding
probe column in $L$ belongs to the image of $A$. This follows by
reading the coordinates against the radical of each block.

Both $L'$ and $C'$ have rank at most $g$. Every row in each has
at most $D_1$ nonzero entries for an absolute constant $D_1$.
Indeed the congruences are internal to five-row blocks, and a new
nonzero entry in $C'$ can connect only two probes meeting a common
block. A row basis covers all nonzero columns, so there are at
most $D_1 g$ such columns in each of these two matrices.

Discard equations with a missing probe or a nonzero probe column
in either residual, and equations touching an original block above
its floor. At most $(1+2D_1+D_0)g$ equations have been discarded.
At each remaining occurrence of bit $i$ the zero $L'$ column of
$X_j$ puts the retained part of $v$ in the block image.
Lemma~\ref{trn:choice} forces an undeleted completion with
$v^{\mathsf t}G_i v=\lambda-b_i$ for one bit $b_i$, shared by all
remaining occurrences. Since no private block touches both probes
of an equation pair, the zero entry of $C'$ between them says that
the equation holds. Assign arbitrary values to unused bits. The
negative promise now gives
$g\ge\eta h/(1+2D_1+D_0)$, as required.
\end{proof}

\subsection{Removing weighted edges without losing the gap}

Clear the fixed denominators of $Q$ by scaling. To obtain a simple
graph, remove one unit of weight $-\sigma$, $\sigma\in\{1,-1\}$,
on an old pair of indices. Add three private indices with mutual
off-diagonals $\sigma$ and join each by ones to both old endpoints,
keeping its other couplings zero. This step is performed in the
matrix before a completion is sought.

\begin{lemma}\label{trn:triangle}
The replacement increases the deleted-diagonal cost by exactly one
over either $\mathbb R$ or $\mathbb C$. A completion without deletions
lifts without deletions, increasing rank by one.
\end{lemma}

\begin{proof}
Keep the private triple and complete it by
$\sigma\mathbf1\mathbf1^{\mathsf t}$. If $w$ indicates the retained
endpoints, elimination of the rank-one block contributes
$-\sigma ww^{\mathsf t}$, restoring the old off-diagonal weight.
Old diagonals are free. This gives the upper bound and the assertion
about lifting.

For the converse write $A_0$ for the retained private block,
$u$ for its all-ones column and $R$ for the retained old block
after removal of the unit. Their coupling is $u w^{\mathsf t}$.
The private cost including deletions is at least one. Equality
forces the full rank-one completion above, since the three nonzero
off-diagonals of a symmetric rank-one triple determine its diagonal.
If $w=0$ the required inequality follows immediately. If $u$ is
in the image of $A_0$, elimination contributes $-\beta ww^{\mathsf t}$
for some scalar $\beta$. At private cost one, $\beta=\sigma$.
At higher cost replacing $\beta$ by $\sigma$ costs at most one
additional unit of rank and is paid for by the private excess.

Otherwise split off the nonsingular part of $A_0$. A private
radical direction pairs nontrivially with one old direction
complementary to $\ker w^{\mathsf t}$. All other private radical
directions can be chosen orthogonal to the old space. The two
paired directions form an invertible pivot
$\left(\begin{smallmatrix}0&a\\a&b\end{smallmatrix}\right)$,
$a\ne0$. The remaining old directions couple only to its second
member, and the corresponding inverse diagonal is zero. Thus the
rank is
\[
          \operatorname{rank}A_0+2+
                      \operatorname{rank}(R|_{\ker w^{\mathsf t}}).
\]
Restoring one row and column shows that the last two summands bound
the rank of $R-\sigma ww^{\mathsf t}$. Together with the private
cost this proves the reverse inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{trn:smooth}]
Apply the replacement to each unit of every nonzero old off-diagonal
entry. Any remaining negative entries are on private triangles.
Replace each such negative edge by a positive triple. This gives
a simple graph with adjacency matrix $A$ of order $n$. If $g$ is
the total number of triples, then $g,n=O(h)$ and degrees are
bounded, since the expansion per original edge is bounded at
both stages. The number of vertices is at least $2h$ because of
the probes. Use \eqref{trn:moment} and the threshold
\[
                         r=ns+3M+g+2 .
\]
In the positive case Proposition~\ref{trn:diaggap} and
Lemma~\ref{trn:triangle} give a real completion of rank $3M+g$
without deletions. Proposition~\ref{trn:two} gives the stated upper
bound. In the negative case even the grouped border cactus rank is
at least $ns+3M+g+c_0 h$. Grouping a simple tensor gives a simple
tensor, so this is a lower bound for ordinary border rank before
grouping. Since $r\le C_d h$ for a fixed constant $C_d$, taking
$h>4/c_0$ permits any fixed rational
$1<\gamma_d<1+c_0/(2C_d)$. A fixed number of disjoint copies of
the input formula removes the size restriction. All steps have
polynomial cost for fixed $d$. The entry and sparsity properties
follow from the moment definition and the degree bound, and
Lemma~\ref{trn:smoothness} proves smoothness.
\end{proof}

\subsection{Every cut has the same price, yet a move changes the problem}
\label{trn:placement}

Place the $d$ slots at sites. Several slots at one site are grouped
into one tensor factor. An edge of dimension $m$ can carry an
index ranging over $m$ values. In a tree representation each site
has a local tensor with its physical slots and incident indices,
and we sum over the latter, matching the two indices on each edge.
A single index shared among \emph{all} sites instead gives a sum
of products of one local vector per site. Allowing a limit of such
expressions gives the grouped border rank. The two accounts predict
sharply different behaviour on the same input.

The language of location and price is related to
\cite{trnEuclidean}. We work here with explicit finite-dimensional
representations. In particular, the price $\log_2 m$ is the
logarithm of a linear message dimension. An unrestricted interactive
protocol on Boolean inputs is a different resource. For the
general tree formalism see \cite{trnTree}. Write a grouped power
for a tensor product of $k$ copies with the factors at each site
collected together.

\begin{theorem}[Placement on smooth forms]\label{trn:cuts}
Let $A$ have at least one edge. Over $\mathbb C$, or over $\mathbb R$
using Euclidean limits, put
\[
     \rho(0)=1,\qquad \rho(1)=n+1,\qquad
     \rho(a)=na+2\quad(2\le a\le s).
\]
For \eqref{trn:moment} the following hold.
\begin{enumerate}
\item Every cut with $a$ slots on its smaller side has matrix rank
$\rho(a)$. On every tree all edge dimensions can simultaneously
attain their cut ranks.
\item If one site holds a strict majority, and $a$ slots lie outside
it, the shared-index border rank is exactly $\rho(a)$. This holds
for any partition of the other slots.
\item Both formulas hold at every grouped power $k\ge1$ with
$\rho(a)^k$ in place of $\rho(a)$.
\item At one copy, any placement which can be merged into $1,s,s$
inherits the constant-factor hardness of
Theorem~\ref{trn:smooth}, with the corresponding choice of moments.
\end{enumerate}
\end{theorem}

\begin{proof}
Consider a nonempty cut of sizes $a,b$, with $1\le a\le s$ and
$b=d-a$. Count each tuple type only once. The rows with a single
type of non-$z$ letter are $x_i^{a-j}z^j$ for $0\le j<a$. On the
columns $x_i^{b-\ell}z^\ell$, $0\le\ell<s$, each containing at
least two non-$z$ letters, these rows give $n$ diagonal blocks,
each consisting of the first $a$ rows of $H$. This gives $na$
independent rows. For an edge $ij$, the column $x_i x_j z^{b-2}$
detects $z^a$ and none of those rows. For $a\ge2$, the additional
row $x_i x_j z^{a-2}$ is supported precisely on $z^b$ and adds a
dimension. All remaining rows are zero or multiples of this last
row. The empty cut has rank one.

Root the tree. At each vertex take the support space of its
subtree, meaning the image obtained by contracting every slot
outside the subtree. This space lies in the vertex's physical
space tensored with the support spaces of its children. Indeed a
functional annihilating a child support kills every such
contraction, and a basis extension in each child proves the
inclusion. Express bases of the supports in these product bases
starting at the leaves, using the tensor itself at the root.
These coefficients provide the required local tensors. Conversely
cutting an edge factors the matrix through that edge space.

For a majority site it suffices to separate all $a$ other slots.
The cases $a=0,1$ are immediate. If $a\ge2$, contracting the large
site gives forms in
\[
  \operatorname{span}\{z^a,\ x_i^j z^{a-j}\ (1\le j\le a),\
                                  z^{a-2}x^{\mathsf t}Ax\}.
\]
The dimension equals $\rho(a)$. Change the diagonal in the
quadratic to make it positive definite, writing the result as $q$.
The span stays fixed. Choose spanning linear forms $v_1,\ldots,v_{n+1}$
with $\sum_i v_i=0$ and $\sum_i v_i^2=q$, by realizing $q$ on
the hyperplane of zero coordinate sum with its usual inner product.
Use the $n+2$ powers
\[
                   z^a,\quad (z+t v_i)^a \quad(1\le i\le n+1).
\]
Divide the first differences by $at$ to obtain, in the limit,
all the first derivatives. Divide the sum of the differences by
$\binom a2 t^2$ to obtain $z^{a-2}q$. On each axis add $a-1$
fixed powers $(z+u x_i)^a$ at distinct nonzero $u$. Modulo the
constant and first order terms, the coefficient matrix in degrees
$2,\ldots,a$ is invertible by Vandermonde. Thus each vector of a
basis is a limit of combinations of the \emph{same} $na+2$ powers.
Absorb all coefficients into factors at the large site to obtain
the claimed border expression. The cut already proved gives
the lower bound.

Matrix rank multiplies at grouped powers and tensor products of
the approximating expressions attain the resulting bound.
Finally merging sites preserves each simple summand, hence cannot
increase border rank. The separated upper and merged lower bounds
of Theorem~\ref{trn:smooth} apply.
\end{proof}

In degrees three and five these alternatives exhaust the
placements. A partition of five with no part above two can always
be merged to $1,2,2$. In degree seven the partition $3,2,2$ is
outside these alternatives. In every odd degree, merging the
singleton of $1,s,s$ with a neighbour suffices to pass to the exact
formula. No choice of tree, even using all cut data at all powers,
reveals any graph information beyond its order and the assumed
presence of an edge. This separates two common interpretations of
an efficient local representation.

\begin{corollary}[Common lower bound on several inputs]\label{trn:sum}
Take a direct sum of these forms on disjoint sets of variables,
including separate $z$ variables. After grouping into $1,s,s$,
its complex border cactus rank is at least
\[
                      \sum_j \big(s n_j+b_{\mathbb C}(A_j)\big).
\]
\end{corollary}

\begin{proof}
Repeat the compression of Proposition~\ref{trn:two} with one
change. In the extra row take the sum of the private $z^s$ rows.
The leading blocks use only pure tuples from their own groups of
variables, and all mixed entries between groups vanish. We obtain
precisely the compressed matrix for $\bigoplus_j A_j$.
Apply the common-plane bound once and use the additivity of
\eqref{trn:diag}.
\end{proof}

The geometry in Theorem~\ref{geom:tensors} concerns equations
cutting out a scheme. The cost here quantifies over actual limiting
decompositions. Even a complete description of the local equations
of an auxiliary scheme would require a comparison with the secant
or cactus locus to answer this cost question. In this example a
lower bound surviving the larger locus and an explicit degeneration
in the smaller one supply both comparisons at the required thresholds.

\section{One extra simple matrix eliminates communication at every power}
\label{trn:exchange}

The previous application hid a search problem in the least size
of a decomposition. We now hide one in the \emph{choice} of
a minimum decomposition while keeping that size fixed. The change
of quantifier matters. Existence is pointwise. A local choice has
to be consistent at all inputs visible to only one party.

Let $S\subseteq\mathbb N$ be computably enumerable. We will
construct a fixed format with $r$ matrix slices and an array
\[
                 T_e(x,y)=T_*+e E_{\rm pub}+x E_A+y E_B,
\]
where $T_*$ is binary and the three units occupy distinct zero
entries of the first slice. The public parameter $e$ is a natural
number. Alice knows $x$, Bob knows $y$. At width $q$ they announce
ordered lists of integral column vectors $a_1,\ldots,a_q$ and
$b_1,\ldots,b_q$, respectively. Success means that the matrices
$a_j b_j^{\mathsf t}$ span all slices over $\mathbb Z$. In other
words, some integral third-mode factors complete the two lists to
a decomposition. The parties need not output those factors. The
problem charges worst-case binary communication and allows
unrestricted local operations and output lengths. Constants can be
chosen separately at each fixed public parameter.

Take $k$ copies with independently varying private inputs, grouping
the corresponding modes together. The input domain of each party
is $[N]^k$ with $[N]=\{0,\ldots,N-1\}$.

\begin{theorem}[Exchange at minimum width]\label{trn:exchangeThm}
For each $S$ there is such an array with these properties for all
$k\ge1$.
\begin{enumerate}
\item Integral rank is exactly $r^k$ at every integer input.
\item At width $r^k+1$, zero communication suffices on all integer
inputs. The announced vectors are integral polynomials of degree
at most one in each of their own private variables. Over
$\mathbb Z[1/p]$ width $r^k$ suffices in this same polynomial sense
for each prime $p$.
\item If $e\in S$, width $r^k$ suffices even integrally with the
same local polynomial guarantee.
\item If $e\notin S$, every protocol of width $r^k$ using at most
$c$ bits with average success probability $\eta$ on uniform inputs
satisfies
\[
                         \eta\le 2^{c/2}(r/N)^k .
\]
A deterministic exact protocol needs at least
$k(2\log_2 N-\log_2 r)$ bits and at most
$2k\lceil\log_2 N\rceil$ suffice.
\end{enumerate}
\end{theorem}

For a complete computably enumerable $S$, already the one-copy
question of zero communication at minimum width on all integers
is computably enumerable complete \emph{on this family}. Indeed
the set of affirmative public indices is exactly $S$. No effective
choice of a successful arithmetic witness from $e\in S$ is part
of the protocol specification. The width ratio tends to one with
$k$, whereas for fixed $N>r$ the exchange bound grows linearly.
We prove both sides, including the passage from a separate extra
matrix in every slot to just one extra matrix in the entire product.

\subsection{A switch with conflicting integral and localized behaviour}

By the Diophantine representation theorem
\cite{rootDPRM,rootDPRMbook}, choose an integral polynomial $F$
such that $e\in S$ exactly when $F(e,w)=0$ has an integral
solution. Nonnegative unknowns can be replaced by sums of four
squares. Start with the equations
\begin{equation}\label{trn:branch}
 s(s-1)=0,\qquad sF(e,w)=0,\qquad
 u=(1-s)x,\qquad v=(1-s)y .
\end{equation}
At $s=0$ there is always a solution. Outside $S$ every solution
retains both private labels. At $s=1$ all internal unknowns can
be chosen independently of those labels.

We implement these equations by adapting the arithmetic devices
of \cite[\S\S4--7]{trnGanzInteger}. We need two further features.
At the prime two every normalized rational solution must have the
same residue for fixed external inputs. At other primes we need
choices permitting local output even in the absence of a witness.

For every internal unknown $q$ in \eqref{trn:branch} store a wire
$Q=2q$ and three auxiliary coordinates subject to
\[
                  B^2+C^2+D^2=8+7Q^2 .
\]
Every integer $q$ lifts, since $2+7q^2$ is $1,2$ or $6$ modulo
eight and the three-square theorem applies \cite{trnSquares}.
Use twice the three roots. Introduce switch coordinates satisfying
\begin{equation}\label{trn:switch}
 h^2=2h,\qquad
 {B'}^2+{C'}^2+{D'}^2=-17Y^2+16hY-2h^2 .
\end{equation}
Write \eqref{trn:branch} in halved variables and clear the
fixed denominators. In particular, using $S_0,U,V$ for the
doubled variables of $s,u,v$, use private residuals
\[
                     U-(2-S_0)x,\qquad V-(2-S_0)y.
\]
Multiply each cleared residual by $2-h$ and require the products
to vanish. The storage equations and \eqref{trn:switch} are imposed
without this multiplier.

\begin{lemma}\label{trn:adic}
Every rational solution has all storage and switch coordinates in
$2\mathbb Z_{(2)}$, where $\mathbb Z_{(2)}$ permits odd
denominators. Integral solutions have $h=0$ and recover precisely
the solutions of \eqref{trn:branch} on dividing the stored variables
by two. For every odd prime $p$ there is a solution over
$\mathbb Z[1/p]$ with $h=2$ in which the storage and switch
coordinates are independent of $x,y$.
\end{lemma}

\begin{proof}
If a sum of three rational squares belongs to $\mathbb Z_{(2)}$,
each root belongs to that ring. Otherwise clearing a minimal
positive power of two would give a sum divisible by four with
an odd root, which is impossible. Such a sum cannot be seven
modulo eight, by listing the square residues $0,1,4$.

Put $q=Q/2$. If $q$ has negative valuation at two, dividing the
halved square equation by $q^2$ gives $7+2/q^2$, excluded by this
test. Applying the root statement to the halved equation proves
the assertion for storage. For $h=0$ all remaining switch
coordinates vanish over the rationals by signs. For $h=2$ set
$z=Y/2$. The sum of the three halved squares is
\[
                         L(z)=-17z^2+16z-2.
\]
Negative valuation of $z$ gives the forbidden residue again on
dividing by $z^2$. Hence all switch coordinates are even at two.
For integral coordinates $z$ would then be an integer, impossible
because $L$ is negative outside $(0,1)$. This proves integral
recovery, including the converse by the lifts above.

At $p=3,5$ take $(Y,B',C',D')=(2,4,6,0)/p$. For $p\ge7$ put
$c=(p-1)/2$. Then
\[
                 p^2 L(c/p)=(7p^2+2p-17)/4
\]
is positive and is $2,5$ or $6$ modulo eight, by substitution of
odd residues modulo $32$. Use $Y=2c/p$ and twice the roots of a
three-square representation divided by $p$. In all these choices
take $s=1$ and $u=v=0$, $w=0$, using fixed integral lifts. The
switched residuals vanish.
\end{proof}

\subsection{Putting each private input on just one side}

Let $E_{ij}=f_i f_j^{\mathsf t}$ be matrix units, with separate
row and column alphabets. The only slice that is not already
simple is
\begin{align}
 D_e(x,y)&=E_{00}+E_{ab}+E_{Zb}+E_{0H}
                      +xE_{Lb}+yE_{0R}+eE_{0J}\label{trn:exception}\\
 &= f_0(f_0+f_H+yf_R+ef_J)^{\mathsf t}
                   +(f_a+f_Z+xf_L)f_b^{\mathsf t}.\nonumber
\end{align}
Call $(0,0)$ the pivot. On a matrix $M$ impose that the other
six displayed cells have their prescribed coefficients times
$M_{00}$. Our anchor equations use fresh rows
$v_0,w_0,d$ and columns $u_0,f$ and take the form
\[
\begin{array}{lll}
 M_{a,0}=M_{0,u_0}, & M_{0,b}=M_{v_0,0}, & M_{w_0,0}=M_{v_0,u_0},\\
 M_{v_0,b}=M_{w_0,b}, & M_{d,0}=M_{a,u_0}, & M_{0,f}=M_{d,u_0}.
\end{array}
\]
On a normalized simple matrix $\alpha\beta^{\mathsf t}$ with
$\alpha_0=\beta_0=1$, the exceptional entries give
$\alpha_a\beta_b=1$. Hence $\beta_{u_0}=\alpha_a$,
$\alpha_{v_0}=\beta_b$, and $\alpha_{w_0}=1$. The fourth equation
forces $\alpha_{v_0}=1$, so all anchor coordinates are one.
Consequently $\alpha_Z=\beta_H=1$ and
$\alpha_L=x,\ \beta_R=y,\ \beta_J=e$.

Every ordinary wire has its own row and column $\ell$ tied by
$M_{\ell,0}=M_{0,\ell}$. Its value occurs at four further cells
\[
            (\ell,u_0),\quad(\ell,f),\quad(a,\ell),\quad(d,\ell).
\]
Use $M_{d,f}$ and $M_{a,J}$ for the unit and public input.
Build the equations with sums, differences, copies, products
and zero tests. Each product is read at the intersection of its
operand wires. For the two private products only, use $(L,\ell)$
and $(\ell',R)$ with fresh copies of $2-S_0$. There are no opposite
copies of $L$ or $R$. Neither $Z$ nor $H$ appears in a gate.
On every solution used with $s=1$, the two private products vanish,
so all ordinary wire values can be chosen independent of $x,y$.

For precision, replace all repeated uses by a chain of copies,
one per operand occurrence, even for squares. A wire needs at most
one linear cell for its definition, one for the next copy and
one for a use. With only one initial use each of the unit and
public cells, all signed linear equations now have disjoint cell
supports. Fix $K\ge2$ bounding the polynomial degrees of the
wires in storage and switch coordinates with external parameters
as coefficients. Add powers up to $Y^K$, and terminal copies
$i,j,j'$ holding $Y^K,Y^K,Y^{K-1}$, respectively. Never use
these copies as operands. The cells $(i,j),(i,j')$ are free.

We describe how to realize all signed equations, including the
anchors and ties, by a fixed list of simple slices. The six
pivot prescriptions stay separate. For each signed equation
join its cells in a path so that successive cells have a common
nonzero row or column. Insert fresh slack cells to achieve the
desired alternating signs.
\begin{itemize}
\item Between cells in nonzero columns $j_1,j_2$ insert
$(s,j_1),(s,t),(s',t),(s',j_2)$ with fresh slack labels.
If both columns are zero transpose the construction.
\item From column $j_1\ne0$ to column zero in row $i_2$ insert
$(s,j_1),(s,t),(i_2,t)$. Reverse to go the other way.
\item Change parity if necessary by inserting one fresh slack
row on a vertical step or column on a horizontal step.
\end{itemize}
Require $(s,0),(0,t)$ to vanish for every slack row and column,
and reserve an additional such row and column $s_*,t_*$ used in
no path. On normalized simple matrices this makes every inserted
slack cell vanish. On general matrices impose just the alternating
sum on each path and the indicated slack zeros.

Use as slices \eqref{trn:exception}, every free cell unit, and
the sum of the two units at each successive path edge. Denote
the latter two lists together by $\mathcal F$. The edges are
simple by construction. These slices form a split basis of the
prescribed matrix space over every commutative coefficient ring.
Indeed the pivot reads the exceptional coefficient and free
cells read their own coefficients. For path entries $m_1,\ldots,m_l$
recover the successive edge coefficients by
$c_0=0,\ c_j=m_j-c_{j-1}$ for $1\le j<l$. The final condition
$m_l=c_{l-1}$ is precisely the alternating sum. This includes
paths of length one. We obtain a fixed integral left inverse
of the vectorized slice list, independent of the inputs.

Any normalized simple solution can replace the exceptional slice
by a triangular basis change with unit diagonal. In particular
the branch $s=0$ proves the pointwise rank upper bound, and the
split basis proves equality. If $e\in S$, take $s=1$ and a
witness. The normalized simple solution is already separated,
with only $\alpha_L,\beta_R$ depending on private inputs. Tensor
the bases and left inverses to obtain parts one and three of
Theorem~\ref{trn:exchangeThm}. Formula \eqref{trn:exception}
proves the extra-matrix assertion at one copy. Tensoring this
last expression directly would cost $(r+1)^k$ matrices.

\subsection{Any minimum decomposition reveals the private labels}

First work over $\mathbb Q$. Hold $\beta$ fixed from a normalized
simple solution. If $z\beta^{\mathsf t}$ lies in the slice space,
then $z$ is a multiple of $\alpha$. Indeed the slack zeros kill
the slack coordinates and the exceptional entries force
$z_a=z_Z=z_0,\ z_L=xz_0$. The anchors determine every remaining
anchor row, and the ties determine the ordinary wires. The
transpose argument for $\alpha z^{\mathsf t}$ uses the exceptional
entries to determine $z_b,z_H,z_R,z_J$, then the anchors and ties.

\begin{lemma}[A single integral pivot]\label{trn:pivot}
In \emph{any} integral list of $r^k$ simple matrices spanning all
the grouped slices, exactly one matrix has a nonzero all-zero
pivot. That pivot is a sign. Both factors of this matrix, normalized
by their own zeroth coordinates, contain the same doubled values
of $u,v$ in every slot.
\end{lemma}

\begin{proof}
In a normalized simple solution in the product slice space,
freezing all but one slot at the pivot gives a normalized solution
in that slot. Now fix all the other column indices to zero while
allowing arbitrary other row indices. This again gives a matrix
in the single-slot space. Its right factor is the one just
determined. By one-sided uniqueness its left factor is the
normalized one times the value at row zero. Repeating this in
each slot factors the entire grouped left vector as a tensor
product. Interchanging rows and columns proves the same for the
right vector.

By Lemma~\ref{trn:adic}, normalized rational solutions in each
slot are integral at two and have a residue determined entirely
by the external inputs. Indeed all ordinary wires are integral
polynomials of the even stored and switch coordinates and those
external inputs, and the slack coordinates vanish. By the
factorization, this holds for grouped solutions too.

Write $P$ for the matrix of vectorized product slices and $Q$ for
the announced matrices as columns. Success at minimum width gives
$P=QC$ for an integral square matrix $C$. Applying the integral
left inverse of $P$ gives an integral left inverse of $C$. Thus
$C$ is unimodular, $Q$ is a basis of the same integral span, and
its columns are independent modulo two. A nonzero even pivot would
turn its column into zero modulo two, by dividing over the rationals
and applying the residue property. Two odd pivots would give equal
columns modulo two. Since the pivot functional takes the value one
on a product slice, exactly one pivot is nonzero and is a sign.
Both its factors normalize integrally. Freeze all other indices
at zero to recover the specified tied values on each side.
\end{proof}

Fix $e\notin S$. By \eqref{trn:branch}, the recovered values
are $2x_\nu,2y_\nu$ in every slot $\nu$. Fix all randomness in a
protocol. Each transcript gives a rectangle $X\times Y$ in the
input square, as in the usual protocol tree argument
\cite{trnComm}. At a fixed index of the output lists, the
successful pairs having that pivot form a matching. Given her own
input and transcript Alice reads at most one possible vector of
Bob's labels from the ratios in her factor. Bob has the reciprocal
property. Thus there are at most $r^k\sqrt{|X||Y|}$ successes on
that rectangle. By Cauchy--Schwarz, summing over at most $2^c$
rectangles and averaging the coins gives at most
$r^k 2^{c/2} N^k$ successes in expectation. This proves the
probability bound.

For a deterministic exact protocol, the subset at any fixed leaf
where both zeroth coordinates at index $j$ are nonzero is itself a
rectangle. Since it is a matching, it has at most one cell.
A leaf has at most $r^k$ cells, proving the stronger exact bound.
Exchanging all labels achieves the claimed upper bound using the
pointwise construction.

\subsection{From one spare per factor to one spare in total}
\label{trn:spare}

The central issue in this direction is to maintain a basis whose
left factors never see any right inputs, and reciprocally. We
use the denominator method of \cite[\S8]{trnGanzInteger}. Its
application here requires controlling the coordinates of
differences \emph{as polynomials}, since simultaneous integer
interpolation at individual inputs would give no local protocol.

\paragraph{Bases after inverting a prime.}
In one slot use the solution with $h=2$ of Lemma~\ref{trn:adic}
to obtain a normalized matrix $A_p$ for each odd prime $p$. Each
factor has coefficient denominators dividing $p^K$. Only the
left coordinate $L$ and right coordinate $R$ vary with $x,y$,
respectively. Thus $(A_p,\mathcal F)$ gives the desired basis
over $\mathbb Z[1/p][x,y]$.

To invert two instead, let $C_p=p^{2K} A_p$ for $p=3,5$, clearing
each factor by $p^K$. Their coordinates at the pivot and two
terminal units are
\[
                   (p^{2K},\, 2^{2K},\, p\,2^{2K-1}).
\]
Replace the exceptional slice and the two terminal units by
$C_3,C_5$ and an integral combination of the two terminal units.
This combination is simple because they share a row. By varying
the combination, the available determinants form the ideal of
$\mathbb Z$ generated by
\[
        2^{2K}(5^{2K}-3^{2K}),\qquad
        15\cdot 2^{2K-1}(5^{2K-1}-3^{2K-1}).
\]
Their greatest common divisor is a power of two. The first
difference is prime to $15$ and subtracting five times the second
difference from it leaves $2\cdot 3^{2K-1}$. B\'ezout gives a unit
after inverting two. Taking tensor products proves the localization
assertion in part two of Theorem~\ref{trn:exchangeThm}.

\paragraph{Constant coordinates.}
We alter $\mathcal F$ by the following integral changes of
polynomial basis, keeping each companion unit.
\begin{align*}
 E_{Zj}&\longmapsto(f_Z+xf_L)f_j^{\mathsf t}
   &&\text{if $(L,j)$ is free and }j\notin\{0,b,R,H\},\\
 E_{iH}&\longmapsto f_i(f_H+yf_R)^{\mathsf t}
   &&\text{if $(i,R)$ is free and }i\notin\{0,L,Z\}.
\end{align*}
Row $Z$ and column $H$ are outside all paths, so each replaced unit
is free. The exclusions ensure that the changes are disjoint and
each preserves separation.

In these coordinates $A_p-A_q$ has numerical rational coefficients
independent of $x,y$. To see this, on each vertical pair the
difference at $(L,j)$ equals $x$ times the difference at $(Z,j)$,
so the companion coefficient vanishes. The same applies horizontally.
The omitted intersections of private rows and columns with fixed
coordinates are independent of the switch, including $xy$ at
$(L,R)$. The only path cells involving a private input are the
two products with $2-S_0$, zero on these solutions, and possible
slack cells, also zero. The path recurrence now gives constants
on every edge.

\paragraph{Simultaneous nonzero residues.}
Use infinitely many primes $p\ge7$ congruent to one modulo three.
For existence, given a finite list take $m$ a multiple of three
and all listed primes. A prime divisor of $m^2+m+1$ is new and
the class of $m$ has order three modulo it. Pass to an infinite
subset on which the finitely many switch coordinates have fixed
residues modulo three. For multiple slots take a common subset
by finite refinement. In each slot $A_5-A_p$ now has a common
residue vector. Its coefficient at the terminal unit
$o=E_{ij'}$ is nonzero, since that entry is $Y^{2K-1}$ evaluated
at $Y_5=2/5$ and $Y_p=(p-1)/p$ and then differenced.

We record the incidence check allowing us to make every coefficient
nonzero modulo three without sacrificing separated factors. Use a
rooted tree of the modified $\mathcal F$, referring to its units
by the original cell names. Each parent with all its children
shares either one left factor or one right factor.
\begin{enumerate}
\item From $o$ attach all other free cells and horizontal edges in
row $i$. From $(i,t_*)$ attach all other free cells in column
$t_*$. The changed vector of row $Z$ there has the same right
factor.
\item For every other reached $(u,t_*)$ with $u\ne Z$ attach the
unassigned free cells and horizontal edges in row $u$. These
share the left factor $f_u$, including any altered vector at $H$.
\item For every nonzero column $j$ other than $H,t_*$ attach its
vertical edges and remaining free cells to $(s_*,j)$. This
includes any modified vector of row $Z$ in that column. No vertical
edges occur at $H,t_*$.
\item Attach $(Z,H)$ to the unchanged $(L,H)$, and $(Z,0)$ to
$(Z,H)$. There are no horizontal edges in row $Z$ or row zero,
and $(0,H)$ is exceptional. The slack-zero prescriptions account
for the omissions at the ends of the reserved row and column.
\end{enumerate}
In parent-before-child order, add to the parent basis vector
all children whose current residue coefficient is zero. The
coefficient of the parent stays nonzero, and those of the chosen
children become its negative. Neither the parent nor its children
have yet had their vectors changed by this procedure when the
parent is processed. The shared factor ensures simplicity of the
replacement and preserves the indicated dependence on the two
inputs. All changes have numerical integral coefficients. Thus
in the resulting list $\mathcal F'$ the coordinates of $A_5-A_p$
are constants, all nonzero modulo three.

\paragraph{Choosing denominator primes by descending level.}
Take the product basis of $(A_5,\mathcal F')$ in each slot over
the rational polynomial ring. Its $r^k$ words $\alpha$ have
levels given by the number of $A_5$ letters. For each positive
level word assign a distinct prime $p_\alpha$ from the infinite
subset above and replace all $A_5$ letters of that word by
$A_{p_\alpha}$. Denote the resulting vector by $V_\alpha$,
unchanged at level zero. Each replacement adds only lower-level
words with numerical rational coefficients. Write
\[
                   B_*=\bigotimes_{\nu=1}^k A_{\nu,5}
                       =\sum_\alpha b_\alpha V_\alpha .
\]
Solving the triangular system in descending order shows that
$b_\alpha$ depends only on primes at strictly higher levels. For
any choices every $b_\alpha$ is nonzero modulo three. Indeed the
alternative letter in each slot is independent of the prime
modulo three. The reduced basis change factors as a tensor product
of slot changes, and the coefficients of the old $A_5$ in each
new slot basis are one and the nonzero residues just arranged.
Their products are all nonzero.

Choose primes in descending order of level, excluding for each
word all previously used primes and divisors of the numerator or
denominator of its already fixed coefficient. The coefficients
are numbers, so each exclusion list is finite. This is where
private-variable independence of the coordinates is essential.

\paragraph{A right inverse over the integer polynomial ring.}
Clear both factors of $V_\alpha$ separately by powers of its own
prime, writing $d_\alpha$ for the total multiplier and setting it
to one at level zero. Clear $B_*$ similarly by a power $d_*$ of
five. Take the resulting $r^k+1$ separated simple matrices. In
the original product slice basis the determinant of the first
$r^k$ columns is, up to sign, $\prod_\alpha d_\alpha$. Replacing
column $\alpha$ by the last one gives, up to sign,
\[
                     d_* b_\alpha\prod_{\beta\ne\alpha}d_\beta .
\]
This is an integer constant because the cleared columns have
integral polynomial coordinates by the split left inverse. For
each positive level word the last display is nonzero modulo
$p_\alpha$. Together the determinants have greatest common divisor
one. A B\'ezout combination of the adjugate identities, inserting
a zero row at each omitted column, gives a polynomial right inverse
for the enlarged list. All cleared factors remain of degree at
most one in each of their private variables. This proves the
remaining assertion of Theorem~\ref{trn:exchangeThm}.

\begin{remark}
The prime in the localization assertion is inverted.
$\mathbb Z[1/p]$ and $\mathbb Z_{(p)}$ have different meanings.
The result also gives a zero-communication basis over each
$\mathbb Z_{(p)}$ by inverting a different prime. Taken together
these local choices fail to imply one integral choice at minimum
width. Every fixed integer input still has an integral minimum
basis. The obstruction concerns simultaneous choices with the
specified dependence on information.
\end{remark}

\section{Arithmetic pigeonholes and the cost of independent obstructions}
\label{trn:sector}

A useful form of a counting argument starts with a proposed list
of $q$ records. If every such list meeting a specification must
supply at least $b_i$ units of test $i$ and each allowed record
$z$ supplies $a_i(z)\ge0$ units, then any finite list of
nonnegative prices $\lambda_i$ gives
\[
           q\sup_z\sum_i\lambda_i a_i(z)
                 \ \ge\ \sum_i\lambda_i b_i .
\]
This follows by summing the demands. In the application below
the difficulty is to find the records. A simple matrix can have
nonzero projection on many diagonal blocks, and its unwanted
off-diagonal parts can cancel with other matrices. Charging it
independently for every block would give a spurious direct sum
argument. We first measure how much dimension those cancellations
consume.

For a free lattice $W$ in integral matrices write $c(W)$ for the
least number of integral simple matrices whose integral span
contains $W$, and $r(W)$ for its rank as a free module. Define
$\Delta(W)=c(W)-r(W)$. If $\Delta(W)=0$, the spanning matrices
need not form a basis of $W$ unless it is saturated. The next
estimate permits external generators even for nonsaturated
lattices.

\begin{theorem}[Independent blocks]\label{trn:external}
For a block diagonal sum $W=\bigoplus_{\nu=1}^n W_\nu$ on
disjoint row and column sets, put
$b=\#\{\nu:\Delta(W_\nu)>0\}$. Then
\[
       \left\lceil 2b/3\right\rceil\le\Delta(W)
                           \le \sum_\nu\Delta(W_\nu).
\]
\end{theorem}

We use a two-factor form of the dimension inequality associated
with the splitting theorem of Lovitz and Petrov \cite{trnLovitz}.
Here is the needed argument. Given a finite list of nonzero
simple matrices over a field, choose a basis from the list.
Join indices in the support of each expansion in this basis.
Assign every matrix to its component of basis indices. Different
components span a direct sum. If a component has span dimension
$t$, the sum of the dimensions of its collective column and row
spaces is at most $t+1$.

Indeed start from one basis matrix. Grow the known indices by
an expansion whose support meets the known indices and adds
$l\ge1$ new ones. The expanded matrix together with the $l$ new
ones has a linear combination with nonzero coefficients equal to
a nonzero matrix supported on the old column and row spaces.
If the $l+1$ right factors span dimension $v$, projecting the
identity modulo the old column space bounds the column increment
by $l+1-v$. This is the rank inequality for a zero product through
a space of dimension $l+1$. The row increment is at most $v-1$
because the nonzero matrix on the old spaces has a row in the
intersection. The dimension sum starts at two and grows by at
most $l$ per step. The remaining list members have their rows
and columns in those already obtained.

\begin{lemma}\label{trn:one}
If at least two diagonal blocks have positive excess, their
sum, even with further blocks, cannot have excess one or zero.
\end{lemma}

\begin{proof}
Let $R=\sum_\nu r(W_\nu)$. In a spanning list of at most $R+1$
matrices discard zeros and call a matrix pure if supported on
one diagonal block. All others are mixed and have nonzero
off-diagonal projection, by the rectangular support of an outer
product. The span of these projections over $\mathbb Q$ has
dimension at most one since at least $R$ independent combinations
are diagonal. With no mixed terms, adding the separate lower
bounds gives the result.

Otherwise the list has exactly $R+1$ independent elements and
the preimage of the diagonal subspace maps bijectively to
$W\otimes\mathbb Q$ by dimension. Choose a nonzero off-diagonal
block $(i,j)$ of the common projection direction. All mixed
terms have the same column line at row block $i$ and the same
row line at column block $j$. At any further block $l$, a nonzero
left component implies a nonzero $(l,j)$ block, again fixing
the left line. Thus the span of mixed contributions on each
individual diagonal block consists entirely of matrices of rank
at most one.

For a block $l$ of rank $r_l$ with $p_l$ pure terms, the preimage
of $W_l\otimes\mathbb Q$ has dimension $r_l$ and contains those
$p_l$ pure coordinate vectors. Reading only its mixed contribution
at $l$ has image dimension at most $r_l-p_l$. Take integral
representations of the generators of $W_l$ and subtract the
pure terms there with their actual coefficients. The residuals
generate a free lattice of rank at most $r_l-p_l$ in that image.
Every nonzero basis element is integrally simple, since one can
extract a primitive generator of its rational column line and
then all column multipliers are integers. Together with the
pure terms these span $W_l$ with at most $r_l$ matrices. This
contradicts positive excess.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{trn:external}]
Concatenation proves the upper bound. For the lower bound omit
empty blocks and induct on $n$. The case $n=1$ is immediate.
In a list of $R+h$ spanning terms the rational off-diagonal
span of the mixed matrices has dimension $j\le h$. Compress
each block $(a,b)$ of a matrix to
\[
                          u_a^{\mathsf t}M_{ab}v_b
\]
with all entries of $u_a,v_b$ independent indeterminates.
This is injective on rational matrices by the coefficients of
the monomials. Over the rational function field the compressed
mixed matrices are simple. Adjoin the $n$ diagonal units to them.
Their joint span has dimension at most $n+j$, by projecting off
the diagonal. If all units are in a single component, its
collective column and row spaces each have dimension $n$. The
dimension inequality gives $2n\le n+j+1$. Thus $h\ge n-1$,
sufficient for $n\ge3$ and for $n=2$ with at most one positive
excess. Lemma~\ref{trn:one} covers the two remaining demands
when $n=2$.

Otherwise group the blocks by the components containing their
diagonal units. In any rational combination of mixed terms giving
a diagonal result, write the compressed result in the adjoined
units. Split this relation into its components. The mixed terms
in each component sum to the compression of exactly the diagonal
blocks in that group. Injectivity on rational matrices gives
the corresponding equality before compression with the original
coefficients. Components containing no units sum to zero.
In particular, for each integral representation of an element
of $W$ this procedure keeps integral coefficients. Add the pure
terms to their own groups and restrict the matrices to those
groups. This allocates disjoint parts of the list to smaller
instances with total excess at most $h$. Add the inductive
bounds.
\end{proof}

\subsection{An exponential difference with identical local costs}

The following application answers the specific powers question
of \cite[\S12.3]{trnGanzInteger}. Its hypotheses allow a split
lattice with all but one element of a basis simple, the last
of matrix rank two, and simple bases over all prime localizations.
The question asks whether one extra external simple generator
always suffices at all powers. The distinction between the
exponential growth rate of rank and the additive error is also
relevant to the product tests and rates for simultaneous rank
and subrank in \cite[Theorems 1.2--1.4]{trnRings}.

\begin{theorem}[Padding a single arithmetic decision]\label{trn:exp}
For any computably enumerable $S$ there is a fixed format with
one variable entry $e$, giving split lattices $W_e$ of fixed
rank $R$ satisfying all the preceding hypotheses. At every
grouped power $k\ge1$ the cost over each $\mathbb Z_{(p)}$ is
$R^k$. Over the integers the alternatives are
\begin{align*}
 e\in S &\quad\Longrightarrow\quad \Delta(W_e^{\otimes k})=0,\\
 e\notin S &\quad\Longrightarrow\quad
 \left\lceil 2(2^k-1)/3\right\rceil
       \le\Delta(W_e^{\otimes k})\le 2^k-1 .
\end{align*}
In particular the proposed one-extra bound fails already at
the square. The ratio of the cost to $R^k$ tends to one in
both alternatives.
\end{theorem}

\begin{proof}
One may use the one-entry family of
\cite[Theorem 1.1]{trnGanzInteger}. Equivalently, in the preceding
construction set $x=y=0$ and add the residual $S_0-2$ to the
list multiplied by $2-h$. Build all paths after this change.
Write $U_e$ for this slice lattice, of rank $r_0$. All switch
solutions at $h=2$ are unchanged, so the localized bases and
the single extra column of Section~\ref{trn:spare} still work.
Only the exceptional slice varies, and \eqref{trn:exception}
has matrix rank two by its minor on rows $0,a$ and columns $0,b$.
By Lemma~\ref{trn:pivot} any list at minimum width in a nonempty
product of these lattices gives integral solutions in every
slot. The extra residual forces $s=1$, so this is possible
exactly when every index lies in $S$. Conversely such witnesses
give a product basis. Thus each nonempty product has excess zero
or one, with the latter occurring exactly when an index fails.

Now $W_e=U_e\oplus\mathbb Z$ with the second summand supported
on a new scalar block. Its rank $R=r_0+1$ is greater than two.
All basis and splitting hypotheses follow by adjoining one
simple unit. Each grouped power splits into $2^k$ diagonal
blocks indexed by the choice of the $U_e$ positions. Exactly
$2^k-1$ blocks have positive excess on failure, each of excess
one. On success every block has excess zero. Apply
Theorem~\ref{trn:external}. All the local ranks attain the split
lower bound by tensoring the local bases.
\end{proof}

More generally adjoin $a\ge1$ scalar units to every slot, and
allow $k$ different public parameters of which $f$ fail. The
number of failing blocks is
\[
                    B=(a+1)^k-a^f(a+1)^{k-f}.
\]
A successful block must choose a scalar at each failing position
and has arbitrary choices elsewhere. Thus the integral excess
is between $\lceil2B/3\rceil$ and $B$ even allowing external
matrices. The direct sum here is intentional. This argument
does not classify indecomposable lattices.

\subsection{One public entry for an entire inventory classification}
\label{trn:joint}

There is a way to make the arithmetic and tensor conclusions refer
to exactly the same family of instances. The distinction at issue
is between constructing a fixed format once and deciding a problem
when one entry of that format is supplied in binary.

\begin{theorem}[Transferring the two activation thresholds]
\label{trn:twoThresholds}
There are two fixed integral tensor formats, a common binary
encoding of public integers $e$ and an absolute integer $N$ with
the following property. For each library of
Theorem~\ref{eng:activation}, each integral specialization and
each fixed inventory, one obtains a fixed binary prefix of $e$.
For inputs with that prefix the following three decisions agree.
\begin{enumerate}
\item In the first format, zero communication at minimum width
suffices on $[N]^2$.
\item In the second format, integral rank equals its split
flattening bound.
\item In the second format, integral rank at the grouped square
is at most one above the squared split bound.
\end{enumerate}
With the encoding of Section~\ref{eng:size}, these problems are
in P for inactive $G$, NP-complete for active $G$ and inactive $L$,
and computably enumerable complete for active $L$. There is a
finite effective description of the two boundaries in the input
inventory, simultaneous over all integral specializations of
each library. In the first format the pointwise integral rank is
constant everywhere, and in the second every prime localization
attains the split bound at every power.
\end{theorem}

\begin{proof}
Use a fixed binary serialization of libraries, parameters and
stocks, allowing an infinity flag for each stock entry. Encode
their combined string $w$ as the prefix $1\,1^{|w|}0w$.
The leading one retains the prefix in ordinary binary notation
for integers. The remaining suffix is a feasibility instance
with the stated size convention. There is a single computably
enumerable set $S$ of all such integers with valid descriptions
and feasible suffix. Check syntax, legality, costs and size
declarations, then enumerate assignments and evaluate the
specified finite trees. Malformed descriptions are outside $S$.
No bound on the time for recognizing membership in $S$ is needed
for the following construction.

Apply Theorem~\ref{trn:exchangeThm} once to this set, let $r$
be its number of slices and take $N=r+1$. On negative inputs a
deterministic exact protocol needs at least
$2\log_2 N-\log_2 r>0$ bits, and on affirmative inputs zero bits
suffice. Apply Theorem~\ref{trn:exp} to the same set to construct
the second format. On failure the excess is one at the first
power and at least two at the square. On success both excesses
are zero. Both formats use the same integer without computing
a witness. With a prefix fixed, adjoining or removing it is a
linear-time operation in the bit model. Theorem~\ref{eng:activation}
therefore gives exactly the stated bounds, and
Theorem~\ref{eng:ideals} supplies the boundary description.
\end{proof}

For example take the two available readouts to be parity at cost
$(1,0)$ and $(a-b)xy$ at cost $(0,1)$ with fixed integral
$a,b$. With no other readouts, stock $(0,0)$ always gives the
first regime. At $(1,0)$ the parity readout gives the second.
When $a\ne b$, enabling the second readout gives the third,
irrespective of the first. At $a=b$ the second permission has
no effect. Thus on the diagonal of the parameter plane one entire
transition disappears in both tensor problems simultaneously.
The encoding is part of this conclusion. It makes no claim about
the distribution of the three regimes for tensors sampled without
these prefixes.

\section{From local distinctions to global tensor tests}
\label{trn:tests}

Tensor products can turn weak distinctions into decisive ones.
One source of this viewpoint is the rank amplification in
\cite[Figure 1.3 and \S2]{trnTate}. For a matrix let its rank
fraction be its rank divided by its number of columns.
For a correct label suppose each of $t$ factors has rank fraction
at least $1-\epsilon$, and for every other label each factor has
fraction at most $1-\delta$. Products then have correct fraction at
least $1-t\epsilon$ and total wrong fraction at most
$m(1-\delta)^t$ for $m$ wrong labels. This uses multiplicativity
of matrix rank and $(1-\epsilon)^t\ge1-t\epsilon$. Thus one needs
to control both the number of alternatives and the price of
obtaining the factors. We use no arithmetic conclusion of that
manuscript.

There is a different way to amplify when one can specify the
\emph{images} of the tests. Even very large wrong images can be
tolerated. This leads to an exact criterion for deployment and
a distinct criterion for removal.

\begin{corollary}[Suppressing many alternatives]\label{trn:amplify}
At each of three sites use $k$ label registers of dimension $D_0$
and an arbitrary payload. A desired diagonal sum is supported
on the label words in $\prod_{\nu=1}^k I_\nu$, where
$|I_\nu|=p_\nu D_0$. Its payloads are arbitrary three-tensors
$B_i$, one for each retained word $i$. Suppose the observations
also include unwanted summands
\[
            \left(\bigotimes_{\nu=1}^k W_{j\nu}\right)\otimes C_j,
\]
grouped by site, where $C_j$ is any joint payload. For each
$j$ choose one site, allowed to depend on $j$ but fixed across
its slots. Let $q_{j\nu}D_0$ be the rank of the flattening of
the label tensor $W_{j\nu}$ at this site. Linear maps on the
labels alone recover exactly a diagonal sum of at least
\[
       D_0^k\left(\prod_\nu p_\nu-
                              \sum_j\prod_\nu q_{j\nu}\right)_+
\]
original payloads, where $(t)_+=\max(t,0)$. In particular, if the
payloads are graph tensors of either encoding, the corresponding
costs of the recovered summands add.
\end{corollary}

\begin{proof}
The unwanted label support at the selected site has dimension
$D_0^k\prod_\nu q_{j\nu}$ by multiplicativity of matrix rank.
Arbitrary joint payloads do not increase this \emph{label}
dimension. Eliminate the errors one at a time by the extraction
in Theorem~\ref{trn:erasure}. At each step all remaining designated
support dimensions can only decrease. This proves the first
claim. For the second use the no-erasure calculation for the
chosen encoding in Theorem~\ref{trn:erasure} or
Proposition~\ref{trn:GR}.
\end{proof}

For instance, if $p_\nu=1$ and there are at most $\exp(\alpha k)$
alternatives with $q_{j\nu}\le q<1$ and $q>0$, the loss fraction
is at most $\exp[-k(\log(1/q)-\alpha)]$ with natural logarithm.
In the range $\alpha<\log(1/q)$ this tends to zero even when
the number of alternatives grows exponentially. If the desired
diagonal itself loses a fraction $1-p_\nu$ at slot $\nu$,
add at most $\sum_\nu(1-p_\nu)$ to this estimate. The order of
the two operations matters. Expanding the power of a sum can
create many mixed words, each of which must then be counted as a
separate alternative.

\subsection{Exact recovery against a fixed set of wrong labels}

Over any field let $U,V_1,\ldots,V_m$ be subspaces of a finite
dimensional vector space $E$, with $d=\dim U>0$ and $m\ge1$.
At depth $t$ a receiver observes a vector of $U^{\otimes t}$
plus an arbitrary vector of
\[
                  W_t=\sum_{j=1}^m V_j^{\otimes t}.
\]
The wrong label is fixed throughout each powered summand. This
distinction from arbitrary changes of label within a word is
essential. Put $L_t=\dim(U^{\otimes t}\cap W_t)$,
$r_j=\dim(U\cap V_j)$ and $r=\max_j r_j$.

\begin{theorem}[Recovery exponent]\label{trn:recover}
The largest dimension of a linear code allowing exact recovery,
even with arbitrary decoding, is $d^t-L_t$. For $t\ge m$,
\[
                 r^t\le L_t\le
              \sum_{k=0}^{m-1}\binom tk d^k r^{t-k}.
\]
In particular $\lim_{t\to\infty} L_t^{1/t}=r$. Positive recovery
at some finite depth is equivalent to asymptotically full
fractional recovery, and both are equivalent to
$U\not\subseteq V_j$ for every $j$. For $r=0$ all dimensions are
recoverable once $t\ge m$.
\end{theorem}

\begin{proof}
Project onto the quotient by $W_t$. Its restriction to any
complement of the intersection in $U^{\otimes t}$ is injective.
Two signals differing by an element of $W_t$ can generate the
same observation, proving optimality. A largest pairwise
intersection raised to the tensor power proves the lower bound.

The restrictions of $V_j^\perp$ to $U$ are exactly the annihilator
of $U\cap V_j$ in $U^*$. Indeed a functional vanishing on the
intersection extends to $U+V_j$ by zero on $V_j$, and then to
$E$. Build a basis of $(U^*)^{\otimes t}$ one factor at a time.
Start at $j=1$. At index $j$ use a basis of $U^*$ whose first
$d-r_j$ elements are restrictions from $V_j^\perp$. For each
of those choices advance to $j+1$, and for each remaining choice
stay at $j$. After the last advance use any basis. The choices
give a tensor basis by induction on the remaining depth, applied
in each direct summand selected by the first factor.

Each path making all $m$ advances lifts to a functional killing
$W_t$. Lift the factor at each advance to the corresponding
annihilator and all other factors arbitrarily. Every summand is
killed by at least one factor. Thus the completed paths give
independent equations on the intersection. An unfinished path
with $k$ advances has at most $d$ choices at each advance and
$r$ elsewhere. This gives the upper bound. The conclusions
follow by taking roots, or dividing by $d^t$ for the fraction.
When $r=d$, one wrong space contains $U$, preventing recovery at
every depth.
\end{proof}

The same argument gives a sharper bound for unequal intersections.
Count the stays at each successive index to get
\[
 L_t\le\sum_{k=0}^{m-1}
 \left(\prod_{j=1}^k(d-r_j)\right)
 \sum_{\substack{b_1+\cdots+b_{k+1}=t-k\\ b_j\ge0}}
       \prod_{j=1}^{k+1} r_j^{b_j},
 \qquad 0^0=1.
\]
If the positive maximum occurs only once, summing geometric series
for all smaller ratios gives $L_t=O(r^t)$. The disjoint-intersection
cutoff can be sharp. Take $U$ spanned by $\sum_{j=1}^m e_j$ in
dimension $m\ge2$ and let $V_j$ be the coordinate hyperplane
omitting $e_j$. Every basis word of length below $m$ misses a
letter, so all of the received space lies in $W_t$. At depth $m$
the signal is recovered exactly.

\subsection{Acquisition, removal and algebraic comparison}

Let experiment $a$ have intended and wrong images
$U_a\ne0,V_{ja}$, with the same finite label set for all
experiments. Installing an experiment allows arbitrary reuse.
For a word of experiments take the product of the intended
images and, for each $j$, the product of the wrong images at
label $j$. Write
\[
                    D_a=\{j:U_a\not\subseteq V_{ja}\}.
\]

\begin{corollary}[Exact installation and removal costs]\label{trn:install}
An installed set permits positive recovery precisely when the
$D_a$ cover all labels. With nonnegative installation prices
the minimum successful cost is the corresponding weighted set
cover optimum. With nonnegative removal prices $p_a$ the minimum
cost destroying all recovery from a successful stock is
\[
                        \min_j\sum_{a:j\in D_a}p_a .
\]
For explicit rational matrices, installing at most $k$ experiments
for positive recovery is NP-complete.
\end{corollary}

\begin{proof}
An uncovered label contains the intended product space for
every word. Conversely choose one experiment per label separating
it and concatenate these at most $m$ experiments. In each slot
take a functional killing its assigned wrong space but nonzero
on its intended space. Their tensor product kills the sum of
wrong images but is nonzero on the intended product. This gives
one signal. Repeating the word gives the fraction statement of
Theorem~\ref{trn:recover}. To destroy recovery one must and may
expose a single uncovered label. Containment is decidable by a
rank test. Any set cover instance \cite{engKarp} is realized by
a common intended line and, for each experiment, the zero wrong
map on its set of covered labels and the identity elsewhere.
\end{proof}

Even in the last one-dimensional construction, treating the
experiment matrix entries as parameters changes what must be
preserved. Here is a direct link to
Theorems~\ref{eng:compare} and~\ref{eng:feedback}. Use a linear
test whose sole possibly nonzero entry is $g_a$ in a polynomial
ring $R$ over $\mathbb Q$. For each label and budget take the
ideal generated by the entries of affordable tests for that
label. Independent tensor experiments multiply entries, so with
resource vectors $u,v$ and no sharing the attainable ideal at
budget $b$ is
\[
                      \sum_{u+v\le b} I_u J_v .
\]
Products of generators generate the right side and every allowed
product has such a cost decomposition. With full reuse and costs
combined by coordinatewise maximum the answer is $I_bJ_b$.
Offering alternatives adds ideals. For example a two-input
polynomial $gxy$ gives the entry $g$ by the rectangular difference
at $0,1$ in both variables. A second test with coefficient $g'$
together with the first yields $gg'$ on their tensor product.

For a parameter map $\phi:R\to R'$ and a budget comparison
$b\mapsto b'$, vanishing of all target entries implying vanishing
of the source entries after every map from $R'$ to a commutative
$\mathbb Q$-algebra is equivalent to
$R'\phi(I_b)\subseteq J_{b'}$. The quotient by $J_{b'}$ tests
necessity and every map killing that ideal factors through the
quotient. Thus $g=a$ and $g=a^2$ in $\mathbb Q[a]$ have identical
field-valued nonvanishing tests but are distinguished at
$a=\epsilon$ in $\mathbb Q[\epsilon]/(\epsilon^2)$. The field
criterion of Corollary~\ref{trn:install} and this finer comparison
retain different information about precisely the same experiments.

\subsection{A price formula for monotone equality promises}
\label{trn:price}

There is a geometric optimization in which the alternatives are
partitions. We use the spectral gate framework and broadcast
lemma of \cite[\S\S7.1--7.2]{trnSun}. The mask recursion
in \cite[\S11]{trnSun} motivates the argument below. We give
the reduction for any family closed under merging blocks. Its
additional ingredient is a simultaneous choice of two numerical
thresholds when a promise involves coincidences on both sides of
a split.

Fix finite sites $S$, an algebraically closed field and a spectral
point, a nonnegative real function of tensors additive on
direct sum, multiplicative on grouped product, monotone under local
linear maps and equal to $M$ on the full shared diagonal of size
$M$. Write $h$ for its base-two logarithm, with $h(0)=-\infty$.
A diagonal of size $M$ placed on a nonempty subset $A$ costs
$w(A)\log_2 M$. Indeed the log price is monotone in $M$ and
additive under multiplication of sizes, so comparison of powers
of $M$ with powers of two gives this formula. Erasing the basis
registers at selected sites shows that $w$ is nondecreasing, with
$0\le w(A)\le w(S)=1$. The lower bound follows by restricting to
one summand.

For the complementary question of which shared-label prices are
compatible with fixed two-site costs on tree metrics, see
\cite{trnGrenfell}. Here the widths are supplied by one spectral
point and we optimize the test at those widths.

A gate on basis controls with labels $x$ maps
\[
          \sum_x e_x\otimes Y_x\quad\longmapsto\quad
                \sum_x e_x\otimes Y_x\otimes F(x).
\]
Gross cost bounds the increase in $h$ for arbitrary auxiliaries
$Y_x$ over the whole domain. A promise restricts only which outputs
are prescribed. A fixed nonzero tensor $Q$ returned along with the
answer on the promise is an offset, and its price is subtracted to
give the net cost. A supplied tensor costs its price. Locally
controlled linear operations cost zero. Composition adds cost
bounds. For sums or differences of gates with net bounds $c_j$
and the same offset, a net bound is $\log_2\sum_j2^{c_j}$ since
a sum is a restriction of a direct sum. Different offsets can be
made common by supplying all the other offsets in each branch.

We use this specific input from
\cite[Lemma 7.2(ii)]{trnSun}. On the promise that a group
$A$ agrees on a $d$-bit label, it can extend this label to a
larger group $B$ with a fixed nonzero offset and net cost at most
\begin{equation}\label{trn:broad}
               (w(B)-w(A))d+C_0\sqrt{d\ell},
             \qquad \ell=\log_2(2|S|).
\end{equation}
The domain permits arbitrary labels at the source sites. The
case of equal groups requires just local copying. The argument
also works for any price satisfying the stated rules
and \eqref{trn:broad}.

Let $P_i$, $i\in I$, be $m$ disjoint nonempty groups, each
holding its own $b$-bit letter at all sites of the group throughout
the domain. Put $K_J=\bigcup_{i\in J}P_i$, $w_J=w(K_J)$,
$W=w_I$. Let $\mathcal A$ be a nonempty family of partitions of
$I$ closed under merging blocks. A test must return a fixed
nonzero offset on a constant column of letters, and zero on every
nonconstant column whose partition by equality lies in
$\mathcal A$. Denote the infimum net cost by $F_{\mathcal A}(b)$.

\begin{theorem}[Price of an equality promise]\label{trn:filter}
For $u(\pi)=\sum_{B\in\pi}w_B$ and
$T=\min_{\pi\in\mathcal A}u(\pi)$,
\[
  (W-T)b\le F_{\mathcal A}(b)
            \le (W-T)b+O(m\sqrt{b\ell}+m\log_2(2m)).
\]
If $u(\pi)\ge W+\delta$ for every partition of $\mathcal A$
with at least two blocks, $0<\delta\le1$, then
\[
          \sup_b F_{\mathcal A}(b)
                  =O(m\log_2(2m)+m^2\ell/\delta).
\]
\end{theorem}

\begin{proof}
Supply independent $2^b$-diagonals on the unions for the blocks
of a minimizing partition and retain their labels. All resulting
patterns are coarsenings of this partition. The test returns the
diagonal on $K_I$ times its offset. Subtracting the input
and offset prices gives the lower bound.

For nonempty $J\subseteq I$ put
\[
             p_J(\pi)=\min_{\sigma\text{ coarsens }\pi}u(\sigma)
\]
on partitions of $J$. This is nondecreasing under merging and
lies between zero and $w_J$. First prove the upper bound for
promises $p_J\ge t$, $0\le t\le w_J$. On $I$ the threshold $T$
includes $\mathcal A$. When the first bit splits $I$ into
two nonempty classes $J,L$, no equality block crosses the split.
Taking minimizing coarsenings on each class gives
\[
                p_J(\pi|_J)+p_L(\pi|_L)\ge p_I(\pi).
\]
For a partition of the original strict-margin family the left
side is at least $W+\delta$, since the combined coarsening is
still proper and belongs to the family.

Write letters of length $d+1$ as $(a_i,v_i)$ with head bit $a_i$
and $d$-bit tail $v_i$. For the main branch supply two independent
shared masks $m_0,m_1$ of $d$ bits on $K_I$, keeping their
registers. Apply the shorter test for the same promise to
$v_i+m_{a_i}$ using bitwise addition. This can merge equality
blocks but cannot split them, so the promise holds. On constant
columns it gives both full masks and the shorter offset. With
equal heads and unequal tails it gives zero. We must subtract
the surviving mask pairs on each ordered mixed split.

For $d\ge1$ and a fixed class $J$ of that split, use levels
$j=0,\ldots,\lfloor dw_J\rfloor$. At level $j$ test the class
tails with threshold $j/d$, then broadcast a common tail on
$K_J$ to $K_I$ by \eqref{trn:broad} using the retained controls.
Add a shared shift $z$ at every site of $K_I$. On $p_J\ge j/d$
the result is the shared basis value $v+z$ if all tails there
equal $v$, and zero otherwise, times a fixed offset. Denote the
desired output without offset by $E_J(z)$. Pad all levels to a
common offset $Q_J$, call the maps $A_j$, and append a zero map.
For $\Delta_j=A_j-A_{j+1}$ we have
\[
   \sum_j\Delta_j=E_J(z)\otimes Q_J,\qquad
   \Delta_j=0\quad\text{for }j<\lfloor dp_J\rfloor.
\]
The first identity uses correctness at level zero and the second
uses correctness at two successive levels. Thus if $p_J+p_L\ge R$
the two required mask outputs, with offsets, are exactly
\[
                  \sum_{j+k\ge dR-2}
                       \Delta_j^J\otimes\Delta_k^L .
\]
Every omitted summand is individually zero. No site has to know
which thresholds are valid.

For the correction check the designated split locally. Supply
a shared $z$ on $K_I$ at cost $Wd$, sum the displayed expression
over it by erasing this control, and subtract the result. Indeed
on the split surviving mask pairs require constant tails within
each class and satisfy $v_i+m_{a_i}=z$ for a unique $z$.
The correction recreates each pair with coefficient one.
Use $R=t$ for a threshold test and $R=W+\delta$ for the original
strict-margin family. At $d=0$ use the unique empty pair without
thresholds. Pad the main branch and all corrections to common
auxiliary offsets. The two full masks form part of the final
offset on a constant column, so their price $2Wd$ can also be
subtracted in accounting for each branch.

For a threshold on $a$ groups of total union width $w_J$ at
length $d$ we prove by induction on group count the net bound
\[
       (w_J-t)d+D_a(d),\qquad
       D_a(d)=C(a-1)\sqrt{(d+1)\ell}+2\log_2(a!).
\]
One group costs zero. The proper groups in the correction
therefore have level costs at most
$Wd-j+D_a(d)+C_0\sqrt{d\ell}$ including broadcast. Passing to
a difference adds at most one. There are at most $(d+1)^2$
level pairs. Using $j+k\ge dR-2$, supplying the shift and
subtracting the masks gives the bound for a split of sizes
$a,m-a$,
\[
 (W-R)d+D_a(d)+D_{m-a}(d)+2C_0\sqrt{d\ell}+4+2\log_2(d+1).
\]
This also bounds the empty-label case.

To add all ordered splits use
\[
  \sum_{a=1}^{m-1}\binom ma(a!)^2((m-a)!)^2
  =(m!)^2\sum_{a=1}^{m-1}\binom ma^{-1}\le(m!)^2.
\]
Thus the aggregate correction has net bound
\begin{align*}
 B_d={}&(W-R)d+C(m-2)\sqrt{(d+1)\ell}+2\log_2(m!)\\
       &+2C_0\sqrt{d\ell}+4+2\log_2(d+1).
\end{align*}
The main term carries the preceding length's net bound forward
unchanged. Starting at cost zero at length zero, the cost through
length $b$ is at most
$\log_2(1+\sum_{0\le d<b}2^{B_d})$. When $R=t\le W$ bound
the summands by their value at $b$ and add $\log_2(b+1)$.
Choosing the absolute constant $C$ sufficiently large absorbs
the error into $D_m(b)$, closing the induction. Use the threshold
$T$ for the original family.

For the strict-margin case run the recursion directly on that
family, using the threshold result for proper classes. With
$R=W+\delta$ we have
\[
        B_d\le 2\log_2(m!)-\delta d/2+O(m^2\ell/\delta)
\]
by completing the square in $\sqrt d$. The logarithm of the
geometric sum adds $O(\log_2(2/\delta))$. This proves the
uniform bound.
\end{proof}

For example take the family of all partitions with a repeated
letter. Suppose that $W>\sum_i w(P_i)$ and the strict-margin
hypothesis holds. For a family of $N$ distinct words of length
$k$ in which every $m$-tuple of words that is not constant has
some column with a repeat and at least two distinct letters,
the diagonal comparison of \cite[Lemma 7.1]{trnSun} gives
\[
       \left(W-\sum_i w(P_i)\right)\log_2 N
         \ \le\ k\sup_b F_{\mathcal A}(b).
\]
Indeed supply one independent diagonal of word indices per group,
retain the indices and apply the tests at all coordinates.
Every nonconstant tuple vanishes and the full word diagonal
remains with the test offsets. This calculation applies equally
to other specified coincidence patterns satisfying the analogous
tuple property. The implication depends on a choice of widths
with the displayed surplus. It does not provide such a choice
for every number of groups.

\clearpage

\section{From a population of arbitrary size to one tensor}\label{root:pop}

Here is an application in which a bound on the number of participants, a logical change of quantifiers and a graph construction all matter. The size of the final object can be large. The payoff is a finite test of an infinite family, with a precise interpretation of failure.

There are $n$ agents and $n+k$ indivisible goods of at most $d$ types, with copies of a type identical to each observer. The nonnegative value of a type may vary arbitrarily from agent to agent. Values add. An allocation is a partition of all the goods. It is EFX if each agent values her bundle at least as much as every other bundle after deletion of any single good from the latter. We include deletion of goods of value zero. For other approaches and results under restrictions on types or number of goods see \cite{rootEFX,rootEG,rootEFour}. We fix $d,k$ but allow any population and any multiplicities. Write $\mathcal E(d,k)$ for universal existence in this family.

\begin{theorem}[Finite population test]\label{root:cutoff}
For $d\ge2$ and $k\ge2$, it suffices to test $\mathcal E(d,k)$ at
\[
          2\le n\le B(d,k)=
          \max\left\{dk,\ k\binom{k+d-2}{d-2}\right\}.
\]
For $d=1$ or $k\le1$ existence holds. There is an effective construction, given $d,k$, of a binary three-tensor and an integer $r$ such that $\mathcal E(d,k)$ holds precisely when its complex border rank exceeds $r$. The same construction works simultaneously for the four costs of Theorem~\ref{trn:graph}.
\end{theorem}
\begin{proof}
First assume strictly positive valuations. Write $M_i$ for the value to $i$ of her favourite individual good among those present. For a submultiset $z$ of the supply with $2\le l=|z|\le k$ let
\[
              R(z)=\{i:v_i(z)>M_i\}.
\]
Call $z$ eligible when $|R(z)|\le k+2-l$, and let $D$ be the union of these sets $R(z)$ over eligible $z$.

\emph{Reinsertion.} For $n\ge2$ remove an $i$ outside $D$ together with a favourite good. Every EFX allocation of the remaining problem extends by giving $i$ the removed good. Others see the empty remainder when comparing with the new singleton. If $i$ violates a comparison, a remainder $z$ of some bundle beats $M_i$. It has at least two goods. All remaining agents hold nonempty bundles, since an empty holder would see a positive remainder in a bundle of size at least two. Thus exactly $k$ goods are in excess of one per remaining agent. The offending bundle consumes $l$ of those extras. In particular $l\le k$, and there are at most $1+k-l$ nonsingleton holders. Every remaining member of $R(z)$ must be one of them, since a singleton has value at most the original favourite and would violate the same comparison. Including $i$ gives $|R(z)|\le k+2-l$, a contradiction.

\emph{Counting.} If $n>B(d,k)$ some type $t$ is designated favourite by more than $k$ agents, after breaking ties. An eligible $z$ cannot contain this type. It would strictly improve on that favourite for all these agents, using positivity and $l\ge2$. In the other $d-1$ coordinates retain only coordinatewise maximal eligible $z$. Their $R(z)$ still cover $D$ by monotonicity. These vectors form an antichain. Increase the first remaining coordinate until the sum equals $k$. This gives an injection, since equal images would make two original vectors comparable. The images need not be available bundles. There are at most $\binom{k+d-2}{d-2}$ of them and each covers at most $k$ agents. Hence $|D|<n$.

Iterate removal down to the stated bound and reinsert in reverse order. One agent takes everything. When $k\le1$ there are no eligible sizes and the same reinsertion argument works down to one agent. For $d=1$ split the goods as evenly as possible. Finally every nonnegative profile is a limit of strictly positive ones with the same supply. Some allocation recurs along a subsequence, and its weak inequalities are closed. This proves the cutoff also with zero values.

\emph{Transfer.} List all populations up to the cutoff and all supplies, using $d$ coordinates with zeros allowed. For each, list the finitely many complete allocations. Their comparison rows in the $nd$ unknown valuations are integral. Proposition~\ref{root:menus} and its Boolean construction give a CNF admitting a model exactly when this menu fails on some profile. Combine these tests by a disjunction, using one Boolean selector for each menu, requiring at least one selector, and guarding every clause by the negation of its own selector. A designated selector can be made true precisely when its entire test succeeds. The empty disjunction denotes false.

Apply the second graph construction of Proposition~\ref{root:colors}, with independent-set threshold $K$ on a graph with $v$ vertices and $m$ edges. A bad profile exists exactly when $\tau\le v-K$. By Theorem~\ref{trn:graph} use its graph tensor with $r=m+v-K$. For trivial true families a fixed graph with an edge and a threshold below its cost suffices.
\end{proof}

The computation of $B(d,k)$ used the number of possible remainders and the demand each could attract. Neither a list of all rankings for infinitely many agents nor a bound on real precision was needed. For instance at $d=3,k=2$ the cutoff is six. More generally, the theorem supplies a tensor for \emph{each} choice of $d,k$. No fixed pair of bounds on these two parameters is supplied for the unrestricted EFX question.

\section{Two exact information costs for the same contraction}\label{root:signs}

An interaction can be invisible for one measurement and expensive for another. We give a second tensor example where the difference is computable in closed form. The measurements are linear messages across a cut and Fourier coefficients requested at individual sites. For graph states the binary cross-matrix formula for Schmidt rank is familiar \cite{rootVDN}. We allow arbitrary finite abelian groups, with a phase defined only on the feasible subgroup. See \cite{rootFourier,rootNorm} for finite Fourier analysis and related quadratic operations.

Write $G=\prod_i G_i$ with additive notation, and choose $L\le G$. Let $\theta:L\to\mathbb C$ have modulus one and $\theta(0)=1$, with
\[
              B(x,y)=\theta(x+y)/(\theta(x)\theta(y))
\]
multiplicative in each variable. This is a symmetric bicharacter. Extend $\theta$ by zero outside $L$ to get a tensor $H$. For arbitrary complex functions $f_i$ we want
\[
                Z=\sum_{x\in L}\theta(x)\prod_i f_i(x_i).
\]
For a set $S$ of sites identify $G_S$ with the subgroup supported on $S$, let $T$ be its complement, and put
\[
 P_S=\pi_S L,\quad K_S=L\cap G_S,\quad
 R_S=\{u\in K_S:B(u,K_T)=1\}.
\]
Let $N=\{u\in L:B(u,L)=1\}$, and $T_i=N\cap G_i$.

\begin{theorem}\label{root:four}
The exact matrix rank across the cut $S,T$ is
\[
             [P_S:R_S]=\frac{|L|}{|K_S||K_T|}
              \left|\operatorname{im}(K_S\to\widehat K_T)\right|
\]
where the map is pairing by $B$. These dimensions can be attained simultaneously on a binary tree of contractions. In the model of individual exact requests
$F_i(\chi)=\sum_y f_i(y)\chi(y)$ for characters $\chi$ of $G_i$, the worst-case number of requests for deterministic exact evaluation is
\[
                           \sum_i [G_i:T_i] .
\]
The formula allows adaptive requests and unrestricted computation between them.
\end{theorem}
\begin{proof}
Nonzero rows across the cut are indexed by $P_S$. Their supports are cosets of $K_T$, equal or disjoint. Rows at $u,v$ have common support exactly when $u-v\in K_S$. On that support the ratio varies under translation by $y\in K_T$ by the factor $B(u-v,y)$. Thus the rows are proportional if $u-v\in R_S$, and otherwise orthogonal by character summation. Choosing one row per class gives the rank. Use $|P_S|=|L|/|K_T|$ and the kernel of the pairing map for the second expression.

For a direct simultaneous construction choose a representative $u_c$ of each class of $P_S/R_S$ and $z_c$ on the complementary sites with $u_c+z_c\in L$. Send
\[
           m_S(c)=\sum_{x\in u_c+R_S}
           \frac{\theta(x+z_c)}{\theta(u_c+z_c)}
                           \prod_{i\in S} f_i(x_i).
\]
Proportionality proves independence from the chosen completion. At a join of $C,E$ with parent $S$ we have $R_C+R_E\subset R_S$. A pair of child classes with representatives $u_b,u_d$ is completable precisely when $u_b+u_d\in P_S$. For its parent class $c$ add to $m_S(c)$ the product
\[
               m_C(b)m_E(d)
                  \frac{\theta(u_b+u_d+z_c)}{\theta(u_c+z_c)} .
\]
Replacing one child representative at a time by terms in the child sum gives exactly its stored ratio, since the rest is a completion. This counts each term once. At the root there is one class with representative zero, giving $Z$. A smaller linear dimension on an edge contradicts the matrix rank there.

For the request model, Fourier inversion expresses $Z$ as a multilinear polynomial in the independent variables $F_i(\chi)$. Up to the nonzero normalization, its coefficient at a tuple of characters forming $\rho$ on $G$ is $\sum_{x\in L}\theta(x)\overline{\rho(x)}$. Squaring its modulus and writing the difference of two summation variables as $u$ gives
\[
 \sum_{u\in L}\theta(u)\overline{\rho(u)}
                       \sum_{x\in L}B(u,x)
             =|L||N|\,\mathbf1_{\rho|_N=\theta|_N}.
\]
The restriction to $N$ is a character. The projection of this support to site $i$ consists exactly of characters extending $\theta|_{T_i}$. Indeed any such character and $\theta|_N$ define a character together on $G_i+N$, which extends to $G$. To extend across one generator of order $h$ modulo the old subgroup just take an $h$th root of the prescribed value on its $h$-fold multiple. This proves the upper bound by requesting only the indicated entries.

Every indicated variable occurs in a monomial with nonzero coefficient. The derivative with respect to it is therefore a nonzero polynomial. The product of all these derivatives is nonzero over $\mathbb C$, so there is a single assignment where all derivatives are nonzero. Fourier inversion realizes this assignment by actual functions. On that input, skipping any of the indicated requests would permit changing just its value while leaving the transcript unchanged. Multilinearity would change the answer. This proves the adaptive lower bound.
\end{proof}

For a sharp separation take two sites each carrying a copy of $\mathbb F_2^{2h}$, with no constraint and phase the product over the sites of $(-1)^{\sum_{j=1}^h x_j x_{j+h}}$. The cross pairing is trivial, so the cut has rank one. Each within-site pairing is nondegenerate, so the request cost is $2\cdot 2^{2h}$. A small edge dimension says very little about what must be learned locally. Conversely, the support factor $|L|/(|K_S||K_T|)$ can give a large rank even for constant phase, as for the diagonal subgroup. This distinction explains why merely computing cross derivatives of a phase outside the feasible set can give a misleading prediction.

\clearpage
\section{One rank condition with arbitrary local geometry}
\label{geom:mainsection}

An ordinary matrix with independent entries has a smooth rank-$b$
locus. What if the only change to the matrix is to identify entries?
The identifications below use equality of sums of exponent vectors.
They suffice to carry every singularity type of finite type over the
integers, even on the stratum where the chosen rank is attained.
Furthermore we can make the rank grow with the smallest possible
\emph{exponent} in the number of essential variables. Singularities
survive this quantitative restriction.

We give the construction in some detail because of a distinction
important for reductions. An incidence description of a fiber can solve
an existence problem. It usually gives little control of the space
obtained on varying the input. We want to recover the source equations
on families, including over rings with square-zero elements, from
the output equations alone. One payoff will be a transfer to cubic
tensors with specified homogeneous pieces. The grading in that assertion
matters.

\subsection{Results and conventions}

A pointed scheme here consists of a scheme of finite type over
$\mathbb Z$ and a point. Following Vakil \cite{geomVak}, use the equivalence
relation generated by smooth morphisms taking one indicated point to
the other. A class for this relation is a \emph{singularity type}.
In particular, extra affine coordinates, open neighborhoods, and
changes by pointed \'etale morphisms have no effect. The points need
not be closed. A realization theorem for every such type is often
called Murphy's Law. We always keep scheme structure.

For a free module $E$ of rank $N$, put $P=\operatorname{Sym} E$.
A degree-$d$ form means a linear functional $F$ on $P_d$.
Thus it is a divided-power form, or equivalently a symmetric
$d$-linear evaluation rule. This convention eliminates the need to
invert factorials. The catalecticant at the split $i,d-i$ is
\[
 C_i(F): P_i\longrightarrow P_{d-i}^*,\qquad
 C_i(F)(v)(w)=F(vw).
\]
For example, with basis indexed by letters and monomials indexed
by multisets, entry $(A,B)$ is the coefficient indexed by the
multiset sum $A+B$. Rank at most $b$ means the scheme cut out by all
minors of size $b+1$. Rank exactly $b$ also requires some minor of
size $b$ to be invertible locally. A form over a field is concise if
$C_1$ is injective.

\begin{theorem}[One split suffices]\label{geom:main}
Fix a singularity type $\sigma$. For all sufficiently large degrees
$d$ depending on $\sigma$, and with $d$ then fixed, there is an
unbounded sequence of numbers of variables $N$ and concise forms
$F$ of degree $d$ in those variables with the following properties.
Write $b_i=\operatorname{rank} C_i(F)$.
\begin{enumerate}
\item For every $2\le i\le d-2$ the scheme
$\operatorname{rank} C_i\le b_i$ has type $\sigma$ at $F$.
Even its local defining ideal is the same for all these choices
of $i$ in the ambient space of forms at $F$.
\item Simultaneously for $2\le i\le d/2$,
\[
              b_i=\Theta_{\sigma,d}\big(N^{(d-i)/(d-1)}\big).
\]
No sequence of concise forms of this degree with $N$ unbounded
can have a smaller growth exponent at any of these splits.
\item For the Hilbert function $(1,b_1,\ldots,b_{d-1},1)$ the standard graded Artin Gorenstein stratum has type $\sigma$ at the apolar
ideal of $F$. Here the ambient polynomial ring has fixed coordinates.
\end{enumerate}
\end{theorem}

The degree bound is existential. In particular the theorem makes
no assertion about a single degree working for all $\sigma$.
For even $d$ it applies to one square middle matrix. For the second
split it gives matrices with rank sublinear in $N$ even though the
linear variables are independent. In this family the tangent
dimension at $F$ divided by $N^2$ tends to one, by
Proposition~\ref{geom:explicit}. The Hilbert functions in this
sequence eventually drop from the first to the second entry after
the initial one.

\begin{theorem}[A fixed-degree rectangular version]\label{geom:cubics}
Every type also occurs on the exact rank stratum of a single map
\[
 \operatorname{Sym}^2 V\longrightarrow (Y\otimes V)^*,\qquad
 p\longmapsto ((y,v)\mapsto B(y)(pv)),
 \qquad B:Y\to(\operatorname{Sym}^3 V)^* .
\]
Here $B$ varies in the full space of systems of cubic forms, the two
module dimensions and the bound can vary, and $B$ itself is injective
at the point. Equivalently one can take a subspace of cubics and
prescribe the dimension of the span of their first contractions.
\end{theorem}

Theorem~\ref{geom:cubics} takes a system of cubics. It does not assert
the first theorem for a single cubic. Indeed the middle split of a
single cubic is the transpose of the first split, which has full
possible rank for concise cubics.

\subsubsection{Relation with earlier work}

The starting singularities are supplied by the incidence and surface
constructions of Lee--Vakil and Vakil
\cite{geomLee,geomVak}. Erman \cite{geomErm} obtained Murphy's Law
for Hilbert function strata of points by passing from an embedded
surface to a truncation of its homogeneous ideal. We also start with
a truncated ring. The problem here is to make the output Gorenstein,
read the source from just one rank condition and bound the rank.
For the distinction between graded and unrestricted deformations,
compare Jelisiejew's negative tangent method and universality up to
retraction \cite{geomJel,geomPath}, as well as the examples of
nonreducedness of the Gorenstein locus in \cite{geomOsz}. Those results
concern different equivalences or different deformation spaces.

The use of the graded dual of a truncation in an algebra with a
square-zero summand belongs to the classical method of trivial
extensions. Stanley's nonunimodality construction \cite{geomStan} and
the asymptotic analysis of Migliore, Nagel and Zanello
\cite[Theorem 3.6]{geomMNZ} are especially pertinent. The exponent
above is familiar in the numerical problem. We claim neither its
first appearance nor an optimal leading constant. The additional
requirement is to realize \emph{prescribed local geometry} with that
exponent. For the parameter spaces of homogeneous ideals and
catalecticants, see \cite{geomHS,geomIK}. For rank equations and the
cactus scheme in a high Veronese compared with the rank, see
\cite{geomBK}. The limit taken here fixes the degree and increases
the rank. We use no identification of our rank scheme with a secant
or cactus variety.

\subsubsection{What the construction must preserve}

The proof has three stages. The first is a reversible encoding of
a projective Hilbert neighborhood into a system of forms. In the
second we allow \emph{all} perturbations of a single form. A shearing
action removes one group of extraneous coordinates and the remaining
ones are a vector bundle. In the third we increase the number of
variables without changing the degree or singularity type. The
difficulty in this last step is to control an ordinary square of
an ideal uniformly over an unbounded family of Segre embeddings.

Throughout we use the standard facts on projective families,
cohomology and base change, relative Serre vanishing, smoothness
and the infinitesimal criterion as in \cite{geomStacks}.
Here are two elementary rules for keeping track of nilpotents.

\begin{lemma}[Pivot rules]\label{geom:pivots}
Over a local ring, let $A\to B\to C$ be a complex of finite free
modules. If it is exact at $B$ over the residue field, it is exact
there over the ring, and both images split off in their targets.
For a matrix with an invertible $b$ by $b$ block, rank at most $b$
is given scheme-theoretically by vanishing of the complementary
block after pivoting.
\end{lemma}
\begin{proof}
Lift a basis of the first image on the fiber by actual images,
and lift a complementary list of vectors in $B$. Together they
form a basis by the determinant test. The second map sends the
complementary list to vectors independent modulo the maximal ideal,
so the images extend to a basis in $C$. For the second assertion,
perform invertible row and column operations to clear the pivot
rows and columns. Each entry of the remaining block occurs, up to
a unit, as a minor of size $b+1$. Conversely the cleared matrix
satisfies the rank equations when that block is zero.
\end{proof}

\begin{lemma}[Removing one side of a weight grading]\label{geom:slice}
Suppose an affine scheme given by weight-homogeneous equations
has a point where all coordinates of nonzero weight vanish.
Suppose the positive-weight tangent space in the fiber is the
image of the differential of an action of a vector group with
independent infinitesimal directions. Choose as many positive-weight
coordinate functions as there are group parameters, with invertible
derivative in those parameters at the point. Set the chosen functions
to zero to obtain a slice. Then near the point on the slice every
positive-weight coordinate vanishes as a scheme function, and group
times slice maps \'etale to the original scheme at the identity and
the point.
\end{lemma}
\begin{proof}
To see the second assertion, over a varying point solve for a group
element whose inverse action puts the point in the slice. The relative
Jacobian criterion gives an \'etale projection. The incidence scheme
of such pairs is group times slice. This argument also applies to a
chart on which the action is only defined on an open neighborhood of
the indicated pair.

Include the equations of the slice. Each equation of positive
weight is in the ideal of positive entries. Write the column of
these equations as a matrix times the column of positive entries.
At the point this matrix is the differential restricted to those
entries. Equations of nonpositive weight have zero differential in
these directions there. Hence the matrix is injective over the
residue field, by the tangent hypothesis and the chosen slice. A
unit minor gives a left inverse locally. The positive entries must
therefore vanish, including in nilpotent directions.
\end{proof}

For example, the last conclusion would not follow from observing
that every solution over a field has zero positive entries. A
coordinate $t$ with equation $t^2=0$ would pass that test. This is
the same distinction that motivates the coefficient algebras in
Theorem~\ref{eng:compare}. Here even mixed characteristic bases
will be allowed.

\subsection{Recovering the source from a system of forms}
\label{geom:recovery}

We first formulate the geometric input in a way that will remain
valid after changing the dimension of the source. Let $k$ be a
residue field. Take a smooth geometrically integral projective
scheme $X\subset\mathbb P(V^*)$ of dimension at least two, in a
complete embedding. Put
\[
 S=\operatorname{Sym}V,\qquad I=I_X,\qquad R=S/I,\qquad
 r_i=\dim_k R_i .
\]
Use the following hypotheses.
\begin{enumerate}
\item The restriction $S_i\to H^0(X,\mathcal O_X(i))$ is surjective
for all $i\ge1$, and $H^j(X,\mathcal O_X(i))=0$ for $i\ge1$,
$j>0$.
\item $I$ is generated by quadrics and its relations among minimal
generators are generated by relations with linear coefficients.
\end{enumerate}
A linearly presented ideal in this discussion always has generators
of a single stated degree. A truncation in higher degree will have
a different set of generators.

\begin{lemma}[Choice of source]\label{geom:source}
One can realize any $\sigma$ at the embedded Hilbert point of a
surface with these properties. It can be chosen to have
$H^1(X,\mathcal O_X)=0$.
\end{lemma}
\begin{proof}
Use the surface input of \cite[Theorems 4.4 and 4.5]{geomVak}
with the scheme-theoretic incidence result of \cite{geomLee},
as in \cite[proof of Theorem 1.2]{geomErm}. It gives a smooth
geometrically connected regular surface with ample canonical
bundle and the prescribed type. Here regular for a surface refers
to vanishing of $H^1(\mathcal O_X)$. We use the embedded version
with a sufficiently high complete pluricanonical system.
The canonical power lifts with the abstract deformation. A lift
of that line bundle, when given, is unique up to isomorphism
over a small extension by vanishing of $H^1(\mathcal O_X)$.
A basis of sections lifts by vanishing of $H^1$ of the high
canonical power. This explains the freedom to pass to still
higher complete powers in the smooth comparison with the embedded
problem. Choose the power projectively normal and large enough for
the positive twist vanishings by Serre vanishing. Smoothness and
geometric connectedness imply geometric integrality here.

To arrange the second hypothesis take a further Veronese. By
Bruns--Conca--R\"omer \cite[Corollary 5.3(a)]{geomBCR}, the index
of the $e$-th Veronese is at least $e$ for $e$ at least the slope
of the fixed standard graded algebra over its polynomial ring.
The slope is finite by a finite graded free resolution. Taking
$e\ge2$ in this range gives quadratic generation and linear
presentation, in arbitrary characteristic. Projective normality
identifies the ring so obtained with the coordinate ring of the
complete new embedding.
\end{proof}

Fix $h\ge3$. On a neighborhood of the embedded point on the
projective Hilbert scheme, the degrees $1$ through $h+1$ of the
homogeneous coordinate ring are bundles compatible with base
change. Indeed the spaces of sections of the universal family
are bundles there by the first hypothesis, cohomology and base
change, and the sections are restrictions of homogeneous
polynomials by surjectivity on the fiber. Shrink to retain these
surjections. In these degrees the ideal pieces are generated by
the quadrics, by Nakayama's lemma. They are direct summands.
We use the same notation for the bundles when no confusion
results. All polynomial spaces on a parameter scheme are formed
in fixed coordinates over $\mathbb Z$.

\begin{lemma}[Linear presentations survive truncation]\label{geom:trunc}
For $a\ge2$, $I_{\ge a}$ is generated in degree $a$ and linearly
presented.
\end{lemma}
\begin{proof}
Suppose a graded module $M$ is generated in degree $b$ with a
linear presentation. Truncate a presentation in degree $b+1$.
The old free module on generators becomes a sum of copies of
the irrelevant ideal with a shift. Its generators in the new
degree have linear relations by the Koszul presentation. The old
kernel was already generated in degree $b+1$. Its chosen
generators therefore add constant relations among this new list
of generators. Eliminate those relations by a change of basis
over the field. The images of the linear relations still generate
all relations of the resulting minimal list. Induction starting at
$b=2$ proves the claim.
\end{proof}

Choose a module $Y$ of rank $r_h$ and a frame in the special
fiber identifying $Y$ with $R_h^*$. Write
\[
 B_0:Y\longrightarrow S_h^*,\qquad B_0(y)(p)=y(\bar p)
\]
for the resulting injection. At a variable $B$ in this affine
space of matrices use the maps
\[
 D_j(B): S_j\longrightarrow(Y\otimes S_{h-j})^*,
 \qquad p\longmapsto\big((y,q)\mapsto B(y)(p q)\big).
\]
At $B_0$ the kernel is $I_j$. In fact a nonzero class in $R_j$
has a nonzero product with a form of degree $h-j$ because $R$
is a domain. The argument would also follow from saturation.

\begin{proposition}[Recovery from one block]\label{geom:block}
For any $2\le a\le h-1$, the scheme
$\operatorname{rank}D_a(B)\le r_a$ near $B_0$ is isomorphic to
an open neighborhood of the indicated frame in the frame bundle
of $R_h^*$ over the embedded Hilbert scheme. In particular the
other maps $D_j$ have exactly their expected ranks near this point,
with scheme structure.
\end{proposition}
\begin{proof}
Require $B$ to be split injective and invert an $r_a$-minor of
$D_a$. Set $U_a=\ker D_a$ and $W=\ker(S_h\to Y^*)$. These are
subbundles by the rank equations. For $a\le j\le h$ use the
complex
\[
 S_{j-a}\otimes U_a\longrightarrow S_j
              \xrightarrow{D_j(B)}(Y\otimes S_{h-j})^*.
\]
The composite vanishes by the definition of $D_a$. At the
residue point its first image is $I_j$ by generation and the
second kernel is $I_j$ by the product test. By
Lemma~\ref{geom:pivots} they agree over the local ring, with a
direct summand $U_j$ as common value. In particular $U_h=W$.

To pass from this finite calculation to all degrees use
$K=\ker(S_1\otimes U_a\to U_{a+1})$, which is locally free.
For each $j>a$ the complex
\[
 S_{j-a-1}\otimes K\longrightarrow S_{j-a}\otimes U_a
                           \longrightarrow S_j
\]
is exact in the middle on the special fiber by
Lemma~\ref{geom:trunc}. Its final image therefore splits over
the local ring by Lemma~\ref{geom:pivots}. Consequently the
quotient by the ideal generated by $U_a$ is flat degree by degree
over that ring. Its Proj is flat there, by localization and passage
to a direct summand in degree zero. The equations of the family
use just $U_a$. Openness of flatness on the source and properness
of the projective family give a flat family on a neighborhood of
the parameter point after shrinking. This step avoids intersecting
infinitely many open sets. Truncation leaves the special Proj equal
to $X$.

Conversely an embedded deformation and a frame of the indicated
dual give $B$ by the restriction map in degree $h$. The diagram
of products factors through $R_a$, so the rank bound holds.
In this direction generation of the ideal sheaf by its degree-$a$
part holds nearby by Nakayama and properness, since it holds on
the special fiber. In the other direction each $U_j$ lies in the
recovered ideal piece in its degree. They are subbundles of equal
rank agreeing in the fiber, hence equal near the point. In
particular $U_h=W$, and the original map $B$ provides the frame
of the recovered quotient dual. These are inverse constructions
on schemes, yielding the assertion also for $j<a$ by passage to
the embedded family.
\end{proof}

Taking $h=3$ and $a=2$ proves Theorem~\ref{geom:cubics} by
Lemma~\ref{geom:source}. A change from a frame to its subspace
is smooth, giving the Grassmannian statement. Notice the role of
$h\ge a+1$. The extra degree lifts the first syzygies. If instead
$h=a$ the exact-rank condition simply describes matrices of given
rank with no such control.

\subsection{Eliminating extra variables in an unrestricted form}

Let $d=h+1$ and $P=\operatorname{Sym}(V\oplus Y)$. Extend $B_0$
to a form $F_0$ on $P_d$ by taking value $B_0(y)(p)$ on $p y$
for $p\in S_h$ and setting its other $Y$-degrees to zero.
At any split $1\le i\le h$ the two blocks of the resulting
catalecticant pair the pure old monomials on one side with the
monomials linear in $Y$ on the other. In particular
\begin{equation}\label{geom:profile}
       b_i=r_i+r_{d-i},\qquad b_1=\dim V+\dim Y.
\end{equation}
Writing $K_i=\ker C_i(F_0)$ and denoting $Y$-degree by parentheses,
we have the direct sum
\[
 K_i=I_i\ \oplus\ M_i\ \oplus\ P_i^{(\ge2)},\qquad
 M_i=\ker(S_{i-1}\otimes Y\to R_{d-i}^*).
\]
The last displayed map is evaluation of $y$ on the product of the
given old factor and a test monomial of degree $d-i$.

Fix $a+c=d$ with $2\le a\le c$. In all degree-$d$ forms impose
only $\operatorname{rank}C_a\le b_a$. On the coefficient of a
monomial having $j$ new variables put weight $j-1$. The minors
are weight-homogeneous since any term uses the same row and
column multidegrees. At $F_0$ the tangent condition for a
perturbation $Q$ is
\begin{equation}\label{geom:tangent}
                         Q(K_aK_c)=0.
\end{equation}
Indeed the differential of the complementary block after pivoting
is the induced map from kernel to cokernel. This computation also
applies when the two sides coincide. The symmetric entries are
taken in the same linear space throughout.

\begin{lemma}[Two-point test]\label{geom:hartogs}
All positive-weight tangents at $F_0$ on this rank scheme are
the independent infinitesimal substitutions $y\mapsto y+\lambda(y)$
on the arguments of the form, for $\lambda:Y\to V$ linear.
\end{lemma}
\begin{proof}
It suffices to compute over an algebraic closure by linear
algebra. For a point $p$ of the embedded variety choose a nonzero
lift to the cone. Write $e_p^i$ for evaluation on degree $i$
and $y_p=e_p^h$. The $y_p$ span $Y$ by reducedness and the
definition of the coordinate ring. If $g\in S_{i-1}$ vanishes at
$p$, then $g y_p\in M_i$.

The part of $Q$ with four or more new arguments vanishes by
\eqref{geom:tangent}, since a monomial can be factored with at
least two new letters on each side. For three new arguments
evaluate on $y_p y_q y_r$ and leave the remaining $d-3$ old
arguments variable. The resulting functional is a multiple of
evaluation at $p$. Indeed use $M_a P_c^{(2)}$, where the
superscript means exactly two new letters. Products of old forms
of degree $a-1$ vanishing at $p$ with arbitrary old forms of
degree $c-2$ span the space of forms of degree $d-3$ vanishing at
$p$, as one sees in coordinates putting $p$ on an axis.
Exchanging $p$ and $q$ gives zero for distinct points, hence
everywhere by density.

For degree two in the new letters, the product $M_a M_c$ shows
that $Q(-\,y_p y_q)$ vanishes on the span of products of old forms
vanishing at $p$ and $q$ respectively in degrees $a-1,c-1$. For
distinct points this is the space of degree $h-1$ forms vanishing
at both points. Put the two on the first two axes. Each monomial
other than the two pure powers has a factor different from the
first variable and a separate factor different from the second.
Therefore
\begin{equation}\label{geom:pair}
        Q(-\,y_p y_q)=A(p,q)e_p^{h-1}+A(q,p)e_q^{h-1}.
\end{equation}
The coefficients are unique and regular off the diagonal by local
invertible minors. The first scales with bidegree $(1,h)$ in the
lifts. In intrinsic language it is a section of
$\mathcal O_X(1)\boxtimes\mathcal O_X(h)$ there. The diagonal has
codimension at least two and the smooth product is normal. The
extension property for sections of line bundles across codimension
two gives a global section. Projective normality and the product
formula identify that space with $V\otimes R_h$. Thus
$A(p,q)=\lambda(y_q)(p)$ for a linear map $\lambda:Y\to V$.

Substitution of $y+\varepsilon\lambda(y)$ for each new variable
in the arguments of $F_0$, with $\varepsilon^2=0$, yields precisely
\eqref{geom:pair} as coefficient of $\varepsilon$. Its other
components are zero. Equality on distinct pairs suffices by
density and spanning. Uniqueness in \eqref{geom:pair} shows the
shear differential is injective. In particular there has been no
division by two, even on the diagonal.
\end{proof}

\begin{remark}
In this argument a naive count of independent scalar coefficients
would miss the essential constraint. The same map $\lambda$ must
work at every pair of points. It is extension across the diagonal
that produces one globally consistent change of coordinates.
For curves the diagonal has codimension one and this argument
would require another input.
\end{remark}

\subsubsection{Exact form of the slice}

Apply Lemma~\ref{geom:slice} with the shear group just computed.
On the slice all degrees in $Y$ above one vanish. Conversely a
point with those coordinates zero already satisfies the slicing
conditions. Write the remaining form as
\[
                F=G+B,\qquad G\in S_d^*,\quad B:Y\to S_h^*.
\]
In the following assertion $I$ varies with the source projective
family.

\begin{proposition}[Local normal form]\label{geom:normal}
Suppose $(S/I^2)_d$ is a bundle over the projective Hilbert scheme
near the chosen point and commutes with base change, using the
ordinary homogeneous square. Near the base point the slice is
an open in the total space of the dual of this bundle pulled
back along the degree-$h$ frame bundle. The one rank bound imposes
all the other rank bounds with their indicated ranks. The resulting
pointed scheme in the full space of forms has the singularity type
of the projective Hilbert point.
\end{proposition}
\begin{proof}
With zero rows and columns omitted the matrix on the slice has
block form
\[
    \begin{pmatrix} C_a(G)&D_a(B)\\ D_c(B)^{\mathsf t}&0\end{pmatrix},
\]
where the convention is to write the arguments from the first
space as row labels. Invert the $r_a$ and $r_c$ pivots in the two
off-diagonal blocks. The rank bound on the whole matrix implies
the separate bounds on these blocks. Indeed a minor of size
$r_a+1$ in the first block can be augmented by the other pivot,
giving a minor of size $r_a+r_c+1$ equal up to sign to the
product, and the reverse argument is identical. Once these
bounds hold, clear each off-diagonal block to its pivot. After
clearing the remaining entries involving the pivot rows and
columns, the only condition is
\[
                 G\big((\ker D_a(B))(\ker D_c(B))\big)=0 .
\]
For clarity, the old kernel rows have zero entries in all the
new columns. Their entries in the old pivot columns can be
removed by rows supported on those columns. This leaves the
old kernel pairing unchanged. The column operation has the same
property. No correction quadratic in $G$ occurs.

By Proposition~\ref{geom:block}, the $D_a$ bound alone identifies
the linear block with the framed surface or higher-dimensional
source family, so the two kernels are $I_a,I_c$. Quadratic
generation in these degrees gives
\[
 I_a I_c = I_2^2 S_{d-4}=(I^2)_d.
\]
This proves the asserted vector bundle description. It gives
the other rank bounds on the slice by exactly the same calculation.
The end ranks are already maximal. All statements persist under
the shear action, and the vanishing of the additional minors
descends along the \'etale map at the point by faithful flatness.
Applying this implication with each split in turn proves equality
of the local defining ideals. The bundle projections and the
pointed \'etale comparison preserve singularity type.
\end{proof}

\begin{lemma}[The ordinary square in high degree]\label{geom:square}
For the fixed source of Lemma~\ref{geom:source} the additional
hypothesis of Proposition~\ref{geom:normal} holds in all sufficiently
large degrees.
\end{lemma}
\begin{proof}
Work over an affine neighborhood on the Hilbert scheme with smooth
projective family and with ideal sheaf $\mathcal I$ generated by
its bundle of quadrics, shrinking by properness. The immersion
of the smooth family into the smooth relative projective space
is regular, with conormal locally free on the family. The quotient
by the square of the ideal sheaf is an extension of the structure
sheaf of the family by that conormal, hence base-flat. The square
ideal sheaf is base-flat as well. Both sequences are compatible
with base change. Pair products give a surjection
\[
 I_2\otimes I_2\otimes\mathcal O(-4)\longrightarrow\mathcal I^2.
\]
Apply relative Serre vanishing to its kernel, to $\mathcal I^2$
and to the quotient sheaf. In high degrees, sections of the square
are all obtained by multiplying the indicated pair products by
ambient forms, and sections of the quotient form a bundle
compatible with base change. Thus the ordinary homogeneous
quotient $S_d/(I_2^2 S_{d-4})$ is that bundle. This computation
only involves a fixed embedding. It supplies no uniform threshold
as the number of variables varies.
\end{proof}

\subsubsection{Passage to graded Gorenstein quotients}

For forms whose ranks have been fixed in all degrees, the kernels
$\ker C_i$ are subbundles. They assemble into a homogeneous ideal,
adjoining everything above degree $d$, because
$F((uv)w)=F(u(vw))$. In the quotient $A$ the complementary-degree
pairings are perfect, by pivoting, and the dual of the top piece
is framed by the original functional. Conversely take the graded
Hilbert scheme with the indicated Hilbert function and restrict
to the open where complementary products into the top line give
perfect pairings. It represents graded Artin Gorenstein quotients
here. Indeed over a field these pairings imply socle equal to the
top line. Conversely a nonzero homogeneous element has a nonzero
multiple in the socle by choosing a nonzero multiple of highest
degree. When the socle is the top line this gives nondegeneracy
in each degree. The corresponding determinant conditions are
open on families.

Choose a trivialization of the top line. Composing the degree-$d$
quotient with this trivialization gives the form, and perfect
pairings identify its kernels exactly with the original ideal
pieces. These are mutually inverse constructions over all bases.
Forgetting the trivialization is smooth. In particular
Proposition~\ref{geom:normal} proves the graded assertion whenever
the rank comparison applies. No choice of a basis for the
degree-one piece is forgotten here.

At $F_0$ this construction can be seen without matrices.
Let $D=R/R_{\ge h+1}$ and put $(D^\vee)_i=D_{d-i}^*$ with
indices outside the truncation interpreted as zero. The algebra
is
\[
     D\oplus D^\vee,\qquad
     (x,\alpha)(z,\gamma)=(xz,x\gamma+z\alpha).
\]
The identification follows by sending $V$ to $D_1$ and $Y$ to
$D_h^*$. The dual summand is generated in degree one since
multiplication by a nonzero form in the domain $R$ detects
every nonzero element in the complementary degree. The top
trace gives $F_0$ and the pairings are perfect. This is the
trivial extension. In contrast, a varying $G$ on the slice need
not leave the pure old summand closed under this chosen splitting.

\subsection{Stabilizing the source without changing its singularity}
\label{geom:stabilization}

The remaining task is quantitative. Fix the source surface as
above, now writing $A$ for its degree-one space of sections and
$m=\dim A$. In this subsection $S=\operatorname{Sym}A$, $I$ is
its ideal and $R=S/I$. Introduce an independent free module $B$
of rank $q$ and consider
\[
     X'=X\times\mathbb P(B^*),\qquad
     \mathcal O_{X'}(1)=\mathcal O_X(1)\boxtimes\mathcal O(1).
\]
Thus the old space $V$ in the construction of forms will now be
$A\otimes B$. Write $B_j=\operatorname{Sym}^j B$. The coordinate
ring has pieces
\[
                R'_j=R_j\otimes B_j.
\]
Restriction is surjective by multiplication and the corresponding
fact for $X$. Positive twists have vanishing higher cohomology by
the product formula.

\begin{lemma}[Smoothness of stabilization]\label{geom:stabsmooth}
The two embedded Hilbert points have the same singularity type.
A smooth cover of a neighborhood at the new point is obtained
from the old Hilbert family by the product construction and
ambient changes of basis.
\end{lemma}
\begin{proof}
Over a neighborhood in the old Hilbert scheme, form the product
family and take the Segre embedding. Allow a variable invertible
linear change of ambient homogeneous coordinates. The resulting
morphism to the new Hilbert scheme is smooth at the source point
with identity change of coordinates. We check the infinitesimal
criterion, including how to lift the polarization.

Suppose $T'\to T$ is a small surjection of Artin local rings with
kernel $J$ annihilated by the maximal ideal. We may work with the
given residue field extended at the test point. A lift of the new
projective family is abstractly a smooth proper $T'$-scheme
$\mathcal Y$ with a specified identification of its reduction with
$\mathcal X_T\times\mathbb P^{q-1}_T$. Smoothness follows from
flatness and smooth special fiber. Undo the given ambient frame
on reduction, lifting that frame arbitrarily to $T'$.

Lift the second projection to $\mathcal Y\to\mathbb P^{q-1}_{T'}$.
The obstruction to lifting a morphism to a smooth target lies in
\[
 H^1(X',p_2^*T_{\mathbb P^{q-1}})\otimes J=0
\]
by the Euler sequence, the product formula and
$H^1(\mathcal O_X)=0$. Concretely, local lifts exist on affines
and their differences form a cocycle in this sheaf. Its vanishing
class allows the lifts to glue. The lifted map is smooth by the
fiberwise criterion for maps between flat families. Take its fiber
at a fixed coordinate section of projective space. This is a
smooth proper lift $\mathcal X'$ of $\mathcal X_T$.

Now lift the first projection with target $\mathcal X'$. Its
obstruction class in $H^1(X',p_1^*T_X)\otimes J$ restricts to
zero on the chosen fiber, since there the identity lifts it.
Restriction to the fiber is an isomorphism on this cohomology
by the vanishing of positive cohomology of the structure sheaf
of projective space. Thus the first projection lifts too. The
two projections identify $\mathcal Y$ with the product over $T'$.
Indeed their product is an isomorphism on reduction, and a map
of flat schemes over an Artin ring which is an isomorphism modulo
the maximal ideal is an isomorphism, by the filtration by powers
of that ideal on structure sheaves.

Restrict the given hyperplane bundle to the chosen fiber to
obtain a lift of $\mathcal O_{\mathcal X_T}(1)$. Its exterior
product with $\mathcal O(1)$ lifts the product polarization.
It is isomorphic to the given hyperplane bundle compatibly with
reduction since $H^1(\mathcal O_{X'})=0$ by the product formula.
Here existence comes from restriction to the lifted fiber. We
do not assume that a vanishing first cohomology group removes
an obstruction in second cohomology. A basis of sections of the
restricted line bundle lifts because $H^1(\mathcal O_X(1))=0$.
It gives a closed embedding over the Artin base by relative very
ampleness, or by the criterion for lifting a closed immersion over
a nilpotent thickening. The product basis and the given basis
of the new system are both complete by base change. Their
comparison supplies the required ambient frame lifting the
original one. This proves the lifting assertion and hence
smoothness. Projection from the space of frames to the old
Hilbert scheme is also smooth.
\end{proof}

\subsubsection{Moving the quadratic presentation}

Write $L=\operatorname{Sym}(A\otimes B)$ and $J$ for the ideal
of the product. To distinguish the two sets of letters, write
$[a,b]$ for the linear form $a\otimes b$ in $L$. Let $H$ be the
ideal of the full Segre variety. It is generated by
\[
 M(a,a';b,b')=[a,b][a',b']-[a,b'][a',b].
\]
Indeed two monomials giving the same pair of monomials in
$S_i\otimes B_i$ differ by successive swaps, and the map onto
that module is surjective. Thus
\[
  (L/H)_i=S_i\otimes B_i,\qquad (J/H)_i=I_i\otimes B_i .
\]
In particular $J$ is quadratically generated. We need linear
presentation over the residue field. Here are details of the
swap argument, including relations in degrees greater than three.

\begin{lemma}\label{geom:segpres}
If $I$ is generated by quadrics with linear first syzygies, then
so is $J$.
\end{lemma}
\begin{proof}
First consider $H$ alone. Choose bases so its generators are the
oriented two by two minors, with one orientation per pair of
distinct rows and columns. In fixed degree $t$ a minor times a
monomial of degree $t-2$ is an oriented edge difference between
two monomials of degree $t$. The relations among such differences
are spanned by closed walks, by taking a spanning tree in each
connected component. We show that each closed walk gives a sum
of relations supported on at most three slots, multiplied by the
other factors. Walks are valued in the free module on the minors,
so this concerns relations before applying the multiplication
map.

Label the $t$ slots and fix the list of their row letters. A step
swaps the column letters at slots $i,j$. If the rows or the
columns coincide the step gives zero in the free module.
Otherwise use the corresponding signed basis minor times the
product in the other slots. The value of the reverse step is
its negative. This description lifts every edge path by choosing
slots at each step. At the end of a closed path, the column
assignments agree with the original ones up to permutation inside
groups of equal rows. Undo these permutations by zero steps.
If we have kept the column occurrences distinguishable as well,
we may undo the remaining permutations of identical columns by
further zero steps. The lifted word in transpositions is now
the identity.

For completeness, the full transposition presentation requires
only involutions and
\[
             (ij)(jk)(ij)=(ik)
\]
on all ordered triples of distinct slots. These relations imply
commutation for disjoint transpositions. To conjugate $(kl)$ by
$(ij)$, write $(kl)=(ik)(il)(ik)$ and conjugate each factor
using the triple relations. The result is $(jk)(jl)(jk)=(kl)$.
The adjacent transpositions generate by the same triple relations,
and satisfy their usual symmetric group presentation. Equivalently
one can reduce a word by moving the last slot to its prescribed
position and then using induction on the other slots. Each
involution contributes zero. A triple relation contributes a
degree-three relation multiplied by the letters outside its
three slots, since the two paths have the same end assignment.
Replacing subwords in a path for the identity proves the assertion
about $H$.

Next choose a basis of $I_2$ and lift its products with all
degree-two monomials in the $B$ letters to quadrics in $J$, one
lift for each pair. They form a basis of $J_2$ together with the
minors. Work first with the projected presentation onto
$(J/H)_t$. Its domain is
\[
           (I_2\otimes B_2)\otimes L_{t-2}.
\]
In this domain the pair of $B$ letters in the generator is
distinguished. Interchanging one of them with the column of a
single remaining factor gives a relation of degree three,
multiplied by the untouched factors. These interchanges, and
the symmetry of the distinguished pair, generate all
permutations of columns, including between two remaining
factors by using a distinguished slot as intermediary.
Modulo these relations the domain identifies with
\[
                 I_2\otimes S_{t-2}\otimes B_t .
\]
Indeed on the monomial bases exactly the permutations with
the same old remaining multiset and the same total column
multiset have been identified. The residual kernel is the old
syzygy space tensored with $B_t$. Its generators lift from
degree three by choosing any three column letters of the
given multiset for the old linear relation, and distributing
the rest on the multiplier. Every degree-three relation used
in this projected computation lifts to an actual linear syzygy
of $J_2$, by subtracting a linear combination of minors with
linear coefficients to cancel its image in $H_3$. Subtract
multiples of these lifts from any syzygy of $J_2$. What
remains is a syzygy of minors, already treated.
\end{proof}

\subsubsection{A uniform square calculation}

The extra variables have changed the ambient dimension. The
threshold in Lemma~\ref{geom:square} for the new embedded family
could depend on $q$. Increasing the degree after choosing $q$
would invalidate the asserted growth statement at fixed degree.
The following computation avoids this exchange of quantifiers.

In the next proposition use the old embedded family near its
point, over its local ring. All graded pieces needed through
degree $d$ are free, by the preceding hypotheses. Write
\[
 Z_A=\ker(A\otimes R_{d-1}\to R_d),\qquad
 Z_B=\ker(B\otimes B_{d-1}\to B_d).
\]
All products and tensor products are relative to this ring.

\begin{proposition}[Ordinary square under a Segre extension]
\label{geom:segsquare}
For $d\ge4$ with $d>m=\operatorname{rank}A$, there is a short
exact sequence
\[
 0\longrightarrow Z_A\otimes Z_B
 \longrightarrow (L/J^2)_d
 \longrightarrow (S/I^2)_d\otimes B_d
 \longrightarrow 0 .
\]
If the old quotient on the right is free, the middle quotient
is free with formation compatible with base change. There is no
bound on $q=\operatorname{rank} B$.
\end{proposition}

\begin{proof}
The last arrow separates the two lists of letters. Its kernel
is the image of $H_d$, since the image of $(J^2)_d$ in
$S_d\otimes B_d$ is $(I^2)_d\otimes B_d$ by multiplication.
Write $D$ for this kernel. Since $H J\subset J^2$, the generators
of $D$ are images of a surjection
\begin{equation}\label{geom:gens}
  (\textstyle\bigwedge^2 A\otimes R_{d-2})\otimes
  (\textstyle\bigwedge^2 B\otimes B_{d-2})\longrightarrow D
\end{equation}
sending a pair of wedges to its minor and using any lift of
the remaining factor to $L_{d-2}$. Choices of lift differ by
$J_{d-2}$, so this is well defined.

The two factors of \eqref{geom:gens} map onto $Z_A,Z_B$ by
the degree-$d$ Koszul differentials. For $A$ the formula is
\[
        (a\wedge a')\otimes v\mapsto
           a\otimes a'v-a'\otimes av .
\]
The kernels are generated by the preceding Koszul differentials.
To check this over the residue field, tensor the Koszul resolution
of the field with $R$. First and second homology in degree $d$
are zero. Indeed computing the same Tor by a minimal resolution of
$R$ over $S$, the shifts in homological degrees one and two are
two and three. Here we use linear presentation of the \emph{old}
ideal. For $B$ we use the polynomial ring itself. The assertions
lift over the local ring by Lemma~\ref{geom:pivots} at the
indicated terms of the Koszul complexes, using that all their
terms are free. In particular the two target modules are free.

We check that \eqref{geom:gens} kills each of the two preceding
Koszul images. For the $A$ differential, choose monomial lifts
of the other factors and single out a column for the one row
letter outside the two-row minor in the alternating sum. The
three summands are a Laplace expansion of a three by three
minor times the remaining $d-3$ factors. For the $B$ differential
single out an old letter of the multiplier instead. Such lifts
span since the ring is generated in degree one. Again one
obtains a three by three minor times a monomial.

Here is the reason this last expression vanishes modulo $H^2$
in our range, even in characteristic two. Expand linearly in
basis letters. Given a row $a$ inside a three by three minor
and a factor $[a',b']$ outside, exchange $a$ and $a'$ leaving
the columns in place. The expression is unchanged modulo $H^2$.
In fact expanding along that row, the difference is a sum of
the two by two cofactors times
\[
                 [a,b][a',b']-[a',b][a,b'].
\]
Among the $d$ row letters two are equal since $d>m$.
Exchanges with outside slots can put both of them inside the
minor. If both are already inside, it vanishes directly.
Thus the product is zero modulo $H^2$. In particular it is
zero modulo $J^2$. This argument uses no averaging or
straightening with rational coefficients.

We have obtained a surjection $Z_A\otimes Z_B\to D$.
To see there are no further relations, use the first polar
map, defined on products of $d$ letters by
\[
 \Delta\left(\prod_i [a_i,b_i]\right)
  =\sum_i
     \left(a_i\otimes\prod_{j\ne i}\bar a_j\right)
          \otimes
     \left(b_i\otimes\prod_{j\ne i} b_j\right).
\]
This is formal differentiation followed by reduction of the
remaining factors in $R'_{d-1}$. It annihilates $J^2$ by the
product rule. On a minor times a multiplier the terms
differentiating the multiplier vanish and the four other
terms are exactly the product of the two Koszul differentials
in \eqref{geom:gens}. Consequently the composite from
$Z_A\otimes Z_B$ to $D$ and then through $\Delta$ is the
natural split inclusion into
$(A\otimes R_{d-1})\otimes(B\otimes B_{d-1})$.
This proves injectivity and the exact sequence. When its
outer terms are free, the sequence splits locally. The
description of the middle term as a cokernel of products of
quadrics is compatible with base change since the quadratic
pieces are subbundles.
\end{proof}

\subsection{Sharp rank growth with prescribed singularity}

\begin{proof}[Proof of Theorem~\ref{geom:main}]
Choose the fixed surface as in Lemma~\ref{geom:source}. Choose
$d\ge4$ greater than $m$ and sufficiently large for
Lemma~\ref{geom:square} on the old family. Keep $d$ fixed for
the remainder of the proof. For each $q$ use the product with
$\mathbb P^{q-1}$. It has the same type by
Lemma~\ref{geom:stabsmooth}, and has the required presentation
by Lemma~\ref{geom:segpres}. Proposition~\ref{geom:segsquare}
verifies the remaining bundle hypothesis on the product
family with a variable ambient frame. It verifies it on the
new embedded Hilbert family itself by faithfully flat descent
at the point. Indeed the degree-$d$ cokernel of products of
quadrics commutes with this pullback, because the quadratic
kernel is a bundle compatible with base change. Thus we may
apply Proposition~\ref{geom:normal} for every $q$. The grading
assertion follows from the top-line construction above.

To see the scale of the result, put $u_j=\dim R_j$ for the
original surface. The new coordinate dimensions and resulting
ranks are exactly
\begin{align*}
 r'_j &= u_j\binom{q+j-1}{j},\\
 N &= mq+u_{d-1}\binom{q+d-2}{d-1},\\
 b_i &=u_i\binom{q+i-1}{i}
       +u_{d-i}\binom{q+d-i-1}{d-i}.
\end{align*}
All $u_j$ here are fixed positive integers. With
$2\le i\le d/2$ and $c=d-i$, the more precise asymptotic
comparison is
\[
 \frac{b_i}{N^{c/(d-1)}}\ \longrightarrow\
 (1+\mathbf 1_{i=c})\frac{u_c}{c!}
           \left(\frac{(d-1)!}{u_{d-1}}\right)^{c/(d-1)}.
\]
The constants may depend on the realization of the singularity.

For completeness we show optimality of the exponent without
a formula for the minimal Hilbert function. For any concise
form of degree $d$ in $N$ variables the apolar quotient has
dimension $N$ in degree $h=d-1$ and dimension $b_i$ in
degree $c$. This follows by transposition of the two respective
catalecticants. Use the standard monomials of an initial ideal
for the apolar ideal over the field. There are $N$ in degree
$h$, and any degree-$c$ divisor of one of them is among the
$b_i$ standard monomials in degree $c$. These facts follow by
row reduction with respect to a monomial order, since the
leading monomials of the ideal are closed under multiplication.

Choose a standard monomial of degree $h$ uniformly and write its
sorted list of letters as $(X_1,\ldots,X_h)$. The entropy of
this list is $\log N$. Every $c$-sublist has entropy at most
$\log b_i$, since the sorting is retained. For a subset $J$
of $c$ positions the chain rule and the fact that conditioning
reduces entropy give
\[
 H(X_J)\ge\sum_{j\in J} H(X_j\mid X_1,\ldots,X_{j-1}).
\]
Sum over all such $J$. Each position occurs
$\binom{h-1}{c-1}$ times, so
\[
            \binom hc\log b_i\ \ge\
                      \binom{h-1}{c-1}\log N .
\]
This is the uniform-cover entropy argument of
\cite{geomShearer} and gives $b_i\ge N^{c/h}$.
One can also apply Macaulay growth from degree $c$ to degree
$h$, as in the numerical problem \cite{geomMNZ}.
\end{proof}

\begin{corollary}[Small ranks and large infinitesimal length]
\label{geom:thick}
For any prime $p$ and $e\ge1$, there are components in the above
exact-rank schemes with $p^e=0$ and $p^{e-1}\ne0$ at the generic
point. In characteristic zero the generic nilpotence index of
the nilradical can be arbitrarily large. Both assertions can be
realized along sequences with the rank exponents of
Theorem~\ref{geom:main}.
\end{corollary}
\begin{proof}
Use the type of $\operatorname{Spec}\mathbb Z/(p^e)$ in the
first case. For the second take the generic point of
$\operatorname{Spec}\mathbb Z[t]/(t^e)$, $e>1$. For a smooth
pointed morphism, locally the nilradical upstairs is the
extension of the nilradical downstairs. Quotienting by the
extended nilradical gives a smooth scheme over a reduced scheme
and thus a reduced scheme. The extended ideal is nilpotent
by Noetherianity. The nonvanishing of a power of this ideal
or of the element $p$ is detected on the local rings by faithful
flatness. The same argument works throughout a neighborhood.
In descending a neighborhood assertion take the image of the
neighborhood by the smooth open map. Consequently the condition
of having the indicated exact exponent throughout a neighborhood
transfers through the zigzag of smooth maps. This includes the
generic point of each component through the specified point.
For the characteristic-zero source the point has characteristic
zero throughout the pointed comparison, as do its generizations.
\end{proof}

There are two qualifications to the interpretation of the
corollary. First, the rank is exact on the open where the
selected pivot is invertible. Thus the generic behavior obtained
there does not come from a smaller-rank stratum. Second, the
statement concerns the ideals of minors. Taking radicals could
erase precisely the behavior just measured.

\subsubsection{A check on the necessity of the dimension restriction}

The distinction between ordinary products of minors in
characteristic two and in other characteristics is classical.
In particular see Bruns--Vetter \cite[Chapter 10, pp.\ 130--131]{geomBV}
for the four by four calculation with one three by three minor
times an entry. Here is a direct count of the corresponding
defect spaces in all degrees relevant to the argument.

When the product is formed, the bound $d>m$ refers to the
\emph{original} number of variables. It is useful to see why
one should be cautious about removing it from the square
calculation. Work over a field of characteristic two with
$m,q\ge d\ge4$ and take $I=0$. Use the multidegree with the
first $d$ distinct rows and columns each used once. Its
monomials are indexed by permutations. Assign to each the
parity of the permutation as a value in the field. This linear
functional kills $(H^2)_d$ in that multidegree. Indeed a
product of two two by two minors times a monomial there gives
four permutations differing by two disjoint transpositions.
Their parities sum to zero. The functional can be set to zero
on every other multidegree since the ideal is multigraded.
On the determinant of the first three rows and columns times
the remaining diagonal entries its value is one, since among
the six permutations exactly three are odd. Yet the first
polar of this element vanishes after reduction on the Segre
variety, because all cofactors are two by two minors. This
exhibits a class lost by a differential test in the unrestricted
format. The repeated-row argument in
Proposition~\ref{geom:segsquare} is what permits that test in
the required degree range.

\begin{proposition}[The missing summands for the full Segre]
\label{geom:parity}
Let $I=0$ and let $A,B$ be free modules of ranks $m,q$ over
a commutative ring $T$. In degree $d\ge4$ set
\[
       D=\ker((L/H^2)_d\longrightarrow S_d\otimes B_d).
\]
The first polar induces an exact sequence
\[
 0\longrightarrow (T/2T)^{\binom md\binom qd}
   \longrightarrow D\xrightarrow{\ \Delta\ } Z_A\otimes Z_B
   \longrightarrow 0 ,
\]
where the first map uses ordered bases. For general $I$ as in
Proposition~\ref{geom:segsquare} the square calculation there
still holds if $d>m$ is replaced by $d>q$ or by invertibility
of two.
\end{proposition}

\begin{proof}
Return to \eqref{geom:gens}. For the full Segre the Koszul
complexes are the ordinary polynomial ones and the degree-$d$
pieces are split exact in the required range over $T$. For
example the decomposition by total monomial multidegree
splits the complex into the augmented simplex complexes on the
sets of variables with positive multiplicity, with the usual
contractions. The composite of \eqref{geom:gens} with $\Delta$
maps onto $Z_A\otimes Z_B$. Its kernel is generated by taking
the preceding Koszul differential on either of the two factors,
by the description of tensor products of quotients. Hence the
kernel on $D$ is generated by classes of three by three minors
times monomials of degree $d-3$. Conversely every such expression
maps to zero by the cofactor calculation.

Exchanges of an inside and an outside row leave the class
unchanged by the Laplace identity above, and so do exchanges
of columns. In either set of slots these transpositions
generate the full symmetric group since $d>3$. A swap of two
inside rows thus leaves the class unchanged while reversing
the sign of the determinant. The class is killed by two.
Repeated rows or columns give zero as before. These identities
also justify the two alternative hypotheses for general $I$,
as they give precisely the vanishing required in the proof of
Proposition~\ref{geom:segsquare}.

For each choice of $d$ distinct rows and $d$ distinct columns
all classes agree up to sign by the same exchanges. The parity
functional above, now taking values in $T/2T$ and supported on
that multidegree, sends one such class to one and all the
classes with other supports to zero. It still annihilates
$H^2$ by the four-permutation argument. This proves the
independence and the precise annihilators asserted.
\end{proof}

For example if $m=q=d=4$ the missing space contributes one
extra dimension over a field of characteristic two. On the
integer base the summand is torsion. Ignoring it solely on the
basis of a calculation over the rationals would lose the
required compatibility across characteristics.

\subsection{Cubic equations retaining a grading}
\label{geom:cubicsection}

We next convert the singularity theorem into one about cubic
tensors. Here cubic means three tensor slots. The equation
degrees for commutation, after possible normalizations, are a
separate matter.

The common-intersection equations are the $111$ equations in the
language of minimal border rank. See the intersection conditions
of Buczy\'nska--Buczy\'nski \cite{geomBB} and the comparison of
$111$, Strassen and end-closed conditions by Jelisiejew,
Landsberg and Pal \cite[Propositions 1.2 and 3.2]{geomJLP}. The interpretation
of commutators of symmetric slices as associativity and the
role of unital Gorenstein algebras are discussed by Biaggi,
Draisma and Seynnaeve \cite[Sections 7--9]{geomBDS}. We spell
out the maps on test rings, since identifying the zero sets over
algebraically closed fields would not suffice here.

Let $L=\bigoplus_{j=0}^d L_j$ be a free graded module with
$\dim L_j=b_j$, $b_0=b_d=1$, $b_j=b_{d-j}$, and a chosen basis
element $e$ in $L_0$. Write $r=\sum_j b_j$.
By the graded trilinear space we mean the linear space of
symmetric trilinear tensors $T$ on $L$ satisfying
\begin{equation}\label{geom:mask}
       T(L_i,L_j,L_k)=0\quad\text{if }i+j+k\ne d.
\end{equation}
We require $\beta=T(e,-,-)$ invertible. The normalized slice
$M_x$ is determined by
\[
                    \beta(M_xy,z)=T(x,y,z).
\]
The normalized commutation equations require
$[M_x,M_y]=0$ on basis vectors $x,y$. They extend to all $x,y$
by bilinearity. The $111$ equations impose rank at most $3r^2-r$
on the map from three endomorphism spaces to two copies of the
space of trilinear tensors taking the two successive differences
of
\[
       T(Dx,y,z),\qquad T(x,Ey,z),\qquad T(x,y,Kz).
\]
The endomorphisms here range over \emph{all} endomorphisms,
including those changing degree. The degree condition concerns
the input tensor only.

\begin{theorem}[Transfer to three slots]\label{geom:tensors}
For varying graded dimensions, both of these equation schemes
on the open of \eqref{geom:mask} with invertible $\beta$
realize every singularity type. The schemes are equal on this
open. One may restrict to the open where the recovered algebra
is generated in degree one. The same realization holds for
the graded scheme of pairwise commuting degree-one matrices
with cyclic vector in degree zero, and also after forgetting
that vector.

More generally, given \emph{any} singularity type realized on
the unrestricted Gorenstein locus of a Hilbert scheme of
points, that type occurs on the corresponding unrestricted
symmetric tensor equation schemes with an invertible slice.
This last assertion is an implication with a different hypothesis.
\end{theorem}

\subsubsection{A pivot comparison with no grading assumptions}

Here is a slightly more general observation. Given a bilinear law
$x*y$ on a rank-$r$ module, suppose it has a two-sided unit $e$.
Write $L_x$ and $R_x$ for its left and right multiplications.
Locally $e$ is part of a basis, since its reduction is the
nonzero unit of every nonzero residue algebra. Commutation of
the $L_x$ implies commutativity upon application to $e$. It then
gives
\[
              (x*y)*z=z*(x*y)=x*(z*y)=x*(y*z).
\]
The converse is immediate.

In the $111$ test for this law take the differences among
\[
                   (Dx)*y,\qquad x*(Ey),\qquad H(x*y).
\]
On the kernel substitute $x=e$ and $y=e$ in turn. This gives
\[
              D=E=H=L_v=R_v,\qquad v=H(e).
\]
Conversely, for each $v$ these formulas give a kernel element
precisely when the indicated multiplications agree and the
three-way identity holds. On the direct summand of triples
satisfying $H(e)=0$ the map is injective on every fiber and
thus split injective locally, of rank $3r^2-r$. The remaining
$r$ columns can be indexed by $v$. By pivoting, the minors
are exactly the requirement that those columns be eliminable,
or that each $v$ admit a kernel lift. This imposes commutativity
and associativity, with the converse holding by direct
substitution. This argument works over arbitrary local rings,
so the commutation and intersection conditions define the same
scheme on unital laws.

For a tensor on three different spaces, given as
$T:A\times B\to C$ with all ranks $r$, fix vectors $a,b$ in
the inputs and suppose $P=T(-,b)$ and $Q=T(a,-)$ invertible.
The product on $C$ defined by
\[
                x*y=T(P^{-1}x,Q^{-1}y)
\]
has two-sided unit $T(a,b)$. The normalization respects the
two equations just compared, via changes of basis and duality
in the output. Conversely one can specify a law with unit and
two independent frames carrying $a,b$ to that unit. These are
smooth extra choices. The two invertible slices matter to this
short argument because they supply the common identity.

\subsubsection{Symmetric tensors and the top line}

In the symmetric situation set $x*y=M_xy$. Then $e$ is its
identity and $\beta$ is invariant, meaning
$\beta(x*y,z)=\beta(x,y*z)$, by symmetry. The substitution of
the $\beta$-adjoint of $K$ for $H$ is an invertible linear
operation in the third endomorphism space over the open of
invertibility. The pivot comparison proves equality of the two
families of equations on this open, even before
\eqref{geom:mask} is imposed.

Because of \eqref{geom:mask}, $\beta$ pairs only complementary
degrees, and those pairings are perfect by invertibility. Thus
$x*y$ is homogeneous of degree $i+j$ when $x,y$ have degrees
$i,j$, and zero for $i+j>d$. Write $\tau(x)=\beta(e,x)$.
It is supported in degree $d$ and frames the top line.
Invariance gives $\beta(x,y)=\tau(x*y)$. Conversely, a
commutative graded associative law with unit $e$ and such a
top trace inducing perfect pairings gives exactly
\[
                      T(x,y,z)=\tau(x*y*z).
\]
These are inverse morphisms of parameter schemes. Their
formulas use only regular operations on the chosen open.
In particular nothing has been symmetrized by division by six.

Take the graded algebra from Theorem~\ref{geom:main}. In each
degree choose a frame for the quotient bundle, fixing the unit
frame and the degree-one frame inherited from the variables.
Choose also a top trace. These are smooth choices. The resulting
parameter scheme is exactly the open of laws just described
generated by degree one. Indeed evaluation of polynomials in
the chosen generators surjects in each degree, an open minor
condition. Its kernels recover the graded ideal and its
identifications with the framed quotient, over arbitrary bases.
Conversely a quotient with these choices recovers the original
law. This proves the first realization.

There is a second presentation by commuting matrices. Write
$n=b_1$. On $L$ take $n$ endomorphisms mapping $L_j$ into
$L_{j+1}$ and killing $L_d$, cut out by their pairwise
commutators. Adjoin a cyclic vector $u\in L_0$, requiring that
evaluation of homogeneous monomials in the matrices on $u$
span the indicated pieces. Since the degrees are bounded, these
are finitely many open spanning tests. Polynomial evaluation
identifies this parameter space with the full graded frame bundle
on the corresponding graded Hilbert scheme. Namely evaluation
on $u$ is a quotient as a module over the polynomial algebra.
Its kernel is an ideal, and the quotient acting on itself
recovers the matrices. Conversely multiplication in a framed
quotient supplies the tuple and the image of one. The Gorenstein
condition is open near the selected point. Forgetting the vector
is smooth since the cyclic locus is open in the product with
$L_0$. All these maps preserve the singularity type.

\subsubsection{Exactly what can be forgotten}

For an unrestricted finite Gorenstein quotient, adjoin a basis
taking the unit to a fixed first vector and a linear functional
$\tau$ for which $(x,y)\mapsto\tau(xy)$ is perfect. These
choices are smooth locally. For a local algebra over a field
a functional nonzero on the simple socle as a module induces
a perfect pairing, since every nonzero ideal meets the socle
nontrivially and must then contain it. In general one takes
such functionals on the local factors and adds them. Being
perfect is an open determinant condition.

The framed quotient with trace is equivalently a unital
commutative associative law with that trace, and an ordered
list of generators indexed by the original variables. Indeed
polynomial evaluation in the generators recovers the quotient.
Generation is open by the spanning tests on monomials of
bounded degree, since the spans through successive degrees
increase up to stabilization in a rank-$r$ algebra and equality
in one step gives stability. Forgetting the generator list is
smooth. The symmetric tensor construction with fixed unit and
without the condition \eqref{geom:mask} now gives the final
implication of Theorem~\ref{geom:tensors}. \hfill$\square$

The grading is part of the conclusion in the unconditional
application. It imposes linear equations. Inclusion of a linear
section in an ambient scheme need not be smooth. For instance
the smooth plane curve $y=x^2$ intersects the line $y=0$ in a
nonreduced point. Forgetting the line loses that infinitesimal
structure. Likewise imposing the $111$ minors in these statements
does not identify the reduced variety of tensors of minimal
border rank with the equation scheme. Restriction to a distinguished
component, taking the radical, and passing to the full space
from the homogeneous subspace would each require a separate
argument.

\subsection{What can one read back from a rank condition?}
\label{geom:countssection}

A singularity type packages more than an obstruction to smoothness.
For instance, can we recognize whether one finite family of integral
interaction tests forces another after every change of coefficients?
By Theorem~\ref{eng:Z} the answer depends on containment of ideals.
We will exhibit exactly this question in the infinitesimal solution
counts for two single catalecticants. The transformation through
singularity types is local. We keep track of residue points, including
the finite extensions needed to make the comparison.

Let $U$ be of finite type over $\mathbb Z$, let $k$ be a finite field,
and let $u\in U(k)$. If $C$ is a finite local ring with residue field
identified with $k$, write $\mathfrak m_C$ for its maximal ideal.
Put
\begin{align*}
 {\cal L}_{U,u}(C)&=\{v\in U(C):v\bmod\mathfrak m_C=u\},\\
 t(U,u)&=\dim_k T_u(U_k),\\
 \lambda_{U,u}(C)&=
 \frac{\# {\cal L}_{U,u}(C)}{|\mathfrak m_C|^{t(U,u)}} .
\end{align*}
We take the tangent space of the fiber over the field. For mixed
characteristic $C$ there is no choice of a coefficient field in
this definition. In particular the lift set can be empty. If the
residue field is enlarged we extend the point and use the same
notation. Tangent dimensions are unchanged. For the rank schemes
the lift set consists simply of lifts of the coefficients satisfying
the requisite minors. A minor that was a unit at the point stays
a unit, and so does any pivot witnessing conciseness.

\begin{lemma}[Canceling the smooth variables]\label{geom:counts}
Suppose $(U,u_0)$ and $(V,v_0)$ have the same singularity type
and $u_0$ is a closed point with finite residue field. One can
choose a finite field $k$, a $k$-point $u$ over $u_0$ and a
$k$-point $v$ of $V$ in any prescribed open neighborhood of $v_0$
so that
\[
                    \lambda_{U,u}(C)=\lambda_{V,v}(C)
\]
for all finite local rings $C$ with residue field $k$ or a finite
extension thereof. More precisely there are integers $e,f\ge0$
and compatible bijections
\[
 {\cal L}_{U,u}(C)\times\mathfrak m_C^{\times e}
    \ \simeq\
 {\cal L}_{V,v}(C)\times\mathfrak m_C^{\times f},
 \qquad
            t(U,u)+e=t(V,v)+f ,
\]
where the powers with superscript $\times$ are Cartesian products.
Compatibility is for local homomorphisms respecting the marked
residue points over $k$.
\end{lemma}

\begin{proof}
A smooth zigzag admits a common smooth refinement
\[
                    U \longleftarrow W \longrightarrow V.
\]
Extend a refinement along the next arrow by composition if the
arrow points forward and by base change otherwise. At each base
change there is a point above the required two points, since the
tensor product of two fields over a common subfield is nonzero.
Intersect with the preimage of the prescribed open. The fiber
above $u_0$ is nonempty and of finite type over a finite field,
so choose a closed point $w$ there. Its residue field $k$ is
finite. Its two images with the induced embeddings of residue
fields give $u,v$. This is why $v_0$ itself can be nonclosed.
In this case $v$ may be a specialization within the chosen open.

A smooth map to $U$ of relative dimension $e$ locally at $w$
has \'etale coordinates over $\mathbb A_U^e$
\cite{geomStacks}. We may take those coordinates to vanish at
$w$. Indeed the residue field extension at $w$ over the image is
finite separable. Thus the relative cotangent space there is
generated by differentials of elements in the maximal ideal by
the cotangent exact sequence. Choose $e$ of these giving a basis.
The resulting map to affine space over $U$ is \'etale by the
relative Jacobian criterion. For each lift of $u$ to $C$ and
each $e$-tuple in $\mathfrak m_C$, formal \'etaleness gives a
unique lift of $w$ with those coordinates. This identifies the
left side of the bijection with $\mathcal L_{W,w}(C)$, naturally
in $C$. The second map gives the right side. Apply the same
calculation to dual numbers to obtain the tangent identity, then
take cardinalities and cancel the smooth factors.
\end{proof}

In particular a single choice of point and coordinates suffices
for all tests on one source. At any fixed split of
Theorem~\ref{geom:main}, take the open where the specified rank
is attained and $C_1$ has full rank. One can further intersect
with the open where all the local ideals of the theorem coincide.
Indeed equality of two coherent ideals at a point holds on a
neighborhood, by applying the support test to the two quotients of
their sum. This gives one point realizing the whole family of
tests for every interior split at once.

\begin{corollary}[A prescribed tower of lifts]\label{geom:jets}
Given a pointed affine scheme of finite type over $\mathbb Z$
with closed marked point, all its normalized lift counts occur,
after a finite residue extension, among the lifts of one concise
form subject to one catalecticant rank bound. This holds with
the degree and rank exponents of Theorem~\ref{geom:main}.
For a fixed choice of the target form the lift bijections after
adding free coordinates commute with all reduction maps in a
tower $C_j=C/\mathfrak m^j$, where $C$ is any complete
Noetherian local ring with compatible finite residue field.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{geom:counts} to a realization as just described.
Each $C_j$ is finite since its successive quotients are
finite-dimensional over a finite field. The reduction maps induce
the identity on that field. In particular the same bijections
describe compatible sequences by taking the inverse limits of
the two sides. In an affine neighborhood, which contains every
lift of the point to a local ring, such sequences are exactly the
solutions over $C$ by completeness.
\end{proof}

\paragraph{A concrete distinction between two towers.}
For an integer $s\ge2$ take the point $z=0$ in characteristic
$p$ of the scheme $\operatorname{Spec}\mathbb Z[z]/(z^s)$.
Its fiber tangent dimension is one. Over the ring
$C_j=k[\epsilon]/(\epsilon^j)$, with $k$ of order $Q$, the
lifts are the multiples of $\epsilon^{\lceil j/s\rceil}$.
Consequently
\[
                     \lambda(C_j)=Q^{1-\lceil j/s\rceil}.
\]
The first drop of the normalized count occurs exactly at
$j=s+1$. In contrast take $(\operatorname{Spec}\mathbb Z/(p^s),p)$.
There is just one lift over every such $C_j$, with tangent
dimension zero. For any finite local $C$ with residue of
characteristic $p$ its normalized count is one or zero according
as $p^s$ is zero or nonzero in $C$. All the values of $s$ thus
agree on the equal characteristic tower. They separate on
rings of characteristic $p^j$ with the same residue field,
which exist by lifting the monic irreducible polynomial defining
that field to a monic polynomial over $\mathbb Z/(p^j)$.
These two behaviors now follow from rank equations. The second
survives even when the imposed matrix is square and symmetric.

\subsection{Transporting polynomial consequences by two rank loci}

There is a useful way to make the preceding comparison uniform
in the source point. Suppose $U$ is any scheme of finite type over
$\mathbb Z$. For each point of $U$, Theorem~\ref{geom:main}
and the refinement argument give a diagram
\[
           U \longleftarrow W_\alpha\longrightarrow V_\alpha
\]
with both maps smooth, where $V_\alpha$ is a single rank locus
restricted to its concise, exact-rank open. The images on the left
are open by smoothness. Quasi-compactness therefore gives
\emph{finitely many} such diagrams covering $U$. Degrees and
numbers of variables may vary across this family. We can impose
any constant lower bounds on them before forming the cover. The
principle of using open images of smooth maps here is standard
\cite{geomStacks}. We apply it to pairs of schemes that track
inclusion of ideals without losing the direction of the inclusion.

Let $D=\mathbb Z[a_1,\ldots,a_n]$, let $I,J$ be two ideals
in $D$, and choose generators $g_1,\ldots,g_l$ of $J$. With
$R=D/I$ put
\[
 U=\operatorname{Spec}R,\quad
 U^+=\mathbb A_U^l,\quad
 U^- = V\left(\sum_{\nu=1}^l z_\nu^2g_\nu\right)\subset U^+ .
\]
Here $z_1,\ldots,z_l$ are the added coordinates, and each
$g_\nu$ denotes also its image in $R$. Both schemes have the
same zero section $U$. Squaring the auxiliary variables ensures
that the additional equation is invisible to first order
along this section, in every characteristic. The equation also
separates the generators, because the square monomials are
distinct members of a free $R$-basis.

\begin{theorem}[Ideal containment on rank loci]\label{geom:detect}
There is a finite family of diagrams with smooth arrows
\[
   V_\alpha^+ \longleftarrow W_\alpha^+ \longrightarrow U^+ ,
   \qquad
   U^- \longleftarrow W_\alpha^- \longrightarrow V_\alpha^- ,
\]
where each $V_\alpha^\pm$ is an open of one catalecticant
rank locus on its concise, exact-rank stratum. Within each pair one may take a common
even degree and in each space use its square middle matrix.
The schemes
\[
 T_\alpha=(W_\alpha^+\times_{U^+}U)
               \times_U (U\times_{U^-}W_\alpha^-)
\]
cover $U$ by their images. For every finite field $k$ and
every $w\in T_\alpha(k)$ write $v^\pm$ for the resulting
points of $V_\alpha^\pm$. Then
\[
        \lambda_{V_\alpha^+,v^+}(C)
                 \ \ge\ \lambda_{V_\alpha^-,v^-}(C)
\]
for every finite local test ring $C$ with residue field $k$.
Equality for all $\alpha,k,w,C$ holds if and only if $J\subset I$.
If inclusion fails, fix an index and a marked pair witnessing a
strict inequality. Strict inequality persists on extending the
test ring by any finite free local extension with a compatible
residue extension, at the induced marked pair.
\end{theorem}

\begin{proof}
At every point of $U$ choose a common sufficiently large even
degree for the two corresponding points on the zero sections.
Apply the refinement construction twice. The fiber product
defining $T_\alpha$ maps smoothly to $U$, with image containing
the given point. Taking a finite subcover gives the claimed
family. For $w$ as in the statement, write $u$ for its image
in $U(k)$. The two applications of the \'etale-coordinate
calculation give
\[
            \lambda_{V_\alpha^\pm,v^\pm}(C)
                          =\lambda_{U^\pm,(u,0)}(C).
\]
Indeed the points of $W_\alpha^\pm$ under consideration have
finite residue fields embedded in $k$, so the separability
argument works directly. The right sides have equal denominators
because both tangent dimensions are $t(U,u)+l$. Every lift
to $U^-$ gives a lift to $U^+$ by inclusion, proving the
inequality. If $J\subset I$ the two schemes coincide.

Conversely let $\overline g_\nu\ne0$ in $R$. Choose a maximal
ideal $\mathfrak m$ of $R$ containing the annihilator of
$\overline g_\nu$. Then $\overline g_\nu$ stays nonzero in
$R_{\mathfrak m}$. By Krull intersection its image is nonzero
in $A=R_{\mathfrak m}/\mathfrak m^b R_{\mathfrak m}$ for some
$b$. This ring is finite local as in the proof of
Theorem~\ref{eng:Z}. Choose an index whose $T_\alpha$ meets
the fiber over $\mathfrak m$, and a closed point in that fiber
with finite residue field $k$. We can extend $A$ to a finite
free local $A$-algebra $A'$ with residue $k$ by a monic
polynomial lifting the minimal polynomial of a generator of
$k$ over the residue of $A$. Indeed the special fiber is a
field and the ideal extended from the maximal ideal of $A$
is nilpotent. Freeness preserves $\overline g_\nu\ne0$.
Use the test ring
\[
                       C=A'[z]/(z^3).
\]
For the indicated lift of $u$ through $A'$, set $z_\nu=z$
and all other $z_i=0$. This belongs to the lift set for $U^+$
but fails the additional equation, since $z^2\overline g_\nu$
is nonzero by the free basis $1,z,z^2$. Thus the normalized
counts on the rank loci are strictly ordered. Finally a strict
inequality for any witness means there is a lift with nonzero
value of the extra equation. Every finite free local extension
is injective, so this same lift after extension still violates
the equation. Tangent dimensions on the two source schemes
remain equal.
\end{proof}

The square in the auxiliary variables is relevant. Merely imposing $g_\nu=0$
can remove the residue point altogether. Imposing $z_\nu g_\nu=0$
can reduce the tangent dimension by one and cause normalization
to erase a linear constraint. With $z_\nu^2g_\nu$ the witness
requires only one auxiliary nilpotent of order three, independently
of the number of tests. The local quotient $A$ itself can require
larger thickness.

\paragraph{Example over the integers.}
Take $I=(4)$ and $J=(2)$. Every field-valued point of the
ambient affine line over $\mathbb Z/(4)$ already satisfies
$2z^2=0$. At the origin in residue characteristic two the fiber
tangent spaces agree. Let $A'$ be free over $\mathbb Z/(4)$
with residue field of order $Q$, obtained by the monic construction
above. In $C=A'[\epsilon]/(\epsilon^3)$ an element of the
maximal ideal is $a+b\epsilon+c\epsilon^2$ with $a\in 2A'$.
Twice its square is $2b^2\epsilon^2$, vanishing precisely for
$b\in 2A'$. Thus the normalized counts of $U^+$ and $U^-$
are $1$ and $Q^{-1}$ respectively. After choosing the residue
field to accommodate a point of $T_\alpha$, these are the
counts for two middle catalecticants. In particular the two
rank tests differ by an exact factor $Q$ after removing the
free coordinates, even though their source equations agree
over every field.

\begin{corollary}[From inventories to symmetric matrices and back]
\label{geom:inventory}
For any comparison of integral interaction tests in
Theorem~\ref{eng:Z} there exists a finite family of paired
catalecticant diagrams of Theorem~\ref{geom:detect} such that
the comparison holds over all rings and stocks precisely when
every marked pair in the family has equal normalized counts
over every finite local ring. Conversely every fixed
catalecticant rank bound as an affine scheme is the vanishing
scheme of global interactions of two-input readouts, with local
interaction ideal zero and modulus two.
\end{corollary}

\begin{proof}
For each source pair $(b_i,g_i)$ in Theorem~\ref{eng:compare}
use the ideal $I$ of target tests affordable at $u(b_i)$
for the same label and $J=(\phi(g_i))$ in the target parameter
ring. The finite integral lists of Theorem~\ref{eng:Z} make this
a finite family, and that theorem gives the exact condition
$J\subseteq I$ at every entry. Apply
Theorem~\ref{geom:detect}. For the converse, use the entries of
the form as parameters, with one readout for each minor $g$ of
size one above the prescribed rank. Its value is $g$ if both
integer inputs are odd and zero otherwise. At zero stock cost
the global difference with the two inputs equal to one returns
$g$, and every such interaction difference is a multiple of
$g$. Changes within fixed residue classes give zero. This is
the zero local ideal case of Theorem~\ref{eng:Zconverse}.
\end{proof}

In one direction the minors themselves are interaction
polynomials. In the other, arbitrary integral polynomial
consequences are represented in the counts of lifts satisfying
minors alone. The latter construction includes the smooth
diagrams specifying which residue points to compare. An effective search for the diagrams is given in
Section~\ref{geom:find}, with no useful complexity bound. The finite-list decision remains available
without the geometric transformation. This separation matters
because the power of the geometric statement lies in how little
freedom it needs in the matrix entries and in how much of the
local solution space it retains.

\subsection{How many free variables did the construction introduce?}
\label{geom:dimension}

The cancellation leading to $\lambda$ works without knowing
the relative dimensions of the smooth morphisms. For the passage
from the embedded surface to a single matrix we can compute the
exact difference. This gives a way to recover the \emph{unnormalized}
lift counts from the matrix, even when the number of variables
of the form varies.

Use the original surface in Lemma~\ref{geom:source}, at a point
defined over a field $k$, and choose its frames over $k$. Write
$\mathcal H$ for its embedded Hilbert scheme and $\mathcal H'$
for that of the Segre product. Let $x,x'$ denote the respective
$k$-points. We use $t$ for the tangent dimension after base change
to $k$ also for infinite fields. These dimensions need not be
dimensions of smooth components.

\begin{lemma}[Relative dimension of the product construction]
\label{geom:productdim}
For $\dim A=m$ and $\dim B=q$, the morphism from
$\mathcal H\times\mathrm{GL}_{mq}$ to $\mathcal H'$ of
Lemma~\ref{geom:stabsmooth} has relative dimension $m^2+q^2-1$
at $(x,1)$. In particular
\[
            t(\mathcal H',x')-t(\mathcal H,x)
                         =(m^2-1)(q^2-1).
\]
\end{lemma}

\begin{proof}
Write $\tau=\dim_k H^0(X,T_X)$. For a smooth geometrically
integral projective variety $Z$ embedded by a complete system
with $n$ sections and $H^1(Z,\mathcal O_Z)=0$, the infinitesimal
stabilizer in $\mathrm{GL}_n$ has dimension $1+\dim H^0(Z,T_Z)$.
Indeed restriction of ambient vector fields to sections of the
ambient tangent bundle on $Z$ is an isomorphism by the Euler
sequence. Both spaces identify with endomorphisms modulo scalars
by completeness, $H^0(\mathcal O_Z)=k$ and the stated vanishing.
The vector fields with zero image in the normal bundle are then
exactly $H^0(Z,T_Z)$. Passing from projective vector fields to
matrix infinitesimals adds the scalars. This uses tangent spaces
of group schemes, so no separability of an orbit map is needed.

Consider the kernel of the differential of the asserted smooth
map. Project this kernel to the tangent space at $x$. Its image
consists precisely of old embedded deformations arising from
infinitesimal changes of ambient coordinates. One inclusion is
immediate by extending a matrix on $A$ to a matrix on $A\otimes B$
and undoing it. For the other, let an infinitesimal deformation
of $X$ become a trivial embedded product after a change of
coordinates reducing to the identity. The old abstract deformation
must be trivial. To see this, take a constant section of the
projective-space factor of the deformed product, follow by the
given trivialization, then project to the constant $X$. The
result reduces to the identity and so is an isomorphism of flat
deformations. Its polarization is the constant lift up to
isomorphism since $H^1(\mathcal O_X)=0$. Completeness of the
lifted system now exhibits the old embedded deformation by an
infinitesimal basis change.

The projection of the kernel thus has image of dimension
$m^2-1-\tau$. Its kernel at zero old deformation is precisely
the infinitesimal stabilizer of $X'$ of dimension
$1+\tau+(q^2-1)$ by the product tangent bundle formula and the
Euler sequence for projective space. Adding proves the relative
dimension asserted, by smoothness. Subtracting this from the
dimension of the free matrix group gives the difference of the
two tangent dimensions.
\end{proof}

Let $h=d-1$ and write
\[
   v_j=\binom{q+j-1}{j},\qquad u_j=\dim R_j,\qquad
   r=u_h v_h,\qquad w_d=\dim (S/I^2)_d.
\]
Here $u_j$ and $w_d$ refer to the original surface. Put
\begin{align}
 D(q)={}&(m^2-1)(q^2-1)+r^2+mqr \notag\\
        &+w_d v_d+(m u_h-u_d)(q v_h-v_d).
                  \label{geom:dimshift}
\end{align}
This integer involves the original square and the old Hilbert
function. It requires no syzygy calculation on a matrix growing
with $q$.

\begin{proposition}[Explicit change of lift counts]\label{geom:explicit}
Use the choices in the proof of Theorem~\ref{geom:main} and
let $V$ denote any of the interior rank loci there with its
marked form $F_0$. Then
\[
                t(V,F_0)=t(\mathcal H,x)+D(q).
\]
For every finite local ring $C$ with residue $k$ or a finite
extension of $k$ when $k$ is finite, we have
\[
       \#\mathcal L_{V,F_0}(C)=
       |\mathfrak m_C|^{D(q)}\#\mathcal L_{\mathcal H,x}(C).
\]
No further residue extension is needed after the embedded surface
and its frame have been specified.
\end{proposition}
\begin{proof}
The product comparison contributes the first summand in
\eqref{geom:dimshift}. The degree-$h$ frame contributes
$r^2$ and the shear group acting through the \'etale chart
contributes $mqr$. The rank of the bundle in
Proposition~\ref{geom:normal} is, by
Proposition~\ref{geom:segsquare}, the sum of $w_d v_d$ and
the product of the dimensions of the two Koszul kernels.
The two multiplication maps are surjective, so these dimensions
are respectively $m u_h-u_d$ and $qv_h-v_d$. This accounts for
every term. For the cardinalities apply the smooth-coordinate
argument of Lemma~\ref{geom:counts} along these maps at the
indicated $k$-points. At the product step it gives
\[
 \#\mathcal L_{\mathcal H,x}(C)\,|\mathfrak m_C|^{m^2q^2}
  =\#\mathcal L_{\mathcal H',x'}(C)\,
       |\mathfrak m_C|^{m^2+q^2-1}.
\]
The other steps are direct multiplications, giving the formula.
\end{proof}

Thus in this family there are $N=mq+r$ variables in the form,
and the tangent dimension divided by $N^2$ tends to one as $q$
increases. Indeed $r$ grows like $q^{d-1}$ and all terms in
\eqref{geom:dimshift} besides $r^2$ are $O(q^d)$, with
$d<2(d-1)$. The ambient dimension grows like $N^d/d!$.
Even at this scale of tangent dimension the normalized lifting
problem retains the entire prescribed source. The comparison
controls both the size of the matrix rank and the size of the
first-order deformation space.

\paragraph{The smallest surface model.}
Take the entire plane in its linear embedding, so $m=3$ and
$I=0$. This smooth example requires no high embedding and
$d=4$ already satisfies the square and presentation conditions.
Here $u_2=6$, $u_3=10$, $u_4=w_4=15$, and the original embedded
Hilbert scheme is a point over the base near this subscheme.
Indeed a flat closed family equal to the full ambient plane
on the fiber has zero ideal locally by flatness of the quotient,
Nakayama and properness. The construction yields
\[
         N=3q+10\binom{q+2}{3},
         \qquad b_2=12\binom{q+1}{2}.
\]
The case $q=1$ has Hilbert vector $(1,13,12,13,1)$ familiar
from Stanley's example \cite{geomStan}. To write the point,
take one new letter $y_M$ for each cubic monomial $M$ on the
three original letters. The quartic functional has value one
on $M y_M$ and zero on every other monomial. The rank locus
is smooth there of relative dimension
$10^2+3\cdot10+15=145$. Indeed the three terms count the
frame, shear and pure quartic, and the embedded plane has
no additional parameters. This calculation works also in
characteristic two with the specified functional convention.
For $q=2$ the middle rank is $36$ in $46$ variables and
\eqref{geom:dimshift} gives
\[
             D(2)=24+1600+240+75+45=1984 .
\]
Thus the same formula that transfers singularities on more
general surfaces recovers smooth neighborhoods with explicit
lift counts in low degree.

\subsection{Finding the finite diagrams}
\label{geom:find}

The diagrams in Theorem~\ref{geom:detect} were obtained by
a geometric existence proof, with unspecified pluricanonical
powers and cohomological thresholds. There is nevertheless a
uniform algorithm to output suitable diagrams. The useful
observation is that \emph{joint surjectivity} can be certified
without enumerating residue fields one at a time. We give
details because this addresses the order of quantifiers in the
comparison. Searching for a separate rank condition for each
failed comparison would not implement the transformation.

\begin{theorem}[Effective local representation]\label{geom:effective}
From the integer polynomials defining $I,J$ one can compute
finite diagrams as in Theorem~\ref{geom:detect}. Given in addition
a rational number $\eta>0$ and positive lower bounds on the degree
and the number of variables, the algorithm can require every
rank target in the diagrams to have even degree $d$ and number
of variables $N$ exceeding those bounds, with middle rank $b$
satisfying
\[
                b\le N^{\,d/(2d-2)+\eta}.
\]
The targets can be taken on the concise, exact-rank opens. The
algorithm uses no decision about the inclusion $J\subset I$.
\end{theorem}

\begin{proof}
Use the proof of Theorem~\ref{geom:detect} with the extra
numerical requirements. For each pair of source points take a
sufficiently large common even $d$. With this fixed, take the
numbers of variables large enough in Theorem~\ref{geom:main}
to absorb both constants into $N^\eta$. Choose principal affine
opens given by the two pivot conditions on each target. Shrinking
the smooth charts accordingly still gives the required open
cover by images. The numerical requirements are decidable
integer inequalities by clearing denominators in the exponents.

We explain how to enumerate smooth diagrams between given affine
bases. For an affine base with ring $A$, list algebras
\[
       \big(A[y_1,\ldots,y_e]/(f_1,\ldots,f_c)\big)_g,\qquad
              c\le e ,
\]
where $g$ is a multiple of a $c$-rowed Jacobian minor in the
$y$ variables. The empty minor is allowed. The Jacobian criterion
makes these smooth and the local standard smooth presentation
theorem supplies such charts around every point of a smooth
map \cite{geomStacks}. A further principal open has the same
form by multiplying $g$ by a numerator. For a smooth diagram
with two arrows out of one scheme there is a neighborhood of
the chosen point admitting both presentations. In fact take
principal opens in the first and then the second affine
neighborhood, each containing the point, the first contained in
their intersection and the second contained in the first open.
The second open is principal also in the first open by restriction
of its defining function. Hence it is principal in the original
first affine neighborhood after clearing a denominator.

List a presentation on each side and an isomorphism between
them over $\mathbb Z$. Such isomorphisms can be enumerated
by listing pairs of polynomial substitutions, treating inverses
of inverted elements as extra generators with defining relations.
To certify well-definedness and the two inverse identities one
need only present the required differences as polynomial
combinations of the finitely many relations. Enumerate these
certificates together with the substitutions. Fiber products
and pullbacks to zero sections are then given explicitly by
polynomial equations.

It remains to recognize a finite cover by the images of the
$T_\alpha$. A point of $U$ belongs to one such image exactly
when the fiber admits a point over an algebraic closure of the
residue field. Indeed a nonempty finite type fiber has a closed
point with finite residue extension. To compute the image,
eliminate the fiber variables one at a time from finite Boolean
combinations of polynomial equations, working over algebraically
closed fields of unspecified characteristic. For clarity, put the
current condition in disjunctive form and combine all inequations
in a clause by multiplication. For the variable $y$ being
eliminated the clause has equations $f_i(y)=0$ and a single
inequation $g(y)\ne0$. Branch on the coefficients that determine
the actual degrees, allowing zero polynomials. If all equations
vanish identically, it suffices that $g$ be a nonzero polynomial
since the field is infinite. Otherwise find the monic greatest
common divisor $h$ of the nonzero equations by Euclidean division.
Branch on the vanishing of coefficients of successive remainders,
clearing denominators known to be nonzero on the branch.
This terminates in finitely many branches by decrease of degree.
There is a solution if and only if
\[
                   \deg h>0,\qquad h\nmid g^{\deg h}.
\]
Indeed the power takes account of all possible root multiplicities
when every root of $h$ is also a root of $g$. Division by the
monic polynomial tests this condition by its remainder.
All these operations give finite Boolean combinations of
integer polynomial conditions on the remaining variables.

At the end take the complement in $U$ of the union of the
images. Each resulting clause is a system of equations with
one inequation. Adjoin an inverse for the inequation. The
clause is empty over all fields exactly when the resulting
integer polynomial ideal contains one, since a nonzero quotient
has a maximal ideal. This can again be certified by polynomial
combinations. Enumerate all the diagrams, numerical data and
certificates together. The finite cover already proved to exist
has finite presentations and certificates of this form, so a
successful list will be found.
\end{proof}

This is a termination argument with no useful size bound. It
produces finite smooth diagrams and a comparison involving all
finite local tests, as opposed to a bound on the cardinality of
a distinguishing ring. It does give two different finite kinds
of evidence in the two cases. For true inclusion one can present
polynomial combination identities. For false inclusion, after
constructing the diagrams one can enumerate the indices, finite
fields, marked points in the explicit $T_\alpha$ and finite
local rings with the given residue field. Strict inequality
of the two displayed counts is decidable on each such datum by
finite enumeration and elementary linear algebra for the tangent
dimensions. Theorem~\ref{geom:detect} ensures success in that
case. The affine charts with both smooth maps specify why such
a comparison of numbers addresses the original inclusion.

\clearpage

\section{From an infinite witness to one embedded sphere}\label{root:top}

What exactly should a geometric encoding remember? A decision reduction can send all true inputs to one yes instance. Even a reduction preserving the number of solutions need not preserve their degrees of unsolvability. We will retain the entire coordinate space of witnesses, including its topology. We start with a device for forcing uniqueness, then build the geometry that will read it.

Write $\mathcal N=\mathbb Z^{\mathbb N}$ with the product of the discrete topologies. A fixed computable bijection between $\mathbb N$ and $\mathbb Z$ identifies this with Baire space whenever natural numbers are more convenient. Write $C_e$ for the complement of the union of all cylinders listed by program $e$. Cylinders are specified by finite prefixes. This convention includes the empty space. A prefix of length zero forbids every stream. In a uniform family the index is part of the input. A computable map on a subspace computes each requested output coordinate after finitely many input queries for each point of its domain. There is no global bound on the number of queries.

For an oriented embedded sphere $A\cong S^2$ in a space $U$, write $\mathcal R(U,A)$ for the space of continuous retractions with the compact-open topology. Use the quotient topology on its set of path components. A spherical class is the pullback of the positive generator of $H^2(S^2;\mathbb Z)$ by a continuous map. We give cohomology classes the topology of their integer evaluations on a specified countable homology basis. All homology and cohomology in this part are integral.

\begin{theorem}[Realization of the space of witnesses]\label{root:witness}
There is one simply connected, one-ended smooth open five-manifold $U$ with $H_3(U)=\mathbb Q$, a computably indexed free basis of $H_2(U)$ of countably infinite rank and embedded spheres $A_e$ in one compact stage, in primitive classes $P+eR$, with the following properties.
\begin{enumerate}
\item The spherical classes evaluating to one on $A_e$ are computably homeomorphic to $C_e$, uniformly in $e$, by a fixed coordinate projection.
\item This projection on actual retractions has a continuous section. Its fibres are precisely the path components. In particular $\pi_0\mathcal R(U,A_e)\cong C_e$ as topological spaces.
\item There is a zigzag of weak equivalences over $C_e$ with
\[
                         C_e\times\prod_{i\ge0}\Omega^2 S^3 ,
\]
restricting to weak equivalences on each fibre.
\item Every compact subset of $U$ containing $A_e$ admits a retraction onto $A_e$.
\end{enumerate}
\end{theorem}

The effective data used below consist of finite homotopy models for an exhaustion, the maps on them, and the degree coordinates. We claim continuity of the section to actual maps. We do not require a computable choice of smooth embeddings, cellular fillings or actual maps in a metric presentation of the manifold.

The square obstruction to a sphere map is classical. The use of Whitehead products to encode Diophantine equations in extension problems goes back in particular to \v Cadek, Kr\v c\'al, Matou\v sek, Vok\v r\'inek and Wagner \cite{rootCadek}. For the distinction between finite and infinite sources and the five-dimensional question see \cite[Theorems 29.1, 29.3 and Question 30.5]{rootSix}. Phantom maps and the failure of finite restrictions to detect global homotopy data have a separate history \cite{rootPhantom,rootMilnor}. Our interest here is in making a single source support a uniform system of measurements with no extraneous witness coordinates. The proof will also explain why replacing a countable system by a single sufficiently large finite subsystem would change the answer.

\subsection{A unique certificate of inequality}

The elementary issue is how to exclude a forbidden prefix without introducing many components above each allowed stream. A representation of an integer as a sum of squares can show nonnegativity, but the representations themselves would be visible witnesses. We instead use deterministic division.

\begin{lemma}\label{root:inequality}
There is a computable countable list of integral equations of degree at most two with distinguished coordinate $x$ such that its remaining coordinates have exactly one solution if $x\ne0$, and none otherwise. That solution is computable on its domain.
\end{lemma}
\begin{proof}
Start with $x_0=x$, $a_0=1$. Use
\[
\begin{split}
 x_j&=2x_{j+1}+r_j,\qquad r_j^2=r_j,\\
 a_{j+1}&=a_j(1-r_j),\qquad y_j=a_{j+1}(1+4y_{j+1}).
\end{split}
\]
The divisions are unique also for negative integers. If $x\ne0$ the first nonzero remainder occurs at $k=v_2(x)$. From $j=k$ onward $a_{j+1}=0$, forcing $y_j=0$. The earlier values are forced backwards. If $x=0$, every remainder is zero, and hence
\[
             y_0=1+4+\cdots+4^{n-1}+4^n y_n
\]
for all $n$. Then $3y_0+1$ is divisible by every $4^n$, which would give $3y_0=-1$. This is impossible.
\end{proof}

The infinite tail is part of the construction. In particular this lemma concerns a different representation problem from finite Diophantine representations with unique witnesses. Compare the finite single-fold problem treated in \cite{rootSingle}. No finite single-fold theorem is needed here.

\begin{lemma}[Affine addressing]\label{root:address}
One computable list of homogeneous integral quadratic equations in countably many variables has a pair of coordinates $h,s$ such that on the slice
\[
                         (1+3e)h-3s=1
\]
the integral solutions project computably homeomorphically onto $C_e$. The projection reads the same stream coordinates on every slice.
\end{lemma}
\begin{proof}
Impose $hl=s^2$. The slice gives $\gcd(h,s)=1$, so $h$ divides $s^2$ and must be $\pm1$. The congruence modulo three forces $h=1$, and then $s=e$ and $l=e^2$. Take stream coordinates $v_0,v_1,\ldots$. Dovetail all forbidden-prefix enumerations with a slot for each finite simulation event. If program $i$ forbids $(b_0,\ldots,b_{t-1})$, introduce a fresh $x$ with
\[
                    hx=(s-ih)^2+\sum_{j<t}(v_j-b_jh)^2.
\]
Use $x=h$ in an unused slot. Give every slot its own copy of Lemma~\ref{root:inequality}. Homogenize all lower terms with $h$ to total degree two. In particular $a_0=h$ and $x_0=x$ can be substitutions rather than extra variables. On the slice the slot is impossible exactly when $i=e$ and the stream starts with the forbidden prefix. Otherwise all additional coordinates are forced. Computing a specified coordinate on the solution domain requires only a fixed finite simulation, finitely many coordinates of the stream and the terminating division procedure. This proves continuity and effective recovery in both directions.
\end{proof}

For example, if $C_e$ is a singleton containing a noncomputable stream, the solution is unique on this slice and still noncomputable. A singleton of this kind is possible in the noncompact space $\mathcal N$. Later we will use first enumeration times to give explicit examples. This point is easy to miss if one works exclusively with finitely branching trees.

\subsection{A five-dimensional inclusion realizing an attaching map}

For a finite set $J$ let $N(J)$ be a compact oriented five-manifold with boundary, the boundary connected sum of copies of $S^2\times D^3$ indexed by $J$ and one copy of $S^3\times D^2$. It has the homotopy type of the wedge of the core spheres. Denote their classes by $a_i$ and $b$. Paths to basepoints introduce no ambiguity since the manifolds are simply connected. For a quadratic form $P(x)=\sum_{i\le k}c_{ik}x_i x_k$ put
\[
                      W(P)=\sum_{i\le k}c_{ik}[a_i,a_k].
\]
The bracket is the Whitehead product, with orientation chosen by the attaching map of the top cell of $S^2\times S^2$. Naturality and bilinearity imply that degrees $x_i$ into $S^2$ send $W(P)$ to $2P(x)$ times a Hopf generator. To see the factor two, fold the wedge onto one sphere and square the sum of the two degree-two generators of the product. This gives twice the product orientation class. The Hopf invariant identifies $\pi_3(S^2)$ with $\mathbb Z$ in this dimension \cite{rootHatcher,rootWhitehead}.

\begin{lemma}[Geometric inclusion]\label{root:inclusion}
If $J\subseteq J'$ are finite, $d>0$ is integral and $P$ uses the indices of $J'$, there is a smooth embedding
\[
                         N(J)\hookrightarrow\operatorname{int}N(J')
\]
taking $a_i$ to $a_i$ and $b$ to $d b+W(P)$.
\end{lemma}
\begin{proof}
Reserve disjoint parallel copies of the target two-sphere cores for the old $a_i$. Use other parallel copies for each occurrence of a Whitehead product, taking two distinct copies even for a square, and take $d$ disjoint parallels of the three-dimensional core. We explain why an occurrence of $[a_i,a_k]$ can be represented by an embedded three-sphere disjoint from the reserved cores.

In a separate coordinate ball introduce two small two-spheres meeting at one point. They can be taken in $\mathbb R^2\times0\times\mathbb R$ and $0\times\mathbb R^2\times\mathbb R$, tangent at the origin to the central hyperplane and on opposite sides of it. Flatten near the origin so that the two disks there are complementary coordinate disks in the hyperplane. Each small sphere is nullhomotopic in the ball. Join it by an embedded connected sum to the specified parallel core. The finitely many arcs can have disjoint interiors avoiding all the cores and spheres, by general position in dimension five. Thin tubes preserve these disjointness conditions.

The resulting two-spheres have trivial oriented normal bundles. Indeed $w_2$ of the ambient tangent bundle vanishes on the basis two-spheres, by the product models and the even Euler number of $TS^2$. Hence it vanishes on every sphere. The Whitney formula gives $w_2=0$ for each oriented rank-three normal bundle, the full obstruction on $S^2$ by clutching. Choose framings extending the local coordinate framings on a smaller disk. One can adjust a given framing there since the disk is contractible and the oriented structure group is connected.

Choose tubular charts agreeing with the coordinate models on still smaller disks, using a metric Euclidean there. Thicken each of the two spheres in the first two normal directions, using the other sphere's tangent plane in the coordinate chart. Keep the fifth direction normal to the thickening there. After shrinking, the only overlap of the thickenings is the common product chart where the base and fibre disks exchange roles. Rounding corners gives the plumbing
\[
                   (S^2\times D^2)\cup(D^2\times S^2)
                                  \ \subset\ S^2\times S^2 ,
\]
a product with an open four-ball removed. It retracts to the two core spheres meeting at one point. Its boundary is an embedded three-sphere representing the top-cell attaching map in that wedge. This is the required product, with sign chosen by orientation. The construction can be made in disjoint neighborhoods for all occurrences.

Take an embedded connected sum of these boundary spheres and the $d$ parallel three-spheres. Again one-dimensional arcs miss all other cores and each other. Collapsing the tubes to paths verifies the sum in $\pi_3$. An oriented normal plane bundle on $S^3$ is trivial since $H^2(S^3)=0$. Take disjoint tubular neighborhoods of this three-sphere and the reserved two-spheres, joining the neighborhoods by one-handles along a tree. This is the required copy of the boundary sum with its prescribed core maps.
\end{proof}

\subsection{Collecting countably many tests in a single end}

\begin{proposition}\label{root:real}
Given a computable sequence of homogeneous integral quadratic forms $Q_i$ on countably many coordinates, each of finite support, the first two homology specifications of Theorem~\ref{root:witness} in degrees two and three can be realized so that the spherical classes are precisely the simultaneous integral zeros. There is a continuous choice of representing maps on this zero set. A prescribed finite group of coordinates can be present from the first stage.
\end{proposition}
\begin{proof}
Choose a computable list of primes $d_j$ in which each prime occurs infinitely often. Put $L_0=1$, $L_{j+1}=d_jL_j$. We first construct formal finite integral combinations $B_j$ of symbols $E_i$ in a free abelian group. Assign distinct primes $q_i$ effectively to the symbols, leaving one prime unused, say 2. Set $T_{q_i}=E_i$, $T_2=0$, using all odd primes in order. Arrange
\[
                  S_j=\sum_{k<j}L_k B_k\equiv T_p
                             \pmod {p^{v_p(L_j)}}
\]
for every prime $p$. At step $j$, only $p=d_j$ acquires an extra digit. For $a=v_p(L_j)$ solve
\[
                 (L_j/p^a)B_j\equiv (T_p-S_j)/p^a\pmod p
\]
coefficient by coefficient on the finite support. The left coefficient is a unit and the right side is integral. Use zero coefficients elsewhere. Substitute $Q_i$ for $E_i$ to get $P_j$ from $B_j$.

Take increasing finite sets $J_j$ exhausting the coordinates and containing the prescribed initial ones, with $J_{j+1}$ large enough for $P_j$. Use Lemma~\ref{root:inclusion} at successive stages with $d=d_j$, $P=P_j$. The nested union of the interiors is a smooth open manifold $U$. It is Hausdorff since pairs of points occur in one open stage, and second countable by the countable union of stage bases. Each compact set lies in some stage. The complement of each closed stage is connected. Indeed in a larger connected stage each exterior component must meet the outer side of a collar of the smaller stage's connected boundary, by taking paths to the smaller stage. This proves the assertion about ends. Simple connectivity follows already on the stages.

The homology in degree two is free on the stable indices. In degree three it is the direct limit of the degree $d_j$ maps on $\mathbb Z$, identified with $\mathbb Q$ by $b_j\mapsto 1/L_j$. There is no other reduced homology. For a useful CW model $K$ start with the wedge of the stable two-spheres and all the three-spheres $b_j$ and add one four-cell for each relation
\[
                          d_j b_{j+1}-b_j+W(P_j).
\]
Map the wedge to the indicated cores in $U$. Lemma~\ref{root:inclusion} gives fillings of the relations. The cellular boundary is injective in dimension four by looking at the least index of a nonzero coefficient. The resulting map induces the computed homology isomorphisms and is a homotopy equivalence by the simply connected Whitehead theorem, since a smooth manifold has CW type.

By universal coefficients every sequence $x$ gives a cohomology class. To realize it by a map to $S^2$, one must and need only choose Hopf indices $y_j$ on the three-spheres such that
\begin{equation}\label{root:hopf}
                        y_j-d_j y_{j+1}=2P_j(x).
\end{equation}
There are no higher attaching maps. Multiplying by $L_j$ and summing to $j<n$ gives a congruence for $y_0$ modulo $L_n$. In the $p$-adic integers this forces $y_0=0$ for $p=2$ and $y_0=2Q_i(x)$ for $p=q_i$. An integer embeds injectively at every prime. Thus all the $Q_i(x)$ vanish. Conversely, at a simultaneous zero each $P_j(x)$ vanishes individually, since we did the calculation with formal symbols. We can use $y_j=0$ throughout.

Choose one based map of each degree on a two-sphere and constant maps on the three-spheres. Use fixed finite attaching representatives. For each four-cell and each realized finite tuple on its support choose one extension. On any finite subcomplex the resulting map is locally constant in the parameter $x$. Every compact subset of $K$ lies in such a subcomplex, which proves continuity into the compact-open space. Precomposition with a fixed homotopy inverse $U\to K$ finishes the construction.
\end{proof}

\begin{remark}
There are two distinct roles for integrality in this argument. Reducing~\eqref{root:hopf} to any fixed finite coefficient group makes the recursion solvable for arbitrary right sides. Even with integer coefficients a finite initial segment can always be solved backwards. It is the requirement of a single integer having \emph{all} the prescribed residues that tests the equations. In particular the factor two from the Whitehead square does no harm.
\end{remark}

Apply Proposition~\ref{root:real} to Lemma~\ref{root:address}. Take $P=a_h-3a_s$ and $R=3a_h$. Use the marked classes $(1+3e)a_h-3a_s$ at the initial stage. They are primitive. Integer sums of two-sphere cores have smooth embedded representatives by general position ($2+2<5$), or by tubing parallel copies. No disjointness between different marks is required. On any stage a primitive mark admits an integral functional taking value one there. The wedge model realizes that functional by a sphere map. Its degree-one restriction to the mark is homotopic to the identity after an oriented identification. A tubular neighborhood gives the homotopy extension property, hence a retraction. Restricting to any smaller compact set containing the mark proves part 4 of Theorem~\ref{root:witness}.

For the continuous section, apply the same extension procedure simultaneously to the maps provided by the proposition. Their restrictions to $A_e$ are locally constant in the parameter since its image in $K$ is compact. Choose one homotopy for each restriction. Use one fixed retraction
\[
                  U\times I\longrightarrow U\times\{0\}\cup A_e\times I
\]
to extend all these homotopies. Joint continuity follows from the compact-open exponential law for the locally compact $U$. Degree evaluation on any compact representative is continuous because sufficiently close sphere maps are homotopic. This gives the promised section and projection. We still have to identify the fibres.

\subsection{Why the mapping spaces have the same higher homotopy groups}

Fix $A=A_e$. Let $V=U/A$ and let $G$ be the group of maps $U\to S^3$ equal to $1$ on $A$, using quaternion multiplication. Equivalently these are based maps out of $V$. The quotient by the compact closed subspace is closed with compact fibres and hence proper here, so the compact-open topologies agree. Restrict to a complementary list of based two-spheres for the marked basis vector, using paths to a point of $A$.
\begin{lemma}\label{root:groupweak}
Restriction induces a weak homotopy equivalence
\[
                          G\longrightarrow\prod_{i\ge0}\Omega^2 S^3 .
\]
In particular $G$ is path connected.
\end{lemma}
\begin{proof}
The homotopy cofiber of the mark in $K$ models $V$. Hurewicz determines the map of the mark from its homology class, and a unimodular change of basis on a finite part of the wedge takes it to the first generator. Thus we can delete that sphere and project the attaching maps to the remaining wedge. After $k\ge1$ suspensions all Whitehead products are zero. The result splits as the complementary $(k+2)$-spheres wedged with the cofiber of the linear map of wedges of $(k+3)$-spheres given by the $d_j b_{j+1}-b_j$. Homotoping attaching maps to achieve this splitting preserves the complementary inclusions up to homotopy.

For an abelian group $D$ define
\[
             \delta_D:\prod_j D\to\prod_j D,\qquad
                         u\longmapsto(u_j-d_j u_{j+1})_j.
\]
For finite $D$ this is invertible. A right side $v$ gives
$u_j=\sum_{i\ge j}(L_i/L_j)v_i$, an effectively finite sum for fixed $j$ since the products eventually contain the exponent of $D$. Iterating the homogeneous relation proves injectivity. For $D=\mathbb Z$ the kernel is zero by divisibility.

Apply based maps into $S^3$ to the cofiber sequence. The cofiber contributes zero if the operator on $\pi_{k+3}(S^3)$ is injective and the operator on $\pi_{k+4}(S^3)$ is surjective. These operators are $-\delta$ on products, since maps from a wedge give products. Both conditions follow for $k\ge1$ from Serre's finiteness theorem for odd spheres \cite{rootSerre}. This computes $\pi_kG$ by adjunction. For $k=0$ use the unsuspended sequence. The two-spheres have only the trivial class into $S^3$, so injectivity follows from the zero kernel for $\mathbb Z$. On suspending once, the suspended three-spheres alone give surjectivity by the finite group $\pi_4(S^3)$. This proves the assertion on components.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{root:witness}]
Identify $S^2$ with the unit imaginary quaternions. Compare the rotation construction in \cite{rootAS}. For two maps $f,f'$ agreeing on $A$, consider choices of $g$ with $gfg^{-1}=f'$ pointwise. Over $(a,b)\in S^2\times S^2$ the conjugating elements form a principal circle bundle, the action given by right multiplication by $\cos\theta+a\sin\theta$. Local rotations give local sections. Its Chern class is, up to sign, the difference of the two generators. Indeed on one factor it is the Hopf bundle and on the diagonal it has the identity section.

If the degrees coincide, the pullback has zero Chern class and even the obstruction relative to $g|_A=1$ vanishes, since $H^1(A)=0$ makes $H^2(U,A)\to H^2(U)$ injective. Principal circle bundles with prescribed section on a subcomplex have this single obstruction, by $BS^1=K(\mathbb Z,2)$ and cofibration. Thus $G$ acts transitively on each fibre. Lemma~\ref{root:groupweak} shows these fibres are path connected. Paths cannot change degree. Since the projection has a continuous section it is a quotient map, giving the topology in part 2.

For each fixed $f$ the orbit map from $G$ to its fibre is a weak equivalence. Indeed a family over a disk $D^k$ with a given lift on its boundary has only the relative obstruction in
\[
 H^2(D^k\times U,\ \partial D^k\times U\cup D^k\times A)
                          \cong H^{2-k}(U,A).
\]
For $k>0$ this vanishes by connectedness and simple connectivity. For $k=0$ we just proved vanishing of the actual obstruction. The disk lifting property implies the asserted isomorphisms, by lifting representatives and nullhomotopies. With $\sigma$ the section, the two maps out of $C_e\times G$ are conjugation of $\sigma(x)$ by $g$ and the product with restriction in Lemma~\ref{root:groupweak}. These maps are continuous and weak equivalences on every fibre. They are weak equivalences globally because connected spheres and paths project constantly to $C_e$ and the component maps are bijective.
\end{proof}

\section{Exact comparison of resources on one manifold}\label{root:order}

Consider a list of possible operations indexed by the natural numbers. Program $s$ enumerates an enabled set $E_s$. Two programs may describe the same capabilities in completely different ways. We want to read inclusion from the computational power of a geometric problem. A first attempt would make the $i$th prime degree attainable just when operation $i$ is enabled. That represents the set accurately, but fails to reflect its order. Distinct finite sets, for instance, would all give decidable tests. We will distinguish even these by an oracle comparison, permitting the comparing machine arbitrary adaptive queries.

Use $\le_m$ for computable many-one reducibility, $\le_T$ for Turing reducibility, and $\equiv_T$ for mutual Turing reducibility. An integer sequence is used as a function oracle, equivalently as its graph for Turing reducibility. Degree will refer both to the integer degree of a sphere map and, with the qualifier Turing, to an equivalence class of oracles.

\begin{theorem}[Two measurements of the same order]\label{root:orderthm}
The manifold in Theorem~\ref{root:witness} can be chosen with two further affine families of primitive two-sphere marks
\[
                   M_s=P_1+sR_1,\qquad N_s=P_2+sR_2
\]
in the same compact stage. Write $D_s$ for the degrees on $M_s$ attained by continuous maps $U\to S^2$. Write $b_s$ for the unique spherical cohomology class with value one on $N_s$, in basis coordinates.
\begin{enumerate}
\item The $D_s$ are uniformly computably enumerable. Each has density one in $\mathbb Z$, misses $\pm1$, and meets every residue class at every modulus. On $N_s$ every integer is attainable.
\item Uniformly, $D_s\equiv_T b_s$. For every $s,t$ one has
\[
\begin{split}
             E_s\subseteq E_t
               &\ \Longleftrightarrow\ D_s\le_m D_t\\
               &\ \Longleftrightarrow\ D_s\le_T D_t
                  \ \Longleftrightarrow\ b_s\le_T b_t .
\end{split}
\]
One partial computable map of $(s,t,n)$ translates degree queries and is total on all triples satisfying the inclusion promise.
\item Every compact subset containing the relevant sphere allows every degree. All the assertions of Theorem~\ref{root:witness} continue to hold on its original family.
\end{enumerate}
\end{theorem}

In particular, the second problem has a constant affirmative decision answer. Its output can still have any of the incomparable powers constructed below. Uniqueness refers to the cohomology class. The mapping space calculation above explains why there should be many actual representatives.

\subsection{Exactly which finite projections can occur?}

Call a subset of $\mathbb Z^d$ effectively analytic if its members are precisely those tuples admitting an infinite witness avoiding an enumerable set of forbidden prefixes, with the tuple included in the test. This is the usual lightface $\Sigma^1_1$ normal form \cite{rootMosch}. The next result is useful in its own right.

\begin{proposition}[Simultaneous degrees]\label{root:spectra}
A single $U$ as above has, for each finite $d\ge1$, distinguished blocks of $d$ basis spheres on which the simultaneous degree sets are precisely the nonempty effectively analytic sets closed under multiplication by every integer. A block can be selected effectively from a describing index with this promise. The blocks may be added to the requirements of Theorem~\ref{root:orderthm}.
\end{proposition}
\begin{proof}
For any manifold built by Proposition~\ref{root:real}, a tuple is attainable exactly when the remaining coordinates solve the list of quadratic equations. A violation has finite evidence. Constant maps and postcomposition by sphere maps of arbitrary degree give the two closure properties.

Conversely enumerate all forbidden-prefix programs in every arity. For a single program introduce the input coordinates, the stream coordinates and an anchor $h$. For every one of the input and stream variables $z$ use the chain
\[
                      z_0=z,\qquad h z_{j+1}=z_j^2 .
\]
If $h=0$ the whole chain is zero. Otherwise $z_j=h(z/h)^{2^j}$. A prime dividing the reduced denominator of $z/h$ would make the valuation negative eventually. Thus every ratio is integral. Conversely all integer ratios are possible for any nonzero $h$.

A forbidden finite tuple $a$ specifies a finite list of these variables, say $z_i$. Introduce a variable $x$ with $hx=\sum_i(z_i-ha_i)^2$ and a copy of Lemma~\ref{root:inequality}, homogenized by $h$. Require the same divisibility chain for $x$ and for each auxiliary of that lemma, without adding further tests to the new chains. On dividing all coordinates by $h\ne0$ the test on integer ratios is exact. Conversely integral witnesses scale by $h$ and all chains then extend. Use finite simulation slots as before so that all indices are effective. At $h=0$ the input projection is zero and the origin is always allowed. Thus the projected set is exactly zero together with every integral multiple of every accepted input.

Use separate blocks for all programs, adding the equations $uv=0$ between any two coordinates in different blocks. This is a computable list. Over $\mathbb Z$ it allows at most one block to be nonzero and every single-block solution extends by zeros. This also works with each additional system for the earlier theorems treated as its own block. A value-one equation on a mark forces its block active, so the other blocks give no extra choices there. Apply Proposition~\ref{root:real}. Every finite block is present from some stage onward. On compact subsets containing its spheres one may prescribe any simultaneous degrees by extending a functional on those basis elements at a sufficiently large stage.
\end{proof}

For $d=1$ this already realizes a complete analytic membership problem. Put into a generating list just the primes indexed by recursive trees having an infinite branch, and close under integer multiples and zero. Testing the corresponding prime retrieves exactly the tree predicate. This example also distinguishes an index for a finite tuple of tests from a finite bound on the work needed to implement even one of them.

\subsection{An independent contribution for every capability}

Here are the details of the computability argument, in order to distinguish the contribution of the enumeration from the contribution it selects. This is the classical finite-injury method of Friedberg and Muchnik \cite{rootFried,rootSoare}.

\begin{lemma}\label{root:ind}
There are uniformly enumerable $W_i\subseteq\mathbb N$ with
\[
                          W_i\not\le_T \bigoplus_{j\ne i} W_j
\]
for each $i$. Use fixed computable tagged addresses and an empty column at the omitted index.
\end{lemma}
\begin{proof}
Order all pairs $(i,e)$ in a computable sequence. The requirement at $(i,e)$ is that oracle machine $e$ fail to compute $W_i$ from the displayed join. At stage $s$ visit the first $s$ requirements in order. A requirement without a witness takes a globally fresh $x$ whose address in column $i$ is larger than all restraints of higher priority. Abandoned witnesses are never reused.

A waiting requirement simulates its machine on $x$ for $s$ steps with the current other columns. If the computation halts with zero, put $x$ into $W_i$. For any other halting output keep $x$ out forever. In either case restrain all lower requirements from changing any address through the maximum queried address, declare the requirement satisfied, and cancel the states and restraints of every lower priority requirement. Changes to column $i$ cannot affect this machine's test. Our enumeration respects all higher restraints, since a new higher action would have canceled the witness.

After the last higher action the requirement can act at most once. A true convergent computation while it waits would eventually be detected because each of the finitely many queried bits stabilizes. If it acts, the computation is preserved and disagrees with the characteristic function. Induction proves finite injury and success for every requirement.
\end{proof}

Let $j=\langle i,n,h\rangle$ be a computable bijective coding and put
\begin{equation}\label{root:entry}
 j\in L_s^*\quad\Longleftrightarrow\quad
 \begin{cases}
 i\text{ first enters } E_s\text{ at stage }h,\\
 n\in W_i .
 \end{cases}
\end{equation}
The star distinguishes the language from the earlier partial products. The stage field is important. If we had used $\langle i,n\rangle$ instead, a test for an enabled column with a known positive entry could disclose the enabling set itself. With the stage field, validity of the tag is decidable.

\begin{proof}[Proof of Theorem~\ref{root:orderthm}]
If $i\in E_s$, fix its first stage. Then $W_i\le_m L_s^*$ by this tag. If $i\notin E_t$, then $L_t^*$ is computable using all columns except $i$, by testing validity first. Thus $L_s^*\le_T L_t^*$ forces inclusion by Lemma~\ref{root:ind}. Under inclusion a valid tag for $s$ can instead be translated by searching for the first stage for $t$, keeping $i,n$ unchanged.

Let $p_j$ be the $j$th prime, starting at two. Define $C$ to contain zero and all signed composites of absolute value at least four. Use the following two-coordinate projection in Proposition~\ref{root:spectra}:
\[
             (C\times\{0\})\ \cup\
             \bigcup_{\substack{i\ge0\\j\in L_i^*}}
                        \mathbb Z\, p_j(1-3i,3).
\]
This enumerable set is closed under integral multiples. Take its two basis marks as $P_1,R_1$. The second part gives values $kp_j(1+3(s-i))$. An absolute prime requires $k=\pm1$ and $1+3(s-i)=\pm1$, which by reduction modulo three forces $i=s$. Consequently
\begin{equation}\label{root:prime}
                   D_s=C\cup\{\pm p_j:j\in L_s^*\}.
\end{equation}
Here $D_s\equiv_T L_s^*$ uniformly. Every residue modulo $m>0$ contains a composite $a(1+m)$ with $a>1$ chosen in the residue. Primes have density zero, for example by sieving out multiples of the first $k$ primes and using divergence of the reciprocal prime sum \cite{rootHW}. Neither unit occurs.

For the many-one map, send $C$ to zero, units and invalid prime tags to one, and valid prime tags to the positive prime indexed by the translated tag. This gives a uniform partial algorithm total under inclusion. Composing these maps through intermediate stocks has the same effect as direct translation, including on the two fixed outputs zero and one.

For the other family let $v_s(j)$ equal one plus the first enumeration stage of $j$ into $L_s^*$, or zero if there is no such stage. The singleton $\{v_s\}$ is uniformly effectively closed. Exclude negative values, reject wrong positive claims by bounded simulation, and reject zero upon an actual entry. These failures enumerate cylinders. Positivity reads membership, and with membership known one can safely search for a positive entry time. Hence $v_s\equiv_T L_s^*$ uniformly. Use Lemma~\ref{root:address} with this uniform family in place of the universal family. The marks are $P_2=a_h-3a_s$ and $R_2=3a_h$, where the subscript $s$ on $a_s$ denotes the address coordinate. The unique class $b_s$ has computably recoverable auxiliaries. All degrees on this mark follow by postcomposition.

Combine the blocks as in Proposition~\ref{root:spectra}, including the original witness block. Put the finitely many coordinates needed for the three affine families into the first stage. Every mark in the families is primitive, so compact attainability follows from the wedge models. This also completes the joint realization assertion.
\end{proof}

\subsection{Consequences for classification and change of resources}

\begin{corollary}\label{root:pi2}
On these indices the three comparison problems in Theorem~\ref{root:orderthm} are $\Pi^0_2$-complete under computable many-one reductions. Every computably enumerable preorder, after identifying mutually comparable elements in both directions, embeds into the resulting order of degrees.
\end{corollary}
\begin{proof}
Inclusion says that every entry by a given stage in one enumeration has a stage of entry in the other. Conversely a predicate $\forall n\,\exists h\,R(x,n,h)$ for recursive $R$ tests inclusion of the full set in the set enumerating $n$ upon such a witness. For a preorder send $x$ to a program enumerating its principal lower set. Reflexivity and transitivity give equivalence between comparison and inclusion.
\end{proof}

A useful refinement concerns joins. For uniformly described $E_s,E_t$, take an index $u$ for their union. Then $D_u\equiv_T D_s\oplus D_t$. Indeed each summand reduces by inclusion. Conversely after checking the stage tag for $u$ one may wait for the indicated operation in either enumeration and query the corresponding prime using that enumeration's first stage. This works also for an effective countable union with an effective list of indices and the tagged countable join. There is no assertion about arbitrary meets of Turing degrees.

\begin{corollary}[From ideal comparison to recovery]\label{root:translate}
In Theorem~\ref{eng:compare} fix a common target polynomial ring over $\mathbb Q$, a common effective set of source stocks and labels, and computable resource maps. There are effective marks of the two kinds of Theorem~\ref{root:orderthm} representing the two sides of the comparison. Its validity is equivalent both to a many-one reduction of the attainable-degree sets in the indicated direction and to a Turing reduction of the corresponding unique-class problems.
\end{corollary}
\begin{proof}
Enumerate triples $(\ell,s,f)$ of label, stock and canonically written polynomial of the common ring. The two programs respectively enumerate the triples for which
\[
                 f\in R_Y\phi(I^X_{\ell,s}),\qquad
                 f\in I^Y_{\ell,u(s)} .
\]
The finite lists of Theorem~\ref{eng:compare} and enumeration of polynomial combinations suffice. Inclusion of the first set in the second is exactly the simultaneous ideal comparison. Apply Theorem~\ref{root:orderthm}. When the ring, stock indexing and substitution are fixed to the same identity conventions, one index per library works for all comparisons.
\end{proof}

This corollary realizes a \emph{comparison order}. It does not assign the Turing degree of the original polynomial decision problem to the geometric test. For example a finite nonempty capability set is decidable but activates an undecidable column in~\eqref{root:entry}. The purpose of those columns is to reveal a missing capability even when a general oracle algorithm is allowed to combine all the others.

\section{Changing the questions on a fixed space}\label{root:select}

The difference between a degree, a list of degrees and a condition on a whole list can now be measured. We give two applications. One concerns quantification over maps. The other asks whether choices can be made as a Borel function of a challenge. In both, after an initial choice of mark we keep it fixed for every input.

\subsection{How much can equality express?}

On $\mathcal R=\mathcal R(U,A)$ let a stream mean the ordered degrees on a fixed computable sequence of basis spheres. Equality of streams is one infinitary test, with an arithmetical definition in the degree coordinates. We work first with lightface pointclasses, where a formula is a finite input. For background on their normal forms and strictness see \cite{rootMosch,rootKechris}.

\begin{theorem}\label{root:levels}
One can fix a single $A$, a scalar degree $m$ and streams $X,Y,Z$ with the following properties. For $n\ge1$ use $n$ alternating nonempty blocks of map variables ending existentially. Allow only conjunctions of
\[
                m(f)=b,\qquad S(f)=T(g)
                     \quad(S,T\in\{X,Y,Z\})
\]
with integer constants $b$. Truth is complete under computable many-one reductions for $\Sigma^1_n$ if the first block is existential, and $\Pi^1_n$ otherwise. Negating gives the dual assertion for disjunctions of negated atoms. In contrast, if only finitely many individual degrees are observed per formula, with a decidable matrix, then for any fixed prefix the truth set is arithmetical in one complete analytic oracle. It belongs to $\Delta^1_2$.
\end{theorem}
\begin{proof}
Write $J(x,y)$ for interleaving. List the effectively closed binary relations $F_b$ on $\mathcal N$ for positive $b$. Use the mark of Theorem~\ref{root:witness} corresponding, after rearranging coordinates, to
\begin{align*}
 &\{(0,x,y,J(x,y)):x,y\in\mathcal N\}\\
 &\qquad{}\cup\{(b,x,y,0): b>0,\ (x,y)\in F_b\}.
\end{align*}
This is effectively closed because tags are discrete and each failure admits finite evidence. Take the four indicated readings. The stream $X$ has full range on unrestricted moves. Quantification over maps agrees with quantification over these tuples by surjectivity, since no other data are read. The restriction to the domain is arithmetical and can be imposed by implication for universal and conjunction for existential moves. This proves membership.

For hardness recall why the last existential move suffices to leave an effectively closed matrix. Start with the desired function quantifiers and an arithmetical matrix. Put number quantifiers into prenex form and record the existential number choices in tables indexed by all preceding universal numbers. Add the tables to the last existential stream. A violation of the universal number checks requires a finite tuple and a finite computation using finitely many coordinates. These enumerate forbidden cylinders. Multiple streams within one block may be interleaved.

Use one unrestricted retraction for each move and read $X$. In the final existential block append tag-zero variables to interleave all the moves by stream equalities, followed by a variable with positive tag for the resulting closed test on the combined stream. The second argument of this test may be required to be zero in its definition. Every move stream is available and the other data on earlier moves do not change the payoff. Induction backwards over blocks gives equivalence. All the additional variables were existential in the last block.

For the last assertion, realizability of a given finite degree tuple on one move is analytic uniformly. Guess a stream in the closed set and terminating computations giving the finitely many requested outputs of the inverse in Theorem~\ref{root:witness}. Thus one complete analytic oracle decides the move domains. Quantification now ranges over finite integer lists, giving the arithmetic bound. To see the final pointclass explicitly, guess the characteristic stream of the oracle and branch witnesses for all its positive answers. Use a universal stream test to exclude any branch at a negative answer. The arithmetical condition on the guessed oracle may be either the original predicate or its negation. This expresses both in $\Sigma^1_2$.
\end{proof}

A finite formula in the first language may still compare every coordinate of two choices. This is the difference from replacing a conjunction of finitely many individual measurements by one longer such conjunction. No bound on the number of individual measurements in the input is required for the last part of the theorem.

\subsection{All challenges have answers, but who can choose them?}

Write $\mathcal B=\mathbb N^{\mathbb N}$ and use computable recoding to and from $\mathcal N$. A full uniformization of $F\subseteq\mathcal B^2$ is a total function $h$ with $(x,h(x))\in F$ for every $x$. Below we use the boldface projective classes on Polish spaces. Our retraction spaces are Polish. Indeed on a compact exhaustion with interiors covering $U$, restrictions to the compact stages identify the mapping space with a closed compatibility subspace of a countable product of Polish mapping spaces, and the identity constraint is closed. Two facts about selection are worth keeping apart. Closed values alone do not imply Borel selection. The standard Kuratowski--Ryll-Nardzewski theorem \cite{rootKRN} has a measurability hypothesis on the multifunction, involving which sections hit each open set.

\begin{theorem}[Uniformization by two equalities]\label{root:borel}
For one $A$ and two disjoint lists of degree coordinates $P,Q$ on $\mathcal R$, ask, given $r$ and $f$, for a $g$ satisfying
\[
                   P(g)=P(r),\qquad Q(g)=Q(f).
\]
Every pair admits answers. Every answer space has path-component quotient homeomorphic to Baire space and each component has weak type $\prod_{i\ge0}\Omega^2 S^3$. Nevertheless the set of $r$ for which there is a total Borel rule $f\mapsto g$ is $\boldsymbol\Sigma^1_2$-complete under Borel reductions.
\end{theorem}
\begin{proof}
We first make a total closed relation that retains the full selection problem. Code closed $F_p$ using a stream $p$: for $(x,y)$ to belong require nonzero entries at all indices of pairs of equal-length prefixes of $(x,y)$. Prefix closure of the allowed nodes can be imposed by testing their ancestors. The tree obtained depends continuously on $p$, and conversely a tree has a continuous characteristic code.

Use streams $c$ to label the nodes of the full countably branching tree. Label zero means countable union, one means complement of child zero, and larger labels name basic clopen subsets of $\mathcal B^2$ or the empty set. Start at the root and visit precisely the children called for by these instructions. A valid code has well-founded active tree and defines a Borel set $D_c$. Every Borel set occurs by closure under the two operations.

For $z=J(c,t)$ construct an effectively closed test $H(z,i,w)$ with a bit $i$ and a stream $w$. It always has a solution, and when $c$ is valid it forces
\[
                          i=1-\mathbf1_{D_c}(t,z).
\]
Indeed let $w$ encode either an infinite active branch, or truth labels of the active nodes at $(t,z)$ with root value $1-i$. In the latter case require at a true union an index of a true child, at a false union falsity of every child, and the exact complement and leaf rules. Every failure is finitely witnessed. An ill-founded code admits the branch alternative. Well-founded recursion gives the required labels and fixes their values for valid codes.

Now take $u=J(x,z)$ and permit two tagged forms of answer $a$.
\begin{enumerate}
\item Give $y$ with $(x,y)\in F_p$.
\item Give $i,w$ passing $H(z,i,w)$.
\end{enumerate}
In either case add a free stream of padding. By interleaving, this defines an effectively closed $C$ of triples $(p,u,a)$. Every section over $(p,u)$ is nonempty and homeomorphic to $\mathcal B$. Indeed before padding the set is nonempty closed in a copy of Baire space. In the product, refine by one more coordinate in each factor, discarding empty pieces. The free factor gives infinitely many children at each node, and closedness gives a point on every branch. Numbering children gives a homeomorphism, without asserting that the numbering is effective.

A Borel selector for $F_p$ always uses the first option and gives a Borel rule on $u$. Conversely let $a(x,z)$ be any Borel rule at this $p$. Choose a valid code $c$ for the set of $(x,z)$ on which the rule uses the second option with bit one. Restrict to $z=J(c,x)$. If the second option were ever used here, its bit would equal its complement. Hence the first option is used throughout this continuous substitution. Reading $y$ gives a Borel selector for $F_p$. Both directions even preserve any specified Borel bound $\boldsymbol\Sigma^0_\xi$ on inverse images of open sets, since the substitutions and relevant projections are continuous.

Apply Theorem~\ref{root:witness} to $C$. Read its first two streams as $P,Q$. Each has a continuous section. For $P$ fix a challenge and one second-option answer independent of $p$. For $Q$ take the all-ones parameter and a constant first-option witness. Use the section to maps in both cases. An answer rule on streams therefore lifts to maps, while a rule on maps can be precomposed with the section of $Q$ and followed by reading the third stream. This proves equivalence for the parameter $P(r)$. Each answer space is the inverse image of a section of $C$ and inherits the restricted continuous section and whole component fibres.

Finally, the set of trees on pairs of naturals whose bodies admit full Borel uniformization is $\boldsymbol\Sigma^1_2$-complete by the Adams--Kechris theorem \cite{rootAK}, in the form proved in \cite[Corollary 3.2]{rootTV}. The continuous conversion between parameters and trees gives the upper bound and hardness on parameters. Continuity of $P$ and its section transfer both statements.
\end{proof}

For the full tree there is a continuous rule. For the empty tree there is no Borel rule, despite the second option being available for every challenge. An intermediate example requires $y(0)$ to be the parity of the first nonzero position of $x$ whenever one exists. This is closed and has a Borel rule. Approaching the zero stream along both parities rules out continuity. These examples use the same two lists of observations.

\clearpage

\section{One comparison in arithmetic, geometry and computability}\label{root:bridge}

In one geometric realization an order of vanishing can be detected by counting points of an infinitesimal neighbourhood. In another, the order of entire \emph{sets of experiments} can be detected by whether the solutions to one problem compute the solutions to another. We give a joint statement and work through a case in which comparing the zero sets over all fields would give a wrong answer.

Fix two libraries on chosen residue branches in the integral version of Theorem~\ref{eng:Z}. Use a polynomial substitution $\phi:R_X\to D=R_Y$, a computable monotone change $u$ of the finite resource vectors and a specified nonempty selection of labels among $G,L$. Write
\[
       J_{\ell,s}=D\phi(I^X_{\ell,s}),\qquad
       K_{\ell,s}=I^Y_{\ell,u(s)}.
\]
All polynomials here are formal polynomials over the integers. A branch first freezes a residue decision and then retains the resulting polynomial. We do not ask an arbitrary coefficient ring to make an integer residue decision.

\begin{theorem}[Equivalent comparisons]\label{root:unify}
From the data above one can construct finitely many pairs of smooth diagrams of single catalecticant rank loci and two indices $i,j$ for the fixed manifold of Theorem~\ref{root:orderthm}. The following assertions are equivalent.
\begin{enumerate}
\item For every stock and each selected label, vanishing of the affordable tests of $Y$ forces vanishing of the corresponding tests of $X$ after substitution, over every commutative ring with identity.
\item The implication holds over every finite local ring.
\item Each listed source generator of cost $b$ is, after substitution, a polynomial combination over $D$ of listed target generators of the same label of cost at most $u(b)$.
\item On each diagram pair the two normalized lift counts agree at all paired residue points over finite fields, over every finite local test ring as in Theorem~\ref{geom:detect}.
\item $D_i\le_m D_j$ for the degree sets in~\eqref{root:prime}.
\item $D_i\le_T D_j$.
\item $b_i\le_T b_j$ for the unique spherical classes of the second family.
\end{enumerate}
One can impose the quantitative requirements of Theorem~\ref{geom:effective} on the diagrams. For a fixed ring, fixed cost coordinates and identity changes, the assignment of an index to each library is independent of its comparison partner.
\end{theorem}
\begin{proof}
Apply a quotient map $D\to D/K_{\ell,s}$ in the first assertion. This recovers $J_{\ell,s}\subseteq K_{\ell,s}$ for each $(\ell,s)$. Conversely inclusion is preserved by applying any coefficient homomorphism. Theorems~\ref{eng:compare} and~\ref{eng:Z} give equivalence with the second and third assertions. In particular testing a generator at its own cost is sufficient by monotonicity of $u$. For that generator $g$ and cost $b$ apply Theorem~\ref{geom:effective} to
\[
                      I=I^Y_{\ell,u(b)},\qquad J=(\phi(g)).
\]
Take all the resulting pairs. By Theorem~\ref{geom:detect} the count test is exact. It uses the zero section of an extra equation with no linear part, so a discrepancy cannot be concealed by the tangent normalization.

Now use the two enumerations of triples in Corollary~\ref{root:translate}, over $\mathbb Z$ in place of $\mathbb Q$. Integer polynomial combinations are still enumerable. The sets enumerated are respectively the graphs of membership in $J_{\ell,s}$ and $K_{\ell,s}$. Apply Theorem~\ref{root:orderthm}. All constructions of indices precede the decision whether inclusion holds. The final assertion follows by using the same enumeration convention for both sides.
\end{proof}

There is no conflict between Corollary~\ref{root:pi2} and decidability here. A comparison problem on a special class of indices can be decidable even when comparison on all indices is complete for a level of the arithmetical hierarchy. The proof gives an algorithm translating queries under inclusion. It need not decide membership in either degree set.

\subsection{A worked comparison with no difference over fields}

Take one cost-zero observation on two integer inputs,
\[
                          f_n(a;x,y)=a^nxy,\quad n\ge1 .
\]
Use modulus one. Both its ideals at every stock are $(a^n)$, since the two coordinate increments read $a^n$ and all differences are multiples of it. For the comparison from $n$ to $m$ in the theorem, the direction is
\[
                (a^n)\subseteq (a^m)\quad\Longleftrightarrow\quad n\ge m.
\]
This direction is easy to reverse inadvertently. The \emph{target's} vanishing must force the source's. Over fields, all the positive exponents have identical vanishing tests. If $n<m$, take $a=t$ in $\mathbb F_2[t]/(t^{n+1})$. The target vanishes but the source does not.

There is also a direct numerical witness for the lift comparison. Over $U=\operatorname{Spec}\mathbb Z[a]/(a^m)$ the two spaces before passage to rank loci have coordinates $a,z$ and the smaller imposes $z^2a^n=0$. Use the point $a=z=0$ in characteristic two. Both tangent dimensions in the fibre are two because $m\ge2$. To get a strict inequality choose
\[
              C=\mathbb F_2[t,w]/(t^{n+1},w^3),\qquad a=t,\ z=w .
\]
The maximal ideal is $(t,w)$ and $t^nw^2$ is a nonzero member of the monomial basis. This lift is lost in the smaller space. The normalization is identical, so the counts differ strictly. The witness remains after finite residue extension, as needed if the smooth diagrams require extending the residue field. In the topological realization the same calculation says that the degree set for $n$ cannot be decided using even adaptive queries to the one for $m$. At every compact stage both permit all degrees.

\subsection{From one scalar measurement to an arbitrary affine scheme}

Write $I=(g_1,\ldots,g_h)$ in $\mathbb Z[a_1,\ldots,a_v]$, and use a single polynomial
\[
                         F_I(a;x,y)=\sum_{\nu=1}^h g_\nu(a)x_\nu y_\nu .
\]
Its global and local interaction ideals for modulus one equal $I$. All differences are in $I$, and increments supported on the two copies of the $\nu$th unit vector read $g_\nu$. Thus for every commutative ring $C$, testing that all interactions vanish recovers exactly
\[
                          \operatorname{Hom}(\mathbb Z[a]/I,C).
\]
This is a natural identification in $C$, including for nonreduced rings. In this sense the input of the comparison theorem already contains all affine schemes of finite presentation over the integers. The difficult extra assertion of Section~\ref{geom:mainsection} is that highly constrained matrices with repeated coefficients and low rank relative to their size still retain the local geometry.

\begin{corollary}\label{root:orderideals}
In a fixed finite number of variables the assignment just described embeds the inclusion order of ideals in the Turing degrees. For incomparable ideals $I,J$ the image of $I+J$ is strictly above the Turing join of their images.
\end{corollary}
\begin{proof}
Use the single readouts in Theorem~\ref{root:unify}, with fixed identity comparisons, modulus and costs. Different generating lists of the same ideal give equivalent oracles. By the union calculation following Corollary~\ref{root:pi2}, a program enumerating the union of the two triple sets gives a join of the oracles. If $I,J$ are incomparable then $I\cup J$ is strictly smaller than $I+J$, by adding elements outside the opposite summands. Thus the triple set for the sum strictly contains the union. Theorem~\ref{root:orderthm} reflects this strict inequality.
\end{proof}

\subsection{An exact passage for individual arithmetic witnesses}

The comparison construction added independent columns on purpose. There is a second route that introduces no extra Turing information in any individual solution. It starts with equations themselves.

\begin{proposition}\label{root:directwi}
Let a program enumerate constraints on an integer sequence, each a decidable predicate of finitely many named entries, with a uniform algorithm for the predicates. On an effectively chosen mark of the fixed $U$ the entire space of solutions is computably homeomorphic to the spherical classes evaluating to one. The projection from retractions has a continuous section. The statement also holds for a finite integer tuple by padding the remaining entries with zero.
\end{proposition}
\begin{proof}
For each listed constraint enumerate all assignments to its finite support, and on failure enumerate every prefix through the largest used index agreeing there. A false nullary predicate forbids the empty prefix. Dovetail the enumerations. This produces an index $e$ for the effectively closed set of solutions. Apply Theorem~\ref{root:witness}, including its extra disjoint blocks.
\end{proof}

For instance, take the difference systems in Theorem~\ref{root:diff}, with the variables expressed in fixed integer coordinates. The resulting retraction exists exactly when $n\in E$. On yes instances its components correspond to \emph{all} assignments of the system, including frame choices. The conversion into a difference system made no promise of uniqueness above a witness of the original Diophantine predicate. Proposition~\ref{root:directwi} preserves precisely what is presented to it.

More generally a uniform transformation between solution spaces computed by finite coordinate queries gives a continuous map on the geometric component spaces. Lift it to a continuous map on the spaces of retractions by precomposing with projection and postcomposing with the section. These lifts compose exactly, since the middle projection cancels the middle section. The lift of the identity is the retraction onto the chosen representatives. It need not be the identity on the full mapping space.

\subsection{One binary input with the same phase boundaries in four settings}

The order embedding purposely changes computational degrees. In contrast, a decision predicate can be transported unchanged, with its bit complexity, to all the following tasks at once. We spell out the encodings to exclude a subtle ambiguity about images of reductions.

\begin{theorem}[Common input]\label{root:common}
Fix any nonzero integral bilinear map $B$ and any finitely generated group $G$ of polynomial growth that is not virtually abelian. There are two fixed tensor formats, one word pattern in $G$, one open five-manifold as in Theorem~\ref{root:witness} and a single convention for reading a binary integer $e$ with the following property. Each library, integral specialization and stock determines a finite prefix, followed by an arbitrary input string. The following predicates of this same integer agree:
\begin{enumerate}
\item the three decisions of Theorem~\ref{trn:twoThresholds};
\item integral solubility of a bounded-pathwidth system of differences of $B$ with offsets from a fixed finite set;
\item solubility of a bounded-pathwidth system of differences of the fixed word pattern in $G$ with constants from a fixed finite set;
\item existence of a retraction onto a two-sphere of class $P_*+eR_*$.
\end{enumerate}
Every system in item 2 is soluble over $\mathbb Z[1/2]$ and $\mathbb Z[1/3]$, every system in item 3 is soluble in every finite quotient, and in item 4 every compact subset containing the mark retracts onto it. Moreover the path-component space in item 4 is discrete and in computable bijection in degree coordinates with the integral solutions in item 2.

With input $e$, these problems are in P, NP-complete and computably enumerable complete respectively in the three cases of Theorem~\ref{eng:activation}, with the same effectively specified boundaries. For items 2 and 3 one may instead take as input the explicit canonical constructed strings, rejecting noncanonical strings, with the same conclusions.
\end{theorem}
\begin{proof}
Let $S$ be the single computably enumerable set of integers in the proof of Theorem~\ref{trn:twoThresholds}, using its convention on malformed suffixes. The two tensor formats are those constructed there. Apply Theorem~\ref{root:diff} to $S$ and $B$. To see the uniformity for item 3, fix the particular representation of $S$ used in the proof of Theorem~\ref{root:growth}. Both lists of systems are computable in time polynomial in the length of $e$. No enumeration of solutions is performed to output them.

For the last item, given $e$ impose the equations of item 2 on a finite initial list of integral coordinates and set every later coordinate to zero. The list length is computed from $e$. A tuple failing an equation and a nonzero padding entry both give finite evidence, so these solution spaces form a uniformly effectively closed family. Each is discrete, because fixing the initial tuple isolates a point. Use this family in Lemma~\ref{root:address}, with $e$ itself as the address. Add this block by the cross equations of Proposition~\ref{root:spectra} and include its two addressing coordinates at the first compact stage. The arguments proving Theorem~\ref{root:witness} apply unchanged. Thus no bound on the length of an index obtained by a general enumeration theorem is needed. The mark is represented by its coefficients in a fixed basis, not by an explicit triangulation of a possibly complicated embedding.

For the assertion on explicit strings one can enforce an easily inverted syntax without changing any equation of the arithmetic part. Prepend a separate block per bit, in order from the leading one. In a block use one copy for zero and two copies for one of the tautology
\[
                  B(X,Y)-B(X,Y)=0
\]
or its word counterpart, with distinct fresh variable names per block, using a separate naming range, in a fixed order. End the prefix with a delimiter in the syntax of the list (equivalently, a prescribed change of variable naming range). Compare the rest of the input byte for byte with deterministic recomputation after recovering $e$. Use the system including these tautologies also for item 4 if that convention is used. The free coordinates add no solubility conditions, are included in the finite tuple, and affect neither bound on the layout. The encoding and recognition costs are polynomial. This proves equivalence in both directions, mapping invalid strings on the reverse decision reduction to a fixed malformed suffix. With a prefix fixed, feasibility in the specified size convention is exactly the source decision. Apply Theorems~\ref{eng:activation} and~\ref{eng:ideals}.
\end{proof}

Here the geometry of a family of marks, the arithmetic of a tensor entry and a choice of syntax in a word system all implement the same \emph{language}. The independent-variable padding just used is inessential for hardness. It is relevant for an upper bound on the image language when the binary parameter is no longer supplied. Claiming the same upper bound for arbitrary systems in the full target language would undo this step.

\begin{example}
Use the parity and determinant library of Section~\ref{trn:joint}. Freeze $a=1,b=3$. A stock of $(1,0)$ gives the NP-complete case simultaneously in all four settings. Raising the stock to $(1,1)$ permits $2xy$ and activates the undecidable case. If $b$ is changed to $1$, the same increase in resources makes no difference. In either situation every finite quotient of the group and every compact piece of the manifold gives the affirmative answer. The two calculations changing the outcome are only $b-a=2$ and $b-a=0$. The long part of the proof is establishing that those are sufficient calculations.
\end{example}

\section{Prediction from physical data}\label{root:motion}

The logical distinctions in this paper have consequences for how one should formulate a complexity claim about dynamics. Doron-Arad and Mossel \cite{rootBody} prove PSPACE-hardness for a three-body prediction task with rational data, even with planar collision-free trajectories on the prediction interval and fixed prediction time. Their theorem supplies a simulation. The question whether \emph{all} inputs to a given problem admit a polynomial-space algorithm requires a separate argument. Earlier general results on complexity of differential equations, length, precision and robustness include \cite{rootODE,rootBlanc}. We give two sufficient mechanisms for an upper bound. The first uses recovery of a program, the second applies directly to motion without a program.

\subsection{How much of a program must be recovered?}

Let $P$ be a language of formatted, prenex quantified Boolean formulas, with a polynomial-time format check. It is convenient to allow the quantifier-free case, a purely existential block, a universal block followed by an existential block, and arbitrary alternation. Take a polynomial-size Boolean circuit for the matrix. All variables are bound. Define the permission set of the empty prefix to be empty, of an existential block alone to be $\{A\}$, of a universal block optionally followed by an existential block to be $\{B\}$, and of every other nonempty prefix to be $\{A,B\}$. Consecutive identical quantifiers belong to a single block. Thus $A,B$ describe the \emph{complete prefix}, with the last case permitting unbounded alternation. They are not two separately identified forces.

\begin{proposition}[Readable inputs]\label{root:prefix}
Suppose a polynomial-time compiler $c$ from such formulas to physical instances has correct yes and no answers. Suppose the image has a polynomial-time decoder $d$ recovering the original formula, defined within a fixed polynomial time bound also off the image, where it may fail. Then the languages of affirmative images with permission sets contained in a prescribed stock, rejecting all other strings, are in P, NP-complete, $\Pi_2^{\rm P}$-complete and PSPACE-complete for the four stocks $\varnothing,\{A\},\{B\},\{A,B\}$ respectively.
\end{proposition}
\begin{proof}
Check $c(d(x))=x$ after checking the decoder output syntax, rejecting on failure. This recognizes the image, so the permission test costs polynomial time. Evaluate the recovered formula by the corresponding quantifier procedure, using depth-first evaluation for unbounded alternation. Conversely satisfiability, universal-existential circuit truth and fully quantified truth reduce by applying $c$. For the fixed prefixes the input bits of a polynomial-time predicate can be wired into a polynomial-size Boolean circuit. The unbounded assertion uses the usual quantified formula theorem \cite{engStockmeyer,engCKS}. This proves both directions.
\end{proof}

For any polynomial-time compiler, even without injectivity, the proposition applies to the \emph{enlarged} input consisting of the formula and its compiled data with a consistency check. Keeping that auxiliary copy changes the question. A particularly instructive failure would be to encode the formula by translating the entire configuration and then to claim recovery from inter-body distances. Translating all positions by a common vector leaves those distances unchanged. A decoder using only relative positions would still have to be proved.

Some transformations do preserve an unlabelled measurement exactly. For example, for masses $m_i>0$ write Newton's equations in gravitational units as
\[
       q_i''=F_i(q)=\sum_{j\ne i}m_j
                       \frac{q_j-q_i}{\|q_j-q_i\|^3}.
\]
If the time horizon is $T>0$, replacing velocities by $T$ times their original values and masses by $T^2$ times their original values gives at time one the positions at time $T$, by differentiating $q_i(Tt)$. Rationality and polynomial description length are preserved for binary rational $T$. The initial positions, mass ratios and final distances are unchanged. This exact conversion cannot by itself read an encoded formula.

\subsection{A geometric bound on rapid encounters}

Here is a calculation on arbitrary collision-free three-body trajectories. For $r_{ij}=\|q_i-q_j\|$, put
\[
 U(t)=\max_{i<j}\frac{\|q_i'-q_j'\|}{r_{ij}},\qquad
 \Omega(t)=\max_{i<j}\sqrt{\frac{m_i+m_j}{r_{ij}^3}},\qquad
 L=\int_0^T U(t)\,dt .
\]
The quantity $L$ is unchanged by translations, boosts, orthogonal transformations and positive changes of space and time units with masses scaled to preserve Newton's equation. It bounds variation of all log distances and length of all the normalized relative direction curves, since the corresponding derivatives are bounded by $U$.

\begin{proposition}\label{root:motionlength}
With absolute constants, every collision-free three-body trajectory satisfies
\[
                     \int_0^T\max\{U(t),\Omega(t)\}\,dt
                                   \le C(1+L).
\]
\end{proposition}
\begin{proof}
At a fixed time write $a_i=q_i''$. First,
\[
               c\Omega^2\le\max_{i<j}
                  \frac{\|a_i-a_j\|}{r_{ij}}\le C_0\Omega^2.
\]
For the upper bound the mutual force gives the claimed scale. Put $\rho=\min(r_{ik},r_{jk})$ for the third body. If $r_{ij}\ge\rho/4$, bound the two fields separately by $m_k/\rho^2$. Otherwise integrate the derivative of $z/\|z\|^3$ along the connecting segment, where distances are at least $3\rho/4$. Both estimates give at most $C_1m_k r_{ij}/\rho^3$.

For the lower bound let $M=\sum m_i$ and $R=\max r_{ij}$. Expanding the pair sums and using $\sum m_i a_i=0$ gives
\[
 \sum_{i<j}m_im_j(q_i-q_j)\cdot(a_i-a_j)
                         =-M\sum_{i<j}m_im_j/r_{ij}.
\]
Hence the maximum ratio is at least $M/R^3$. If $M/R^3<\delta\Omega^2$, a pair attaining $\Omega$ has separation at most $\delta^{1/3}R$. The third body is at distance at least $R/2$ from both for small $\delta$. Its contribution to the ratio is at most $8C_1M/R^3$, less than half the mutual term for $\delta$ sufficiently small. This proves the two bounds.

Consider a subinterval starting at $t_0$ with $\int U\le\eta$, for a small absolute constant $\eta$. Each relative vector moves by at most $(e^\eta-1)$ times its initial length, by integration and the log-distance bound. Thus $\Omega$ is comparable to $\Omega_0=\Omega(t_0)$. The acceleration difference of a pair varies from its initial value by at most $C_2\eta\Omega_0^2r_{ij}(t_0)$. Here is a direct justification. For the mutual field and in the far case $r_{ij}(t_0)\ge\rho(t_0)/4$ apply the derivative bound separately along the short displacements. In the close case write the difference of the third body's fields as the integral of the derivative times the connecting vector. The latter changes by $O(\eta r_{ij}(t_0))$. The segment moves by $O(\eta\rho(t_0))$ if the two distances are comparable, as they are in this case. The second derivative of the field is bounded by $C_3/\rho(t_0)^4$ on the swept segments. These estimates give the stated variation.

Choose the pair giving the lower bound at $t_0$. Project its relative position onto the initial direction of its relative acceleration. On the whole interval its second derivative is at least $c\Omega_0^2r_{ij}(t_0)/2$ for small $\eta$. Over duration $h$ the sum of endpoint values minus twice the midpoint is at least $c\Omega_0^2r_{ij}(t_0)h^2/8$. The displacement bound makes this at most $O(\eta r_{ij}(t_0))$. Hence $\int\Omega$ on this interval is bounded by an absolute constant. Cut into at most $1+L/\eta$ such intervals by accumulating $U$. Summing proves the result.
\end{proof}

This estimate charges a high gravitational frequency to actual relative motion, even near a turning point where instantaneous speed can be small. It does not give a polynomial bound on $L$ in terms of the bit length of arbitrary initial data.

\subsection{A space bound by interpolating the rounding errors}

Fix the spatial dimension and number of bodies. For a binary rational input of length $n$ take time one and a rational distance threshold. Let $p(n)\ge1$ be a fixed integer polynomial. Make the following promise for every measurable additional acceleration $u$ of norm at most $\epsilon=2^{-p(n)}$ per body, including zero. The forced motion exists through time one, has all pair distances at least $\rho=2^{-p(n)}$ and ends strictly on the same side of the threshold for the chosen pair. Norms of positions or velocities below are maxima of the Euclidean norms per body.

\begin{theorem}[Forced trajectories]\label{root:robust}
On this promise the side of the threshold is decidable in polynomial space. No formula or encounter program is required as part of the input.
\end{theorem}
\begin{proof}
Let $M$ be the sum of the masses and $V_0$ the maximum initial speed. On separations at least $\rho/2$ the force is bounded by $A=4M/\rho^2$. On a segment of configurations with such separations its Lipschitz constant is at most $K=32M/\rho^3$, by the derivative bound. Use $V=V_0+A+2$ as an upper bound on speeds of admissibly forced trajectories. These quantities can be replaced by larger positive dyadic bounds using $O(n+p(n))$ bits in the exponent and, here, also in the length of the resulting integers.

At a current state $(q,v)$ take a dyadic step $h=2^{-l}$ and approximate $F(q)$ by $\tilde a$ within $\epsilon/8$. Compute
\[
                q+hv+\tfrac12 h^2\tilde a,\qquad v+h\tilde a
\]
and round both to a fixed dyadic grid, with errors $e_q,e_v$ of norm at most $\xi$. Take the initial state exactly. Join the rounded data by the curve, for $0\le t\le h$ and $s=t/h$,
\[
    Q(t)=q+tv+\tfrac12 t^2\tilde a+
         (3s^2-2s^3)e_q+h(s^3-s^2)e_v.
\]
It matches both positions and velocities at both ends. Its second derivative differs from $\tilde a$ by at most $10\xi/h^2$ when $h\le1$. Its displacement from $q$ is at most
$D=hV+h^2(A+1)+2\xi$. Choose $l=O(n+p(n)+1)$ sufficiently large and $\xi\le\epsilon h^2/80$ dyadic so that $D\le\rho/4$ and $KD\le\epsilon/4$. All inequalities can be enforced using the preceding dyadic bounds.

Inductively the current state is reached by an admissible forcing up to that time. Extend that forcing by zero to apply the promise, so separations at the start are at least $\rho$ and the speed bound applies. The displacement estimate puts the entire segment from $q$ to each $Q(t)$ in the region of separations at least $\rho/2$. Thus
\[
         \|Q''(t)-F(Q(t))\|
                \le 10\xi/h^2+\epsilon/8+KD\le\epsilon .
\]
This defines the next piece of admissible forcing. At the finitely many joints choose arbitrary values of the forcing within the bound. The interpolant is continuously differentiable with absolutely continuous velocity, which suffices for the integral equation. The induction is valid since a forcing already constructed on a prefix can always be extended by zero, and away from collisions the solution is unique.

The final rounded position is therefore the endpoint of an admissibly forced trajectory. Compare its squared distance with the squared nonnegative threshold exactly, handling a negative threshold directly. The grid, counter and state have polynomial bit length, since even unrounded position magnitudes are bounded by the initial magnitudes plus $V$. Force approximation uses rational arithmetic and square-root bisection to polynomial precision. In detail, for a distance in $[\rho,2(\max_i\|q_i(0)\|+V)]$ the derivative of its inverse cube has magnitude at most $3/\rho^4$, so polynomially many guard bits suffice for the products by masses and coordinate differences. Reuse memory on the $2^l$ steps.
\end{proof}

The purpose of the cubic correction is to convert roundoff at a position register, which is not an acceleration, into a genuine force over the step. The promise controls the answer along that force. We never assumed that the computed positions shadow the unforced orbit. To combine this upper bound with a hardness construction one must prove the same quantitative promise for every output of that construction. Collision avoidance alone does not supply it.

\section{Which conclusions travel together?}\label{root:status}

Consider a choice of polynomial updates, parameters and budgets. The following three questions can now be answered in quite different ways.
\begin{enumerate}
\item \emph{What can I express?} Run the finite experiment construction and retain its actual witnesses. On the integer branches evaluate the two lists and take minimal costs of surviving tests. Even if feasibility at the given budget is undecidable, this calculation terminates.
\item \emph{Would another library suffice?} Specify a substitution and a resource comparison. If the requirement is implication of vanishing under arbitrary change of coefficients, produce the identities of Theorem~\ref{root:unify} or separate the tests at a finite local ring. A source generator failing the identity gives the label and stock of a failure. A comparison only at a particular integer value is a weaker requirement.
\item \emph{Can I export the answer?} For the fixed families of Theorem~\ref{root:common} use the same prefix and suffix in every model. If a witness is needed, the components in the retraction construction recover the assignments of the specified bilinear system. If only an order is needed, the independent columns in Theorem~\ref{root:orderthm} make arbitrary oracle comparisons exact. Those columns would be inappropriate in a proof that purported to preserve the original witness's Turing degree.
\end{enumerate}

The following distinctions explain the scope and provenance of the main arguments. Results already available in earlier work are used as such, even where it is convenient to give their proofs again.

\paragraph{Finite observations and expressive power.}
First-order compactness, minimax decision trees and the polynomial method for queries are classical \cite{rootMarker,rootBDW}. The finite obstruction in Theorem~\ref{root:cost} uses the dimension after restricting monomials to the actual worlds and separates the number of possible answers from that dimension. The use of existential conjunctions, invariance under operations and Boolean clones has earlier foundations in \cite{engGeiger,engPost}. The five evaluation bounds use the address-circuit model, alternation \cite{engCKS} and the specified leaf constants. The reverse construction in Theorem~\ref{eng:gates} and the upper bounds on arbitrary syntax for its tables are distinct from a functional completeness criterion.

\paragraph{Polynomial identities.}
The Hilbert method and its use for transducers predate this work \cite{engSeidl,engHilbert,engSchmude}. Theorem 15 of \cite{engBS} assumes a computable commutative ring without zero divisors. Here we obtain actual tests before specialization, including rings with zero divisors. The proof uses effective primary decomposition, integer localization and truncated Witt operations. The potentially enormous height of the tests is a consequence of the lower bound of \cite{engBDSW}. In particular the construction is an algorithmic finiteness theorem. It supplies no general small bound useful for a search by brute force.

\paragraph{Bilinear and group equations.}
Manin's Conjecture 7.2 \cite{rootManin} is a historical address for the bilinear problem. The adjoint interpretation and integral classification appear in \cite{rootGanz}. The group dichotomy without our restrictions follows from \cite{rootGMO1,rootKP}. The number-field definability step remains external. Theorems~\ref{root:diff} and~\ref{root:growth} put the arithmetic in differences with finite offsets, bounded layout and simultaneous local solutions. The reduction needs a fixed finitely generated group. It is not an algorithm on arbitrary presentations.

\paragraph{Tensors and limits.}
Exact tensor rank hardness and universality results include \cite{trnHastad,trnHillar,trnShitov,trnSchaefer}. For border rank the starting reductions here are the preprints \cite{trnGanzBorder,trnGanzGap}. In particular the identity with vertex cover is credited at its statement. We use the limiting plane again with deletion, symmetric moments and sparse graph constraints to obtain Theorem~\ref{trn:smooth}. Its smoothness is a statement about the hypersurface of a form. It must be distinguished from smoothability of an algebra, which concerns deformation of a finite scheme. The erasure curve refers to specified label quotients. The placement result compares different groupings and prices. No universal additivity of tensor rank is used.

For integral tensors the one-entry construction in \cite{trnGanzInteger} motivates both the communication question and the question about powers in its Section 12.3. Theorems~\ref{trn:exchangeThm} and~\ref{trn:exp} give opposite behaviours under the two specifications. The local polynomial strategy announces the two private lists. Requiring the parties also to produce a common third factor would alter the model. For the placed partition tests we use the broadcast result of \cite{trnSun}. The rank fraction calculation in \cite{trnTate} motivates the amplification argument. None of these applications needs a conclusion about the Tate conjecture.

\paragraph{Singularities.}
The input to the construction comes from the universality theory of \cite{geomVak,geomLee,geomErm}. The numerical exponents are related to the established extremal theory of Gorenstein Hilbert functions \cite{geomStan,geomMNZ}. The joint conclusion in Theorem~\ref{geom:main} concerns arbitrary prescribed type, simultaneous equality of local ideals at the interior splits and optimal growth exponents as the number of variables increases. The degree can depend on the type. The cubic system of Theorem~\ref{geom:cubics} and the graded schemes of Theorem~\ref{geom:tensors} do not prove the corresponding unrestricted cubic assertion. The effective construction in Theorem~\ref{geom:effective} has no polynomial size guarantee. In particular the hardness on smooth cubics is proved separately.

\paragraph{Topology and choice.}
The Whitehead-product encoding is an established technique in map extension \cite{rootCadek}. The six-dimensional results and the five-dimensional question in \cite{rootSix} are antecedents. The additional constructions here include a single open five-manifold with one end, continuous representatives, exact component spaces and two affine families reflecting the same order. The computability proof uses finite injury \cite{rootFried,rootSoare}. The descriptive complexity of full uniformization of closed relations is imported from \cite{rootAK,rootTV}. The reduction makes every challenge solvable with a fixed component quotient type while retaining the selection question. No claim of computability for a choice of actual smooth embeddings or continuous representatives in arbitrary metric encodings is made.

\paragraph{Interpreting a classification.}
Theorems~\ref{root:unify} and~\ref{root:common} separate two senses of universality. In the former each missing polynomial consequence can be exposed by another mathematical object, even though feasibility of individual equations may already be undecidable. In the latter a single language reappears with the same yes instances. For a new system the pertinent mathematical question is which readings, simulations and recovery maps its own structure supports. A proof of one implication can transfer a lower bound. An exact classification needs enough information to establish the reverse direction as well.

\medskip
\noindent\textbf{Preparation and scope of verification.}
This manuscript was prepared primarily with OpenAI Codex, including mathematical drafting, literature search and cross-checking of arguments. The proofs are written mathematical arguments. The manuscript makes no claim of formal verification, independent peer review or exhaustive priority.

\clearpage\phantomsection

\end{document}